\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,longtable,enumitem}
\usepackage{graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{float,flafter}
\floatstyle{ruled}
\newfloat{algorithm}{tbp}{loa}
\floatname{algorithm}{Algorithm}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\usepackage{needspace}
\hypersetup{pdftitle={Explicit Polynomial Bounds for Linear Programming and Maximum-Norm Fixed Points},pdfauthor={Mohammad Hajiaghayi and Danny Mittal}}
\setlist{topsep=4pt,itemsep=1.5pt,parsep=0pt}
\AtBeginDocument{\fontsize{10.95}{13.2}\selectfont}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{.05\textwidth}\setlength{\rightmargin}{.05\textwidth}}\item[]\begin{center}\textbf{Abstract}\end{center}}{\end{list}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\RR}{\mathbb R}

\newcommand{\EE}{\mathbb E}
\newcommand{\softO}{\widetilde O}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Slots}{\mathcal S}
\title{\bfseries Explicit Polynomial Bounds for Linear Programming\\
and Maximum-Norm Fixed Points\thanks{An initial version of this paper
appeared on December~8, 2026. This version lowers the fixed-point
bounds from dimension exponent $29.67$ to $26.159$ for polylogarithmic
precision length, and from total degree $40.967$ to $28.336$ for
precision length linear in the dimension,
and lowers the linear-programming exponent from $60.71$ to $33.15$,
with rewritten proofs. It presents the fixed-point result first and
adds Appendix~\ref{app:model}, which explains the choice of model for
linear programming.}}
\author{Mohammad Hajiaghayi\\
University of Maryland, College Park\\
\texttt{hajiagha@umd.edu}
\and Danny Mittal\\
University of Maryland, College Park\\
\texttt{dannymittal@gmail.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Strongly polynomial linear programming and polynomial-time computation
of fixed points of maximum-norm contractions connect numerical
optimization to several longstanding questions in game solving.
OpenAI's November 2026 framework establishes both results without
specifying the degrees of the resulting polynomials. Earlier work on
contractions gave polynomial query bounds (Chen, Li, and Yannakakis,
STOC 2024) but no polynomial-time algorithm. For linear
programming, a direct accounting of the price search with OpenAI's
parameters gives a polynomial upper bound of degree in the hundreds.
By refining the search and its implementation, we obtain a bound of
$O((m+1)^{33.15}+(m+n+2)^9)$ charged operations for $m$ inequalities
and $n$ variables, with exact optimality,
unboundedness, or infeasibility certificates and polynomial rational
heights. For a maximum-norm contraction in dimension $d$, with gap at
least $2^{-b}$ and requested location error $2^{-k}$, let
$L=2+b+k+\lceil\log_2(d+2)\rceil$. We obtain external bit work
\[
 O\!\left(\min\{d^{26.159}L^{2.935},\,d^{26.322}L^{2.014}\}
 +\min\{d^{24.731}L^{3.605},\,d^{27.168}L^{3.001}\}\right),
\]
including oracle communication.
The map's evaluation work is additional. For polylogarithmic $L$, the
dimension exponent is $26.159$ up to logarithmic factors. For $L=\Theta(d)$,
the total degree is $28.336$. The common construction uses
independent integer guesses for pairwise comparisons, signed weights on
the ranks of an expert's options, and recursion schedules
that place larger expert descriptions at shallower depths. For linear
programming, we price signed markets by comparing them with temporary
winner markets on larger tuples; anisotropic sign compression and exact certificate recovery
close the strongly polynomial accounting. For fixed points, oracle labels
act as an infinitesimal second coordinate. This lets a recursive call
return a list of price quantiles, and a single coupling argument
handles violations of both signs. We also explain the polynomial
consequences for simple stochastic, mean-payoff, and parity games, and
the related problems identified by Soleymani and Farina.
\end{abstract}

\section{Introduction}\label{sec:intro}

The difference between polynomial time and strongly polynomial time
is a question about what an optimization algorithm must learn from
numerical data. A rational linear program may have a short list of
constraints but coefficients with arbitrarily long encodings. The
ellipsoid method makes the total binary input length polynomially
manageable~\cite{khachiyan1980,gls1981}. A strongly polynomial algorithm
must additionally bound its number of arithmetic operations using only
the numbers of constraints and variables, while keeping intermediate
rationals polynomially short. The general problem is Smale's ninth problem. The November 24, 2026
OpenAI preprint gives a strongly polynomial algorithm~\cite{openai2026}. The same preprint gives polynomial-time
approximation of fixed points of maximum-norm contractions, with
logarithmic dependence on the inverse contraction gap.

These two results share a method, not merely a source. Both reduce
to finding prices from signs that are reliable only at coordinates
of largest violation. A recursive learning procedure amplifies this
limited feedback. Its apparent simplicity hides substantial work:
every proposal requires optimization over an enormous implicit
collection of experts, and the distribution on those experts depends
on the preceding recursive history. The source proves that these
operations can be implemented in polynomial time. It does not state
a numerical degree for either complete algorithm.

\paragraph{Our contribution.}
We make these degrees explicit and reduce them by analyzing the
search, its representation, and its numerical requirements together.
For linear programming, the large exponent in a direct analysis of
OpenAI's algorithm comes from two costs that compound. The demand range
in the original calibration bounds the number of price proposals, and
the cost of optimizing each market grows with the history of earlier
proposals. Section~\ref{lp:reference-bound} works out this dependence
for an implementation using the calibration, market parameters, and
price selection rule of OpenAI~\cite{openai2026}. We reduce the demand
range and the work per proposal, obtaining
$O((m+1)^{33.15}+(m+n+2)^9)$ charged operations for a linear program
with $m$ inequalities and $n$ variables.

For a contraction in dimension $d$, let $b$ bound the binary
logarithm of the inverse contraction gap and let $k$ specify
the requested binary location accuracy. Define
$L_d:=2+b+k+\lceil\log_2(d+2)\rceil$, which combines those parameters
with the coordinate-index length. Table~\ref{tab:tradeoff} gives the
bound in the two regimes of interest. This counts external bit work on a finite-word
random-access machine, including all query and answer bits. An
implemented evaluator contributes its own running time. Giving
both exponents makes the improvement meaningful when the
contraction gap or requested error is very small.

\begin{table}[ht]
\centering
\begin{tabular}{lcc}
\toprule
Precision length & External bit work & Exponent of $d$\\
\midrule
$L_d\le d$ & $O(\min\{d^{26.159}L_d^{2.935},\,d^{26.322}L_d^{2.014}\})$ & $26.159$ at $L_d=O(\log d)$\\
$L_d>d$ & $O(\min\{d^{24.731}L_d^{3.605},\,d^{27.168}L_d^{3.001}\})$ & $28.336$ at $L_d=\Theta(d)$\\
\midrule
Previous version & $O(\min\{d^{29.67}L_d^{27.88},\,L_d(d+L_d)^{39.967}\})$ & $29.67$ and $40.967$\\
\bottomrule
\end{tabular}
\caption{Work to locate the fixed point to accuracy $2^{-k}$. The schedule of Section~\ref{sec:fixedpoints} depends on the ratio $\log L_d/\log d$. The last row gives the bound of the first version of this paper for comparison.}\label{tab:tradeoff}
\end{table}

\paragraph{The common idea.}
The polynomial degree is driven by two competing choices. More
guessed coordinates per expert improve the amplification of
feedback, but increase the dimension of the arrangement needed
to maintain the experts' weights. Using the same choice at every
depth pays the expensive representation at the numerous deepest
calls. We instead decrease the number of guesses with depth and
balance all endpoint costs. An expert guesses each pairwise
comparison among its slots independently. A price history then
consists of one-dimensional cuts, and within a short block the
market can be priced from a fixed product measure instead of the
actual weights. Near the root we replace the winner rule, under
which the best option receives the whole bid, by signed weights on
the ranks of the options. This increases the amplification of
feedback per level, at the price of a market that is harder to
price. The LP analysis also compresses logarithmic comparisons in
unequal coordinate ranges. The fixed-point analysis lets a call
return a list of price quantiles instead of a single median, and
uses the oracle labels to make every comparison with a parent
price exact.

\paragraph{Why these quantitative bounds matter.}
An explicit degree turns a qualitative polynomial algorithm into
a sequence of mathematical costs that can be compared and
improved. Here the analysis identifies which costs arise from
geometry, which from learning, and which from exact numerical
recovery. It also shows that the two applications benefit from
different implementations of the same price interface. Their
importance extends to games: the contraction framework supports
polynomial algorithms for simple stochastic games and, through
established reductions, stochastic mean-payoff and parity games.
Soleymani and Farina's quasipolynomial contraction algorithm
describes this reduction hierarchy~\cite{SoleymaniFarina2026};
OpenAI's polynomial theorem already makes it polynomial.
Our contribution is the explicit quantitative implementation,
with the models and precision costs retained. For contractions a
single schedule, chosen from the ratio of precision length to
dimension, improves both the dimension exponent and the total degree
of the first version of this paper.

\section{Results and computational models}\label{sec:results}

The two problems have different input formats, so we use two machine models.
For fixed points, coordinates and oracle messages are explicit dyadic
strings. A finite-word random-access machine is allowed; arithmetic,
copies, and messages are charged by their finite lengths.

For linear programming, a scalar is available through exact addition,
subtraction, multiplication, division by a nonzero scalar, comparison,
and copying. Discrete control is charged at bit cost, and large
collections are traversed sequentially. An integer formed by the
algorithm, for instance a packed list of fields, is a scalar like
any other, so arithmetic on it costs one operation whatever its
length; Section~\ref{hs:section} states the model in full, and the
history bounds use this convention. The only fixed scalar constants
needed are rational and can be constructed from zero and one. For
rational input, intermediate reduced fractions have polynomial
binary length; the implementation also preserves polynomial lengths
for the stated unreduced numerator--denominator representation.
Appendix~\ref{app:model} explains why we keep this model rather than
one that charges long constructed numbers by their length.

Both algorithms are deterministic.
All logarithms without a base subscript are natural logarithms.
The notation $\widetilde O$ suppresses fixed powers of logarithms
of the displayed parameters. Constants may depend on a fixed
arity, a fixed market accuracy, or a fixed positive exponent
slack, but never on the input dimensions or coefficient magnitudes.

\subsection{Contractive and nonexpansive maps}

A maximum-norm contraction of the cube $[-1,1]^d$ is a self-map
whose Lipschitz constant is strictly below one. The gap is one minus
that constant. Let $b,k$ be nonnegative integers specifying a promised
gap at least $2^{-b}$ and a location tolerance $2^{-k}$. The parameters
$d,b,k$ are given in unary. At a dyadic query point and binary precision
$s$, the evaluation oracle returns a point of the cube with $s$ fractional
bits per coordinate and maximum-norm error at most $2^{-s}$. The precision
length is $L_d$ as defined in the introduction.

\begin{theorem}[Explicit maximum-norm fixed points]
\label{thm:fp-main}
There is a deterministic algorithm returning a point within
$2^{-k}$ of the unique fixed point with external bit work
\[
 O\bigl(\min\{d^{26.159}L_d^{2.935},\,d^{26.322}L_d^{2.014}\}
 +\min\{d^{24.731}L_d^{3.605},\,d^{27.168}L_d^{3.001}\}\bigr).
\]
Its number of evaluations is
\[
 O\bigl(\min\{d^{23.159}L_d^{1.935},\,d^{23.322}L_d^{1.014}\}
 +\min\{d^{22.731}L_d^{1.605},\,d^{25.168}L_d^{1.001}\}\bigr).
\] Every oracle request uses
at most $b+k+4$ fractional bits per coordinate. Query construction and
answer reading are included; internal evaluation work is additional.
In particular the bit work is $d^{26.159+o(1)}$ when $L_d$ is
polylogarithmic in $d$, and $O(d^{28.336})$ when $L_d=O(d)$. A second
choice of parameters, which trades bit work for fewer evaluations, uses
$O(d^{21.316}L_d)$ evaluations and $O(d^{28.316}L_d^{8.001})$ bit work.
\end{theorem}

In each bound the first minimum dominates when $L_d\le d$ and the second
when $L_d\ge d$; Table~\ref{tab:tradeoff} lists the resulting regimes.

Section~\ref{sec:fixedpoints} proves the theorem from the certified runs, the pricing and the history maintenance of the preceding sections. The term \emph{location} refers
to distance to the unique fixed point. For a nonexpansive map,
whose Lipschitz constant is at most one, the corresponding
polynomial guarantee bounds the residual, the maximum-norm
distance between an output and its image. It need not locate
a prescribed fixed point. Section~\ref{sec:fixedpoints}
gives this reduction explicitly.

\subsection{Linear programming}

Let $m,n$ be the numbers of inequalities and variables, and let
$A,b,c$ be the explicit real matrix, right-hand side, and objective
vector of the linear program
\[
       \max\{c^\top x:Ax\le b\},\qquad
       A\in\mathbb R^{m\times n},\quad
       b\in\mathbb R^m,\quad c\in\mathbb R^n.
\]
The three outcomes below are those of OpenAI~\cite{openai2026}.

\begin{theorem}[Explicit strongly polynomial linear programming]
\label{thm:lp-main}
There is a deterministic algorithm for this linear program using
$O((m+1)^{33.15}+(m+n+2)^9)$ charged operations in the exact-scalar
model described above. It returns a strictly complementary optimal primal--dual
pair, a feasible point and an improving feasible ray, or a Farkas
infeasibility certificate supported on at most one plus the rank
of $A$, as appropriate. Its intermediate rational heights are
polynomial in the rational input length, including the unreduced
integer-pair implementation.
\end{theorem}

Sections~\ref{lp:section} and~\ref{ls:section} give the reduction, the exact recovery procedure and the cost of the price search. The largest cost exponent verified by the exact certificates of Section~\ref{ls:section} is $33.146$; the difference to
$33.15$ absorbs the remaining fixed logarithmic factors. The repeated
search takes place in slack dimension linear in $m$, which
explains the separated dependence on the original variable
dimension. Exact preprocessing and recovery account for the
second summand.

\section{Our Approach and Techniques}\label{sec:techniques}

This section explains the common mechanism and the changes that
lower its cost. We use $N$ for the dimension of the price problem;
it is the map dimension for fixed points and a slack dimension
for LP. A price is a vector of $N$ real numbers. A hidden demand
places a lower bound on a signed coordinate, meaning either a
coordinate or its negative. Its surplus is demand minus signed
price. At a query, only signs at coordinates of largest
nonnegative surplus are guaranteed to point in the correct
direction. We seek prices satisfying every demand compatible
with all replies. This formulation is common to OpenAI's two
algorithms~\cite[Sections 4--6 and 8]{openai2026}.

\subsection{A common learning procedure}

\paragraph{A market converts failed guesses into progress.}
An expert proposes demands on a fixed number of signed
coordinates. Its utility is the largest proposed surplus or
zero, whichever is greater. Choose prices minimizing the
wealth-weighted sum of these utilities. At a minimizer, moving
in any feedback direction cannot decrease the objective.
Equivalently, the weighted sum of the experts' least payoffs
at maximizing options is nonpositive. Multiplicative updates
therefore control total wealth, while an expert that repeatedly
identifies a violated consistent demand gains wealth. Taking
medians converts a majority of successful proposals into one
price satisfying every consistent demand.

One expert for each complete hypothesis gives a transparent
argument with an exponentially large implementation. The
recursive algorithm instead gives each expert a constant-size
tuple of guesses. A call of the recursion makes an odd number of
\emph{probes}: each probe posts a price, calls a child at that price,
and turns the child's answer into feedback. Every depth of the
recursion has its own class of experts, its \emph{activation class},
which is priced and receives gain updates only at probes of that
depth. Classes of deeper depths are \emph{later} classes; a call
returns to each of them a factor that summarizes how its weights
changed inside the call. A recursive child transforms the sparse
extremal feedback into correct feedback on a larger fraction
of a suitable distribution on coordinates. Failure in the
child supplies compensating return on the weight invested
there. The analysis consequently combines local gains with
returns from later activation classes. These distributions
appear only in the analysis.

\paragraph{Guess every comparison separately.}
Let $q$ denote an expert's number of guessed coordinates, its
\emph{arity}. An expert also carries a threshold, against which its
guessed demands are measured. The threshold is either zero or the
signed price posted at a recorded slot, the \emph{pivot}, by the probe
of a recorded earlier depth on the current root-to-node path; it is
therefore described by that depth and the pivot. In OpenAI's market an
expert guesses $q$ demands, and every comparison between two of its
options is a difference of two guesses. A recorded history then cuts
the guess box into the cells of a $q$-dimensional arrangement, and
the weights must follow these cells. We instead let an expert guess
each of the $\binom{q+1}2$ pairwise comparisons among its options and
the outside option independently. The true comparisons of a
consistent hypothesis are still among the guesses. Every recorded
comparison now cuts a single axis, so the weights are constant on
products of intervals. Within a block of polylogarithmically many
updates, a fixed product measure on these intervals dominates the
actual weights, and we price from that measure instead. At the end
of a block the actual weights are divided by a public polynomial,
which costs only $O(\log N)$ in log wealth per block
(Lemma~\ref{ex:restart}).

The price for this flexibility is that an expert's preferences among
its options can be cyclic, so the market is no longer a convex
minimization. We therefore separate two prices. The pricing algorithm
computes a \emph{test price}, an arbitrary rational vector, and the
child is called at a \emph{posted price}, a nearby point of a fixed
grid. An expert is paid the feedback of the option that beats all
others at the test price shifted by a small multiple of the feedback,
and $-1$ if there is no such option. The posted price is chosen so that
it keeps every comparison that a true expert could win
(Lemma~\ref{ex:posting}). Section~\ref{pc:sec} computes test prices
by balanced assignments for fixed points and by cutting-plane methods
for LP.

\paragraph{Pay only for retained recursive dependence.}
A call passes to its parent, for each class activated at its depth or
below, a \emph{return}: the factor by which the call changed the
weights of the class, damped by a fixed exit fraction. A class
activated deep in the tree influences the root only through these
returns. In the analysis, its mass at a call decreases geometrically
with the distance of the call from its activation depth, and the
logarithm of a positive return has a public polynomial bound. Their
product bounds the charge lost by discarding the return of the class
at a sufficiently distant call. We say that the class is
\emph{retained} at the calls below this cutoff. The cutoff depends
only on public parameters, so it is fixed before any label is read.
At the first call that does not retain the class, the class restarts
at unit weights and its weights are maintained jointly over the
subtree of that call only. Thus no class needs its full history, yet
no needed correlation is lost.

\paragraph{Signed weights on ranks.}
Under the winner rule the first option that beats the outside option
receives the whole bid. The amplification of feedback per level is
governed by the probability that this option certifies the child's
answer. Near the root we instead give the options weights according
to their rank: more than one to the first, and alternating smaller
weights to the following ones. The expected weight on an initial
segment of mass $z$ is a polynomial in $z$ whose slope at zero exceeds
that of the winner rule. The weights are not monotone, so a signed
market cannot be priced like a winner market. Section~\ref{sg:section}
develops the common analysis of signed rules, and
Sections~\ref{pc:sec} and~\ref{hs:section} implement them in the two
models.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex,
 box/.style={draw,rounded corners=1.5pt,align=center,text width=43mm,minimum height=11mm,font=\small},
 node distance=9mm and 11mm]
\node[box] (fp) {Contractive maps\\rounded movement signs};
\node[box,right=of fp] (lp) {Linear programming\\exact circuit signs};
\coordinate (middle) at ($(fp.south)!.5!(lp.south)$);
\node[box,below=9mm of middle,text width=67mm] (price) {Common recursive price search\\independent comparison guesses and retained histories};
\node[box,below=of price,xshift=-32mm,text width=56mm] (ram) {Interval records and range sums\\pricing by balanced assignments};
\node[box,below=of price,xshift=32mm,text width=56mm] (seq) {Sequential interval histories, packed queries\\pricing on successive scales};
\draw[->] (fp)--(price);
\draw[->] (lp)--(price);
\draw[->] (price)--(seq);
\draw[->] (price)--(ram);
\end{tikzpicture}
\caption{The shared information interface and its two costed
implementations. The fixed-point implementation charges
finite-word random access and oracle communication. The LP
implementation preserves exact-scalar and sequential accounting.}
\label{fig:common-framework}
\end{figure}

\subsection{Reducing the fixed-point exponent}

\paragraph{Condition on the rank that can cause failure.}
For fixed points, the input itself supplies a short binary
precision scale, so no compression of logarithms is needed, unlike
for linear programming (Section~\ref{sec:techniques-lp}). We can
improve the recursive probability argument directly. At a proposal, order the supported
coordinates by surplus and choose a pivot from a fixed
initial interval of this probability mass. The child fails
only when the chosen rank lies after the mass of coordinates
whose surplus would certify its returned price.

The analysis charges the failure of a call to a measure on true experts, its reference. When a child fails, a multiple of part of this reference is handed to the child, which must pay for it from its own failure; we call this the charge transferred to the child. At a given rank, several changes to the slot distribution preserve the expansion needed at the leaves, and they allow different multipliers. We divide the interval of possible pivot ranks into finitely many cells. In each cell we choose the change with the largest multiplier allowed by finitely many numerical inequalities, which our certificates check exactly (Definition~\ref{pr:row}). The probability laws occur only in the proof. The executed recursion uses the same price and label for every choice in a cell.

\paragraph{Return lists of oriented prices.}
A call that returns the coordinatewise median of its children's
prices reports only whether at least half of the children went far
enough. A call can instead return a list of quantiles of these prices,
and the parent's feedback becomes the fraction of the list on each
side of its posted price. For contractions a list can violate the
parent's demands at its low end in one coordinate and at its high end
in another. We attach to each returned coordinate the oracle label at
that price and order prices lexicographically, so that the label acts
as an infinitesimal second coordinate. Every comparison with a parent
price is then strict, and one auxiliary uniform variable couples the
violations in all coordinates. The resulting charge test
(Lemma~\ref{pr:charge-test}) handles both signs; its one-sign case is
the argument used for LP.

\paragraph{Choose the widths according to the precision.}
A \emph{run} is a maximal sequence of consecutive levels of the
recursion with the same parameters: arity, branching number (the
number of children of a call), pricing rule and rule for combining the
child prices. The fixed-point schedule uses eight run types: signed-rank types of
arities six, five and four, a winner type of arity six that returns a
list of quantiles, and median winner types of arities five down to
two. A signed probe of arity $q$ pays an extra factor $L_d^{q+1}$ for
its history and pricing. Signed bids depend on the order of all $q$
guessed demands, so the history keeps a separate weight on each of
the $O(L_d^q)$ cells that the $\softO(L_d)$ comparisons recorded per
axis in a block cut out of its guess space (Lemma~\ref{hs:fp-signed}),
and a probe may need $\softO(L_d)$ pricing attempts
(Lemma~\ref{pc:fp-signed}). A winner probe pays an extra factor of at
most $1+L_d^2/d^2$. We measure the width of a run by the logarithm, base
$d$, of its product of branching numbers, and make every width an
explicit piecewise affine function of $\log_dL_d$. The lower signed
runs are used only while $L_d$ is a small power of $d$. Below the
signed six-slot run we insert a six-slot winner run whose width pays
for the signed run's extra precision cost. Section~\ref{sec:fixedpoints}
obtains from this one schedule the dimension exponent $26.159$ and the
degree $28.336$ at linear precision length.

\subsection{Making linear programming quantitative}\label{sec:techniques-lp}

The LP reduction asks for signs obtained from a matrix whose
columns are scaled by the current prices. Those scales can
have arbitrary real magnitudes. OpenAI~\cite{openai2026} replaces
logarithms of minor magnitudes by short surrogates preserving
all comparisons needed by the calibration procedure. Such
compression must be valid not only for minors already
requested, but for every later minor that the correctness
argument may use.

\paragraph{Compress unequal coordinate ranges together.}
In an intermediate sign-compression problem, let $t$ be the
dimension of a real weight vector, and let $T_i$ bound the
absolute value of the integer test coefficient in coordinate
$i$. The set of tests is an integer box, and its side lengths
may be very unequal. An adaptive sequence of lattice
approximations removes the span of already resolved short
comparisons. Charge each approximation denominator to the
rank actually removed at that step. Determinants then
telescope along the sequence, so the total height depends
on the sum of logarithmic side lengths rather than repeatedly
paying the largest side length in every coordinate.

This matters for minor compression because the decoded
coordinates have very different ranges: learned common
scales and one residual are not interchangeable. The
anisotropic estimate gives a logarithmic minor range of
$\widetilde O(N^4)$. All coefficient tests are implemented
by exact products and comparisons; there is no primitive
for taking the logarithm or extracting the bits of an
arbitrary real scalar. The resulting short-bit market
problems can be solved by a conventional rational ellipsoid
method. This use of a bit-polynomial LP subroutine is not
circular: its input lengths have already been bounded by
the dimension alone. To calibrate a label query, we combine bases for two smaller subspaces and choose pivots on their dyadic approximations. We request the original minors once for each row of the resulting basis. Across the recursion this takes $\softO(N^2)$ minor requests of $\softO(N^4)$ operations each. The labels then follow from $N$ short feasibility tests on the calibrated basis, and the requests and tests together cost $\softO(N^6)$ per query (Lemma~\ref{ls:labels}).

\paragraph{Change arity where its costs change.}
As for fixed points, more guesses at a shallow level improve the amplification of feedback.
Reducing the arity deeper in the recursion lowers the cost of the most
frequent market computations. Equal arities can still use different
numerical parameters. A history cutoff uses the product of level-specific
decay factors. For LP we also bound the mass on each individual tuple.
Multiplying by the number of possible tuples gives a second bound on
the history that must be retained.

For each phase the calculation counts the number of calls, the number
of tuple and pivot descriptions, the length of the retained history,
and the cost of its market. The resulting exponents are piecewise
affine. In addition to the phase endpoints, we test the points where
the retaining ancestor crosses a phase boundary or the two history
bounds exchange order. Section~\ref{ls:section} gives the exact
certificate for these comparisons. A \emph{root trial} is one execution of the whole recursion;
the algorithm repeats it $\softO(N^4)$ times and returns a coordinatewise
median of the trial outputs. The LP schedule has four runs: a
signed run of arity six near the root, followed by winner runs of
arities six, five and four. The winner run of arity six returns
eleven ordered quantile vectors instead of a median. At every run
endpoint the number of root trials, the number of probes per trial and
the work per probe multiply to the same power $N^{33.146}$.

\paragraph{Price signed markets through temporary winner markets.}
A signed market with arbitrary weights need not have a price at which
its mean gain is small. We compare it with a larger winner market. The
signed rule charges every nonempty bid a small activation fee, which is
part of the signed gain. For every probability law on slots, the mean
signed gain of the true experts whose six slots are drawn independently
from the law is then at most a fixed constant $c_9$ times the expected
winner payoff on nine independent draws from the same law
(Lemma~\ref{sg:active-prefix}). At each probe the algorithm builds a
temporary list of nine-slot winner games from a common partition of
the comparison values and runs an online learner on it. Either the
learner finds a test price that serves as a post for the signed
market, or its regret yields a correction of the weights. A correction
has mean at most one under the pricing weights and increases the log
wealth of the true experts (Lemma~\ref{pc:lp-signed}). Only the
boundaries of the partition enter the price histories.

\paragraph{Include exact recovery.}
A price-search bound alone does not solve the original
optimization problem. The LP reduction must identify the
primal--dual sign partition and recover exact witnesses.
A lexicographic skew lift of the subspace turns the recovery of an
exact witness into at most two computations of a full sign pattern,
so the linear program needs a constant number of signature searches.
A change of the learned logarithms during a search no longer restarts
it. The analysis compares experts across a change of scale through
polytopes of demands consistent with all past labels, and a transport
map moves the centres of new priors to the next scale. The resulting
costs retain strict complementarity, sparse infeasibility
certificates, and feasible improving rays. The final calculation
includes all searches, their arithmetic, and their rational heights.

\section{Related work}\label{sec:related}

\paragraph{Linear programming and strong polynomiality.}
Khachiyan's ellipsoid algorithm established polynomial-time
linear programming in the binary input model~\cite{khachiyan1980}.
The separation--optimization framework of Gr\"otschel,
Lov\'asz, and Schrijver provides the finite rational
optimization subroutines used in many subsequent algorithms
\cite{gls1981}. For matrices with at most two nonzero entries per row or at most two per column, Dadush et al.~\cite{DKNOV2024} obtain a strongly polynomial bound through minimum-cost generalized flow.
Tardos's work and the Frank--Tardos
simultaneous-approximation method isolate how numerical
coefficients can be replaced while preserving relevant
combinatorial comparisons~\cite{Tardos1986,AKContextFT1987}.
Our anisotropic compression belongs to this latter line:
its role is to preserve all short integer tests in unequal
coordinate ranges. The exact LP framework, its reduction
to price learning, and its certificate alternatives are
due to OpenAI~\cite{openai2026}. The present analysis
changes its quantitative compression and implementation,
and chooses nonstationary recursion parameters.

\paragraph{Contractions, queries, and total computation.}
Chen, Li, and Yannakakis give polynomial query complexity
for maximum-norm fixed points, with an exponential
computational overhead in selecting queries
\cite{ChenLiYannakakis2025}. Soleymani and Farina give
quasipolynomial total arithmetic and evaluation complexity
using recursive amplification~\cite{SoleymaniFarina2026}.
In fixed dimension, Chen, Li, and Yannakakis improve the
number of queries to $O(\log^{\lceil d/2\rceil}(1/\varepsilon))$
\cite{ChenLiYannakakis2026}, and Feodorov and Haslebacher give
algorithms whose running time is
$(\log(1/\varepsilon))^{O(\sqrt d\log d)}$~\cite{FeodorovHaslebacher2026}.
Fearnley gives an exposition of OpenAI's contraction algorithm
\cite{Fearnley2026}.
OpenAI's later framework gives polynomial total work and
a finite-precision evaluation interface
\cite[Section 8]{openai2026}. These statements address
different resources. Our fixed-point theorem retains
the finite-precision interface and makes its external
bit-work exponents explicit; it does not replace total
work by a query bound.

\paragraph{Implementing the market.}
In OpenAI's formulation the market is a convex piecewise-linear
minimization, which a direct implementation solves with
ellipsoid and minimum-cost-flow algorithms~\cite{gls1981,detflow2023,flow2022}.
With independent comparison guesses the market is no longer convex.
For LP we price a short list of winner games through a sequence of
strongly monotone variational inequalities, each solved by a
volumetric cutting-plane method in the style of Vaidya and of Lee,
Sidford, and Wong~\cite{Vaidya1996,LSW2015}. The list is shortened by
a deterministic coloring and a selection by trace powers, related to
the deterministic sparsification of Li and Vaughn~\cite{LiVaughn2026},
together with fast matrix multiplication~\cite{AlmanVW2021}. For fixed
points the winner market is replaced by additive games, whose market
is an exact balanced assignment computed by the cost scaling method of
Goldberg and Tarjan~\cite{GoldbergTarjan1990}. Signed markets use
projected online gradient ascent~\cite{Zinkevich2003} and the regret of
multiplicative weights. In every case the explicit input of the
optimizer is a list built from the retained histories; no optimizer is
applied to an unrepresented expert distribution.

\paragraph{Game consequences.}
Condon's simple stochastic games and Shapley's
discounted games explain why logarithmic dependence
on the inverse contraction gap matters
\cite{Condon1992,Shapley1953}. Andersson and Miltersen
establish the polynomial equivalences among several
turn-based stochastic objectives
\cite{AnderssonMiltersen2009}. Etessami and Yannakakis
analyze the role of representation and precision in
fixed-point computation~\cite{EtessamiYannakakis2010}.
Section~\ref{sec:game-consequences} states the resulting
implications individually, including their exactness
and input assumptions. We do not claim that the reduced
problems inherit our dimension exponent.

\section{The common price problem}\label{sec:common}

The two algorithms use the same information interface. We first state
that interface and the part of the algorithm that is common to both
applications. The numerical representation of the weights will then
depend on the application.

Let $N$ be a positive integer, let $R$ be a positive integer demand
bound, and let $\mathcal S$ denote the set of signed coordinates
$[N]\times\{-1,+1\}$. A signed coordinate will be called a slot, as
in the price formulation of OpenAI~\cite[Section 6]{openai2026}.
For a slot $s=(i,\sigma)$, use $y_s:=\sigma y_i$;
this convention evaluates a price vector on a signed coordinate.
A hypothesis consists of a nonempty subset $S$ of slots and an
integer demand $a_s$ in $[-R,R]$ for each slot in $S$.
Define its surplus by
\[
                 d_s(y):=a_s-y_s .
\]
This is the amount by which the signed price falls short of the demand.
A query at a price vector returns a sign vector $z$ in
$\{-1,+1\}^N$. Extend signs to slots by $z_s:=\sigma z_i$,
using the same signed-coordinate convention. A hypothesis is
\emph{consistent} with the query when every maximizing slot has
positive sign whenever its maximum surplus is nonnegative.
The task is to return prices satisfying every demand of every
hypothesis consistent with the entire transcript. The oracle may
answer adaptively; the algorithm requires no description of the
consistent hypotheses.

\subsection{Background: experts and relative demands}

This subsection is background. It recalls the market of
OpenAI~\cite{openai2026}, which our algorithm does not use in this
form: Section~\ref{ex:sec} replaces its relative guesses by
independent comparison guesses, and Section~\ref{sg:section} replaces
its winner rule near the root by signed rank weights. We keep it
because it is the simplest setting for the market interface below.
Each depth of the recursion has its own class of experts, which is
active only at probes of that depth, its \emph{activation depth}. A
recursion schedule fixes an integer arity $q$ for each class. The
\emph{ancestral proposals} of a node are the prices posted on the path
from the root to the node. An expert has an ordered tuple of $q$
slots, a threshold description, and $q$ integer guesses. A zero
threshold uses guesses in $[-R,R]$ as its bids. A nonzero description
consists of an earlier depth, a pivot slot, and relative guesses in
$[-2R,2R]$. Its bid in each tuple position is the corresponding
relative guess plus the signed price at that pivot in the ancestral
proposal at that depth. The expert always has an outside option with
utility zero.

This representation has $q$ integer coordinates even when a pivot
is present. In the analysis, subtract the true pivot demand from
each true tuple demand. The resulting relative guesses belong to
the expert pool. Initial wealth is one for every relative tuple;
no multiplicity from a different representation is needed. For a
fixed activation depth, there are $\widetilde O(N^{q+1})$ groups of
experts, a group being the experts with a prescribed tuple of slots
and pivot description. The factor beyond
the tuple count chooses the pivot slot; the earlier-depth choices
contribute only logarithmic factors. Genuine pivot descriptions
remain separate when histories are maintained.

For an expert $e$, write $w_e$ for its positive wealth and $U_e(y)$
for the maximum of its option utilities. The market objective is
\[
                       \Phi(y):=\sum_e w_e U_e(y).
\]
At feedback $v$ in $\{-1,+1\}^N$, let $g_e(y,v)$
be the least signed feedback among all utility-maximizing options,
including the outside payoff zero when that option ties. Then
\[
              \Phi'(y;v)=-\sum_e w_e g_e(y,v).
\]
The equality follows because the directional derivative of a
maximum of affine functions is the maximum active slope, and
those slopes are the negatives of the option payoffs.
Thus an exact minimizer has nonpositive weighted gain for every
feedback vector. For the winner markets of Section~\ref{ex:sec} the objective is no
longer convex, but we keep the corresponding guarantee
\begin{equation}\label{eq:market-interface}
      \sum_e w_e g_e(y,v)\le \varepsilon_*\sum_e w_e,
      \qquad \varepsilon_*:=10^{-12}.
\end{equation}
We call~\eqref{eq:market-interface} the market interface, with error
allowance $\varepsilon_*$. Its form for independent
comparison guesses is~\eqref{ex:contract}, and Section~\ref{pc:sec}
obtains it uniformly over all feedback, including every tie. The signed
markets of Section~\ref{sg:section} meet instead the signed contract of
Definition~\ref{sg:signed-contract}, which lets the test price be chosen
after the feedback.

\subsection{Recursive execution}

The shape of the recursion tree is fixed by a schedule
(Section~\ref{pr:runs}). The schedule groups the levels into runs of
identical parameters. At an \emph{ordinary} level a call makes an odd
number $r$ of probes, and each probe calls one child. Between two
consecutive runs the schedule inserts two auxiliary calls, the
\emph{boundary market} and the \emph{repetition frame}
(Section~\ref{pr:join}); they post no proposal that later levels use.
Every depth activates its own class of experts. For the calls at that
depth it is the \emph{local} class, and the classes of deeper depths are
\emph{later} classes. At each probe the local class is priced and
receives a gain update, and the later classes receive the factors
returned by the child. A child returns factors and does not change its caller's
weights; an in-place implementation must not apply them twice.

A local update multiplies the weight of expert $e$ by
$(1+\eta g_e)/(1+\eta\varepsilon_*)$, where $\eta>0$ is the learning
rate of the row and $g_e$ the gain of the expert; signed classes use
the allowance $\varepsilon_{\rm sg}$ of
Definition~\ref{sg:signed-contract} in place of $\varepsilon_*$. At its
exit a call returns to each class activated at its depth or below the
\emph{affine return} $1-s+sP$, where $P$ is the product of the factors
the class received inside the call and $s\in[0,1]$ is a fixed exit
fraction (Lemma~\ref{ex:wealth}). Section~\ref{pr:sec} gives the exit
fractions of each row. Inside the short blocks of
Section~\ref{ex:blocks-sub}, the local class is priced on \emph{virtual
weights}, started from a public measure at the entry of the block,
instead of its actual weights; both receive the same factors.

\begin{algorithm}[htbp]
\caption{Recursive price search}\label{alg:price-recursion}
\textbf{Input:} A schedule, the ancestral proposals of the current
node, and current weights.
\begin{enumerate}[leftmargin=*,label=\arabic*.]
\item If the node is a leaf, return the weighted coordinatewise median
of the ancestral proposals posted at ordinary levels, where the
proposal of a level has the weight $\log B>0$ of its row
(Section~\ref{pr:runs}). If the last row returns lists, orient this
price by its labels and repeat it.
\item Otherwise repeat the following steps for each of the $r$ probes
of the row:
\begin{enumerate}[label=(\alph*)]
\item On the pricing weights of the local class, compute a test price
      satisfying the market contract~\eqref{ex:contract} (winner types),
      or apply the corrections and fix the post of
      Definition~\ref{sg:signed-contract} (signed types), and post the
      grid price of Lemma~\ref{ex:posting}.
\item At an ordinary level append the posted price to the ancestral
      proposals; at a boundary market keep it only for feedback. Call
      the child with the current weights of the later classes.
\item Query labels at a returned single or ordered price (a returned
      list keeps the orientations attached to it), and
      form feedback by~\eqref{eq:common-feedback} for a single price or
      by the list feedback of Definition~\ref{pr:oriented}.
\item Apply the local factors to the local class (for signed types,
      after selecting the test price as in Definition~\ref{sg:signed-contract},
      with no update in case (E)) and the returned child factors to the
      later classes, and restore the ancestral proposals.
\end{enumerate}
\item Return the combination of the child prices prescribed by the
row: the coordinatewise median, a list of quantiles, or an ordered
list (Section~\ref{pr:runs}). Return the affine returns of the local
class and of the retained later classes.
\end{enumerate}
\end{algorithm}

A repetition frame posts no price. It enters the lower run $m_0$
times in succession, keeping the lower weights from one entry to the
next, and returns the coordinatewise median of the middle members of
the returns (Section~\ref{pr:join}). The leaf rule
is justified by Lemma~\ref{pr:leaf}: if the leaf price violates a
demand, then proposals of at least half the total weight violated it
too, and at each such level the analysis multiplied the mass of the
violated slot by a fixed factor larger than one.

The feedback in step 2(c) for a single price is as follows. Let $y$ be
the posted price, let $x$ be the child's returned price, and let $z$
be the labels queried at $x$. Define
\begin{equation}\label{eq:common-feedback}
 v_i:=\begin{cases}
       \operatorname{sgn}(x_i-y_i),&x_i\ne y_i,\\
       z_i,&x_i=y_i.
      \end{cases}
\end{equation}
The oracle label is used only where the coordinate did not move.

A \emph{root trial} is one execution of Algorithm~\ref{alg:price-recursion}
from the root. The algorithm starts every class at unit weights (for
linear programming, the classes retained at the root start each stage at
the priors of Section~\ref{ls:trials-sub}), runs
an odd number of root trials with the weights of every class carried
from one trial to the next, and outputs the coordinatewise median of
the trial outputs (Theorem~\ref{pr:schedule}). The number of trials is
proportional to the logarithm of the number of experts in a class. For
linear programming a class is restarted at unit weights at the first
call that does not retain it (Section~\ref{hs:retention-sec}).

For a hypothesis with slot set $S$, write
$D(x):=\max_{s\in S}d_s(x)$ for the maximum surplus at a price $x$, and
say that $x$ \emph{meets} a threshold $t\ge0$ if $D(x)\le t$. In the
analysis, the calls on a root-to-leaf path carry nonnegative
thresholds that do not decrease from the root towards the leaf.

\begin{lemma}[Feedback and medians]\label{lem:common-feedback}
Fix a consistent hypothesis, a posted price $y$ and a threshold
$t'\ge0$.
\begin{enumerate}[label=(\alph*)]
\item If the child's returned price $x$ meets $t'$, then every slot
$s\in S$ with $d_s(y)\ge t'$ has positive
feedback~\eqref{eq:common-feedback}, that is, $v_s=1$.
\item If more than half of a finite family of prices meet a threshold
$t\ge0$, then so does their coordinatewise median, provided the family
has odd size.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $s=(i,\sigma)\in S$ satisfy $d_s(y)\ge t'$. Then
\[
                    d_s(x)\le D(x)\le t'\le d_s(y).
\]
Subtracting the common demand shows $x_s\ge y_s$. If $x_s>y_s$, then
$\sigma(x_i-y_i)>0$, so $v_i=\sigma$ and $v_s=\sigma v_i=1$. If
$x_s=y_s$, then $x_i=y_i$ and $v_i=z_i$. Moreover
$d_s(x)=d_s(y)\ge t'\ge D(x)$, so $s$ maximizes the surplus at $x$ and
the maximum is nonnegative. Consistency gives $z_s=1$, hence $v_s=1$.
(b) Every demand is a lower bound $x_s\ge a_s-t$ on one signed
coordinate. A majority of the prices satisfies every such bound, so
the median satisfies it. Changing the sign of a coordinate commutes
with taking an odd median.
\end{proof}

The distributions on slots and the thresholds used in the analysis
are not algorithmic state. They can be chosen separately for each
consistent hypothesis after the actual execution has been fixed.
So we may average over them although both algorithms are deterministic.

\providecommand{\exshift}{\vartheta}
\providecommand{\desc}{\mathfrak d}
\providecommand{\Zr}{Z_R}

\section{Experts with independent comparisons}\label{ex:sec}

An explicit expert for every integer guess would make the market
exponentially large in the demand bit length. Section~\ref{sec:common}
therefore describes an expert by an ordered tuple of slots, a threshold
description, and $q$ integer relative guesses. All comparisons among
the utilities of its options are then differences of two guesses or
comparisons of one guess with zero. A record of past comparisons
partitions the guess box into the cells of an arrangement of difference
hyperplanes, and both the weights and every summary of them must follow
these cells.

In this section an expert guesses each pairwise comparison separately.
With $q$ tuple positions and the outside option there are
$\binom{q+1}{2}$ independent integer guesses, and they need not be
differences of $q$ numbers. The true experts of the analysis remain in
the pool, because the comparisons of a true descriptor are differences
of demands. The change has two consequences. First, every comparison
now involves a single guess coordinate. A recorded comparison cuts one
axis, the weights are constant on products of one-dimensional gaps, and
a simple product measure dominates them. This lets us restart the
pricing weights after every polylogarithmic number of updates, which is
the source of the small history costs (Theorems~\ref{hs:fp-cost} and~\ref{hs:lp-cost}). Second,
an expert with nonadditive guesses can prefer its options cyclically,
so the market is no longer the minimization of a convex function of the
price. We pay an expert the feedback of its Condorcet winner at a
slightly shifted test price, and $-1$ if there is none. A grid price
posted after the test price retains every comparison that a true expert
could win, so a true expert is paid at least the least feedback among
its maximizing options at the posted price. This is the inequality
required by the progress analysis.

The section provides the following interfaces. Definitions~\ref{ex:descriptor},
\ref{ex:true} and~\ref{ex:winner-gain} fix the experts and the gain,
and~\eqref{ex:contract} is the market contract. Lemma~\ref{ex:posting}
constructs the posted price and Lemma~\ref{ex:true-gain} bounds the gain
of a true expert. Lemma~\ref{ex:wealth} controls total weight under the
updates and affine returns, and Lemma~\ref{ex:restart} justifies pricing
a short block on a public entry measure in place of the actual weights.
Both applications use these statements. Costs are stated in bit work on
a finite-word random-access machine for fixed points and in the
sequential exact-scalar model for linear programming, as in
Section~\ref{sec:results}.

\subsection{Descriptors and comparison guesses}

We keep the notation of Section~\ref{sec:common}. For a slot
$s=(i,\sigma)$ write $\mathbf e_s:=\sigma\mathbf e_i$, so that
$y_s=\mathbf e_s^\top y$ for a price $y$ and $f_s=\mathbf e_s^\top f$
for a feedback vector $f\in[-1,1]^N$. The outside option is denoted
$\bot$, with $\mathbf e_\bot:=0$; its utility and its feedback are both
zero. Every depth of the recursion at which prices are posted activates
its own class of experts. A class is shared by all calls at its depth,
in all root trials, and the schedule fixes its arity $q$. Write
$\Zr:=[-4R,4R]\cap\Z$ for the range of a single guess. This range is twice
the range $[-2R,2R]$ of the relative guesses of Section~\ref{sec:common},
because a guess of a true expert is the difference of two relative
guesses (Definition~\ref{ex:true}).

\begin{definition}[Descriptors, experts, comparison matrix]
\label{ex:descriptor}
A \emph{descriptor} $\desc$ of arity $q$ at activation depth $k$
consists of an ordered tuple $(s_1,\ldots,s_q)$ of slots, repetitions
allowed, and a threshold description. The threshold description is
either \emph{zero} or a \emph{pivot} $(\hat s,\ell)$, consisting of a
slot $\hat s$ and an ordinary depth $\ell<k$, called the birth depth.
Put $s_0:=\bot$. At a probe of the class, the \emph{historical price}
of $\desc$ is $h:=0$ for a zero threshold and $h:=Y^{(\ell)}_{\hat s}$
for a pivot, where $Y^{(\ell)}$ is the price posted at depth $\ell$ on
the current path. An \emph{expert} is a pair $e=(\desc,z)$, where
$z=(z_{ij})_{0\le j<i\le q}$ has every coordinate in $\Zr$. Its
\emph{comparison matrix} is the skew-symmetric matrix with entries
\[
 A_{ij}:=z_{ij}+\mathbf 1_{\{j=0\}}\,h\quad(i>j),\qquad
 A_{ji}:=-A_{ij},\qquad A_{ii}:=0 .
\]
At a price $y$ its comparisons are
\[
 A_{ij}(y):=A_{ij}-(\mathbf e_{s_i}-\mathbf e_{s_j})^\top y,
 \qquad 0\le i,j\le q .
\]
\end{definition}

The pair $\{i,j\}$ with $i>j$ is an \emph{axis} of the descriptor, and
$z_{ij}$ is the guess on that axis. A positive entry $A_{ij}(y)$ means
that option $i$ is preferred to option $j$ at price $y$. The matrix
$A(y)$ is again skew-symmetric. To see how this extends the
representation of Section~\ref{sec:common}, call an expert
\emph{additive} if there are integers $z_1,\ldots,z_q$ with
$z_{ij}=z_i-z_j$ for all $i>j$, where $z_0:=0$. For an additive expert
put $u_0(y):=0$ and $u_i(y):=z_i+h-y_{s_i}$ for $i\ge1$. Then
$A_{ij}(y)=u_i(y)-u_j(y)$ for all $i,j$: for $i,j\ge1$ the historical
price cancels, and for $j=0$ the entry is $z_i+h-y_{s_i}$. Thus an
additive expert is an expert with $q$ relative guesses and utilities
$u_i$, as before. A general expert need not be additive, and its
preferences can be cyclic.

For a fixed activation depth there are $(2N)^q(1+2ND)$ descriptors,
where $D=O(\log(N+2))$ bounds the number of depths. This is
$\softO(N^{q+1})$; the factor beyond the tuple count chooses the pivot
slot, and the birth depth contributes a logarithmic factor. A class
therefore has at most $\softO(N^{q+1})(8R+1)^{\binom{q+1}2}$ experts.
The logarithm of this count is $O(q^2\log(R+1)+q\log(N+2))$, which is
$O(L_d)$ for fixed points, where the demand bound $R$
of~\eqref{eq:fp-scale} has $\log_2R=b+k+5\le L_d+3$, and
$\softO(N^4)$ for linear programming.
Replacing $q$ relative guesses by $\binom{q+1}2$ independent ones thus
changes the logarithm of the expert count by a constant factor only.
Some classes of signed type (Definition~\ref{sg:rule}) contain a fixed
number of labelled copies of every expert. We regard the label as part
of the descriptor; all statements below apply unchanged.

The analysis compares the algorithm with one expert per descriptor,
chosen from the hidden demands.

\begin{definition}[True experts]\label{ex:true}
Fix a hypothesis with slot set $S$ and demands $a_s\in[-R,R]$ for
$s\in S$, as in Section~\ref{sec:common}. A descriptor is
\emph{supported} by the hypothesis when its tuple slots, and its pivot
slot if any, belong to $S$. The \emph{true expert} of a supported
descriptor has the guesses
\[
 z_{ij}:=z_i-z_j\quad(0\le j<i\le q),\qquad
 z_0:=0,\qquad
 z_i:=\begin{cases}a_{s_i},&\text{zero threshold},\\
                   a_{s_i}-a_{\hat s},&\text{pivot }(\hat s,\ell).
      \end{cases}
\]
Its \emph{threshold} at a probe is $t:=0$ for a zero threshold and
$t:=a_{\hat s}-h=d_{\hat s}(Y^{(\ell)})$ for a pivot. Its
\emph{utilities} at a price $y$ are $u_0(y):=0$ and
$u_i(y):=d_{s_i}(y)-t$ for $1\le i\le q$.
\end{definition}

The guesses of a true expert lie in $\Zr$, because $|z_i|\le2R$. They
depend only on the demands and on the descriptor, not on the historical
price $h$. The same expert is therefore true at every probe of its
class, although $h$ and the threshold $t$ change with the current path.
This is what allows its weight to accumulate across probes in different
calls. A true expert is additive, and its utilities are those of the
preceding paragraph, since $z_i+h-y_{s_i}=a_{s_i}-y_{s_i}-t$ in both
cases. Hence
\begin{equation}\label{ex:true-utilities}
 A_{ij}(y)=u_i(y)-u_j(y)\qquad\text{for every price }y
 \text{ and all }0\le i,j\le q .
\end{equation}
The remaining experts, additive or not, require no reference mass in
the analysis. They only enlarge the logarithm of the expert count by
the constant factor noted above.

\subsection{The winner rule and the market contract}

The gain of an expert must be defined for every expert, it must be
cheap to price, and it must be large on true experts. Since a general
expert may have no best option, we use pairwise majorities. Each pair
is oriented at the test price shifted by a small multiple of the
feedback. The shift lowers the utility of an option in proportion to
its feedback, so among options tied at the test price the one of least
feedback wins. This reproduces the least-payoff rule
of~\eqref{eq:market-interface} through comparisons at a single price,
and these comparisons differ from those at the test price by a small
amount only. Fix a positive integer $k_0$. All posted prices lie in
$(2k_0)^{-1}\Z^N$, and hence all historical prices lie in
$(2k_0)^{-1}\Z$. For fixed
points $k_0=1$; for linear programming $k_0$ is the fixed grid
denominator of Section~\ref{lp:section}. The shift is
\[
 \exshift:=\frac{1}{16Nk_0}.
\]
Any positive value below $1/(8Nk_0)$ would serve in the cycle estimate
in the proof of Lemma~\ref{ex:posting}; we fix this one.

\begin{definition}[Winner rule]\label{ex:winner-gain}
Let $e$ be an expert, $y\in\Q^N$ a test price and $f\in[-1,1]^N$ a
feedback vector. For distinct options $i,j$, option $i$ \emph{beats}
$j$ if $A_{ij}(y+\exshift f)>0$, or if $A_{ij}(y+\exshift f)=0$ and
$i<j$. A \emph{winner} is an option that beats every other option. The
\emph{winner payoff} is
\begin{equation}\label{ex:winner-payoff}
 G_e(y,f):=-1+\sum_{i=0}^q\bigl(1+f_{s_i}\bigr)
              \prod_{j\ne i}\mathbf 1_{\{i\text{ beats }j\}} .
\end{equation}
A \emph{gain rule of winner type} assigns to every expert $e$ of the
class and every pair $(y,f)$ a gain $g_e(y,f)\in[-1,1]$ such that
$g_e(y,f)\ge G_e(y,f)$ whenever $e$ is additive. The \emph{basic}
winner rule is $g_e=G_e$.
\end{definition}

By skew symmetry, for distinct $i,j$ exactly one of ``$i$ beats $j$''
and ``$j$ beats $i$'' holds. Hence there is at most one winner, and
\eqref{ex:winner-payoff} equals $f_{s_i}$ if $i$ is the winner and $-1$
if there is none. Both values lie in $[-1,1]$. The sum of products in
\eqref{ex:winner-payoff} expresses the payoff through the events that
one option beats all others; the sparsification of the pricing
algorithms uses this form. The fixed-point implementation
(Lemma~\ref{pc:fp-winner}) uses a gain that exceeds $G_e$ on some
experts. The definition allows this, since the analysis uses only
true experts.

For a probe of a class with a winner-type gain, let $\widetilde w$
denote the nonnegative weights used to choose the test price $y$. The
market contract is
\begin{equation}\label{ex:contract}
 \sum_e\widetilde w_e\,g_e(y,f)\le\varepsilon_*\sum_e\widetilde w_e
 \qquad\text{for every }f\in[-1,1]^N .
\end{equation}
This replaces the least-payoff rule of~\eqref{eq:market-interface} by
the winner rule and keeps the allowance $\varepsilon_*=10^{-12}$. The
inequality is required for all $f$ in the cube, not only for sign
vectors. A probe that receives a list of child prices averages their
feedback vectors, which produces fractional feedback
(Lemma~\ref{pr:oriented-lists}); the contract covers it without change.
The orientation in Definition~\ref{ex:winner-gain} depends on $f$, so
the gain is a function of the pair $(y,f)$. This is all the contract
needs: the feedback becomes known only after posting, and the pricing
algorithm guarantees~\eqref{ex:contract} for every $f$ in advance.
The weights $\widetilde w$ in~\eqref{ex:contract} are the
\emph{pricing weights}. They are the actual weights of the class
except inside the blocks of Section~\ref{ex:blocks-sub}, where they are
virtual weights started from a public measure.

\subsection{Posting a price}

The test price $y$ is produced by a pricing algorithm and can be an
arbitrary rational vector. The child is called at a posted price $Y$
instead. The posted price must lie on the fixed grid, so that
denominators do not grow across levels. It must also satisfy every
comparison that a true expert could win at $y+\exshift f$. We do not
know which experts are true, and $f$ is not known yet, so the
construction keeps all such comparisons simultaneously, for every
descriptor and every guess.

Every comparison ``$i$ over $j$'' of an expert at $Y$, that is,
$A_{ij}(Y)\ge0$, has the form
\begin{equation}\label{ex:comparison-form}
 w^\top Y\le\kappa+z,\qquad w=\mathbf e_{s_i}-\mathbf e_{s_j},\quad
 \kappa\in\{0,h,-h\},\quad z\in\Zr .
\end{equation}
Indeed, for $i,j\ge1$ the right side is $\pm z_{ij}$, and $\Zr$ is
symmetric. For $j=0$ it is $z_{i0}+h$, and for $i=0$ it is
$-z_{j0}-h\in-h+\Zr$. A pair $(w,\kappa)$ occurring in this way is a
\emph{direction}. A direction with $\kappa=0$ has $w=\mathbf e_a-\mathbf e_b$
or $w=\pm\mathbf e_a$ for slots $a,b$, so there are $O(N^2)$ of them. A
direction with $\kappa\neq0$ is determined by one slot, a sign, and the
pivot data of the descriptor, so there are $O(N^2D)$ of them. As the guess varies,
the right sides of one direction run through the translate
$\kappa+\Zr$.

\begin{lemma}[Posting a grid price]\label{ex:posting}
Let $y\in\Q^N$ be a test price. Suppose that every historical price at
the current probe lies in $(2k_0)^{-1}\Z$ and has absolute value at most
$M_h$. One can compute $Y\in(2k_0)^{-1}\Z^N$, independent of any
feedback, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item For every descriptor of every arity, every guess vector, and all
distinct options $i,j$: if $A_{ij}(y)\ge-2\exshift$, then
$A_{ij}(Y)\ge0$. In particular, every comparison that is nonnegative
at some price $y'$ with $\|y'-y\|_\infty\le\exshift$ is nonnegative at
$Y$; this applies to $y'=y+\exshift f$ for every $f\in[-1,1]^N$.
\item $\|Y\|_\infty\le(2N-1)(4R+M_h)$.
\item In the sequential exact-scalar model the computation uses
$O(N^2D\log(R+2))+\softO(N^3)$ operations; with $\log R=\softO(N^4)$
this is $\softO(N^6)$. If $y$, the historical prices and $R$ have
binary length at most $b_{\rm in}$, the computation uses $\softO(N^3b_{\rm in})$ bit work
on a finite-word random-access machine; for fixed points, with $N=d$
and $b_{\rm in}=\softO(L_d)$, this is $\softO(d^3L_d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For each direction $(w,\kappa)$ let $c(w,\kappa)$ be the least element
of $\kappa+\Zr$ that is at least $w^\top y-2\exshift$, if such an
element exists. A comparison with $A_{ij}(y)\ge-2\exshift$ in this
direction has right side $\kappa+z\ge w^\top y-2\exshift$, so its right
side is at least $c(w,\kappa)$. It therefore suffices to find a grid
point $Y$ with $w^\top Y\le c(w,\kappa)$ for every direction for which
$c(w,\kappa)$ exists. If $w=0$, the two slots coincide and $\kappa=0$;
then $c(0,0)$ is an integer at least $-2\exshift>-1$, so the constraint
$0\le c(0,0)$ holds automatically. We discard these directions.

We encode the remaining constraints on a graph whose vertices are the
$2N$ slots. A vector $Y$ assigns the value $Y_a=\mathbf e_a^\top Y$ to
slot $a$, so that $Y_{-a}=-Y_a$, where $-a$ denotes the opposite slot.
Write $c=c(w,\kappa)$. If $w=\mathbf e_a-\mathbf e_b$ with $b\ne\pm a$,
the constraint $Y_a-Y_b\le c$ gives an arc $b\to a$ of length $c$ and
its reflection $-a\to-b$ of the same length, which encodes the same
constraint. If $w=2\mathbf e_a$, the two slots are opposite, and the
constraint $Y_a-Y_{-a}\le c$ gives an arc $-a\to a$ of length $c$. If
$w=\mathbf e_a$ or $w=-\mathbf e_a$, write the unary constraint on the
signed slot $a'$ with $w=\mathbf e_{a'}$ as $Y_{a'}-Y_{-a'}\le 2c$, an
arc $-a'\to a'$ of length $2c$. A vector $Y$ satisfies all constraints
exactly when every arc $b\to a$ of length $l$ has $Y_a-Y_b\le l$.

All arc lengths lie in $k_0^{-1}\Z$. Lengths from directions with
$\kappa=0$ are integers. A historical price enters only unary
constraints, whose lengths $2(\kappa+z)$ lie in $k_0^{-1}\Z$ because
$\kappa\in(2k_0)^{-1}\Z$. Next, the test price nearly satisfies every
arc. Using the values $y_a=\mathbf e_a^\top y$, the reduced length
$l-(y_a-y_b)$ of an arc is at least $-2\exshift$ for the first two kinds
and at least $-4\exshift$ for unary arcs, by the choice of $c$. Along a
cycle the values $y_a$ telescope, so the length of a cycle is the sum of
its reduced lengths. A simple cycle has at most $2N$ arcs, so its length
is at least $-8N\exshift=-1/(2k_0)$. Since the length lies in
$k_0^{-1}\Z$, it is nonnegative. Thus there is no negative cycle.

Add a source vertex with an arc of length zero to every slot, and let
$\pi(a)$ be the shortest distance from the source to $a$. It is
attained by a simple path, so $\pi(a)\in k_0^{-1}\Z$, and every arc
$b\to a$ of length $l$ satisfies $\pi(a)\le\pi(b)+l$. Define
\[
 Y_i:=\tfrac12\bigl(\pi(i,+)-\pi(i,-)\bigr),\qquad 1\le i\le N.
\]
Then $Y_a=\tfrac12(\pi(a)-\pi(-a))$ for every slot $a$, including
negative ones. For a pair of reflected arcs of length $l$,
\[
 Y_a-Y_b=\tfrac12\bigl(\pi(a)-\pi(b)\bigr)
        +\tfrac12\bigl(\pi(-b)-\pi(-a)\bigr)\le l ,
\]
since both differences are bounded by $l$. For an arc $-a\to a$ of
length $l$, $Y_a-Y_{-a}=\pi(a)-\pi(-a)\le l$. Hence $Y$ satisfies all
constraints, and $Y\in(2k_0)^{-1}\Z^N$. This proves (i). The second
assertion of (i) follows because
$|(\mathbf e_{s_i}-\mathbf e_{s_j})^\top(y'-y)|\le2\|y'-y\|_\infty$,
so a comparison that is nonnegative at $y'$ is at least $-2\exshift$
at $y$.

For (ii), every retained right side lies in $\kappa+\Zr$, so every arc
length has absolute value at most $2(4R+M_h)$. A shortest path uses the
source arc and at most $2N-1$ further arcs, and $\pi\le0$ because of
the source arcs. Hence $-(2N-1)\cdot2(4R+M_h)\le\pi(a)\le0$, and
$|Y_i|\le(2N-1)(4R+M_h)$.

For (iii), consider one direction and the scalar
$x=w^\top y-2\exshift-\kappa$. Two comparisons decide whether
$x\le-4R$, in which case $c=\kappa-4R$, or $x>4R$, in which case the
direction is discarded. Otherwise $\lceil x\rceil$ is found by binary
search over the integers of $[-4R,4R]$, using the powers of two up to
$8R$, which are built once by doubling and read in decreasing order.
This takes $O(\log(R+2))$ comparisons and additions per direction. Keep
the least length for each ordered pair of vertices; this leaves $O(N^2)$
arcs. Shortest distances are then obtained by $2N$ rounds of relaxation
starting from $\pi\equiv0$. In the sequential model one round sorts the
arcs by tail, joins them with the current distances, and sorts the
candidates by head, using $\softO(N^2)$ operations with short indices.
This gives the first bound. In the bit model, the ceilings cost
$\softO(b_{\rm in})$ each, by one division of $b_{\rm in}$-bit integers. The distances lie
in $k_0^{-1}\Z$ and have absolute value $O(N(R+M_h))$, so every
relaxation operates on numbers of $O(b_{\rm in}+\log N)$ bits. The $2N$ rounds
over $O(N^2)$ arcs cost $\softO(N^3b_{\rm in})$.
\end{proof}

Lemma~\ref{ex:posting} keeps all prices short across the recursion,
provided every posted price is obtained from it or is zero.
Write $M_j$ for the largest absolute coordinate of a price posted at
depth at most $j$. The historical prices at depth $j+1$ were posted at
smaller depths, so (ii) gives $M_{j+1}\le2N(4R+M_j)$, and induction gives
$M_j\le(2N+1)^{j+1}\,4R$. Every price returned by a call is a
coordinatewise selection among posted prices, since medians, weighted
medians and quantiles select one of their arguments. Over $D=O(\log(N+2))$
depths all prices therefore have binary length
$O(\log(R+2)+\log^2(N+2))$. This is $\softO(L_d)$ for fixed points
and $\softO(N^4)$ for linear programming.

\begin{lemma}[Gain of a true expert]\label{ex:true-gain}
Fix a hypothesis and a descriptor supported by it, with true expert $e$,
threshold $t$ and utilities $u_0,\ldots,u_q$. Let $y\in\Q^N$, let $Y$
satisfy Lemma~\ref{ex:posting}(i) for $y$, and let $f\in[-1,1]^N$.
\begin{enumerate}[label=(\alph*)]
\item The expert has a winner at $y+\exshift f$, namely the option of
largest utility $u_i(y+\exshift f)$, with ties broken toward the smaller
index.
\item This winner maximizes $u_i(Y)$ over $0\le i\le q$.
\item Consequently
\[
 G_e(y,f)\ \ge\ \min\Bigl\{f_{s_i}:\ 0\le i\le q,\
                 u_i(Y)=\max_{0\le j\le q}u_j(Y)\Bigr\},
 \qquad f_{s_0}=f_\bot=0,
\]
and every gain rule of winner type satisfies the same lower bound at
$e$.
\end{enumerate}
\end{lemma}

\begin{proof}
By~\eqref{ex:true-utilities}, $A_{ij}(y+\exshift f)>0$ exactly when
$u_i(y+\exshift f)>u_j(y+\exshift f)$, and the tie rule breaks equal
utilities toward the smaller index. The beating relation is therefore
the strict total order by decreasing utility at $y+\exshift f$ and then
by increasing index. Its first element beats every other option, which
proves (a). Let $i$ be this winner. For every $j\ne i$ the comparison
$A_{ij}$ is nonnegative at $y+\exshift f$, which lies within
$\exshift$ of $y$ in maximum norm. By Lemma~\ref{ex:posting}(i),
$A_{ij}(Y)\ge0$, that is, $u_i(Y)\ge u_j(Y)$ by~\eqref{ex:true-utilities}.
This proves (b). Then $G_e(y,f)=f_{s_i}$ with $i$ a maximizer at $Y$,
which gives the inequality in (c). A true expert is additive, so a gain
rule of winner type is at least $G_e$ there.
\end{proof}

In terms of surpluses, $\max_ju_j(Y)=\max\{0,\max_id_{s_i}(Y)-t\}$. If
some tuple slot has surplus above $t$ at $Y$, Lemma~\ref{ex:true-gain}
bounds the gain below by the least feedback over the tuple slots of
largest surplus. If every tuple slot has surplus below $t$, the outside
option is the only maximizer and the gain is nonnegative. Together with
Lemma~\ref{lem:common-feedback}, these are the lower bounds used in
the progress analysis (Theorem~\ref{pr:schedule}). Lemma~\ref{ex:true-gain} holds for every test
price, however it was chosen. In particular it does not depend on which
weights were used to price the market.

\subsection{Total weight under updates and affine returns}

We next describe how the weights of one class evolve, and show that
pricing controls their total. The recursion is traversed in depth-first
order. Fix a class activated at depth $k$, and let $p$ denote its
current weight vector, which is nonnegative. Its weights change only at
the following two kinds of events. In this subsection a letter $s$ with
a call as subscript denotes an exit fraction, not a slot.

\begin{enumerate}[label=(\Alph*)]
\item A \emph{local step} at a probe of a call at depth $k$ multiplies
$p$ coordinatewise by a nonnegative factor vector $\varphi$. Local steps
are gain updates and, for signed types, the corrections allowed by
Definition~\ref{sg:signed-contract}.
\item At the exit of a call $u$ at depth at most $k$, let $p$ be the
weights at entry to $u$ and $p\cdot P_u$ the weights just before the
exit. The exit sets the weights to $p\cdot(1-s_u+s_uP_u)$, with a
fraction $s_u\in[0,1]$ common to the class.
\end{enumerate}

\noindent
Here and below, products of vectors are coordinatewise. For a call at
depth $k$, $P_u$ is the product of the local factors applied in $u$.
For a call above depth $k$, $P_u$ is the product of the returns
$1-s_c+s_cP_c$ of its children $c$, in order, since each child starts
with the weights left by its predecessors. The class is idle while a
call at depth $k$ descends to its child. Consecutive runs of the
recursion are joined by two further kinds of calls, boundary markets
and repetition frames, which make no local steps for lower classes and
only combine the returns of their children (Section~\ref{pr:join}).
They are calls in this sense; for example, a return $(1+P)/2$ has $s_u=1/2$. An omitted
return has $s_u=0$.

A local step with factor $\varphi$ applied to weights $p$ is
\emph{priced on $p$} if $\sum_e p_e\varphi_e\le\sum_e p_e$. The same
factor applied to a different vector need not satisfy this inequality.

\begin{lemma}[Total weight]\label{ex:wealth}
\begin{enumerate}[label=(\alph*)]
\item Let $\eta>0$, let the gains satisfy $|g_e|\le g_{\max}$ with
$\eta g_{\max}<1$, and suppose~\eqref{ex:contract} holds for the
weights $p$ and the realized feedback, with $\widetilde w=p$, or that
the corresponding mean-gain inequality of a signed type holds (then with
$\varepsilon_*$ replaced by the allowance $\varepsilon_{\rm sg}$ of
Definition~\ref{sg:signed-contract}). Then the
update $\varphi_e=(1+\eta g_e)/(1+\eta\varepsilon_*)$ is positive and
priced on $p$. A correction $\varphi_e=(1-\alpha V_e)/(1-\alpha\gamma)$
with $\alpha|V_e|<1$, $0\le\alpha\gamma<1$ and
$\sum_ep_eV_e\ge\gamma\sum_ep_e$ is positive and priced on $p$. More
generally, every nonnegative factor whose mean under the normalized
weights $p$ is at most one is priced on $p$.
\item Let $u$ be a call at depth at most $k$, entered with weights $p$.
Suppose every local step inside $u$ is priced on the weights it
multiplies. Then at every moment between entry and exit the total
weight is at most $\sum_ep_e$, and
$\sum_ep_e(1-s_u+s_uP_u(e))\le\sum_ep_e$.
\item If this holds for every call, the total weight of the class never
exceeds its total at the start of the execution, including across root
trials.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), positivity follows from $\eta|g_e|<1$ and $\alpha|V_e|<1$. By
the contract,
\[
 \sum_ep_e\frac{1+\eta g_e}{1+\eta\varepsilon_*}
 =\frac{\sum_ep_e+\eta\sum_ep_eg_e}{1+\eta\varepsilon_*}
 \le\frac{(1+\eta\varepsilon_*)\sum_ep_e}{1+\eta\varepsilon_*}
 =\sum_ep_e ,
\]
and similarly
$\sum_ep_e(1-\alpha V_e)\le(1-\alpha\gamma)\sum_ep_e$. The general
statement is the definition.

For (b) we use induction on $k$ minus the depth of $u$. If $u$ has
depth $k$, its weights change inside $u$ only by local steps, each of
which does not increase the total. Hence the total stays at most
$\sum_ep_e$, and in particular $\sum_ep_eP_u(e)\le\sum_ep_e$. If $u$ has
smaller depth, its weights change inside $u$ only inside and at the
exits of its children. The first child is entered with $p$; by
induction the total stays at most $\sum_ep_e$ inside it and after its
exit. The next child is entered with weights of total at most
$\sum_ep_e$, and so on. Thus the total stays at most $\sum_ep_e$
throughout, and again $\sum_ep_eP_u(e)\le\sum_ep_e$. In both cases the
exit gives
\[
 \sum_ep_e\bigl(1-s_u+s_uP_u(e)\bigr)
 =(1-s_u)\sum_ep_e+s_u\sum_ep_eP_u(e)\le\sum_ep_e ,
\]
since $0\le s_u\le1$. Part (c) applies (b) to the consecutive root
trials.
\end{proof}

Lemma~\ref{ex:wealth}(b) concerns the weights that set the prices. If
prices are chosen on some other vector, the same realized factors
applied to the actual weights carry no such guarantee. This is the
situation inside the blocks of the next subsection, and
Lemma~\ref{ex:restart} handles it by a separate argument. The lower
bounds $\varphi_e\ge(1-\eta g_{\max})/(1+\eta\varepsilon_*)$ and
$1-s_u+s_uP_u\ge1-s_u$ give the floors used in the progress analysis.

\subsection{Records, entry measures and short-block restarts}
\label{ex:blocks-sub}

The pricing algorithms need the current weights of all experts of a
class, and these weights depend on the entire history of the class.
With independent comparisons, every recorded comparison cuts a single
axis. At the beginning of a short block we therefore replace the actual
weights, for pricing purposes only, by a public product measure that
dominates them after normalization. Pricing then needs only the records
made inside the block, together with one-dimensional data about the old
cuts. At the end of the block the actual weights receive a discounted
return, which keeps their total from growing. The cost is one logarithm
of the polynomial mass of the entry measure per block.

\begin{definition}[Cuts, gaps and determined functions]\label{ex:cuts}
A \emph{cut} on an axis is an integer $c$ with $-4R\le c\le4R-1$; it
separates $c$ from $c+1$. Let $C$ be a finite multiset of cuts on one
axis. Listing $C$ together with the walls $-4R-1$ and $4R$ in
nondecreasing order as $c_0\le c_1\le\cdots\le c_{m+1}$, the
\emph{gaps} of $C$ are the sets $\{c_{l-1}+1,\ldots,c_l\}$ for
$1\le l\le m+1$. A gap is empty when $c_{l-1}=c_l$; the nonempty gaps
partition $\Zr$. A \emph{cut family} $\mathcal K$ assigns a finite
multiset $\mathcal K_{\desc,ij}$ of cuts to every descriptor $\desc$ of
the class and every axis $\{i,j\}$. A function $F$ on the experts of
the class is \emph{determined by} $\mathcal K$ if $F(\desc,z)=F(\desc,z')$
whenever, for every axis, $z_{ij}$ and $z'_{ij}$ lie in the same gap of
$\mathcal K_{\desc,ij}$.
\end{definition}

\begin{lemma}[Keys and closure]\label{ex:keys}
\begin{enumerate}[label=(\alph*)]
\item For a real number $\kappa$, the sign of $z-\kappa$ for
$z\in\Zr$ is determined by the cuts $\lceil\kappa\rceil-1$ and
$\lfloor\kappa\rfloor$, keeping those that are cuts.
\item At fixed $(y,f)$, the winner payoff $G_e(y,f)$ is determined by
the family with the two cuts of (a) on every axis $\{i,j\}$ of every
descriptor, for the key
$\kappa_{ij}=(\mathbf e_{s_i}-\mathbf e_{s_j})^\top(y+\exshift f)
-\mathbf 1_{\{j=0\}}h$.
\item If $F_1$ and $F_2$ are determined by $\mathcal K_1$ and
$\mathcal K_2$, then $F_1F_2$ and $a+bF_1$, for constants $a,b$, are
determined by the union $\mathcal K_1\cup\mathcal K_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For an integer $z$, $z<\kappa$ holds exactly when
$z\le\lceil\kappa\rceil-1$, and $z>\kappa$ exactly when
$z\ge\lfloor\kappa\rfloor+1$. Thus the three possible signs correspond
to the three gaps of the two cuts, the middle one being $\{\kappa\}$ if
$\kappa$ is an integer and empty otherwise. A cut outside
$[-4R,4R-1]$ does not split $\Zr$ and can be dropped. This proves (a).
For (b), $A_{ij}(y+\exshift f)=z_{ij}-\kappa_{ij}$ for $i>j$, and the
entries with $i<j$ are their negatives. The beating relation, and hence
the winner payoff, depends only on the signs of these entries. Part (c)
holds because two guess vectors in the same gaps of the union are in the
same gaps of each family.
\end{proof}

We require every local factor of the algorithm to be determined by a
bounded number of cuts per axis. For the basic winner rule this is
Lemma~\ref{ex:keys}(b) with Lemma~\ref{ex:keys}(c). The gains of the
fixed-point winner implementation and of the signed types, and the
corrections, depend on comparison signs at a bounded number of prices
and on interval labels with a bounded number of endpoints per axis
(Lemmas~\ref{pc:fp-winner}, \ref{pc:fp-signed} and~\ref{pc:lp-signed});
Lemma~\ref{ex:keys} applies to each. The algorithm keeps, for every completed local step, a
\emph{record}: a cut family and a description of the factor as a
function determined by it.

\begin{definition}[Actual weights]\label{ex:actual}
The initial weights of a class are determined by a fixed \emph{static}
cut family; for unit initial weights this family is empty. A
\emph{start} of the class is the beginning of the execution or a moment
at which the history rules reset its weights to the initial weights,
such as the first parent that omits the class in the linear-programming
schedule. The
\emph{actual weight} of an expert at a moment of the execution is the
value obtained from its initial weight by applying, in execution order,
the factors of the records as they are currently stored, the affine
exits, and the discounts of Lemma~\ref{ex:restart}. The history
procedures (Lemma~\ref{hs:widening}) may replace a completed record by a
coarser one (widening). A replacement factor is pointwise at most the
factor it replaces and is determined by the cuts of the new record. By
definition, the actual weights are always computed from the records as
they stand.
\end{definition}

By Lemma~\ref{ex:keys}(c) and induction over the events, the actual
weights at any moment are determined by the union of the static family
and the cut families of all records stored at that moment. Exits and
discounts use coefficients common to the class, so they do not add
cuts. This is what makes widening compatible with restarts: Lemma~\ref{ex:restart} uses only that the actual weights
are determined by the stored cuts.

\begin{definition}[Entry measure]\label{ex:entry}
Let $\mathcal K$ be a cut family. On one axis, with cuts and walls
$c_0\le\cdots\le c_{m+1}$ as in Definition~\ref{ex:cuts}, let
$\psi_{\desc,ij}$ give mass $1/(c_l-c_{l-1})$ to every point of each
nonempty gap $\{c_{l-1}+1,\ldots,c_l\}$, and a unit atom at $c_l$ for
each empty gap. The \emph{entry measure} of $\mathcal K$ is
\[
 \psi_{\mathcal K}(\desc,z):=\prod_{0\le j<i\le q}\psi_{\desc,ij}(z_{ij}).
\]
\end{definition}

Every gap, empty or not, receives unit mass, so $\psi_{\desc,ij}$ has
total mass $|\mathcal K_{\desc,ij}|+1$, counting multiplicity, and
\begin{equation}\label{ex:entry-mass}
 \psi_{\mathcal K}(\text{all experts})
 =\sum_{\desc}\ \prod_{0\le j<i\le q}\bigl(|\mathcal K_{\desc,ij}|+1\bigr).
\end{equation}
The atoms at repeated cuts are not needed for the domination below.
They make the cumulative mass through the $l$th gap of an axis equal to
$l$, which the history procedures use for indexing.

\begin{lemma}[Domination]\label{ex:domination}
Let $w\ge0$ be a function on the experts of a class, determined by a
cut family $\mathcal K$, with total $W$. Then
$w(\desc,z)\le W\,\psi_{\mathcal K}(\desc,z)$ for every expert.
\end{lemma}

\begin{proof}
Fix an expert $(\desc,z)$ and let $F$ be the set of guess vectors $z'$
such that $z'_{ij}$ lies in the gap of $\mathcal K_{\desc,ij}$ that
contains $z_{ij}$, for every axis. This set is a product of nonempty
gaps, and $w(\desc,\cdot)$ is constant on it. Hence
$|F|\,w(\desc,z)\le W$. On the other hand,
$\psi_{\mathcal K}(\desc,z)\ge\prod_{i>j}1/|\text{gap of }z_{ij}|=1/|F|$.
\end{proof}

We now define where restarts take place. The shape of the recursion
tree is fixed by the schedule and does not depend on the execution.
For a class activated at depth $k$ and a depth $j\le k$, let $l_j$ be
the number of probes of the class inside one call at depth $j$ within
one root trial. A probe counts once, regardless of its corrections. Let
$r_{\max}\ge2$ bound the number of children of every call, including
the boundary and repetition frames, and the number of probes of every
call.

\begin{definition}[Blocks]\label{ex:blocks}
Fix an integer $L_{\rm b}>r_{\max}$.
\begin{enumerate}[label=(\Roman*)]
\item If $l_0\ge L_{\rm b}$, let $\lambda$ be the largest depth $j\le k$
with $l_j\ge L_{\rm b}$. The \emph{blocks} of the class are the calls at
depth $\lambda$, in all root trials.
\item If $l_0<L_{\rm b}$, the blocks are the groups of $L_{\rm b}$
consecutive root trials, the last group possibly shorter.
\end{enumerate}
\end{definition}

The blocks partition the probes of the class. In case (I) we have
$l_k\le r_{\max}<L_{\rm b}$, hence $\lambda<k$ and $l_{\lambda+1}<L_{\rm b}$.
A block then contains between $L_{\rm b}$ and $r_{\max}L_{\rm b}$
probes. Since $l_\lambda\le r_{\max}^{\,k-\lambda+1}$, the block lies
at least $\log L_{\rm b}/\log r_{\max}-1$ edges above the activation
depth. In case (II) a block contains fewer than $L_{\rm b}^2$ probes.
With $L_{\rm b}$ a fixed power of $\log(d+L_d+2)$ for fixed points
and of $\log(N+2)$ for linear programming, every block thus
contains polylogarithmically many probes, and in case (I) its distance
to activation tends to infinity. The progress analysis uses this
distance to bound the reference mass of the class at the block.

Inside a block the algorithm prices on \emph{virtual weights}
$\widetilde w$. At entry to the block let $\mathcal K$ be the union of
the static family and the cut families of all records stored at that
moment, the \emph{old cuts}, and fix a public integer
$\Gamma\ge\psi_{\mathcal K}(\text{all experts})$. Set
$\widetilde w:=\psi_{\mathcal K}$ at entry. Inside the block,
$\widetilde w$ receives exactly the local factors and affine exits that
the class receives there, and every local step of the class is priced on
$\widetilde w$. No record made inside the block is widened before the
block ends. For a block of type (I) at the call $u$, let $P(e)$ be the
product of the returns of the children of $u$ to the class. For a block of
type (II), let $P(e)$ be the product of the returns of its root trials
to the class. In both cases $P(e)$ is a function of the expert and the
transcript only. The block replaces the ordinary exit factor
$1-s_u+s_uP$ of type (I) by $1-s_u+s_uP/\Gamma$. In a block of type
(II) the actual weights are left unchanged during the group and are
multiplied by $P/\Gamma$ at its end.

\begin{lemma}[Short-block restarts]\label{ex:restart}
Consider a block of a class in which the class is not restarted, run
as just described, and let $W$ be the actual total weight of the class
at its entry.
\begin{enumerate}[label=(\alph*)]
\item The actual total weight after the block is at most $W$. If the
realized factors inside the block are applied to the actual entry
weights, the total at every moment inside the block is at most
$\Gamma W$.
\item For every expert, the logarithm of the discounted factor is at
least the logarithm of the undiscounted factor minus $\log\Gamma$:
\[
 \log\Bigl(1-s_u+s_u\frac{P}{\Gamma}\Bigr)\ge\log(1-s_u+s_uP)-\log\Gamma,
 \qquad
 \log\frac{P}{\Gamma}=\log P-\log\Gamma .
\]
Hence, if a reference measure of mass at most $U$ on the class
integrates these logarithms, the discount costs at most $U\log\Gamma$.
\item The discounted exit is a positive affine function of $P$ with
intercept $1-s_u$, and the discount of type (II) is a common positive
scalar. The actual weights after the block are determined by the old
cuts together with the cuts of the records made inside the block.
Replacing records made inside the block by records with pointwise
smaller factors after the block ends preserves (a). A discount
increases binary lengths by $O(\log\Gamma)$ bits.
\item Suppose every block of the class is run in this way. Then at the
end of every block, and at every moment outside blocks, the actual
total weight is at most the total $W_0$ at the last start of the class,
and every individual actual weight is at most $\Gamma W_0$ at every
moment.
\end{enumerate}
\end{lemma}

\begin{proof}
The actual weights $w$ at entry are determined by the old cuts, by the
remark after Definition~\ref{ex:actual}. Lemma~\ref{ex:domination}
gives $w\le W\psi_{\mathcal K}$ pointwise. Inside the block the virtual
weights start at $\psi_{\mathcal K}$ and every local step is priced on
them. By Lemma~\ref{ex:wealth}(b), applied to the call $u$ in type (I)
and to the consecutive root trials in type (II), their total at every
moment is at most $\psi_{\mathcal K}(\text{all experts})\le\Gamma$.
Just before the discount the virtual weights equal
$\psi_{\mathcal K}P$, so $\sum_e\psi_{\mathcal K}(e)P(e)\le\Gamma$.
Since $P\ge0$,
\[
 \sum_ew_eP(e)\le W\sum_e\psi_{\mathcal K}(e)P(e)\le W\Gamma .
\]
For type (I) the actual total after the exit is therefore
\[
 \sum_ew_e\Bigl(1-s_u+s_u\frac{P(e)}{\Gamma}\Bigr)
 =(1-s_u)W+\frac{s_u}{\Gamma}\sum_ew_eP(e)\le W ,
\]
and for type (II) it is $\Gamma^{-1}\sum_ew_eP(e)\le W$. At an
intermediate moment the realized factors so far form a product $P'$,
and the virtual weights equal $\psi_{\mathcal K}P'$, with total at most
$\Gamma$; the same domination gives $\sum_ew_eP'(e)\le\Gamma W$. This
proves (a).

For (b), $\Gamma\ge1$ gives
$(1-s_u)\Gamma+s_uP\ge1-s_u+s_uP$; dividing by $\Gamma$ gives the first
inequality, and the second is an identity. Integrating against the
reference measure gives the stated cost. For (c), the form of the exits
is immediate. The factor $P$ is a product of factors determined by the
cuts of records made inside the block, combined by affine exits with
common coefficients, so Lemma~\ref{ex:keys}(c) applies. Replacing a
record by one with a pointwise smaller factor decreases $P$ pointwise,
since all factors and coefficients are nonnegative, and so decreases the
totals in (a). Finally, $\Gamma$ is an integer of $O(\log\Gamma)$ bits.

For (d), consider first blocks of type (I) at depth $\lambda$. Outside
the blocks, the class weights change only at exits of calls above depth
$\lambda$. By (a), the exit of a block multiplies the actual weights
by a factor that does not increase their total, whatever the entry
weights are. The induction in the proof of Lemma~\ref{ex:wealth}(b),
with blocks in place of local steps, shows that every call above depth
$\lambda$ and every root trial preserves this property. Hence the total
is at most $W_0$ outside blocks. Inside a block, (a) bounds the
conceptual actual total by $\Gamma$ times the entry total, which is at
most $\Gamma W_0$. For type (II), the actual weights change only at the
ends of groups, and each such change does not increase the total by
(a). Individual weights are bounded by totals.
\end{proof}

The bound $\Gamma$ is polynomial whenever the cut counts are. Suppose
every record has at most $C_{\rm rec}$ cuts per axis and descriptor,
the static family has at most $C_{\rm st}$ cuts per axis, and the class
makes at most $n_{\rm loc}$ local steps over the execution. Then by
\eqref{ex:entry-mass} one may take
\[
 \Gamma=N_{\desc}\bigl(C_{\rm rec}n_{\rm loc}+C_{\rm st}+1\bigr)^{\binom{q+1}2},
\]
where $N_{\desc}=\softO(N^{q+1})$ is the number of descriptors. Thus
$\log\Gamma=O(\log N_{\desc}+q^2\log(n_{\rm loc}+C_{\rm st}+2))$. When $n_{\rm loc}$ and
$C_{\rm st}$ are polynomial this is $O(\log(N+2))$ for linear
programming and $O(\log(d+L_d+2))$ for fixed points. For a block of type (I), Lemma~\ref{ex:restart}(b) costs at
most $U_u\log\Gamma$ in the score of the call $u$, where $U_u$ bounds the
reference mass of the class at $u$. For blocks of type (II), with $U$
bounding the root reference mass of the class and $T$ root trials, the
total cost over the execution is at most $U\lceil T/L_{\rm b}\rceil
\log\Gamma$.

\begin{remark}[The progress analysis does not depend on the pricing
weights]\label{ex:pricing-weights}
The progress analysis (Theorem~\ref{pr:schedule}) fixes a consistent hypothesis and
integrates logarithms of the realized factors of true experts. These
factors are functions of the realized test prices, posted prices,
feedback and records. The market enters the lower bounds only through
Lemma~\ref{ex:true-gain}, which holds for every test price, and through
the correction guarantees of Definition~\ref{sg:signed-contract}, which concern true
references and not the pricing weights. Weights enter only through
bounds on actual weights: the upper bounds of Lemma~\ref{ex:restart}(d)
and lower bounds obtained from the floors of the factors. Neither uses
the identity of the pricing weights. Therefore any rule for choosing
test prices is admissible, provided every local step is priced on the
weights that are then updated as in Lemma~\ref{ex:restart}. In
particular, pricing on virtual weights inside blocks is legitimate.
\end{remark}

\providecommand{\Bin}{\operatorname{Bin}}
\providecommand{\Wrow}[1]{\mathsf W_{#1}}
\providecommand{\Srow}[1]{\mathsf S_{#1}}

\section{Certified progress of the recursive search}\label{pr:sec}

We now prove that the recursion of Section~\ref{sec:common} returns a price satisfying every consistent hypothesis, once its runs are certified by finitely many inequalities. Here a root trial means one invocation of the full recursion from its first level. The argument follows the price change of a failing call across levels: a failing call must have failing children, and the analysis charges the failure to the logarithm of the wealth of true experts. Section~\ref{ex:sec} supplies the experts, the gain rule and the posting rule; this section uses only Lemma~\ref{ex:true-gain}, the floors of the update factors, and the wealth bounds of Lemmas~\ref{ex:wealth} and~\ref{ex:restart}.

Throughout we fix the price problem of Section~\ref{sec:common} with $N\ge2$, the slot set $\Slots$ and demand bound $R$. A hypothesis has a support $S\subseteq\Slots$ and demands $a_s$; its surplus is $d_s(y)=a_s-y_s$ and we write
\[
 D(y):=\max_{s\in S}d_s(y)
\]
for its maximum surplus. A price $y$ \emph{fails} a nonnegative threshold $t$ if $D(y)>t$. The signed unit vector of a slot is $\mathbf e_s$, so that $y_s=\mathbf e_s^\top y$, and the outside option $\bot$ has $\mathbf e_\bot=0$, as in Section~\ref{ex:sec}.

The section has three parts. The first describes the returns of a call: besides the coordinatewise median of the earlier sections, a call may return a list of quantiles. Labels are attached to such prices as an infinitesimal second coordinate (Definition~\ref{pr:oriented}). The second part fixes the analysis of one call and states a general charge test (Lemma~\ref{pr:charge-test}). Its hypotheses are finitely many inequalities between constants, which we verify by computer, in exact arithmetic, for each row (Section~\ref{pr:verify}). The third part joins runs of different rows, proves the terminal case at the leaves, and concludes over the root trials (Theorem~\ref{pr:schedule}).

\subsection{Runs, list returns and oriented prices}\label{pr:runs}

At each ordinary level, the algorithm prices a market of descriptors of a fixed arity $q$, makes an odd number $r$ of probes, and combines the child prices. A probe posts a grid price $Y$ by Lemma~\ref{ex:posting}, calls the child, forms feedback from the child's return, and updates the local class. A \emph{run} is a maximal sequence of consecutive ordinary levels with identical parameters. The parameters of a run form a \emph{row}: its arity, its odd branching number $r$, its rule for combining child prices, its pricing type, its learning rate and its exit fractions, together with the analysis data introduced in Section~\ref{pr:analysis}. A schedule is a list of rows of nonincreasing arity, each with a depth; consecutive rows may have equal arity. We use the following row types.
\begin{itemize}
\item $\Wrow q$, $2\le q\le5$: winner pricing (Definition~\ref{ex:winner-gain}) and the coordinatewise median of the child prices.
\item $\Wrow 6^{\rm list}$: winner pricing at arity six, returning a list of quantiles.
\item $\Wrow 6^{\rm ord}$: winner pricing at arity six, returning $n_{\rm ord}=11$ ordered quantile vectors. This row is used for linear programming only.
\item $\Srow q$: signed-rank pricing (Definition~\ref{sg:rule}) at arity $q$, returning a median or a list of quantiles.
\end{itemize}
A run of the last row ends at leaves. A leaf returns the coordinatewise weighted median of the ordinary ancestral posted prices, with weight $\log B$ at each level, where $B>1$ is a parameter of the row of that level. Comparisons of sums of these weights reduce to comparisons of products of rational numbers. If the last row returns lists or ordered prices, the leaf orients its price by labels and repeats it $J$ or eleven times. Consecutive runs are joined by the two frames of Section~\ref{pr:join}.

\paragraph{Oriented prices.} A probe that receives several child prices needs a sign for every coordinate of every child price, also where the child price equals the posted one. The label returned by the oracle at a price breaks such a tie. We attach it to the price as a second coordinate.

\begin{definition}[Oriented prices and lists]\label{pr:oriented}
An \emph{oriented price} is a vector $X=((x_i,z_i))_{i\le N}$ of pairs with $x_i\in\Q$ and $z_i\in\{-1,1\}$. Pairs are compared lexicographically. For a slot $s=(i,\sigma)$ put $X_s:=(\sigma x_i,\sigma z_i)$, and compare a scalar $c$ with pairs as the pair $(c,0)$. A price $x$ is \emph{oriented} by attaching the labels $z$ queried at $x$. An \emph{oriented list} is a finite sequence $X^1,\ldots,X^J$ of oriented prices with positive member weights $\omega_1,\ldots,\omega_J$ of sum one; unless stated otherwise the weights are uniform. For a hypothesis and a real $t$, the \emph{failure fraction} of the list is
\[
 p_X(t):=\max_{s\in S}\ \sum_{m:\ a_s-X^m_s>(t,0)}\omega_m ,
\]
where $a_s-X^m_s$ denotes the pair $(a_s-\sigma x^m_i,-\sigma z^m_i)$. The \emph{feedback} of the list at a posted price $Y$ is the vector $f\in[-1,1]^N$ with
\[
 f_i:=\sum_{m=1}^J\omega_m\sgn\bigl(X^m_i-(Y_i,0)\bigr),\qquad 1\le i\le N.
\]
\end{definition}

The function $p_X$ is nonincreasing. It is a maximum of marginal fractions: it does not require a member that fails in every coordinate, and the slot attaining the maximum may differ between thresholds. No pair equals $(Y_i,0)$, so every sign in the feedback is $\pm1$. For a slot $s=(i,\sigma)$ we have $f_s:=\mathbf e_s^\top f=\sum_m\omega_m\sgn(X^m_s-(Y_s,0))$, because multiplying both entries by $-1$ reverses the lexicographic order. For a single price $x$ oriented by its labels, the feedback is exactly the rule~\eqref{eq:common-feedback}: the sign of $x_i-Y_i$ when it is nonzero and the label otherwise. Median rows use this rule. In particular, if a slot $s$ has $x_s=Y_s$ and maximizes the surplus at $x$ with nonnegative maximum, consistency labels it positive and its feedback is $+1$.

\paragraph{Returns.} Each row combines the child returns in one of three ways.
\begin{enumerate}[label=(\roman*)]
\item \emph{Median.} Each child returns a price. The call returns the coordinatewise median of its $r$ child prices. A probe orients the child price by querying labels there.
\item \emph{List} with odd length $J$ and trimming $\alpha\in(0,\frac12)$. Each child returns an oriented list of length $J$ with uniform weights. The call pools the $rJ$ members and returns, in each coordinate separately, the order statistics of rank $\lceil rJ u_m\rceil$ of the pooled pairs, where
\begin{equation}\label{pr:ranks}
 u_m:=\alpha+(1-2\alpha)\frac{m-\frac12}{J},\qquad 1\le m\le J .
\end{equation}
The ranks lie in $[1,rJ]$, and the members are nondecreasing in every coordinate.
\item \emph{Ordered} with $n_{\rm ord}=11$ members. Each child returns eleven prices $x^1\le\cdots\le x^{11}$, ordered coordinatewise, and the probe queries labels at each of them. The member weights are $W_l-W_{l-1}$ for fixed rationals $0=W_0<W_1<\cdots<W_{11}=1$ with $W_{11-l}=1-W_l$. The call returns, for $1\le l\le11$ and in each coordinate, the order statistic of rank $\lceil r\tau_l\rceil$ among the $r$ child middle prices $x^6$, for fixed rationals $0<\tau_1<\cdots<\tau_{11}<1$ with $\tau_{12-l}=1-\tau_l$.
\end{enumerate}
Whenever a single price is needed from a list, the algorithm uses its \emph{middle member}, of index $(J+1)/2$ or $6$. In particular a root trial returns the middle member of its root call, and a probe of a median row whose child returns a list uses the middle member. The coordinatewise median of $r$ prices is the list rule with $J=1$ applied to scalars, since $\lceil r/2\rceil=(r+1)/2$.

The next lemma collects the facts about these returns that the analysis uses. Part (a) is where label consistency enters. Parts (c) and (d) replace the median assertion of Lemma~\ref{lem:common-feedback}, and part (f) replaces its first assertion.

\begin{lemma}[Oriented lists]\label{pr:oriented-lists}
Fix a hypothesis and a threshold $t\ge0$, and assume all labels are consistent with the hypothesis.
\begin{enumerate}[label=(\alph*)]
\item For a price $x$ oriented by its labels, $p_X(t)=1$ if $D(x)>t$ and $p_X(t)=0$ otherwise.
\item If the middle member of an oriented list $X$ with uniform weights, odd length $J$ and members nondecreasing in every coordinate fails $t$ as a scalar price, then $p_X(t)\ge(J+1)/(2J)>\frac12$.
\item If a list call returns $X$ from child lists $X^{(1)},\ldots,X^{(r)}$ and $p_X(t)>0$, then
\[
 \frac1r\sum_{k=1}^rp_{X^{(k)}}(t)\ \ge\ \alpha+(1-2\alpha)\Bigl(p_X(t)-\frac1{2J}\Bigr).
\]
\item If a median call returns $x$, oriented by its labels, and $D(x)>t$, then at least $(r+1)/2$ of the oriented child prices have failure fraction one at $t$. Hence (c) holds with $J=1$ and $\alpha=\frac12$.
\item The feedback of every oriented list lies in $[-1,1]^N$.
\item If a list $X$ has $p_X(t')=0$ for some $t'\ge0$, then every slot $s\in S$ with $d_s(Y)\ge t'$ has feedback $f_s=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), $a_s-X_s>(t,0)$ holds exactly when $d_s(x)>t$, or $d_s(x)=t$ and $\sigma z_i=-1$. If $D(x)>t$, a maximizing slot gives the first case. If $D(x)\le t$ and $d_s(x)=t$, then $s$ maximizes the surplus at $x$ and the maximum $t$ is nonnegative, so consistency gives $\sigma z_i=+1$ and $s$ does not fail. Thus every slot satisfies $a_s-X_s<(t,0)$.

For (b), suppose the middle member $X^{(J+1)/2}$ has a slot $s=(i,\sigma)$ with $d_s(x^{(J+1)/2})>t$. If $\sigma=1$, every member $m\le(J+1)/2$ has $X^m_i\le X^{(J+1)/2}_i$ and hence $a_s-X^m_s>(t,0)$. If $\sigma=-1$, the same holds for every $m\ge(J+1)/2$. Either way $(J+1)/2$ members fail at $s$.

For (c), let $s=(i,\sigma)$ attain $p_X(t)=n/J$ with $n\ge1$. Write $P_{(1)}\le\cdots\le P_{(rJ)}$ for the pooled pairs in coordinate $i$, so that $X^m_i=P_{(\lceil rJu_m\rceil)}$. Suppose $\sigma=1$. A pair $P$ fails at $s$ exactly when $P<(a_s-t,0)$. The failing members therefore form an initial segment $1,\ldots,n$. Member $n$ fails, so every pooled pair of rank at most $\lceil rJu_n\rceil$ fails at $s$, and the pooled fraction failing at $s$ is at least $u_n$. Suppose $\sigma=-1$. A pair $P$ fails at $s$ exactly when $P>(t-a_s,0)$, and the failing members form a final segment $J-n+1,\ldots,J$. Member $J-n+1$ fails, so every pooled pair of rank at least $k=\lceil rJu_{J-n+1}\rceil$ fails. Their number $rJ-k+1$ exceeds $rJ(1-u_{J-n+1})=rJu_n$, by~\eqref{pr:ranks}. In both cases at least a fraction $u_n=\alpha+(1-2\alpha)(p_X(t)-1/(2J))$ of the pool fails at $s$. The pooled fraction failing at $s$ is the average over the children of their fractions failing at $s$, and each of these is at most the child's failure fraction.

For (d), a slot with $d_s(x)>t$ has $\sigma x_i$ strictly below $a_s-t$. Since an odd median commutes with the sign change, at least $(r+1)/2$ child prices $x^{(k)}$ satisfy $d_s(x^{(k)})>t$. By (a) their oriented versions have failure fraction one, so the average of the child fractions is at least $\frac12$. Part (e) holds since the weights sum to one. For (f), let $m$ be a member and $s\in S$ with $d_s(Y)\ge t'$. Then $a_s-X^m_s\le(t',0)$, and equality is impossible because the second entries differ, so $X^m_s>(a_s-t',0)\ge(Y_s,0)$. Every sign in $f_s$ is therefore $+1$.
\end{proof}

\subsection{The analysis of one call}\label{pr:analysis}

The distributions on slots, the thresholds and the reference measures in this subsection are not algorithmic state, as in Section~\ref{sec:common}. They are chosen separately for each consistent hypothesis after the execution has been fixed.

\paragraph{Analysis data.} Fix a consistent hypothesis. Each call carries \emph{analysis data}: a probability law $\mu$ on $S$, a threshold $t\ge0$ with its threshold description, and a state $i$ of its row. At the root $\mu$ is uniform on $S$, $t=0$ with zero threshold description, and $i=0$. At a probe with posted price $Y$, sort the unit slot mass $\mu$ by decreasing surplus $d_s(Y)$ (fix ties). Split the unit interval into the corresponding slot intervals, and write $d_Y(w)$ for the surplus of the slot whose interval contains the rank $w\in(0,1]$. A rank at the common endpoint of two intervals belongs to the preceding slot.

A row has finitely many states $0\le i\le K$ with scales $1=g_0\le g_i$. For winner rows $g_i=G^i$ for a ratio $G>1$. The row has parameters $B>1$, $\kappa\in(0,1)$ and $\rho\in(0,1)$, and we put
\[
 Z=1+(B-1)\kappa,\qquad \beta=B/Z,\qquad x_0=\rho/\beta,\qquad A_*=\sqrt B/Z .
\]
Here $\kappa$ is the initial rank cutoff, $\beta$ is the boost in state zero, $x_0$ bounds the transfer multiplier, and $A_*$ is the expansion of one level. In state $i$ the ranks in $(0,h_i]$ are partitioned into finitely many \emph{cells}; for winner rows $h_i=(ZG^i-1)/(B-1)$ and the cells are $m_c$ equal intervals. Each cell $(u,W]$ carries a child state $j$, a multiplier $\lambda>0$ and a rank density cap $f>0$. Put $b'=\beta g_j/g_i$. The row requires
\begin{equation}\label{pr:admissible}
 b'>1,\qquad b'[1+(B-1)W]\le B .
\end{equation}
The top cell has $W=h_i$, so~\eqref{pr:admissible} and $b'>1$ give $1+(B-1)h_i<B$, that is $h_i<1$. Thus $(0,h_i]$ is an interval of ranks; the certificates verify this as part of~\eqref{pr:admissible}.
For rank $0<w\le W$ in this cell multiply the top mass $w$ by $b'$ and the remaining mass by $(1-b'w)/(1-w)$. Condition~\eqref{pr:admissible} puts this second multiplier in $[b'/B,1]$, since it decreases in $w$ and equals $b'/B$ at $w=W$ when~\eqref{pr:admissible} is an equality. Aggregating split slots gives the child law $\mu'$. Signed rows with boosted-count rates use the strict variant, and signed rows with labelled copies use the full boost above (Section~\ref{sg:sec-rows}). In the strict variant only slots with surplus strictly above the child threshold receive $b'$, and the remaining mass $1-a$ of the slots is multiplied by $(1-b'a)/(1-a)\in[b'/B,1]$, where $a\le w$ is the boosted mass. Pass the larger of the incoming threshold and the surplus at rank $w$,
\[
 t'=\max(t,d_Y(w)),
\]
to the child, in state $j$. A strict increase gives a new pivot at the slot containing $w$, born at this level. Endpoints of rank intervals have measure zero. The child invocation is the same for all ranks; the rank only selects analysis data for it.

\paragraph{Tuple laws.} The local reference of a call is a measure on true experts of the local class (Definition~\ref{ex:true}), obtained from a law on tuples of slots. At the first level of a run the tuple is a product of $q$ independent draws from $\mu$. A transfer may use a law of smaller density, which still hits large sets of slots.

\begin{lemma}[Tuple laws of a transfer]\label{pr:tuple}
Let $b'>1$, $0<w\le W<1$ and $b'W<1$, let $\mu'$ be obtained from $\mu$ at rank $w$ as above, and let $X\sim\Bin(q,W)$. Put
\[
 C:=\max_{0\le k<q}\frac{qb'W-k}{\EE(X-k)_+} .
\]
There are laws on $q$-tuples of slots with density at most $(b')^q$, respectively at most $C$, with respect to $\mu^{\otimes q}$, such that each hits every set of slots of $\mu'$-mass $z$ with probability at least $H_q(z):=1-(1-z)^q$.
\end{lemma}

\begin{proof}
The first law is $\mu'^{\otimes q}$. Its density is a product of $q$ slot multipliers, each at most $b'$, and it misses a set of $\mu'$-mass $z$ with probability exactly $(1-z)^q$.

For the second law, represent $\mu^{\otimes q}$ by $q$ independent uniform ranks. The number of ranks in $(0,W]$ is $X$. Fill counts from $q$ downwards: put $v_q=\min(C,1/\Pr(X=q))$ and, for $k<q$, $v_k=\min(C,(1-\sum_{l>k}v_l\Pr(X=l))/\Pr(X=k))_+$. Since $C\ge qb'W/\EE X=b'>1$, the total $\sum_kv_k\Pr(X=k)$ reaches one. Let $Y$ have $\Pr(Y=k)=v_k\Pr(X=k)$. If the filling is complete above $k_0$ and partial at $k_0$, then $\EE Y=k_0+C\,\EE(X-k_0)_+$. The function $k\mapsto k+C\,\EE(X-k)_+$ is convex with slope $1-C\Pr(X>k)$, so this value is its minimum over $k$. By the definition of $C$ the minimum is at least $qb'W$, with equality at the maximizing index of $C$; the index $k=q$ gives $q>qb'W$. Thus $\EE Y=qb'W$.

We claim that $Y$ lies below $X'\sim\Bin(q,b'W)$ in convex order. The ratio $\Pr(X=k)/\Pr(X'=k)=(1/b')^k((1-W)/(1-b'W))^{q-k}$ decreases in $k$. Hence $\Pr(Y=k)-\Pr(X'=k)$ is nonpositive below $k_0$, and from $k_0$ on it is first nonnegative and then nonpositive; the value at $k_0$ can only shorten the nonnegative block. There are therefore integers $k_1\le k_2$ such that the difference is nonnegative exactly on $[k_1,k_2]$. For a convex function $\phi$ let $\ell$ be the affine function agreeing with $\phi$ at $k_1-\frac12$ and $k_2+\frac12$. Then $\phi-\ell\le0$ on $[k_1,k_2]$ and $\phi-\ell\ge0$ at the other integers. Since $Y$ and $X'$ have equal mass and mean,
\[
 \EE\phi(Y)-\EE\phi(X')=\sum_k\bigl(\Pr(Y=k)-\Pr(X'=k)\bigr)\bigl(\phi(k)-\ell(k)\bigr)\le0 .
\]

Now thin: keep each of the $Y$ counted positions independently with probability $w/W$, obtaining a count $Y'$. Place $Y'$ positions uniformly in $(0,w]$ and the other $q-Y'$ positions according to $\mu$ conditioned on $(w,1]$, in a uniformly random order, and map ranks to slots. Under $\mu^{\otimes q}$ the same experiment with $X$ in place of $Y$ gives exactly $\mu^{\otimes q}$, with count $\Bin(q,w)$. Since $\Pr(Y=k)\le C\Pr(X=k)$ for every $k$, the thinned counts satisfy the same inequality, and the conditional laws given the count agree. So the density is at most $C$. Thinning preserves convex order: for convex $\phi$ the function $k\mapsto\EE\phi(\Bin(k,w/W))$ is convex, since its increments $\EE[\phi(S_k+\xi)-\phi(S_k)]$, with $\xi$ an independent Bernoulli variable, increase with $k$. Hence $Y'$ lies below $\Bin(q,b'w)$ in convex order.

Let $A$ be a set of slots, split at $w$ into masses $\mu(A_1)$ in $(0,w]$ and $\mu(A_2)$ in $(w,1]$, so that $z=\mu'(A)=b'\mu(A_1)+\frac{1-b'w}{1-w}\mu(A_2)$. Given $Y'=k$, the tuple misses $A$ with probability $\pi_1^k\pi_2^{q-k}$, where $\pi_1=1-\mu(A_1)/w$ and $\pi_2=1-\mu(A_2)/(1-w)$. This is convex in $k$. By the convex order the miss probability is at most $\EE\pi_1^{K}\pi_2^{q-K}$ with $K\sim\Bin(q,b'w)$, which equals $(b'w\pi_1+(1-b'w)\pi_2)^q=(1-z)^q$.
\end{proof}

The second law matters for large $q$ and small $W$: then $C$ is much smaller than $(b')^q$ (for $qb'W<1$ it equals $b'$), and a smaller density bound gives a larger multiplier below. A winner row uses, in a cell, the law with the smaller certified density bound $D'\in\{(b')^q,C\}$, and its cell multiplier is
\begin{equation}\label{pr:lambda}
 \lambda=\min\Bigl(\frac{x_0}{(b')^q},\ \frac{o\,x_0}{M_jD'}\Bigr),
\end{equation}
where $M_j$ is the local mass in state $j$ and $o>0$ is a row parameter. It sets the scale of the deep part of the references, which Section~\ref{pr:rows} calls the reserve.

\paragraph{Scores and references.} At a call, a class activated $\ell$ levels below it within the current run is at \emph{offset} $\ell$; the local class has offset zero. The return of a class at offset $\ell$ is $1-s_\ell+s_\ell P$, where $P$ is the product of its local factors (offset zero) or of the returns of the children (offset $\ell\ge1$), and $s_\ell\in(0,1)$ is the exit fraction of the row at offset $\ell$. Winner rows specify $s_0,s_1,s_2,s_3$ and use $s_\ell=s_\infty$ for $\ell\ge4$. Classes activated in later runs use the far fraction $s_\infty$ of the current row. Consequently the return of a class at offset $\ell$ to each of its true experts is at least $e^{-\mathcal L_\ell}$, where
\[
 \mathcal L_0=-\log(1-s_0),\qquad
 \mathcal L_\ell=-\log\bigl(1-s_\ell+s_\ell e^{-r\mathcal L_{\ell-1}}\bigr)\ (1\le\ell\le5),\qquad
 \mathcal L_\ell=-\log(1-s_\infty)\ (\ell\ge6),
\]
since each local factor of a true expert is positive and each of the $r$ child returns is at least $e^{-\mathcal L_{\ell-1}}$. References are carried by true experts (see below), so the floors are needed only for them; the factor zero of the live-box discards of Section~\ref{hs:section} never touches a true expert. The offset $\ell$ is charged with the floor $\mathcal L_{\ell-1}$ of the children, so offsets $\ell\le6$ are charged with the recursive floors $\mathcal L_0,\ldots,\mathcal L_5$, and offsets $\ell\ge7$ with the single-exit floor $-\log(1-s_\infty)$. Put $\bar{\mathcal L}:=\max_\ell[-\log(1-s_\ell)]$, the largest single-exit floor; every return to a true expert is at least $e^{-\bar{\mathcal L}}$.

A \emph{reference} of a call is a finite nonnegative measure on true experts of the classes active at the call, with the local part at offset zero and the deep part at offsets $\ell\ge1$. The \emph{score} of the call on a reference is the integral of the logarithm of the returns of the call. The \emph{nominal} reference $\mathcal V$ of a call is determined by its incoming analysis data before any probe. The \emph{executed} reference $\mathcal V^{\rm ex}\le\mathcal V$ may also depend on the probe outcomes, and has the same local part. By the floors, for every call
\begin{equation}\label{pr:common-ref}
 \int\log(\text{returns})\,d\mathcal V\ \ge\ \int\log(\text{returns})\,d\mathcal V^{\rm ex}-\mathcal V(\text{all})\bar{\mathcal L},
 \qquad
 \int\log(\text{returns})\,d\mathcal V\ \ge\ -\mathcal V(\text{all})\bar{\mathcal L}.
\end{equation}

\paragraph{Modified returns.} The implementation may change returns: Lemma~\ref{ex:restart} discounts some exits, and the histories of linear programming omit returns of classes with negligible reference mass. A \emph{modification} at a call replaces the return $R=1-s_\ell+s_\ell P$ of a class, computed from the factors actually received, by some value $R'$ that is still at least the floor $e^{-\mathcal L_\ell}$ of that offset. The \emph{deficit} of the call on a reference is the integral of $(\log R-\log R')_+$. A discount $1-s_\ell+s_\ell P/\Gamma$ at offset $\ell\ge6$ keeps the floor, and by Lemma~\ref{ex:restart}(b) its deficit is at most the reference mass of the class times $\log\Gamma$. An omitted return $R'=1$ keeps every floor. So does a widening (Lemma~\ref{hs:widening}): conservative values are again return expressions with positive event factors and the same exits, so the recursion that defines the floors applies to them unchanged. In the deficit, $R$ is computed from the children's returns as they stood when the induction was applied to the children. A later widening at an ancestor $v$, which also lowers these returns, is charged entirely to the deficit of $v$; Lemma~\ref{hs:conservative}(c) bounds the drop of the whole return expression at $v$, and the reference at $v$ has mass at most the public cap $U_v$ of Lemma~\ref{pr:concat}(d).

The following lemma is the bookkeeping of a call. It allows us to add local log gains and transferred child scores, at a fixed price per call. Write $n_i$ for the normalization allowance of a probe in state $i$; for winner rows $n_i=M_i\log(1+\eta\varepsilon_*)$. The \emph{local log numerator} of a probe is $\int\log\Phi\,d\sigma+n_i$, where $\Phi$ is the product of the local factors applied at the probe and $\sigma$ is the local reference. For a winner row with local mass exactly $M_i$ it equals $\int\log(1+\eta g_e)\,d\sigma(e)$.

\begin{lemma}[Accounting of a call]\label{pr:accounting}
Consider a call with local reference $\sigma$ of mass at most $M$, and executed deep reference with mass at most $a_\ell$ at offset $\ell\ge1$, where the classes at offset $\ell$ have exit fraction $s_\ell$ and floor $\mathcal L_{\ell-1}$ at the children. On probe $k$ let $\Lambda_k$ be the local log numerator, and let $\pi_k$ be a subprobability on ranks. For each rank $w$ let $\mathcal V_{k,w}$ be the nominal reference of the child in the analysis data of rank $w$, and $\mathrm{Sc}_{k,w}$ its score on an executed reference $\mathcal V^{\rm ex}_{k,w}\le\mathcal V_{k,w}$. Suppose that $\mathcal V_{k,w}$ and $\mathcal V^{\rm ex}_{k,w}$ depend measurably on $w$, and that the deep part of the executed reference dominates $\int\lambda(w)\mathcal V_{k,w}\,d\pi_k(w)$ for every $k$, with offsets increased by one. Then the score of the call is at least
\[
 \sum_{k=1}^r\Bigl(\Lambda_k+\int\lambda(w)\,\mathrm{Sc}_{k,w}\,d\pi_k(w)\Bigr)-K-\text{deficit},
 \qquad
 K:=rn+M\log\frac1{s_0}+\sum_{\ell\ge1}a_\ell\Bigl(r\mathcal L_{\ell-1}+\log\frac1{s_\ell}\Bigr),
\]
where $n\ge n_i$ is the normalization allowance per probe and the deficit is taken on the executed reference.
\end{lemma}

\begin{proof}
First ignore modifications. For the local class, $1-s_0+s_0P\ge s_0P$, so its log return is at least $\log s_0+\sum_k\log\Phi_k$. Integrating against $\sigma$ gives at least $\sum_k\Lambda_k-rn-M\log(1/s_0)$. For a class at offset $\ell\ge1$, $\log(1-s_\ell+s_\ell P)\ge\log s_\ell+\sum_k\log R_k$, where $R_k$ is the return of the $k$th child. Write $\log R_k=(\log R_k+\mathcal L_{\ell-1})-\mathcal L_{\ell-1}$. The bracket is nonnegative by the floor, so its integral against the executed deep reference is at least its integral against $\int\lambda\mathcal V_{k,w}\,d\pi_k$, which in turn is at least $\int\lambda(w)\int(\log R_k+\mathcal L_{\ell-1})\,d\mathcal V^{\rm ex}_{k,w}\,d\pi_k(w)$, because $\mathcal V^{\rm ex}_{k,w}\le\mathcal V_{k,w}$. Dropping the nonnegative shift on the right and summing over the offsets of the child gives $\int\lambda\,\mathrm{Sc}_{k,w}\,d\pi_k$. Removing the shift on the left costs at most $ra_\ell\mathcal L_{\ell-1}$, and the exit costs $a_\ell\log(1/s_\ell)$. A modification lowers the logarithm of a return by at most $(\log R-\log R')_+$; it does not affect the shifted domination, since the floors still hold.
\end{proof}

The references used below depend measurably on the rank. The layout uses a fixed order among equal surpluses, so the child state, threshold and pivot are constant on the finitely many pieces of $(0,1]$ cut out by the cells and the slot intervals, and the child slot masses and mark probabilities are rational functions of $w$ on each piece. Every subprobability $\pi_k$ chosen below maximizes the integral of a step function of $w$ under density caps; we take the canonical maximizer that fills the steps of positive value at the cap in decreasing order of value, ties broken by position, with constant density on the last, partly filled step. These choices use finitely many comparisons and arithmetic operations on the incoming data. By induction on the height, the lifted densities, their finite maxima, their projections (integrals depending on parameters) and atomwise minima are Borel functions of $w$ and the incoming data.

\paragraph{Certified rows.} The induction proves for every call a lower bound on its executed score, called its \emph{target}, whenever its return fails. For a median row the target in state $i$ is a constant $c_i$, claimed when the returned price fails. For a list row the target is
\begin{equation}\label{pr:target}
 T_i(p):=\gamma_i\bigl(\alpha+(1-2\alpha)p\bigr)-P_i ,
\end{equation}
claimed when the returned list has failure fraction $p>0$; here $\gamma_i,P_i$ are constants of the row. For the ordered row the target is $c_{i,k}$, claimed when the return has grade $k\ge1$ (Lemma~\ref{pr:ordered-row}). We write $T_i^{\rm mid}$ for the least target implied by failure of the middle member, namely $c_i$, $T_i((J+1)/(2J))\ge\gamma_i/2-P_i$, or $c_{i,6}$, and $T_i^{\max}$ for the largest target in state $i$.

\begin{definition}[Certified row]\label{pr:row}
A row with arity $q$, odd branching $r$, return rule, pricing type, exit fractions, parameters $B,\kappa,\rho$, states, cells, local masses $M_i$ and targets is \emph{certified} with nominal masses $U_i$, margin $\upsilon>0$, rate $\varpi$ and slope $\hat\varpi$ if the following hold.
\begin{enumerate}[label=(R\arabic*)]
\item \emph{Transitions.} Every cell satisfies~\eqref{pr:admissible}. Every slot multiplier at a transferred rank lies in $[b'/B,b']$, and every slot with surplus at $Y$ strictly above the child threshold receives $b'$. Every cell multiplier satisfies $\lambda\le x_0/(b')^q$, and every density cap is at most a constant $f_{\max}$ of the row.
\item \emph{References.} For each call in state $i$ there are a nominal reference $\mathcal V$ and an executed reference $\mathcal V^{\rm ex}\le\mathcal V$ with local part of mass at most $M_i$, such that $\mathcal V(\text{all})\le U_i$, the nominal mass at offset $\ell$ is at most $C_0(1+\ell)\rho^\ell$ for a constant $C_0$, and every nominal deep component, as well as the local part of a call in state zero with a product tuple law (with all marks zero for signed rows), is a constant multiple of a product of at most $q+1$ independent draws from the incoming law (tuple slots and possibly an unborn pivot), together with fixed threshold data and copy indices (the indices of the labelled copies of signed classes, Section~\ref{ex:sec}; they are unrelated to oracle labels). For every probe and every subprobability $\pi$ on ranks with density at most $f$ on each cell, the deep part of $\mathcal V$ dominates $\int\lambda(w)\mathcal V_w\,d\pi(w)$, where $\mathcal V_w$ is the nominal reference of the child in state $j$ with the analysis data of rank $w$; the deep part of $\mathcal V^{\rm ex}$, which may be chosen after the probe outcomes are known, dominates this measure for the subprobability $\pi$ used on that probe by the analysis.
\item \emph{Induction.} Consider a call in state $i$ whose probes meet the pricing hypothesis of the row: posting by Lemma~\ref{ex:posting} and a gain rule of winner type for winner rows, or Definition~\ref{sg:signed-contract} for signed rows. Suppose that every child of the call, in every analysis data obtained by a transfer at which the child's return fails, has executed score at least its target. Suppose finally that the executed reference of the call may contain further deep components, which dominate the corresponding components of the children as in (R2), and let $\xi_{\rm def}$ be the deficit of the call plus the mass of the further components times $r\bar{\mathcal L}+\log(1/s_\infty)$. If $\xi_{\rm def}\le\upsilon$, the executed score is at least the target whenever the return fails. This must remain true when the deep parts of the nominal and executed references are replaced by smaller measures that still dominate the transfers of (R2); and the coefficients of the nominal components in (R2) depend only on the row, the state and the incoming data, not on the demands.
\item \emph{Entry gap.} $T_0^{\rm mid}>2U_0\bar{\mathcal L}+\upsilon$.
\item \emph{Rates.} $\varpi<\log A_*/\log r$ and $\hat\varpi<\log(\beta^{q+1}/\rho)/\log r$.
\end{enumerate}
\end{definition}

Condition (R3) is not an assumption of the analysis. It is the statement to be proved for each row, in a form that takes the children's targets as given; Lemmas~\ref{pr:charge-test}, \ref{pr:charge-median} and~\ref{pr:ordered-row}, and Lemma~\ref{sg:median-induction} for the signed median rows, derive it from finitely many numerical inequalities, and Theorem~\ref{pr:schedule} assembles these statements by induction on the height of a call. The rate measures expansion against branching: $r^{k\varpi}\le A_*^k$ for a run of depth $k$. The slope does the same for the absolute mass bound of Lemma~\ref{pr:concat}, and is used only for the histories of linear programming. The constants in (R1)--(R5) are fixed by the row and do not depend on $N$, $R$ or the input.

\subsection{Coupled signs and a general charge test}\label{pr:charge}

We now give the argument behind (R3) for list and median rows, in a form that separates the market from the transfer. Fix a probe with posted price $Y$ in a call with threshold $t$ and law $\mu$, and let $X$ be the child's oriented return with failure fraction function $p(\cdot)=p_X(\cdot)$. Put $p:=p(t)$ and $z_t:=\mu\{s:d_s(Y)>t\}$.

\begin{lemma}[Coupled signs]\label{pr:coupling}
Let $U'$ be uniform on $(0,1)$. For $s\in S$ put $\pi_s:=\sum_{m:\,X^m_s<(Y_s,0)}\omega_m$, and define the auxiliary sign $\varsigma_s:=-1$ if $U'\le\pi_s$ and $\varsigma_s:=+1$ otherwise.
\begin{enumerate}[label=(\alph*)]
\item $\EE\varsigma_s=f_s$ for every $s\in S$.
\item If $d_s(Y)\ge t$, then $\pi_s\le p(d_s(Y))$. Hence on $\{U'>p\}$ every slot with $d_s(Y)\ge t$ has $\varsigma_s=+1$.
\item On $\{U'\le p\}$ let $\zeta$ be the $\mu$-mass of the slots with $d_s(Y)>t$ and $p(d_s(Y))<U'$. These slots form an initial segment of the surplus order, consisting of whole classes of equal surplus, and all have $\varsigma_s=+1$. If $p>0$, then for all but finitely many $w\in(0,1]$
\[
 Q(w):=\Pr(\zeta<w\mid U'\le p)=\frac{p(\max(t,d_Y(w)))}{p} .
\]
The function $Q$ is nondecreasing, equals one for $w>z_t$, and $p\,Q(w)$ is the failure fraction of $X$ at the child threshold $t'=\max(t,d_Y(w))$ of rank $w$.
\item For every true expert of a winner-type class,
$\log(1+\eta g_e)\ge\EE\log\bigl(1+\eta\min_{o}\varsigma_o\bigr)$, where the minimum is over the options $o$ maximizing utility at $Y$ and $\varsigma_\bot:=0$. For every function $G$ affine on the slot cube $[-1,1]^S$ with $1+\eta G>0$ there, $\log(1+\eta G((f_s)_{s\in S}))\ge\EE\log(1+\eta G(\varsigma))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\Pr(\varsigma_s=-1)=\pi_s$ and $f_s=(1-\pi_s)-\pi_s$. (b) $X^m_s<(Y_s,0)$ holds exactly when $a_s-X^m_s>(d_s(Y),0)$, so $\pi_s$ is at most the fraction of members failing at $s$ at threshold $d_s(Y)$. Since $p$ is nonincreasing, $\pi_s\le p(d_s(Y))\le p(t)=p<U'$ on $\{U'>p\}$. (c) Since $p$ is nonincreasing, $\{v:p(v)<U'\}$ is an up-set of the real line, so the slots described form an initial segment of the order by decreasing surplus that never splits a class of equal surplus. By (b) these slots have $\pi_s\le p(d_s(Y))<U'$. A rank $w$ in the interior of a slot interval lies outside the segment, that is $\zeta<w$, exactly when $d_Y(w)\le t$ or $p(d_Y(w))\ge U'$. Conditionally on $U'\le p$, the first case has probability one and the second has probability $p(d_Y(w))/p$, because $p(d_Y(w))\le p$ when $d_Y(w)>t$. Both cases are covered by the displayed formula. Monotonicity follows since $d_Y$ and $p$ are nonincreasing, and for $w>z_t$ we have $d_Y(w)\le t$. (d) By Lemma~\ref{ex:true-gain}, $g_e\ge\min_of_o=\min_o\EE\varsigma_o\ge\EE\min_o\varsigma_o$, and $v\mapsto\log(1+\eta v)$ is increasing and concave. The second statement is Jensen's inequality for the concave function $\log(1+\eta G)$ composed with an affine map, since $\EE\varsigma=(f_s)_{s\in S}$ by (a).
\end{proof}

The auxiliary signs of the two slots of one coordinate need not be opposite, so $\varsigma$ is in general not a feedback vector; this is why (d) is stated on the slot cube. At a fixed test price, the signed gain~\eqref{sg:true-bid} of a true expert depends on the feedback only through $f_s$ for the slots $s\in S$ of its tuple, so it is the restriction of an affine function on $[-1,1]^S$; winner rows use the first statement of (d) instead. The auxiliary signs are never used by the algorithm; they only average lower bounds on true log numerators. The coupling replaces the nesting of failing members across slots, which holds only when all slots of the hypothesis have one sign.

For a winner row the coupling gives the local profiles directly.

\begin{lemma}[Local profiles of winner rows]\label{pr:winner-profile}
Suppose the local reference is $M$ times a tuple law that hits every set of slots of $\mu$-mass $z$ with probability at least $H_q(z)$, and the probe meets the pricing hypothesis of a winner row. Put
\[
 l(z):=H_q(z)\log(1+\eta)+(1-H_q(z))\log(1-\eta),\qquad S(z):=H_q(z)\log(1+\eta).
\]
Then the local log numerator is at least $M\,\EE\mathcal G(U')$, where $\mathcal G(U')\ge l(\zeta)$ on $\{U'\le p\}$ and $\mathcal G(U')\ge S(z_t)$ on $\{U'>p\}$.
\end{lemma}

\begin{proof}
Let $\mathcal G(U')$ be the average over the tuple law of $\log(1+\eta\min_o\varsigma_o)$; Lemma~\ref{pr:coupling}(d) gives the first claim. A true expert's utilities at $Y$ are $d_{s_i}(Y)-t$ and zero for $\bot$. On $\{U'\le p\}$, if the tuple contains a slot of the segment of Lemma~\ref{pr:coupling}(c), that slot has utility above zero, so every maximizing option is a tuple slot of surplus at least as large; since the segment is an initial segment, all maximizers lie in it and have $\varsigma=+1$. The minimum is then $1$, and otherwise it is at least $-1$. This gives $\mathcal G\ge l(\zeta)$. On $\{U'>p\}$, a maximizing option is either $\bot$, with $\varsigma_\bot=0$, or a slot of surplus at least $t$, with $\varsigma=+1$; if the tuple meets the set of mass $z_t$, all maximizers are slots of surplus above $t$. This gives $\mathcal G\ge S(z_t)$.
\end{proof}

\paragraph{The charge test.} The test below applies to a call in state $i$ of a list row. Its hypotheses involve, for each cell $C=(u,W]$ with child state $j=j_C$, multiplier $\lambda_C$ and density cap $f_C$, the quantities
\[
 m_C=f_C(W-u),\quad d'_C=M_i\bigl(l_i(W)-l_i(u)\bigr),\quad
 c'_C=\lambda_CT_j(1),\quad b'_C=\lambda_C(1-2\alpha)\gamma_j .
\]
They are the rank capacity of the cell, the loss of local profile across it, the transferred credit at full failure, and the part of that credit proportional to the child's failure fraction. Thus $c'_C-b'_C=\lambda_CT_j(0)$ is the credit at vanishing failure fraction. Put $L_i^*=M_il_i(h_i)$.

\begin{lemma}[Charge test]\label{pr:charge-test}
Consider a call in state $i$ of a list row with trimming $\alpha$ and length $J$, whose children satisfy their targets~\eqref{pr:target} at every transfer of positive failure fraction. Assume:
\begin{enumerate}[label=(H\arabic*)]
\item On every probe the local log numerator is at least $M_i\EE\mathcal G(U')$ for a function $\mathcal G$ with $\mathcal G\ge l_i(\min(\zeta,h_i))$ on $\{U'\le p\}$ and $\mathcal G\ge S_i(z_t)$ on $\{U'>p\}$, where $l_i$ is continuous, nondecreasing and concave on $[0,h_i]$ and $S_i\ge0$ is nondecreasing.
\item The cells partition $(0,h_i]$, have $b'_C\ge0$, and every transfer by subprobabilities of density at most $f_C$ on each cell $C$ is dominated as in (R2).
\item \emph{(Dual test.)} At $v=0$ and at $v=c'_C$ for every cell with $c'_C>0$,
\begin{equation}\label{pr:dual}
 L_i^*+v-\sum_C\Bigl[d'_C-\min\bigl(m_C,d'_C/b'_C\bigr)(c'_C-v)_+\Bigr]_+\ >\ \gamma_i/r ,
\end{equation}
with $d'_C/b'_C=+\infty$ when $b'_C=0$.
\item \emph{(Cutoff test.)} If $\Xi:=\max_C(b'_C-c'_C)_+>0$, the cells $C=(u_C,W_C]$ with $c'_C>c'_{C'}$ for every cell $C'$ with $b'_{C'}>c'_{C'}$, and with $M_iS_i(u_C)\ge\Xi$, have total capacity $\sum m_C>1$.
\item \emph{(Expenses.)} $K_i+\gamma_i(1-2\alpha)/(2J)<P_i$, where $K_i$ is the expense of Lemma~\ref{pr:accounting}.
\end{enumerate}
Let $\upsilon_i>0$ be the least of the slack in~\eqref{pr:dual} times $r\alpha$ and the slack in (H5). If the call's deficit and further expenses total at most $\upsilon_i$, its executed score is at least $T_i(p_{\rm out})$ whenever its return has failure fraction $p_{\rm out}>0$.
\end{lemma}

In (H3), $v$ is the dual variable of the constraint that a transfer has mass at most one. The minimum over $v\ge0$ of the left side of~\eqref{pr:dual} bounds from below the local log numerator plus the best transfer, per unit of failure fraction, for the worst step function $Q$, and (H3) asks that this bound exceed the per-probe share $\gamma_i/r$ of the target. Condition (H4) prevents the best transfer from being forced onto cells whose credit $c'_C-b'_C$ at vanishing failure fraction is negative. When every cell is the band of a single child state $j$, as for the signed rows, write $m_j,d'_j,c'_j,b'_j$ for the quantities of that cell. Then~\eqref{pr:dual} and (H4) are exactly the dual tests~\eqref{as:dual} and the cutoff test of Appendix~\ref{as:section}. The cutoff test is needed: for the signed six-slot row of Section~\ref{sg:section} some cells of states $0$ to $5$ have $b'_C>c'_C$.

\begin{proof}
We first show that on every probe, for a suitable transfer $\pi$,
\begin{equation}\label{pr:probe}
 \text{local log numerator}+\text{transferred child score}\ \ge\ p\Bigl(\frac{\gamma_i}r+\varepsilon_{\rm d}\Bigr),
\end{equation}
where $\varepsilon_{\rm d}>0$ is the slack in~\eqref{pr:dual}, the least over its finitely many test points. If $p=0$, take no transfer; the local log numerator is at least $M_i S_i(z_t)\ge0$.

Let $p>0$. By (H1) the local log numerator is at least
$pM_i\EE[l_i(\min(\zeta,h_i))\mid U'\le p]+(1-p)M_iS_i(z_t)$. Since $l_i$ is continuous and nondecreasing, $l_i(\min(\zeta,h_i))=l_i(h_i)-\int_0^{h_i}\mathbf 1_{\{\zeta<w\}}\,dl_i(w)$, so by Lemma~\ref{pr:coupling}(c)
\[
 M_i\EE[l_i(\min(\zeta,h_i))\mid U'\le p]=L_i^*-M_i\int_0^{h_i}Q(w)\,dl_i(w)\ \ge\ L_i^*-\sum_Cd'_C\overline Q_C ,
\]
where $\overline Q_C$ is the average of $Q$ over $C$. The inequality holds cell by cell: $l_i$ is concave, so its derivative $l_i'$ is nonincreasing, while $Q$ is nondecreasing; integrating $(l_i'(w)-l_i'(w'))(Q(w)-Q(w'))\le0$ over $C\times C$ gives $(W-u)\int_Cl_i'Q\le\int_Cl_i'\int_CQ$.

At a rank $w$ of cell $C$ with $Q(w)>0$ the child fails with fraction $pQ(w)$ by Lemma~\ref{pr:coupling}(c), and its target times $\lambda_C$ is
\[
 \lambda_CT_j(pQ(w))=p\,\tilde c(w)+(1-p)(c'_C-b'_C),\qquad \tilde c(w):=c'_C-b'_C(1-Q(w)).
\]
Put $\tilde c=0$ where $Q=0$. All functions here are step functions with finitely many steps, since $d_Y$ takes finitely many values and so does $p(\cdot)$. Let $V$ be the largest value of $\int\tilde c\,d\pi$ over subprobabilities supported on $\{Q>0\}$ with density at most $f_C$ on each cell. Filling the positive values of $\tilde c$ in decreasing order (ties in any order) at full density, until mass one or exhaustion, attains $V$, and with $v^*$ the last value filled (or zero on exhaustion)
\[
 V=v^*+\sum_Cf_C\int_C(\tilde c-v^*)_+\,dw\ \ge\ \min_{v\ge0}\Bigl(v+\sum_C\frac1{W-u}\int_Cm_C(\tilde c(w)-v)_+\,dw\Bigr).
\]
On each cell and for every $v\ge0$ we have the pointwise bound
\[
 m_C(\tilde c(w)-v)_+-d'_CQ(w)\ \ge\ -\bigl[d'_C-\min(m_C,d'_C/b'_C)(c'_C-v)_+\bigr]_+ .
\]
Indeed, if $Q(w)=0$ the left side is zero; if $v\ge c'_C$ it is at least $-d'_C$; otherwise, with $m'=\min(m_C,d'_C/b'_C)$, it is at least $m'(c'_C-v)-m'b'_C(1-Q)-d'_CQ\ge m'(c'_C-v)-d'_C$, using $m'b'_C\le d'_C$ and $0\le Q\le1$. Averaging over each cell and adding,
\[
 L_i^*-\sum_Cd'_C\overline Q_C+V\ \ge\ L_i^*+\min_{v\ge0}\mathcal F(v),\qquad
 \mathcal F(v):=v-\sum_C\bigl[d'_C-\min(m_C,d'_C/b'_C)(c'_C-v)_+\bigr]_+ .
\]
Each bracket is a convex function of $v$ on $(-\infty,c'_C]$ and constant afterwards. Hence $\mathcal F$ is concave between consecutive points of $\{0\}\cup\{c'_C:c'_C>0\}$ and increasing beyond the largest, and its minimum over $v\ge0$ is attained at one of these points. By~\eqref{pr:dual} the right side is at least $\gamma_i/r+\varepsilon_{\rm d}$.

Let $\pi^*$ attain $V$. The transferred score is at least $pV+(1-p)\int\lambda_CT_j(0)\,d\pi^*$, so the left side of~\eqref{pr:probe} is at least $p(\gamma_i/r+\varepsilon_{\rm d})+(1-p)\bigl[M_iS_i(z_t)+\int(c'_C-b'_C)\,d\pi^*\bigr]$. If no cell has $b'_C>c'_C$, the bracket is nonnegative. Otherwise let $\mathcal C_{\rm g}$ be the set of cells named in (H4), and $a_0$ the least left endpoint of a cell of $\mathcal C_{\rm g}$; then $M_iS_i(a_0)\ge\Xi$ by monotonicity, and every cell of $\mathcal C_{\rm g}$ lies in $(a_0,h_i]$. If $z_t\ge a_0$, the bracket is at least $M_iS_i(a_0)-\Xi\ge0$, since $\pi^*$ has mass at most one. If $z_t<a_0$, then $Q=1$ on every cell above $a_0$, so the cells of $\mathcal C_{\rm g}$ carry the value $c'_C$, which exceeds every value of $\tilde c$ on a cell with $b'_C>c'_C$. Their capacity, which exceeds one, is exhausted only after mass one is reached, and $\pi^*$ puts no mass on cells with $b'_C>c'_C$. The bracket is again nonnegative. This proves~\eqref{pr:probe}.

Let $p_k$ be the child failure fraction on probe $k$. Summing~\eqref{pr:probe} and using Lemma~\ref{pr:accounting}, Lemma~\ref{pr:oriented-lists}(c), and $\frac1r\sum_kp_k\ge\alpha$ when $p_{\rm out}>0$,
\[
 \text{score}\ \ge\ \gamma_i\Bigl(\alpha+(1-2\alpha)\bigl(p_{\rm out}-\tfrac1{2J}\bigr)\Bigr)+r\alpha\varepsilon_{\rm d}-K_i-\upsilon_i\ \ge\ T_i(p_{\rm out}),
\]
where the last step uses (H5) and the definition of $\upsilon_i$.
\end{proof}

For a median row, the children return scalars and $Q$ is the indicator of $w>\zeta$ with $\zeta=\mu\{s:d_s(Y)\ge D(x)\}$. The certificate then tests the step functions directly, which is sharper than~\eqref{pr:dual}.

\begin{lemma}[Charge test for median returns]\label{pr:charge-median}
Consider a call in state $i$ of a median row whose children satisfy their targets $c_j$ at every transfer at which the child price fails. Assume (H1) and (H2) with the scalar coupling, and, for a constant $\upsilon_{\rm m}\in(0,1)$, let $V_i(z)$ be the largest integral of $\lambda_C(c_{j_C}-\upsilon_{\rm m})$ over subprobabilities on $(z,h_i]$ with density at most $f_C$ on each cell. If
\begin{equation}\label{pr:median-charge}
 c_i+K_i\ <\ \frac r2\bigl\{M_il_i(z)+V_i(z)\bigr\}\qquad(0\le z\le h_i),
\end{equation}
then for some $\upsilon_i>0$ a call with deficit and further expenses at most $\upsilon_i$ has executed score at least $c_i$ whenever its returned price fails.
\end{lemma}

\begin{proof}
Let the returned price fail. By Lemma~\ref{pr:oriented-lists}(d) at least $(r+1)/2$ child prices $x$ fail $t$. On such a probe $p=1$, the coupling is deterministic, and $\zeta=\mu\{s:d_s(Y)\ge D(x)\}$. By (H1) the local log numerator is at least $M_il_i(\min(\zeta,h_i))$. Every rank $w\in(\zeta,h_i]$ has $d_Y(w)<D(x)$, so the child fails at $t'=\max(t,d_Y(w))$ and pays $c_j$; the transfer yields at least $V_i(\zeta)$, with $\upsilon_{\rm m}$ to spare per unit of transferred mass. For $\zeta\ge h_i$ take no transfer and use $l_i(h_i)$. On the other probes the local log numerator is at least $M_iS_i(z_t)\ge0$ and we take no transfer. The finitely many strict inequalities~\eqref{pr:median-charge}, checked at cell endpoints and interpolated as in Appendix~\ref{app:envelopes}, have a positive least slack. Lemma~\ref{pr:accounting} completes the proof.
\end{proof}

\subsection{The certified rows}\label{pr:rows}

\paragraph{Reference measures of winner rows.} The three kinds of winner rows share the following nominal references; their deep part is the \emph{reserve} used in Appendix~\ref{app:envelopes}. The true experts of a class active at a call depend on the analysis data only through their tuple, their copy index and the threshold description at the activation call of the class. That description is either inherited from above the current call, and then it is fixed data, or it names a pivot born at an edge between the current call and the activation; only the last birth on this path matters. We say that such a pivot is born $k$ edges ahead if it is born at the $(k+1)$st edge below the current call. Let $f_i$ be the density cap of state $i$, namely $f_i=F/h_i$ for the median and list rows and $f_i=F/(\kappa G^i)$ for the ordered row, where $F>0$ is a row parameter. For the median and list rows let $U_G:=\max_{0\le j\le K}G^j/h_j$. The coefficients of the nominal reference are
\[
 I_\ell:=o\,x_0^\ell,\qquad
 P^i_{\ell,0}:=I_\ell f_i,
\]
and, for $1\le k<\ell$,
\[
 P^i_{\ell,k}:=I_\ell F\beta^kG^{-i}U_G\quad\text{(median and list rows)},\qquad
 P^i_{\ell,k}:=\frac{I_\ell F\beta^k}{\kappa G^i}\quad\text{(ordered row)}.
\]
The \emph{nominal reference} of a call in state $i$ with incoming law $\mu$ consists of the following components. Its local part is $M_i$ times the tuple law of Lemma~\ref{pr:tuple} chosen by the parent, or the product law $\mu^{\otimes q}$ at run entry. At each offset $\ell\ge1$ it has the inherited component $I_\ell\,\mu^{\otimes q}$, with the inherited threshold description, and for each $0\le k<\ell$ the component $P^i_{\ell,k}\,\mu^{\otimes q}\otimes\mu$, whose last draw is the pivot born $k$ edges ahead. Each component is pushed forward to true experts of the class at offset $\ell$.

\begin{lemma}[Reserve domination]\label{pr:reserve}
Consider a winner row satisfying~\eqref{pr:admissible} in every cell, with the multipliers~\eqref{pr:lambda}. For every probe and every subprobability $\pi$ on ranks with density at most $f_i$, the measure $\int\lambda(w)\mathcal V_w\,d\pi(w)$, where $\mathcal V_w$ is the nominal reference of the child with the analysis data of rank $w$ and offsets are increased by one, is dominated by the deep part of the nominal reference of the call. The nominal mass at offset $\ell$ is at most $C_0(1+\ell)\rho^\ell$ for a constant $C_0$ of the row, and the total nominal deep mass is at most
\begin{equation}\label{pr:nominal}
 R_i^*=\frac{o\,x_0}{1-x_0}\Bigl(1+\frac F{h_i}+\frac{FU_G}{G^i}\frac{\rho}{1-\rho}\Bigr),\qquad\text{respectively}\qquad
 R_i^*=\frac{o\,x_0}{1-x_0}\Bigl(1+\frac{F}{\kappa G^i(1-\rho)}\Bigr)
\end{equation}
for the median and list rows, respectively the ordered row.
\end{lemma}

\begin{proof}
Fix a cell $(u,W]$ with child state $j$ and $b'=\beta G^{j-i}$, and a rank $w$ in it. By the construction of $\mu'$, every slot multiplier is at most $b'$, so a product of $k$ draws from $\mu'$ has density at most $(b')^k$ with respect to $\mu^{\otimes k}$. We compare each component of $\lambda\mathcal V_w$ with a component of the parent, and then integrate against $\pi$, which has mass at most one. Two cases arise for the threshold. If no pivot is born at the edge, the child's inherited description is the parent's. If a pivot is born at rank $w$, it is the slot containing $w$, and integrating $\pi$ over the ranks of one slot $e$ gives at most $f_i\mu_e$; so the pivot becomes a draw from $\mu$ and the coefficient gains the factor $f_i$.

\emph{Child local part.} It is $M_j$ times a tuple law of density at most $D'$, so $\lambda M_jD'\le o\,x_0=I_1$ by~\eqref{pr:lambda}. Without a birth it fits under $I_1\mu^{\otimes q}$; with a birth it fits under $I_1f_i\,\mu^{\otimes q}\otimes\mu=P^i_{1,0}\,\mu^{\otimes q}\otimes\mu$.

\emph{Child inherited components.} At child offset $\ell-1\ge1$ the coefficient $I_{\ell-1}$ times density $(b')^q$ times $\lambda\le x_0/(b')^q$ gives at most $I_\ell$. Without a birth this fits under the parent's inherited component at offset $\ell$, and with a birth under $P^i_{\ell,0}$.

\emph{Child pivot components.} A pivot born $k$ edges ahead of the child is born $k+1$ edges ahead of the parent; a birth at the current edge is irrelevant, since it is not the last one. The $q+1$ draws have density at most $(b')^{q+1}$, so the coefficient becomes at most $\lambda(b')^{q+1}P^j_{\ell-1,k}\le x_0b'P^j_{\ell-1,k}$. For the median and list rows, $x_0b'P^j_{\ell-1,0}=I_\ell F\beta G^{-i}(G^j/h_j)\le P^i_{\ell,1}$ since $G^j/h_j\le U_G$, and $x_0b'P^j_{\ell-1,k}=P^i_{\ell,k+1}$ for $k\ge1$. For the ordered row, $x_0b'P^j_{\ell-1,k}=I_\ell\beta^{k+1}F/(\kappa G^i)=P^i_{\ell,k+1}$ for all $k\ge0$, using $b'F/(\kappa G^j)=\beta F/(\kappa G^i)$.

All these bounds are uniform in $j$ and $w$, so integrating against $\pi$ keeps them. For the masses, $\sum_{\ell\ge1}I_\ell=o\,x_0/(1-x_0)$ and, since $x_0^{k+1}\beta^k=x_0\rho^k$,
\[
 \sum_{\ell\ge2}\sum_{k=1}^{\ell-1}x_0^\ell\beta^k=\sum_{k\ge1}\beta^k\frac{x_0^{k+1}}{1-x_0}=\frac{x_0}{1-x_0}\frac{\rho}{1-\rho},
\]
which gives~\eqref{pr:nominal}; for the ordered row the sum starts at $k=0$ and gives $x_0/((1-x_0)(1-\rho))$. At offset $\ell$ every coefficient is a constant times $x_0^\ell\beta^k\le\rho^\ell$, since $x_0=\rho/\beta$, $\beta>1$ and $k<\ell$, and there are at most $\ell+1$ of them; this is the offset bound.
\end{proof}

The executed reference takes, for each nominal component, the pointwise maximum over the $r$ probes of the required transfer densities, computed with independent uniform positions inside slots and then projected to experts; it is dominated by the nominal reference and, by Lemma~\ref{pr:reserve}, dominates every transfer. Appendix~\ref{app:env-measures} gives this construction in detail, and Appendix~\ref{app:env-mass} bounds the masses $a_\ell$ of the executed reference at each offset by the executed orderings. Appendix~\ref{al:sec} records the changes for the list and ordered rows. With these masses the expense of Lemma~\ref{pr:accounting} is
\[
 K_i=rM_i\log(1+\eta\varepsilon_*)+M_i\log\frac1{s_0}+\sum_{\ell\ge1}a_\ell\Bigl(r\mathcal L_{\ell-1}+\log\frac1{s_\ell}\Bigr),
\]
with the offsets from seven onward paid at the common rate of the far fraction.

\begin{lemma}[Median rows]\label{pr:median-rows}
The rows of arities $2,3,4,5$ in \path{certificates/transport/envelopes/rows}, with their policies, are certified median rows of winner type $\Wrow q$. Their branching numbers, rates and slopes are those of Table~\ref{pr:table}.
\end{lemma}

\begin{proof}
(R1) is checked in exact arithmetic by the certificate of Appendix~\ref{app:envelopes}, together with Lemma~\ref{pr:tuple} and~\eqref{pr:lambda}. (R2) is Lemma~\ref{pr:reserve} together with the executed masses of Appendix~\ref{app:env-mass}. For (R3), Lemma~\ref{pr:winner-profile} gives (H1) with the profile $l$ there, and Lemma~\ref{pr:charge-median} applies with $\upsilon_{\rm m}=10^{-3}$, since the certificate verifies~\eqref{eq:envelope-charge}, which is~\eqref{pr:median-charge}. The same certificate verifies~\eqref{eq:envelope-floor}, which is (R4) with $U_i=M_i+R_i^*$ and a margin $\upsilon\le10^{-3}$. (R5) is verified with interval logarithms by the certificates described in Section~\ref{pr:verify}.
\end{proof}

\begin{lemma}[The list row]\label{pr:list-row}
The arity-six row in \path{certificates/lists}, with list length $J=10\,000\,001$, is a certified list row of winner type $\Wrow6^{\rm list}$. It has $r=9943$, $25$ states and $192$ cells per state; its targets are~\eqref{pr:target} with the coefficients $\gamma_i$, allowances $P_i$ and trimming $\alpha$ of the data file.
\end{lemma}

\begin{proof}
(R1) and (R2) follow as for the median rows, with the masses of Appendix~\ref{al:list}. For (R3) we apply Lemma~\ref{pr:charge-test}. Lemma~\ref{pr:winner-profile} gives (H1) with $l_i=l$ and $S_i=S$; $l$ is concave and increasing on $[0,1]$ because $H_6$ is. In state $i$ the cell quantities are $m_C=F/m_c$, $d'_C=M_i(\log(1+\eta)-\log(1-\eta))(H_6(W)-H_6(u))$, $c'_C=\lambda((1-\alpha)\gamma_j-P_j)$ and $b'_C=\lambda(1-2\alpha)\gamma_j$, and $L_i^*=M_i[\log(1+\eta)-(\log(1+\eta)-\log(1-\eta))(1-h_i)^6]$. The certificate verifies~\eqref{pr:dual} at all test points and $K_i<P_i-10^{-3}$, and (H4) is vacuous because no cell has $b'_C>c'_C$; moreover $\max_i\gamma_i/(2J)<10^{-4}$, so (H5) holds with slack above $9\cdot10^{-4}$. It also verifies $\gamma_i/2-P_i>2(M_i+R_i^*)\bar{\mathcal L}+10^{-3}$, which gives (R4). (R5) is verified by the same certificate.
\end{proof}

For the certified data every credit at vanishing failure fraction is positive, $\alpha\gamma_j>P_j$, so the cutoff test (H4) holds vacuously for this row. The signed six-slot row of Section~\ref{sg:section} needs (H4).

\paragraph{The ordered row.} For linear programming every hypothesis we need has its support on slots of one sign (Section~\ref{lp:section}). Then the members of an ordered return can be compared as a whole. Fix such a hypothesis, with common sign $\sigma_0$. Read the eleven prices of a return in increasing signed order, reversing them if $\sigma_0=-1$. Along this order every signed price of a slot of $S$ is nondecreasing, so every surplus is nonincreasing, and the prices failing a threshold $t$ form an initial segment. Its length is the \emph{grade} of the return at $t$. By the symmetry $W_{11-l}=1-W_l$, the first $k$ prices in signed order carry total feedback weight $W_k$.

\begin{lemma}[The ordered row]\label{pr:ordered-row}
For hypotheses supported on slots of one sign, the arity-six row in \path{certificates/ordered}, with $r=10093$, $25$ states, $168$ cells per state and $n_{\rm ord}=11$, is a certified row of winner type $\Wrow6^{\rm ord}$ with targets $c_{i,k}=r\tau_kb_i-K_i$ at grade $k\ge1$, where $b_i$ and $K_i$ are the per-probe credits and allowances of the data file.
\end{lemma}

\begin{proof}
(R1) and (R2) are as for the other winner rows, with the masses of Appendix~\ref{al:ordered}. For (R4) the certificate verifies $c_{0,6}>2(M_0+R_0^*)\bar{\mathcal L}+10^{-3}$, and (R5) is verified by the same certificate. It remains to prove (R3).

\emph{Quantiles.} Suppose the $k$th returned price in signed order fails $t$ at a slot $s=(i,\sigma_0)$. We claim that at least $r\tau_k$ child middle prices fail $t$ at $s$. If $\sigma_0=1$, the $k$th price has $i$th coordinate equal to the order statistic of rank $\lceil r\tau_k\rceil$ of the child middle prices, and all child prices up to this rank fail at $s$. If $\sigma_0=-1$, the $k$th price in signed order is the returned price of index $12-k$, whose rank is $\lceil r(1-\tau_k)\rceil<r(1-\tau_k)+1$; the child prices of this rank and above, more than $r\tau_k$ of them, fail at $s$.

\emph{One probe.} Let the child prices in signed order have maximum surpluses $D_1\ge\cdots\ge D_{11}$, let $\bar s=\#\{l:D_l>t\}$ be the child grade, and for a rank $w$ let $k(w)=\#\{l:D_l>\max(t,d_Y(w))\}$; this is the child grade at the transferred threshold, and it is nondecreasing in $w$. Put $G_k=\log(1+\eta(1-2W_k))$. Consider a true expert, and an option $o$ maximizing utility at $Y$ (Lemma~\ref{ex:true-gain}).

If $\bar s<6$, an inside maximizer $o$ has $d_o(Y)\ge t$. At each of the $11-\bar s$ successful child prices its surplus is at most $t$, so its signed price is at least $Y_o$, with equality only if $o$ maximizes the surplus there with value $t\ge0$, when consistency gives a positive label. These prices have weight $1-W_{\bar s}>\frac12$, so $f_o\ge1-2W_{\bar s}>0$, while $f_\bot=0$. The gain is nonnegative.

If $\bar s\ge6$, let $w$ be the rank of the best slot of the tuple. If $k(w)<\bar s$, then $d_Y(w)>t$, every maximizer is a tuple slot $o$ with $d_o(Y)=d_Y(w)$, and every child price with $D_l\le d_Y(w)$ gives $o$ a positive sign, at equality by consistency since then $d_Y(w)>t\ge0$. These are $11-k(w)$ prices of weight $1-W_{k(w)}$, so the gain is at least $1-2W_{k(w)}$. If $k(w)=\bar s$, an inside maximizer has positive sign at the successful prices, and $\bot$ has payoff $0\ge1-2W_{\bar s}$. In both cases $\log(1+\eta g_e)\ge G_{k(w)}$. The function $w\mapsto G_{k(w)}$ is nonincreasing and constant on slot intervals, and the best rank of the tuple is at most $z$ with probability at least $H_6(z)$ at slot boundaries. Summing over the slot boundaries, the local log numerator is at least
\begin{equation}\label{pr:graded-local}
 M_i\int_0^1G_{k(w)}\,dH_6(w).
\end{equation}

At a rank $w$ of a cell with child state $j$ the child has grade $k(w)$, and for $k(w)\ge1$ its target is $c_{j,k(w)}$. Put $\mathsf Q_0=0$ and $\mathsf Q_k=\lambda(c_{j,k}-10^{-3})_+$. As in the proof of Lemma~\ref{pr:charge-test}, the best transfer yields
\begin{equation}\label{pr:graded-dual}
 \max_\pi\int\mathsf Q_{k(w)}\,d\pi=\min_{y\ge0}\Bigl[y+\frac F{\kappa G^i}\int_0^{h_i}(\mathsf Q_{k(w)}-y)_+\,dw\Bigr].
\end{equation}
On each cell $G_{k(w)}$ and $H_6'(w)$ are both nonincreasing, so the average of their product is at least the product of their averages. The contribution of a cell is therefore at least the uniform average over $w$ in the cell of $M_i[H_6(W)-H_6(u)]G_{k(w)}+\frac{F(W-u)}{\kappa G^i}(\mathsf Q_{k(w)}-y)_+$, which is at least the minimum over $k$ of the same expression. Hence the sum of~\eqref{pr:graded-local} and~\eqref{pr:graded-dual} is at least the minimum over $y\ge0$ of
\begin{equation}\label{pr:piece}
 y+M_i(1-h_i)^6G_{11}+\sum_{(u,W]}\min_{0\le k\le11}\Bigl\{M_i[H_6(W)-H_6(u)]G_k+\frac{F(W-u)}{\kappa G^i}(\mathsf Q_k-y)_+\Bigr\}.
\end{equation}
Between consecutive values of the $\mathsf Q_k$, including zero, every term is a minimum of affine functions of $y$, so~\eqref{pr:piece} is concave there, and beyond the largest value it increases. The certificate evaluates this piecewise linear function exactly and verifies that its minimum over $y\ge0$ exceeds $b_i$, for every state $i$.

\emph{Induction.} Let the return have grade $k\ge1$. By the quantile claim at least $r\tau_k$ probes have a failing child middle price, and on each of them local log numerator plus transfer exceeds $b_i$. On every other probe the gain is nonnegative and we transfer nothing. Lemma~\ref{pr:accounting} with the certified bound on the expense, which is below $K_i$, gives score above $r\tau_kb_i-K_i=c_{i,k}$. The certificate also verifies $c_{i,1}>10^{-3}$. All margins are strict and finite in number, which gives the margin $\upsilon$ of (R3).
\end{proof}

\paragraph{Signed rows.} Section~\ref{sg:section} supplies the signed rows $\Srow6$, $\Srow5$ and $\Srow4$ for fixed points (Lemma~\ref{sg:rows-fp}) and the signed six-slot row for linear programming (Lemma~\ref{sg:row-lp}). They are certified rows in the sense of Definition~\ref{pr:row}. For the list rows $\Srow6$ and $\Srow5$, (R3) is obtained from Lemma~\ref{pr:charge-test}, and for the median rows from Lemma~\ref{sg:median-induction}. Both lemmas are applied with the profiles $l_i,S_i$ of the signed rows, which include the effect of the corrections allowed by Definition~\ref{sg:signed-contract}. The local references have mass at most $M_i$, and the boosts are those of Section~\ref{sg:section}: strict for rule (B) and full for rule (L).

The numerical data of the rows (the branching numbers, the list length $J$, the numbers of states and cells, $n_{\rm ord}$, the weights $W_l$ and the quantiles $\tau_l$) come from a numerical search, and the proofs use them only through the inequalities that the certificates check. Roughly, $r$ trades the rate $\log A_*/\log r$ against the work of one level, $J$ must make $\gamma_i/(2J)$ negligible in (H5), and the cells discretize the rank interval. The margin $10^{-3}$, written $\upsilon_{\rm m}$ for median rows, is one fixed constant for all rows. These choices make the constants hidden in our $O$-bounds very large; for instance each ordinary level multiplies the number of calls by $r$, which lies between $6519$ and $18023$ for the winner rows.

\begin{table}[htbp]
\centering
\begin{tabular}{llrrll}
\toprule
row & return & $r$ & states & rate $\varpi$ & slope $\hat\varpi$\\
\midrule
$\Wrow6^{\rm list}$ & list, $J=10^7+1$ & 9943 & 25 & .0412466 & .8401\\
$\Wrow6^{\rm ord}$ & ordered, $n_{\rm ord}=11$ & 10093 & 25 & .0411746 & .8377\\
$\Wrow5$ & median & 7227 & 13 & .036957 & .785\\
$\Wrow4$ & median & 6519 & 13 & .029353 & .785\\
$\Wrow3$ & median & 6955 & 13 & .019343 & .7739\\
$\Wrow2$ & median & 18023 & 13 & .007887 & --\\
\bottomrule
\end{tabular}
\caption{The certified winner rows. The rates and slopes are rational lower bounds certified by interval logarithms. The slopes enter only the histories of linear programming, which use those of $\Wrow6^{\rm ord}$, $\Wrow5$ and $\Wrow4$; the other slopes are listed for completeness.}\label{pr:table}
\end{table}

\subsection{Joining runs}\label{pr:join}

Between two consecutive runs, with upper row $\mathsf R$ and lower row $\mathsf R'$ of arities $q\ge q'$, the schedule inserts two frames (Figure~\ref{pr:fig-frames}).

\begin{definition}[Boundary frames]\label{pr:frames}
Fix an odd integer $m_0$, chosen in Lemma~\ref{pr:concat}.
\begin{enumerate}[label=(\roman*)]
\item The \emph{boundary market} is an additional call of the upper type, the last activation of the upper run. It makes $r$ probes of the upper row with the law and threshold it receives, without boosts and without assigning a pivot. It updates its local class as the upper row does, and returns to lower classes with the far fraction $s_\infty$ of the upper row, as do the ordinary calls of the upper run.
\item Each probe of the boundary market obtains its child price from a \emph{repetition frame}. The frame passes the unchanged threshold and law to $m_0$ successive \emph{lower entries}, each a call of the lower row in state zero with a product tuple law, and keeps the lower weights from one entry to the next. It returns the coordinatewise median of the middle members of the entries' returns, and it returns $(1+P)/2$ to each lower class, where $P$ is the product of that class's returns on the $m_0$ entries.
\item The probe orients the median returned by its repetition frame by its labels and forms its feedback. The boundary market returns the coordinatewise median of its $r$ probe prices. If the upper row returns lists, the boundary market orients this median and repeats it $J$ times; if the upper row returns ordered prices, it repeats it $n_{\rm ord}$ times.
\item Neither frame creates a pivot or contributes a price to the leaf median.
\end{enumerate}
\end{definition}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  every node/.style={font=\small},
  box/.style={draw,rounded corners,inner sep=3pt,align=center},
  >=Stealth]
\node[box] (up) at (0,0) {last ordinary call of the upper run};
\node[box] (bm) at (0,-1.2) {boundary market (upper type, $r$ probes)};
\node[box] (f1) at (-3.6,-2.6) {repetition frame};
\node (fd) at (0,-2.6) {$\cdots$};
\node[box] (f2) at (3.6,-2.6) {repetition frame};
\node[box] (l1) at (-5.2,-4.0) {lower entry};
\node (ld) at (-3.6,-4.0) {$\cdots$};
\node[box] (l2) at (-2.0,-4.0) {lower entry};
\node at (3.6,-4.0) {$m_0$ lower entries};
\draw[->] (up) -- (bm);
\draw[->] (bm) -- node[above left,pos=.5] {probe $1$} (f1);
\draw[->] (bm) -- node[above right,pos=.5] {probe $r$} (f2);
\draw[->] (f1) -- (l1);
\draw[->] (f1) -- (l2);
\draw[->] (f2) -- (3.6,-3.7);
\node[align=center] at (-3.6,-4.75) {$m_0$ entries in state zero,\\ lower weights kept between them};
\end{tikzpicture}
\caption{The frames at a boundary between runs. Each lower entry starts a run of the lower row.}\label{pr:fig-frames}
\end{figure}

The proof that these frames preserve the induction transports a reserve for the lower run up through the upper run. The next lemma bounds the cost of this transport, and of transport across any number of runs.

\begin{lemma}[Transport across runs]\label{pr:transport}
Let a component of a reference be a constant times a product of $k$ independent draws from the law of a child, at an ordinary edge of a certified row of arity $v\ge k-1$, from state $i$ to state $j$. Its transfer by $\lambda\,d\pi$ is dominated by a product of $k$ draws from the parent law with coefficient multiplied by at most
\[
 \rho\,\beta^{k-1-v}(g_j/g_i)^{k-v}.
\]
If instead one of the draws is a pivot born at this edge, the factor is at most $f_{\max}\rho\,\beta^{k-2-v}(g_j/g_i)^{k-1-v}$, and the pivot becomes a draw from the parent law.
\end{lemma}

\begin{proof}
By (R1) every slot multiplier is at most $b'=\beta g_j/g_i$, so the density of the child product with respect to the parent product is at most $(b')^k$, and $\lambda(b')^k\le(\rho/\beta)(b')^{k-v}$. Integrating against $\pi$, of mass at most one, does not increase this. At a present birth the pivot is the slot containing the rank $w$; integrating $\pi$ over the rank interval of a slot $e$ gives at most $f_{\max}\mu_e$, so the pivot becomes a draw from $\mu$ with factor $f_{\max}$, and only $k-1$ draws carry multipliers.
\end{proof}

Within a run the state ratios telescope. Fix a class of arity $q_c$ and a call $u$ above its activation. Let $I_u$ be the set of ordinary edges from $u$ down to the activation, with arities $v_e$ and row parameters $\rho_e,\beta_e$, and let $\mathcal D$ be the total depth of the recursion.

\begin{lemma}[Joining runs]\label{pr:concat}
Fix a schedule of certified rows of nonincreasing arity, consecutive rows possibly of equal arity, joined by the frames above. The frames may join a list or ordered row to a median row, a signed row to a winner row and conversely, and rows of equal arity.
\begin{enumerate}[label=(\alph*)]
\item \emph{Relative decay.} There are constants $C_0,a$ such that, with references built as below, the nominal mass of every class at every call $u$ is at most
\[
 U_u^{\rm rel}:=C_0(1+\mathcal D)^a\prod_{e\in I_u}\rho_e\beta_e^{q_c-v_e}\ \le\ C_0(1+\mathcal D)^a\prod_{e\in I_u}\rho_e .
\]
\item \emph{Absolute caps.} The references can be capped atomwise so that the mass of every class at $u$ is also at most
\[
 U_u^{\rm abs}:=C_0(1+\mathcal D)^a(2N)^{q_c+1}\prod_{e\in I_u}\rho_e\beta_e^{-v_e-1},
\]
without changing (R3), (R4), or the domination and mass bounds of (R2), for any row; the capped deep components need not be products. Both caps depend only on public data.
\item \emph{Boundaries.} There are a rational $\theta>0$ and an odd $m_0$ for each boundary, depending only on the rows, and a constant $\upsilon_0>0$, such that the following holds for every consistent hypothesis. Suppose every call of the schedule has deficit at most $\upsilon_0$ on its nominal reference (hence also on its executed reference, since the integrand of the deficit is nonnegative). Then every ordinary call satisfies the condition $\xi_{\rm def}\le\upsilon$ of (R3) for its row, with the further components below. If, moreover, every lower entry below a boundary market whose middle member fails has executed score at least its target $T_0^{\rm mid}$, then the boundary market, whenever its return fails, has executed score at least $T^{\max}_j$ of the upper row in every state $j$.
\item \emph{Public caps.} Put $U_u:=\min(U_u^{\rm rel},U_u^{\rm abs})$. For each class, $U_u$ bounds the mass of every reference, nominal or executed, against which the analysis integrates the log returns of the class at $u$, and $U_u$ does not increase along the path from the activation of the class up to the root.
\item \emph{Overhead.} The two frames of one boundary multiply the number of calls below them by at most $r\,m_0$, and the number of label queries and median computations by a constant depending only on the rows.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{References.} Proceed upwards from the last run. Within a run the references are those of (R2). At the boundary market use zero local reference. Its deep reference is $\theta\mathcal V_{\rm low}$, where $\mathcal V_{\rm low}$ is the nominal reference of a lower entry in state zero with the incoming law and threshold of the boundary; the same $\mathcal V_{\rm low}$ serves every repetition and every probe, since their incoming data agree. At an ordinary upper call add, as further components, the transport of these boundary reserves: for each component, each possible birth level of a pivot in the upper run, and each sequence of states compatible with the edges, multiply the coefficient by the factors of Lemma~\ref{pr:transport}, and take the maximum over state sequences. A transfer at a rank of state $j$ is dominated because the state sequences through $j$ are among those maximized over. Repeating this for every boundary gives the references of all calls.

(a) For a class of the current run, the nominal mass at offset $\ell$ is at most $C_0(1+\ell)\rho^\ell$ by (R2), which is the claim with $\beta^{q_c-v}=1$. For a class activated in a later run, the factors of Lemma~\ref{pr:transport} have exponents $k-v\le q_c+1-v\le1$ and $k-1-v\le q_c-v$; since $\beta>1$, each edge costs at most $\rho_e\beta_e^{q_c-v_e}$ times a power of a state ratio. Along a stretch of one run with a fixed number of draws, the state ratios telescope to a ratio of two scales raised to a bounded power, which is bounded since $1\le g_i\le g_{\max}$. A birth splits at most one stretch, and contributes the bounded factor $f_{\max}$. The boundary frames multiply by $\theta$ and do not change the law. There are finitely many runs, at most $1+\mathcal D$ birth levels, and boundedly many copy indices, so the coefficients sum to the claimed bound. The second inequality holds since $q_c\le v_e$.

(b) Start with the cap $\max_iM_i$ on every atom (a descriptor with its true expert) of the local reference. Propagate it upwards: at an edge of arity $v$ an atom's cap is multiplied by at most $\lambda\le(\rho/\beta)(b')^{-v}=\rho\beta^{-v-1}(g_i/g_j)^v$, since $\pi$ has mass at most one, and at a present birth by at most $f_{\max}\lambda$, since the ranks naming a given pivot have $\pi$-mass at most $f_{\max}$. Taking the maximum over compatible state sequences, the ratios telescope as in (a). The number of atoms of a class with given birth level and copy index is at most $(2N)^{q_c+1}$. Replace every nominal and executed component by its atomwise minimum with the propagated cap. A transferred child component is dominated by the parent's executed component, and it is dominated by the parent's cap, since the child's capped measure is at most the child's cap. Hence the minimum still dominates every transfer. The local parts are not changed, since an atom of a local reference has mass at most $\max_iM_i$. The capped deep components are in general no longer products; the product form is used only to construct the uncapped references and to prove (a), and the induction uses only the domination of transfers, the local parts and the masses. All masses can only decrease, so the expense, the floor losses, the domination and mass bounds of (R2), and (R3)--(R4) remain valid for the capped references.

(c) Let $\mathcal V_{\rm low}$ have mass at most $U_{\rm low}$, and let $\bar{\mathcal L}'$ and $U_0'$ be the largest single-exit floor and the nominal mass in state zero of the lower row. Every return integrated at a lower entry, also for classes activated in runs further below, uses the exit fractions of the lower row, so it is at least $e^{-\bar{\mathcal L}'}$. We assume by induction from below that the lower calls satisfy their targets, and that the entry gap (R4) of the lower row holds with $U_{\rm low}$ in place of $U_0'$. The second assumption is trivial if the lower run is the last one, since then $U_{\rm low}=U_0'$; otherwise $U_{\rm low}$ exceeds $U_0'$ by the transported reserves of the boundary below, and the assumption is part of the choice of $\theta$ there (see below). By (R4) and~\eqref{pr:common-ref}, a lower entry whose middle member fails has score at least $c':=T_0^{\rm mid}-U_{\rm low}\bar{\mathcal L}'$ on $\mathcal V_{\rm low}$, and every lower entry has score at least $-a':=-U_{\rm low}\bar{\mathcal L}'$ on $\mathcal V_{\rm low}$. Thus $c'-a'=T_0^{\rm mid}-2U_{\rm low}\bar{\mathcal L}'>0$.

Each repetition frame has nominal and executed reference $\theta\mathcal V_{\rm low}$, with zero local part, and its deficit is measured there; we take $\theta\le1$. Consider a boundary market whose return fails. A slot violated by its median is violated by at least $(r+1)/2$ repetition medians, and each of these is violated by at least $(m_0+1)/2$ middle members of lower entries, which therefore fail. For a probe with a failed repetition median, the product $P$ of the returns of the $m_0$ lower entries has $\int\log P\,d\mathcal V_{\rm low}\ge\frac{m_0+1}2c'-\frac{m_0-1}2a'\ge m_0(c'-a')/2$. Since $\log\frac{1+P}2\ge\max(\log P,0)-\log2$, the return of its repetition frame has integral at least $m_0(c'-a')/2-U_{\rm low}\log2$ on $\mathcal V_{\rm low}$, and at least $-U_{\rm low}\log2$ on every probe. The boundary market returns $1-s_\infty+s_\infty\prod_k\frac{1+P_k}2\ge s_\infty\prod_k\frac{1+P_k}2$ to lower classes. Its score on $\theta\mathcal V_{\rm low}$ is therefore at least
\[
 \theta\Bigl(\frac{rm_0}4(c'-a')-U_{\rm low}\bigl(r\log2+\log\tfrac1{s_\infty}\bigr)\Bigr)-(r+1)\upsilon_0 ,
\]
where the last term pays the deficits of the frames. Its local reference is zero. A boundary return fails exactly when its scalar median fails, by Lemma~\ref{pr:oriented-lists}(a) for a list and because all copies agree for an ordered return; the failure fraction is then one and the grade eleven. So the boundary market meets the largest target of the upper row once $m_0$ is large, for fixed $\theta$.

At an upper ordinary call at distance $n$ above the boundary, the further components have mass at most $C_0\theta U_{\rm low}(1+n)\rho^n\le C'\theta U_{\rm low}$ by (a), uniformly in $n$, and they dominate the corresponding components of the children by construction. Their expense in Lemma~\ref{pr:accounting} is at most $C'\theta U_{\rm low}(r\bar{\mathcal L}+\log(1/s_\infty))$. For a signed median row, where $s_\infty=1/r$, this is the term $U_{\rm f}(r\bar{\mathcal L}+\log r)$ of Lemma~\ref{sg:median-induction} with $U_{\rm f}=C'\theta U_{\rm low}$. Choose $\theta$ so small that this is at most half the margin $\upsilon$ of every upper row, that the entry gap (R4) of the upper row still holds with $U_0+C'\theta U_{\rm low}$ in place of $U_0$, and put $\upsilon_0$ equal to half the least margin. Then (R3) applies to every upper ordinary call: its children are ordinary calls of the same row or boundary markets, which meet their targets, and its deficit plus further expense is at most $\upsilon$. Choose $m_0$ after $\theta$. The mass of the lower reserve does not grow with $m_0$, because all repetitions use the same $\mathcal V_{\rm low}$. The choices proceed from the last boundary upwards, and there are finitely many of them.

(d) The references are those of (a) after the capping of (b), so their masses are at most both caps. Passing from a call $u$ to its parent adds one ordinary edge $e$ to $I_u$, or none if the parent is a frame. The factor of $e$ is $\rho_e\beta_e^{q_c-v_e}\le\rho_e<1$ in $U^{\rm rel}$, since $q_c\le v_e$, and $\rho_e\beta_e^{-v_e-1}<1$ in $U^{\rm abs}$. Hence both caps, and their minimum, do not increase upwards. (e) The boundary market makes $r$ probes, each calling one repetition frame, which calls $m_0$ lower entries; each frame makes $O(1)$ label queries per child and computes one coordinatewise median.
\end{proof}

The argument is the same for equal consecutive arities as for strictly decreasing ones: at $q_c=v$ an edge costs $\rho/\beta$ or $\rho\,(g_j/g_i)$, the ratios telescope, and the one edge at which a pivot is born costs the bounded factor $f_{\max}\rho/\beta$. It makes no use of the pricing type of either row, since the boundary market takes no local credit and the lower reserve crosses upper edges only through (R1). In particular it covers a signed upper row, whose classes contain labelled copies of experts, above an ordered row, which is the junction of the linear-programming schedule. There the lower entry is an ordered call in state zero, whose entry gap (R4) is $c_{0,6}>2(M_0+R_0^*)\bar{\mathcal L}+10^{-3}$, and the boundary market of the signed row returns its oriented scalar median. The signed corrections, copy indices and marks of the upper row play no role, because the transported reserve sees only the cell multipliers $\lambda\le x_0/(b')^q$ and the slot multipliers at most $b'$. The decay across signed boundaries is part (a), using for signed rows the offset bound of (R2) supplied by Lemma~\ref{sg:nominal}. The joins used in Section~\ref{sec:fixedpoints} join consecutive types of Table~\ref{fx:types}: signed or winner, list or median, of equal or decreasing arity. They are all instances of the lemma.

\subsection{Leaves, the root and the trials}\label{pr:root}

\begin{lemma}[Leaves]\label{pr:leaf}
Suppose the product of $A_*$ over the ordinary levels of every root-to-leaf path exceeds $2N$. Then for every analysis data reachable from the root by transfers, the leaf price $x$ satisfies $D(x)\le t$, and its orientation by labels has failure fraction zero at $t$.
\end{lemma}

\begin{proof}
Suppose a slot $s\in S$ has $d_s(x)>t$. The leaf price is a weighted median, so the levels at which the posted signed price of $s$ is at most $x_s$ carry at least half of the total weight $\sum\log B$. At such a level the posted surplus of $s$ exceeds $t$, which is at least the threshold passed at that level, since thresholds never decrease. The slot therefore lies entirely above the transferred rank and receives the full multiplier $b'$ by (R1), also under the strict boost. At every other ordinary level it receives at least $b'/B$. The boundary frames do not change the law. Thus the leaf law satisfies
\[
 \log\frac{\mu_{\rm leaf}(s)}{\mu_{\rm root}(s)}\ \ge\ \sum_{\text{levels}}\Bigl(\log\beta-\frac12\log B\Bigr)+\sum_{\text{runs}}\log\frac{g_{\rm end}}{g_0}\ \ge\ \sum_{\text{levels}}\log A_*>\log(2N),
\]
because the weight of the other levels is at most half, $\beta/\sqrt B=A_*$, and in each run the state ratios telescope from $g_0=1$ to a final scale at least one. Since $\mu_{\rm root}(s)\ge1/(2N)$, this gives $\mu_{\rm leaf}(s)>1$, which is impossible. The second claim follows by Lemma~\ref{pr:oriented-lists}(a).
\end{proof}

In particular no transfer of positive failure fraction ends at a leaf, so the induction needs no assertion about leaves. With a schedule of depths $k_t$ chosen as the least integers with $r_t^{k_t}\ge(4N)^{w_t}$, the hypothesis of Lemma~\ref{pr:leaf} holds whenever $\sum_t\varpi_tw_t\ge1$, since then $\prod A_*\ge\prod r_t^{k_t\varpi_t}\ge(4N)^{\sum\varpi_tw_t}\ge4N$. Lemma~\ref{pr:leaf} needs only the base $2N$; the base $4N$ leaves a factor two of slack and changes no exponent.

\begin{theorem}[Certified schedules]\label{pr:schedule}
Fix a schedule of certified rows of nonincreasing arity, joined by the frames of Section~\ref{pr:join} with the constants of Lemma~\ref{pr:concat}, whose ordinary levels satisfy the hypothesis of Lemma~\ref{pr:leaf}. If the schedule contains the ordered row, consider only hypotheses supported on slots of one sign. Assume all labels are consistent with the hypothesis considered, every winner probe posts by Lemma~\ref{ex:posting} with a gain rule of winner type, and every signed probe meets Definition~\ref{sg:signed-contract}. There are constants $U_*$ and $c_*>a_*>0$, and $\upsilon_0>0$, depending only on the rows, with the following properties.
\begin{enumerate}[label=(\alph*)]
\item \emph{Root score.} For every consistent hypothesis there is a reference $\mathcal V_{\rm root}$ on true experts of the classes active at the root, of mass at most $U_*$, whose coefficients on descriptors depend only on the support of the hypothesis. If every call has deficit at most $\upsilon_0$ on its nominal reference, then the score of every root trial on $\mathcal V_{\rm root}$ is at least $c_*$ if the trial's output fails $0$, and at least $-a_*$ always.
\item \emph{Trials.} Suppose moreover that every call of every trial has deficit at most $\upsilon_0$ on its nominal reference, that the trials are run consecutively with the weights of every class carried from trial to trial, that every class starts with unit weights and at most $e^{B_0}$ experts, that all local steps are priced as in Lemma~\ref{ex:restart} with block discounts $\Gamma$, and that the total logarithm of the discounts of blocks of type (II) on root classes over the trials is at most $\Psi$ per expert. If the number $n_{\rm tr}$ of trials is odd and $n_{\rm tr}(c_*-a_*)/2>U_*(B_0+\log\Gamma+\Psi)$, then the coordinatewise median of the $n_{\rm tr}$ trial outputs satisfies every demand of every consistent hypothesis.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Fix a consistent hypothesis and build the references of Lemma~\ref{pr:concat}. We prove by induction on height that every call meets its target whenever its return fails, for every analysis data reachable from the root. A transfer of positive failure fraction never reaches a leaf by Lemma~\ref{pr:leaf}. For an ordinary call, the children meet their targets by the induction, the probes meet the pricing hypotheses of the theorem, and Lemma~\ref{pr:concat}(c) gives $\xi_{\rm def}\le\upsilon$; so (R3) gives the target of the call. For a boundary market, the lower entries meet their targets by the induction, and Lemma~\ref{pr:concat}(c) gives the largest target of the upper row. Lower entries are ordinary calls in state zero.

Let $\mathcal V_{\rm root}$ be the nominal reference of the root, including the transported reserves, and $U_*$ a bound on its mass. If a trial's output, the middle member of the root's return, fails $0$, the root's executed score is at least $T_0^{\rm mid}$ of the first row, and by~\eqref{pr:common-ref} its score on $\mathcal V_{\rm root}$ is at least $c_*:=T_0^{\rm mid}-U_*\bar{\mathcal L}$; always it is at least $-a_*:=-U_*\bar{\mathcal L}$. By (R4) and the choice of $\theta$ in Lemma~\ref{pr:concat}(c), $c_*>a_*$. The coefficients of $\mathcal V_{\rm root}$ on descriptors are built from the uniform law on $S$, the row constants, the transport factors and the caps, none of which uses the numerical demands.

(b) Suppose the median fails a consistent hypothesis at a slot $s$. Then at least $(n_{\rm tr}+1)/2$ trial outputs fail at $s$, and the sum of the root scores over the trials is at least $\frac{n_{\rm tr}+1}2c_*-\frac{n_{\rm tr}-1}2a_*\ge n_{\rm tr}(c_*-a_*)/2$. For each root class and each expert, the product of its root returns over the trials equals its final weight divided by its initial weight one, times the inverse of the type-(II) discounts. Here a root class is never restarted, since by hypothesis its weights are carried from trial to trial, and the root returns are taken as finally recorded: an omission or a widening of a root return is a modification at the root call of its trial, and (a) already absorbs it through the deficit of that call. By Lemma~\ref{ex:restart}(d) every individual weight is at most $\Gamma e^{B_0}$, so the logarithm of the product of the root returns is at most $B_0+\log\Gamma+\Psi$. Integrating against $\mathcal V_{\rm root}$ bounds the sum of the root scores by $U_*(B_0+\log\Gamma+\Psi)$, a contradiction.
\end{proof}

The hypotheses of (b) concern the blocks of Lemma~\ref{ex:restart}. Blocks of type (I) cause deficits inside a trial, and blocks of type (II) cause the term $\Psi$. Both are small when the block length $L_{\rm b}$ is a large enough power of the logarithm of the input size. Write $r_{\max}$ for the largest number of children of a call, including the $m_0$ entries of a repetition frame, as in Section~\ref{ex:blocks-sub}, and $\rho_{\max}<1$ for the largest parameter $\rho$ of the rows of the schedule, and put
\[
 e_\rho:=\frac{\log(1/\rho_{\max})}{\log r_{\max}}>0 .
\]

\begin{corollary}[Number of trials]\label{pr:trials}
Consider a schedule as in Theorem~\ref{pr:schedule}, with block discounts $\Gamma\ge3$, and let $a$ and $C_0$ be the constants of Lemma~\ref{pr:concat}(a). There are constants $C_{\rm b}$ and $K_0$, depending only on the rows, such that the following holds. If
\[
 L_{\rm b}>r_{\max}^7\qquad\text{and}\qquad L_{\rm b}\ \ge\ C_{\rm b}\max\Bigl\{\bigl((1+\mathcal D)^{a+1}\log\Gamma\bigr)^{1/e_\rho},\ (1+\mathcal D)\log\Gamma\Bigr\},
\]
then the discounts of blocks of type (I) keep the floors and cause a deficit of at most $\upsilon_0$ at every call, and the conclusion of Theorem~\ref{pr:schedule}(b) holds for every odd $n_{\rm tr}\ge K_0(1+B_0+\log\Gamma)$.
\end{corollary}

\begin{proof}
A block of type (I) of a class ends at a call $u$ at least $\log L_{\rm b}/\log r_{\max}-1$ edges above the activation of the class (Section~\ref{ex:blocks-sub}). Since $L_{\rm b}>r_{\max}^7$, this distance exceeds six, so the discount is applied at an offset $\ell\ge6$, or to a class of a later run, and keeps the floor (paragraph on modified returns). By Lemma~\ref{ex:restart}(b) it costs at most $U_u\log\Gamma$ at $u$. At most two edges per boundary are frame edges, and there are finitely many boundaries, so at least $\log L_{\rm b}/\log r_{\max}-c$ of these edges are ordinary, for a constant $c$. Each ordinary edge contributes a factor at most $\rho_{\max}$ to $U^{\rm rel}_u$ in Lemma~\ref{pr:concat}(a), hence
\[
 U_u\ \le\ C_0(1+\mathcal D)^a\rho_{\max}^{\log L_{\rm b}/\log r_{\max}-c}\ =\ C_0\rho_{\max}^{-c}(1+\mathcal D)^aL_{\rm b}^{-e_\rho}.
\]
At most one class per activation depth ends a block at $u$, that is at most $1+\mathcal D$ classes, so the deficit at $u$ is at most $C_0\rho_{\max}^{-c}(1+\mathcal D)^{a+1}L_{\rm b}^{-e_\rho}\log\Gamma$. This is at most $\upsilon_0$ once $C_{\rm b}^{e_\rho}\ge C_0\rho_{\max}^{-c}/\upsilon_0$.

For type (II), $\Psi\le\lceil n_{\rm tr}/L_{\rm b}\rceil\log\Gamma\le(n_{\rm tr}/L_{\rm b}+1)\log\Gamma$. If also $C_{\rm b}\ge8U_*/(c_*-a_*)$, then $U_*\Psi\le n_{\rm tr}(c_*-a_*)/8+U_*\log\Gamma$, and the inequality of Theorem~\ref{pr:schedule}(b) follows from $3n_{\rm tr}(c_*-a_*)/8>U_*(B_0+2\log\Gamma)$. This holds for $n_{\rm tr}\ge K_0(1+B_0+\log\Gamma)$ with $K_0=6U_*/(c_*-a_*)$.
\end{proof}

The constants $C_{\rm b}$ and $K_0$ do not depend on the input. By Section~\ref{ex:sec}, $\log\Gamma=O(\log(N+2))$ for linear programming and $O(\log(d+L_d+2))$ for fixed points, so a block length polylogarithmic in the input size satisfies the corollary. The number of trials is then $O(1+B_0+\log\Gamma)$: this is $\softO(N^4)$ for linear programming, where $B_0=\softO(N^4)$, and $O(1+B_0+\log(d+L_d))$ for fixed points. Linear programming uses a variant of this argument with $\softO(N^4)$ trials (Section~\ref{ls:trials-sub}); this is the term $4$ in the exponent $4+X+C$ of Table~\ref{ls:runs}.

\subsection{Exact verification}\label{pr:verify}

The certificate files and checkers are available at \url{https://github.com/TlatoaniHJ/linear-programming-bounds}. The median rows are verified by \path{certificates/transport/envelopes/check.py}, described in Appendix~\ref{app:envelopes}. The list and ordered rows have the following checkers. Both run in a few seconds from the repository root with \texttt{python3 -I certificates/lists/check.py} and \texttt{python3 -I certificates/ordered/check.py}; optional arguments select states. Neither depends on the input.

\paragraph{The list row.} The file \path{certificates/lists/data} starts with the integers $q,K,r,m_c$, the parameters $B,\kappa,\rho,\eta,o,G,F,\alpha$ and the exit fractions $s_0,s_\infty,s_1,s_2,s_3$, followed by the vectors $M_i$, $\gamma_i$ and $P_i$; \path{policies} gives the child state of each of the $192$ cells of every state. For each state the checker verifies~\eqref{pr:admissible} in exact rational arithmetic, computes the cell multipliers~\eqref{pr:lambda} and the envelope masses of Appendix~\ref{al:list}, and verifies $K_i+10^{-3}<P_i$ and $\gamma_i/2-P_i>2(M_i+R_i^*)\bar{\mathcal L}+10^{-3}$. It then rounds $d'_C$ up and $c'_C$ and $\min(m_C,d'_C/b'_C)$ down to multiples of $10^{-26}$, using the enlarged $d'_C$ throughout the cell, and evaluates the left side of~\eqref{pr:dual} at its breakpoints by an exact sweep. Rounding $c'_C$ down only increases each subtracted term for $v<c'_C$, with full loss beyond the rounded value, so the rounded function bounds the exact one from below. It checks (H4) with lower bounds on the credits of good cells against upper bounds on those of bad cells. Interval endpoints are 48-digit decimals widened outward by one unit in the last place after every operation, including the correctly rounded logarithm and exponential. The function \texttt{ledger} verifies the rate and slope inequalities of Table~\ref{pr:table} for this row and for the median rows of arities $5,4,3$. The output reports, for each state, the slack in $r$ times~\eqref{pr:dual} (at least $0.0336$) and in the expense inequality (at least $0.0398$).

\paragraph{The ordered row.} The file \path{certificates/ordered/head} starts with the integers $q,K,r,m_c,n_{\rm ord}$, the parameters $B,\kappa,\rho,\eta,o,G,F$ and the exit fractions $s_0,s_\infty,s_1,s_2,s_3$, followed by $M_i$, $b_i$, $K_i$, then $W_1,\ldots,W_5$ and $\tau_1,\ldots,\tau_5$, which are extended by symmetry. For each state the checker verifies~\eqref{pr:admissible} exactly, the expense bound of Appendix~\ref{al:ordered}, $c_{i,1}>10^{-3}$, and for $i=0$ the entry gap. It verifies the lower bound $b_i$ on~\eqref{pr:piece} by an exact integer sweep (Appendix~\ref{al:ordered}). Intervals use integer endpoints in units of $10^{-40}$ with directed rounding. Logarithms use 70 terms of the series of $2\operatorname{atanh}$ after reduction to $[1,2)$, and exponentials use degree $40$ after halving the argument into $[-1,1]$. The function \texttt{ledger} verifies the rates and slopes of the ordered row and of the median rows of arities $5$ and $4$. The least certified margin in~\eqref{pr:piece}, over all states, is $4.69\cdot10^{-6}$.

The rate of $\Wrow2$, and again all other rates, are verified by \path{certificates/schedule/fp_exponent.py} (Section~\ref{sec:fixedpoints}).

\providecommand{\Bin}{\operatorname{Bin}}

\section{Signed rank weights}\label{sg:section}

In a winner market a true expert is paid through the leading option of its
tuple. Suppose the slots with positive feedback form an initial segment of
slot mass $z$ in the expert's order. For a tuple of $q$ independent draws the
expected payment is then governed by the hit probability $1-(1-z)^q$, whose
slope at zero is $q$. This slope controls the log wealth earned by a failed
probe when $z$ is small, and hence the expansion rate of a run. In this
section every option that beats the outside option is paid, with a weight
that depends on its rank among the inside options. The first weight exceeds
one and some later weights are negative. The expected weight of an initial
segment of mass $z$ is a polynomial $H_w(z)$ with $H_w'(0)=qw_1$. For the
six-slot rows below, $qw_1$ is about $8.80$ in the fixed-point schedule and
$9.29$ in the linear-programming schedule, against $6$ for the winner rule.

Signed weights cause two difficulties. The gain of an individual expert is no
longer the least feedback among its maximizing options, so a market of such
experts cannot be priced like a winner market. Lemmas~\ref{pc:fp-signed} and~\ref{pc:lp-signed} price it using properties of the \emph{mean} bid of
true experts that we prove here. For concave coverage the mean bid is a
monotone field, even in a quantitative sense on each true reference
(Lemma~\ref{sg:monotone}). In the linear-programming row the mean gain is
bounded by a constant times the payoff of a winner game on nine draws
(Lemma~\ref{sg:active-prefix}). The second difficulty is that the larger first
weight increases the second moment of the gain, which enters the local log
numerator with a negative sign. We control this term by an exact identity for
weighted order statistics (Lemma~\ref{sg:moment}) and by rates. An expert whose
tuple consists of boosted draws of the preceding transfer uses a larger
learning rate. The local reference divides by the rate. Consequently the rate
cancels in the mean bid, while the density transferred to ancestors on the
boosted event is divided by the rate.

We first define the rule and its local references and derive the coverage,
monotonicity and second-moment properties. We then bound the local log
numerator, state what pricing must provide, and verify the certified rows used
by the two schedules. The rows of the fixed-point schedule are
Lemma~\ref{sg:rows-fp}, the row of the linear-programming schedule is
Lemma~\ref{sg:row-lp}, and Lemma~\ref{sg:active-prefix} gives the comparison
with nine draws. Envelope calculations and the exact certificates are in
Appendix~\ref{as:section}.

\subsection{The rule and its local references}\label{sg:sec-rule}

An expert of arity $q$ is as in Definition~\ref{ex:descriptor}. It has slots
$s_1,\ldots,s_q$ in its positions, a threshold description, integer guesses,
and the comparison matrix $A_{ij}(y)$, $0\le i,j\le q$, with $A_{ji}=-A_{ij}$.
Option $0$ is the outside option, which we call ground. For a slot $s=(i,\sigma)$
put $\mathbf e_s=\sigma\mathbf e_i\in\R^N$, so that $\mathbf e_s^\top y=y_s$ and
$\mathbf e_s^\top f=f_s$ in the signed-coordinate convention of
Section~\ref{sec:common}. For a weight vector $w\in\R^q$ write
\[
 W_j=\sum_{\ell\le j}w_\ell\quad(W_0=0),\qquad
 S_w=\sum_{\ell=1}^q|w_\ell|,\qquad
 S_w^+=\max_{\ell}|w_\ell|+(q-1)\max_{\ell\ge2}|w_\ell| .
\]

\begin{definition}[Signed rank rule]\label{sg:rule}
A signed rank rule of arity $q$ consists of rank weights $w\in\Q^q$ with
$W_q=1$, an activation fee $\varphi\in\Q$, $\varphi\ge0$, and one of the
following two rate rules.
\begin{enumerate}[label=(\Alph*),leftmargin=*]
\item[(L)] \emph{Labelled copies.} A rational $\chi>1$ is given. Every expert
of the class is present in two copies, with rates $\theta_e=1$ and
$\theta_e=\chi$ and otherwise identical data. Both copies start with the same
initial weight (unit weight, or the stage prior of Section~\ref{ls:trials-sub}).
\item[(B)] \emph{Boosted-count rates.} Rationals
$1=\theta_0\le\theta_1\le\cdots\le\theta_q=:\chi$ are given. Let
$Y^{\rm prev}$ be the price posted by the parent probe when the parent level
belongs to the same run. Expert $e$ has rate $\theta_e=\theta_{k_e}$, where
\[
 k_e=\#\{1\le l\le q:\ A_{l0}(Y^{\rm prev})>0\},
\]
and $k_e=0$ at the first level of a run.
\end{enumerate}
At a test price $y\in\Q^N$ option $i$ \emph{beats} option $j\neq i$ if
$A_{ij}(y)>0$, or if $A_{ij}(y)=0$ and $i$ comes first in the priority order:
ground first, then slots in a fixed order of $\Slots$, then positions. Let
$k_i(y)$ be one plus the number of inside options beating $i$, and call
$i\ge1$ \emph{active} if it beats ground. The bid vector and the gain at
feedback $f\in[-1,1]^N$ are
\begin{equation}\label{sg:bid}
 b_e(y)=\theta_e\sum_{i\ \mathrm{active}}w_{k_i(y)}\mathbf e_{s_i},\qquad
 g_e(y;f)=f^\top b_e(y)-\theta_e\varphi\,
           \mathbf 1\{\text{some option is active}\}.
\end{equation}
\end{definition}

The test price is the price at which comparisons are evaluated. It need not
be the posted price, and pricing may select it after the feedback is known
(Definition~\ref{sg:signed-contract}). The relation ``beats'' is complete and
antisymmetric but need not be transitive on an arbitrary expert; $k_i$ is
defined in any case. Two inside options cannot both have $k_i=1$, since one
beats the other. Hence
\begin{equation}\label{sg:norm}
 \|b_e(y)\|_1\le\theta_eS_w^+,\qquad |g_e(y;f)|\le\theta_e(S_w^++\varphi)
\end{equation}
for every expert. In rule (B) the rate is a function of the guesses and of
one recorded price. It is fixed during the single call in which the class is
active. The choice of a copy in rule (L), and the marks below, occur only in
the analysis. The winner-type special case $w=(1,0,\ldots,0)$, $\varphi=0$ pays
the option that no inside option beats, when it beats ground.

\paragraph{True experts.}
Fix a consistent hypothesis with demands $a_s$ and surpluses
$d_s(y)=a_s-y_s$. By Definition~\ref{ex:true}, a true expert with threshold
$t\ge0$ (the pivot's surplus at its birth, or zero) has
\begin{equation}\label{sg:true-comparisons}
 A_{ij}(y)=d_{s_i}(y)-d_{s_j}(y)\quad(i,j\ge1),\qquad A_{i0}(y)=d_{s_i}(y)-t ,
\end{equation}
which is \eqref{ex:true-utilities} with the utilities $u_0=0$ and $u_i=d_{s_i}(y)-t$.
Thus on a true expert ``beats'' is the order by the utilities $u_0=0$,
$u_i=d_{s_i}(y)-t$, with ties resolved by the priority order. We call it the
\emph{true order} at $y$. The active options are those with $d_{s_i}(y)>t$.
They form an initial segment, and $k_i(y)$ is the rank of $i$. If
$s_{(1)},\ldots,s_{(m)}$ are the active slots in true order, then
\begin{equation}\label{sg:true-bid}
 b_e(y)=\theta_e\sum_{\ell=1}^m w_\ell\mathbf e_{s_{(\ell)}},\qquad
 g_e(y;f)=\theta_e\Big(\sum_{\ell=1}^m w_\ell f_{s_{(\ell)}}
                          -\varphi\mathbf 1\{m>0\}\Big).
\end{equation}
Under rule (B), \eqref{sg:true-comparisons} at $Y^{\rm prev}$ gives
\begin{equation}\label{sg:true-count}
 k_e=\#\{l:\ d_{s_l}(Y^{\rm prev})>t\}.
\end{equation}

\paragraph{Layouts.}
The analysis uses a probability measure $\mu$ on $\Slots$, the slot law.
Given $\mu$, a test price $y$, a threshold $t$ and a feedback $f$, order the
slots by decreasing $d_s(y)$, breaking ties by the fixed slot order, and give
slot $s$ the interval $I_s=(m_s,m_s+\mu_s]$ of $(0,1]$, where $m_s$ is the mass
of the slots before $s$. The slots with $d_s(y)>t$ fill the interval $(0,a]$,
$a=\mu\{s:d_s(y)>t\}$. Define the payoff profile $\hat f:(0,1]\to[-1,1]$ by
$\hat f(u)=f_s$ for $u\in I_s$ with $s$ active and $\hat f(u)=0$ for $u>a$. We call
$(I_s)$, $a$ and $\hat f$ the layout at $(y,t,f)$.

\begin{definition}[True local references]\label{sg:reference}
Fix a consistent hypothesis, a threshold description with threshold $t\ge0$,
a slot law $\mu$ and a mass parameter $M>0$. A \emph{marked tuple law} is the
law of $q$ independent identically distributed pairs $(s_l,\varkappa_l)$ with
$s_l\sim\mu$ and marks $\varkappa_l\in\{0,1\}$. Under rule (B) the marks must
be $\varkappa_l=\mathbf 1\{d_{s_l}(Y^{\rm prev})>t\}$, and all marks are zero
at the first level of a run. Each outcome determines a true expert $e$ with
tuple $(s_1,\ldots,s_q)$ and the given threshold description. Under rule (L)
it is the copy with $\theta_e=\chi$ if all marks are one and the copy with
$\theta_e=1$ otherwise. Under rule (B), \eqref{sg:true-count} shows that
$\theta_e=\theta_k$ with $k=\sum_l\varkappa_l$. The \emph{true local
reference} $\sigma$ is $M$ times the image of the marked tuple law on experts,
with density $1/\theta_e$. Its mass lies in $[M/\chi,M]$. The
\emph{normalized} reference is $\sigma$ divided by its mass, and the
\emph{mark probability} is $\pi=\Pr(\varkappa_l=1)$.
\end{definition}

\subsection{Coverage}\label{sg:sec-coverage}

The coverage polynomial of $w$ and its derivative are
\[
 H_w(z)=\EE\,W_{\Bin(q,z)}=\sum_{j=0}^q W_j\binom qj z^j(1-z)^{q-j},
 \qquad P_w=H_w' .
\]
For $w=(1,0,\ldots,0)$ it is the hit probability $1-(1-z)^q$ of the winner
rule.

\begin{lemma}[Coverage]\label{sg:coverage}
Let $w\in\R^q$ with $W_q=1$.
\begin{enumerate}[label=(\alph*)]
\item $H_w(0)=0$, $H_w(1)=1$ and
\begin{gather*}
 P_w(z)=q\sum_{k=0}^{q-1}w_{k+1}\binom{q-1}k z^k(1-z)^{q-1-k},\\
 H_w''(z)=q(q-1)\sum_{k=0}^{q-2}(w_{k+2}-w_{k+1})\binom{q-2}k z^k(1-z)^{q-2-k}.
\end{gather*}
In particular $P_w(0)=qw_1$. If $U_{(1)}<\cdots<U_{(q)}$ are the order
statistics of $q$ independent uniform points of $(0,1]$, then $P_w$ is the
weighted sum $\sum_\ell w_\ell\rho_\ell$ of their densities $\rho_\ell$.
\item For every measurable $\hat f:(0,1]\to[-1,1]$ and $0\le a\le1$,
\[
 \EE\sum_{\ell:\,U_{(\ell)}\le a}w_\ell\,\hat f(U_{(\ell)})
       =\int_0^aP_w(u)\hat f(u)\,du .
\]
\item Fix a rule with weights $w$ and fee $\varphi$, a true local reference
$\sigma$ of mass parameter $M$, a test price $y$ and a feedback $f$, and let
$a,\hat f$ be the layout at $(y,t,f)$. Then
\begin{equation}\label{sg:mean-gain}
 \frac1M\int g_e(y;f)\,d\sigma(e)=\int_0^aP_w(u)\hat f(u)\,du-\varphi\big(1-(1-a)^q\big),
\end{equation}
and the rate cancels in the mean bid:
\begin{equation}\label{sg:rate-cancels}
 \frac1M\int b_e(y)\,d\sigma(e)
 =\EE\sum_{\ell\le m}w_\ell\,\mathbf e_{s_{(\ell)}}
 =\sum_{s:\,d_s(y)>t}\big(H_w(m_s+\mu_s)-H_w(m_s)\big)\mathbf e_s .
\end{equation}
Here the expectation is over $q$ independent draws from $\mu$, and the right
sides do not depend on the rates or on the marks.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The values at $0$ and $1$ are $W_0=0$ and $W_q=1$. Differentiating a
polynomial $\sum_jc_j\binom nj z^j(1-z)^{n-j}$ gives
$n\sum_{k<n}(c_{k+1}-c_k)\binom{n-1}k z^k(1-z)^{n-1-k}$. Applying this to the
coefficients $W_j$ and then to $w_{k+1}=W_{k+1}-W_k$ gives both formulas. For
the last claim note that $H_w(z)=\sum_\ell w_\ell\Pr(\Bin(q,z)\ge\ell)
=\sum_\ell w_\ell\Pr(U_{(\ell)}\le z)$.

(b) By (a) the left side is $\sum_\ell w_\ell\int_0^a\rho_\ell\hat f
=\int_0^aP_w\hat f$.

(c) Represent the $l$th draw by a uniform point $U_l$ of $(0,1]$ and let $s_l$
be the slot whose interval contains $U_l$. The slots are independent with law
$\mu$, and the marks may be generated jointly with them. The true order sorts
the inside options by decreasing surplus, with ties by slot order and then by
position. It agrees with the order of the points except among draws of a
common slot. Such draws carry the same vector $\mathbf e_s$ and occupy
consecutive ranks, so by \eqref{sg:true-bid}
\[
 \frac{b_e(y)}{\theta_e}=\sum_{\ell:\,U_{(\ell)}\le a}w_\ell\,
 \mathbf e_{s(U_{(\ell)})},
\]
where $s(u)$ is the slot of the interval containing $u$. Some option is active
if and only if the least point lies in $(0,a]$, which has probability
$1-(1-a)^q$. Integrating against $\sigma$ multiplies by $M/\theta_e$ and
integrates over the marked tuple law. The factor $\theta_e$ cancels, and the
remaining integrand depends only on the slots. Now (b) with $\hat f$ gives
\eqref{sg:mean-gain}, and (b) with the indicator of $I_s$ gives
\eqref{sg:rate-cancels}.
\end{proof}

The rows of the fixed-point schedule use weights with concave coverage,
constructed from prescribed double roots of $-H_w''$.

\begin{lemma}[Shape of the coverage]\label{sg:shape}
\begin{enumerate}[label=(\alph*)]
\item Suppose $w_q\ge0$ and $H_w''\le0$ on $[0,1]$. Then $H_w$ is nondecreasing
and concave, $\int_0^1|P_w|=1$, and for $0\le p\le1$
\[
 \EE\,w_{1+\Bin(q-1,p)}=P_w(p)/q\ge0,\qquad
 \EE\big(w_{1+\Bin(q-2,p)}-w_{2+\Bin(q-2,p)}\big)=-H_w''(p)/(q(q-1))\ge0 .
\]
\item Let $\alpha_1,\ldots,\alpha_h\in(0,1)$ with $2h\le q-2$, and expand
\[
 (1-z)^{q-2-2h}\prod_{\nu=1}^h(\alpha_\nu-z)^2=\sum_{k=0}^{q-2}p_kz^k(1-z)^{q-2-k}.
\]
Suppose that the vector $w^\circ$ with $w^\circ_q=0$ and
$w^\circ_{k+1}-w^\circ_{k+2}=p_k/\binom{q-2}k$ for $0\le k\le q-2$ has positive
sum, and rescale it to sum one. Then $w^\circ$ satisfies the hypotheses of (a).
\item Let $w^\circ$ satisfy (a), $0<\zeta\le1$ and
$u_j=2(q+1-j)/(q(q+1))$. Then $w=(1-\zeta)w^\circ+\zeta u$ satisfies (a) and,
with $\delta_q=2\zeta/(q(q+1))$,
\begin{equation}\label{sg:strict}
 \EE\,w_{1+\Bin(q-1,p)}\ge\delta_q,\qquad
 \EE\big(w_{1+\Bin(q-2,p)}-w_{2+\Bin(q-2,p)}\big)\ge\delta_q\qquad(0\le p\le1).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{sg:coverage}(a), $P_w(1)=qw_q\ge0$. Since $P_w$ is
nonincreasing it is nonnegative, so $\int|P_w|=H_w(1)-H_w(0)=1$. The two
identities are the formulas of Lemma~\ref{sg:coverage}(a) written as
binomial expectations.
(b) By Lemma~\ref{sg:coverage}(a), $-H_{w^\circ}''$ equals $q(q-1)$ times the
displayed nonnegative polynomial, up to the positive normalization, and
$w^\circ_q=0$.
(c) The vector $u$ sums to one, so $W_q=1$. It satisfies $u_q>0$ and has
constant differences $u_j-u_{j+1}=2/(q(q+1))$, so $H_u''\le0$, and both
expectations in \eqref{sg:strict} are at least $2/(q(q+1))$ for $u$. The
corresponding expectations for $w^\circ$ are nonnegative by (a). Both sides are
linear in the weights.
\end{proof}

\begin{lemma}[Monotone mean bids]\label{sg:monotone}
Fix a rule with $\varphi=0$, a consistent hypothesis, a threshold $t\ge0$ and
a slot law $\mu$. Let $A_0\ge0$ satisfy $A_0\ge a_s-t$ for every slot.
\begin{enumerate}[label=(\alph*)]
\item Suppose $H_w$ is nondecreasing and concave on $[0,1]$, and let
$D_\mu(y)$ denote the common value \eqref{sg:rate-cancels} of the normalized
mean bid. Then for all test prices $y,y'$
\[
 (y-y')^\top\big(D_\mu(y)-D_\mu(y')\big)\le0,\qquad y^\top D_\mu(y)\le A_0 .
\]
\item Suppose $w$ satisfies \eqref{sg:strict} with some $\delta_q>0$, and let
$D\ge\max(1,\chi S_w^+)$. Let $\EE_\sigma$ be expectation under a normalized
true local reference (either rate rule). Then
\[
 \EE_\sigma X\le-\frac{\delta_q}{2D}\,\EE_\sigma|X|
\]
for each of the variables $X=y^\top b_e(y)-DA_0$ and
$X=(y-y')^\top\big(b_e(y)-b_e(y')\big)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For an ordered list $\Lambda=(s^1,\ldots,s^n)$ of distinct slots with
cumulative masses $c_k=\mu_{s^1}+\cdots+\mu_{s^k}$, $c_0=0$, put
\[
 \Phi_\Lambda(y)=\sum_{k=1}^n\big(H_w(c_k)-H_w(c_{k-1})\big)\big(d_{s^k}(y)-t\big),
\]
an affine function of $y$, and let $\Phi$ be the maximum of $\Phi_\Lambda$ over
all lists, including the empty one. We claim that the active slots in layout
order attain the maximum at $y$. Exchanging two adjacent entries of masses
$b_1,b_2$ that follow total mass $c$ and have utilities $v_1<v_2$ changes
$\Phi_\Lambda(y)$ by
\[
 (v_2-v_1)\big(H_w(c+b_1)+H_w(c+b_2)-H_w(c)-H_w(c+b_1+b_2)\big)\ge0,
\]
by concavity. Thus sorting by decreasing utility does not decrease the value,
and the order among equal utilities is irrelevant. In a sorted list, deleting
a last entry of nonpositive utility does not decrease the value, and
appending a missing slot of positive utility and sorting again does not
decrease it either, since $H_w$ is nondecreasing. Hence the list of active
slots attains $\Phi(y)$. Its gradient is $-D_\mu(y)$ by
\eqref{sg:rate-cancels}, so $-D_\mu(y)$ is a subgradient of the convex function
$\Phi$ at $y$. Monotonicity of subgradients gives the first inequality. For the
second, $D_\mu(y)=\sum_sc_s\mathbf e_s$ with nonnegative coefficients of total at
most $H_w(1)=1$, supported on active slots, and $y_s<a_s-t\le A_0$ there.

(b) The normalized reference has density proportional to $1/\theta_e$ with
respect to the marked tuple law, so it suffices to prove
$\EE[X/\theta_e]\le-(\delta_q/2D)\EE[|X|/\theta_e]$ under that law. The
slots are independent with law $\mu$. To count ranks we break ties between
draws of a common slot by independent uniform priorities, used at every test
point. This does not change any bid of a true expert.

For the radial variable, \eqref{sg:true-bid} gives
\[
 -\frac X{\theta_e}=\Big(\frac D{\theta_e}-W_m\Big)A_0
   +\sum_{\ell\le m}w_\ell\big(A_0-y_{s_{(\ell)}}\big).
\]
The first term is nonnegative, since $W_m\le S_w\le S_w^+\le D/\chi$. In the
second, each gap $A_0-y_s$ with $s$ active is positive. Fix a named draw and
condition on its slot and priority. If it is active, the number of other draws
ahead of it is binomial with $q-1$ trials, so by \eqref{sg:strict} its
conditional mean coefficient is at least $\delta_q$, while $|w_\ell|\le D$.
Summing over draws, the expectation of $-X/\theta_e$ is at least $\delta_q/D$
times the expectation of the first term plus $D$ times the summed gaps, which
bounds $\EE|X|/\theta_e$.

For the pair variable, $\theta_e$ cancels and $X/\theta_e$ depends only on
the true orders at $y$ and $y'$ on the options $0,\ldots,q$. Pass from the
order at $y$ to the order at $y'$ by adjacent exchanges, moving the elements
in their order at $y'$ successively forward to their final positions. Each
pair of options ordered differently at $y$ and $y'$ is exchanged exactly once,
and no other pair is exchanged. When $j$ passes $i$, the options ahead of both
are those before $j$ at $y'$ together with those before $i$ at $y$. An
exchange changes $b_e/\theta_e$ as follows. If ground is ahead of both
inside options there is no change. If both are inside and ahead of ground,
with $k$ inside options ahead, the change is
$(w_{k+1}-w_{k+2})(\mathbf e_{s_j}-\mathbf e_{s_i})$. If $i$ is inside and $j$
is ground the change is $-w_{k+1}\mathbf e_{s_i}$, and if $i$ is ground it is
$w_{k+1}\mathbf e_{s_j}$. The utility comparisons at $y$ and at $y'$ give
$(y-y')^\top(\mathbf e_{s_j}-\mathbf e_{s_i})\ge0$ in the first case,
$(y-y')^\top\mathbf e_{s_i}\le0$ in the second and
$(y-y')^\top\mathbf e_{s_j}\ge0$ in the third. Hence $-X/\theta_e$ is a sum over
exchanges of a coefficient ($w_{k+1}-w_{k+2}$ or $w_{k+1}$) times a nonnegative
displacement. Condition on the two exchanged options with their slots and
priorities. Whether ground is ahead is then determined, and each other draw is
ahead of both independently with a common probability, so $k$ is binomial with
$q-2$ or $q-1$ trials. By \eqref{sg:strict} the conditional mean coefficient is
at least $\delta_q$, and every coefficient is at most $2D$ in absolute value.
Summing over pairs proves the claim.
\end{proof}

\subsection{Second moments of weighted order statistics}\label{sg:sec-moment}

Let $U_1,\ldots,U_q$ be independent uniform points of $(0,1]$ with order
statistics $U_{(1)}<\cdots<U_{(q)}$. For a bounded measurable payoff
$a:(0,1]\to\R$ put $G(a)=\sum_jw_ja(U_{(j)})$ and
\[
 \Upsilon(a,a')=\EE\sum_{j\ne k}w_jw_k\,a(U_{(j)})\,a'(U_{(k)}),
\]
a symmetric bilinear form. Suppose that $w_j=0$ implies $w_{j+1}=0$, and define
the ratios $\tau_j=-w_{j+1}/w_j$ for $j<q$, with $\tau_j=0$ when
$w_j=w_{j+1}=0$, and $\tau_q=0$. The second moment of a payoff that is $\pm1$
can be much smaller than $S_w^2$, because the cross terms nearly cancel.

\begin{lemma}[Second moments]\label{sg:moment}
\begin{enumerate}[label=(\alph*)]
\item Let $V_1<\cdots<V_{q-2}$ be the order statistics of $q-2$ independent
uniform points, cutting $(0,1]$ into gaps $\mathcal J_1,\ldots,\mathcal J_{q-1}$ in order.
For a payoff $a$ put $\mathfrak b_j=\int_{\mathcal J_j}a$ and
$\Sigma_j=\sum_{\ell\le j}w_\ell\mathfrak b_\ell$. Then
\[
 \Upsilon(a,a)=-q(q-1)\,\EE\sum_{j=1}^{q-1}(\tau_j-\tau_{j+1})\Sigma_j^2 .
\]
\item If $|a|\le1$ then
\[
 \EE\,G(a)^2\le V_w:=\sum_jw_j^2+\sum_{j=1}^{q-1}(\tau_{j+1}-\tau_j)_+\,
 j(j+1)\max_{\ell\le j}w_\ell^2 .
\]
\item If $\tau_1\ge\tau_2\ge\cdots\ge\tau_q$, then $\Upsilon$ is negative
semidefinite, $V_w=\sum_jw_j^2$, and $\EE\,G(a)^2\le\sum_jw_j^2$ whenever
$|a|\le1$.
\item Suppose in addition to (c) that $W_q=1$, $W_j\ge0$ for all $j$, and let
$W_*=\max_jW_j$. Let $\eta,C\ge0$ and suppose that the polynomial
\begin{equation}\label{sg:tangent-pol}
 \Pi(u)=\sum_{j=0}^{q-1}\binom{q-1}ju^j(1-u)^{q-1-j}\,w_{j+1}
 \Big[\eta-2C\big(w_{j+1}-1+2W_*\mathbf 1\{j>0,\ w_{j+1}>0\}\big)\Big]
\end{equation}
is nonnegative on $[0,1]$. If $a:(0,1]\to[-1,1]$ equals $1$ almost everywhere
on $(0,z']$, then
\[
 \EE\big[\eta G(a)-CG(a)^2\big]\ge B(z'):=\EE\big[\eta(2W_I-1)-C(2W_I-1)^2\big],
 \qquad I\sim\Bin(q,z').
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $\Upsilon(a,a)$ as a sum over ordered pairs of distinct named points
$U_l,U_{l'}$. Condition on the other $q-2$ points, which form the gaps. If $U_l$
lies in gap $i$ and $U_{l'}$ in gap $j>i$, their ranks are $i$ and $j+1$. If
both lie in gap $i$ their ranks are $i$ and $i+1$ in some order. Hence the
conditional contribution of the pair is
\[
 \sum_{i,j=1}^{q-1}w_{\min(i,j)}w_{\max(i,j)+1}\mathfrak b_i\mathfrak b_j
 =\sum_jw_{j+1}\mathfrak b_j\big(2\Sigma_{j-1}+w_j\mathfrak b_j\big)
 =-\sum_j\tau_j\big(\Sigma_j^2-\Sigma_{j-1}^2\big),
\]
using $w_{j+1}=-\tau_jw_j$. Summation by parts with $\Sigma_0=0$ and
$\tau_q=0$ turns the last sum into $-\sum_{j=1}^{q-1}(\tau_j-\tau_{j+1})\Sigma_j^2$.
There are $q(q-1)$ ordered pairs, all with the same law.

(b) The diagonal part of $\EE G(a)^2$ is at most $\sum_jw_j^2$. In (a),
$-(\tau_j-\tau_{j+1})\Sigma_j^2\le(\tau_{j+1}-\tau_j)_+\Sigma_j^2$ and
$\Sigma_j^2\le\max_{\ell\le j}w_\ell^2\,(\sum_{\ell\le j}|\mathfrak b_\ell|)^2$. The last
sum is at most the right end of gap $j$, which is $V_j$ for $j\le q-2$ and $1$
for $j=q-1$. Since $V_j$ has the Beta$(j,q-1-j)$ law,
$\EE V_j^2=j(j+1)/(q(q-1))$, which is also the value $1$ for $j=q-1$.

(c) Each term of (a) is then nonpositive, and $\Sigma_j$ is linear in $a$, so the
quadratic form $\Upsilon$ is negative semidefinite.

(d) Put $a_*=2\mathbf 1_{(0,z']}-1$, so that $G(a_*)=2W_I-1$ with $I$ the number
of points in $(0,z']$. The diagonal part of $\EE G(a)^2$ is at most
$\sum_jw_j^2$, which is the diagonal part for $a_*$. Negative semidefiniteness
gives $\Upsilon(a,a)\le\Upsilon(a_*,a_*)+2\Upsilon(\delta,a_*)$ with $\delta=a-a_*$.
Hence the claim follows from
\[
 \eta\,\EE\big(G(a)-G(a_*)\big)-2C\,\Upsilon(\delta,a_*)\ge0 .
\]
The function $\delta$ is nonnegative and vanishes on $(0,z']$. Fix a named
point at $u>z'$ with $J$ other points before it, $m$ of which lie in $(0,z']$.
Its rank is $J+1$, and the other points contribute
$W_m-(W_J-W_m)-(1-W_{J+1})=2W_m-1+w_{J+1}$ to $\sum_kw_ka_*(U_{(k)})$. Thus the left
side equals
\[
 q\int_{z'}^1\delta(u)\,\EE\Big[w_{J+1}\big(\eta-2C(2W_m-1+w_{J+1})\big)\Big]du,
 \qquad J\sim\Bin(q-1,u).
\]
If $w_{J+1}>0$ we bound $W_m\le W_*$, and $W_m=0$ when $J=0$. If $w_{J+1}<0$ we
bound $W_m\ge0$. The resulting conditional expectation is $\Pi(u)\ge0$.
\end{proof}

\subsection{The local log numerator}\label{sg:sec-lognum}

The local log numerator of a probe is the logarithm of the product of the
factors applied to a local expert, without the normalizing denominator
$1+\eta\varepsilon_{\rm sg}$ of Definition~\ref{sg:signed-contract}. The next
lemma bounds its integral against a true local reference. Part (a) serves the
rows with labelled copies and part (b) the rows with boosted-count rates. For
part (b) fix analysis weights $w^\circ$, put
\[
 S_*=S_{w^\circ},\quad V=\sum_j(w^\circ_j)^2,\quad W_*=\max_jW^\circ_j,\qquad
 C_k\ge\frac{-\log(1-\eta\theta_kS_*)-\eta\theta_kS_*}{\theta_kS_*^2}
 \quad(0\le k\le q),
\]
\begin{gather*}
 \Lambda_k(u)=S_*^2\Pr\big(\Bin(q,u)\ge k\big)-(S_*^2-V)u^q,\\
 B_0(z)=\EE\big[\eta(2W^\circ_I-1)-C_0(2W^\circ_I-1)^2\big],\qquad I\sim\Bin(q,z).
\end{gather*}

\begin{lemma}[Local log numerator]\label{sg:lognum}
Fix a rule, a true local reference $\sigma$ with mass parameter $M$ and mark
probability $\pi$, a test price $y$ and a feedback $f$ with layout $a,\hat f$.
Suppose $0\le z\le a$ and $\hat f=1$ on $(0,z]$.
\begin{enumerate}[label=(\alph*)]
\item (Labelled copies.) Let $S=S_w+\varphi$ with $\eta\chi S<1$, and let $V'$
bound $\EE G^2$ for $G=\sum_{\ell\le m}w_\ell\hat f'(U_{(\ell)})-\varphi\mathbf 1\{m>0\}$,
uniformly over slot laws and profiles $\hat f'$ with values in $[-1,1]$. If
$P_w\ge0$ on $[0,z]$, then
\[
 \int\log\big(1+\eta g_e(y;f)\big)\,d\sigma\ge
 M\Big[\eta\Big(2H_w(z)-\int_0^1|P_w|-\varphi\Big)-b(1)-\pi^q\big(b(\chi)-b(1)\big)\Big],
\]
where $b(\theta)=\eta^2\theta V'/(2(1-\eta\theta S))$.
\item (Boosted-count rates.) Let $\varphi=0$ and $w=(1-\zeta)w^\circ+\zeta u$ as
in Lemma~\ref{sg:shape}(c), where $w^\circ$ satisfies the hypotheses of
Lemma~\ref{sg:moment}(c),(d) with $C=C_0$. Suppose
$C_0\le C_1\le\cdots\le C_q$, $\eta\chi S_*<1$, and
$e_\zeta\ge\eta\zeta(S_*+1)/(1-\eta\chi S_*)$. Then for every $z'\le z$
\[
 \int\log\big(1+\eta g_e(y;f)\big)\,d\sigma\ge
 M\Big[B_0(z')-e_\zeta-\sum_{k=1}^q(C_k-C_{k-1})\Lambda_k(\pi)\Big].
\]
\item (Success.) If $z=a$ and $W_j\ge\varphi$ for $1\le j\le q$, then every true
gain $g_e(y;f)$ is nonnegative. Under the hypotheses of (b), if $z=a$ and
$H_{w^\circ}$ is nondecreasing, then for every
$0<A_+\le\log(1+\eta\chi W_*)/(\chi W_*)$
\[
 \int\log\big(1+\eta g_e(y;f)\big)\,d\sigma\ge M\max\big(0,\ A_+H_{w^\circ}(a)-e_\zeta\big).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Write $G=g_e(y;f)/\theta_e$. By \eqref{sg:true-bid} and the representation
in the proof of Lemma~\ref{sg:coverage}(c), $G=G(\hat f)-\varphi\mathbf 1\{U_{(1)}\le a\}$
depends only on the points, and
$\int\log(1+\eta g_e)\,d\sigma=M\,\EE[\theta_e^{-1}\log(1+\eta\theta_eG)]$.

(a) Here $|G|\le S$ and $\eta\theta_e|G|<1$. From
$\log(1+x)\ge x-x^2/(2(1-|x|))$ for $|x|<1$ we get
$\theta^{-1}\log(1+\eta\theta G)\ge\eta G-b(\theta)G^2/V'$. Let $E$ be the
event that all marks are one; then $b(\theta_e)=b(1)+\mathbf 1_E(b(\chi)-b(1))$.
We have $\EE G^2\le V'$. Conditional on $E$ the draws are still independent and
identically distributed, so $\EE[\mathbf 1_EG^2]\le\pi^qV'$. Finally
Lemma~\ref{sg:coverage}(c) gives
$\EE G=\int_0^aP_w\hat f-\varphi(1-(1-a)^q)$. Since $\hat f=1$ and $P_w\ge0$ on
$(0,z]$, $\int_0^zP_w\hat f=H_w(z)$ and
$\int_z^aP_w\hat f\ge-\int_z^1|P_w|=H_w(z)-\int_0^1|P_w|$.

(b) Let $G^\circ=G^\circ(\hat f)$ be the analogous sum with weights $w^\circ$.
Then $|G^\circ|\le S_*$, $|G|\le S_w\le(1-\zeta)S_*+\zeta\le S_*$ because
$S_*\ge W^\circ_q=1$, and $|G-G^\circ|\le\zeta\sum_j|u_j-w^\circ_j|\le\zeta(1+S_*)$.
The derivative of $x\mapsto\theta^{-1}\log(1+\eta\theta x)$ on
$[-S_*,S_*]$ is at most $\eta/(1-\eta\chi S_*)$, so replacing $G$ by $G^\circ$
costs at most $e_\zeta$. For $|x|\le X<1$ the series of the logarithm gives
$\log(1+x)\ge x-(x/X)^2(-\log(1-X)-X)$. With $x=\eta\theta_kG^\circ$ and
$X=\eta\theta_kS_*$ this yields
$\theta_k^{-1}\log(1+\eta\theta_kG^\circ)\ge\eta G^\circ-C_k(G^\circ)^2$.
Let $K=\sum_l\varkappa_l$, so $\theta_e=\theta_K$, $K\sim\Bin(q,\pi)$, and
$C_K=C_0+\sum_{k=1}^K(C_k-C_{k-1})$. Lemma~\ref{sg:moment}(d) applied to the
profile $\hat f$, which equals one on $(0,z']$, gives
$\EE[\eta G^\circ-C_0(G^\circ)^2]\ge B_0(z')$. For $k\ge1$,
\[
 \EE\big[\mathbf 1\{K\ge k\}(G^\circ)^2\big]\le
 S_*^2\big(\Pr(K\ge k)-\pi^q\big)+\pi^qV=\Lambda_k(\pi),
\]
because conditional on $K=q$ the draws are independent with the law $\mu$
restricted to the marked slots, and Lemma~\ref{sg:moment}(c) applies to that
law.

(c) On a true expert every active option has payoff one, so
$g_e=\theta_e(W_m-\varphi\mathbf 1\{m>0\})\ge0$. Under (b) the gain with the
actual weights is $\theta_eW_m\ge0$ by $W_m=(1-\zeta)W^\circ_m+\zeta\sum_{j\le m}u_j$,
so its log is nonnegative. Also $G^\circ=W^\circ_m\in[0,W_*]$. By concavity of
$x\mapsto\log(1+\eta\theta x)$ and since $\log(1+x)/x$ decreases,
$\theta^{-1}\log(1+\eta\theta x)\ge A_+x$ on $[0,W_*]$ for $\theta\le\chi$.
Lemma~\ref{sg:coverage}(c) gives $\EE W^\circ_m=H_{w^\circ}(a)$, and the
perturbation costs at most $e_\zeta$ as in (b).
\end{proof}

The order at the test price is related to surpluses at the posted price by a
retention property, which the pricing procedures provide through
Lemma~\ref{ex:posting}.

\begin{lemma}[Retention]\label{sg:retention}
Suppose every comparison of an expert of the class that holds weakly at the
test price $y$ also holds weakly at the posted price $Y$, that is,
$A_{ij}(y)\ge0$ implies $A_{ij}(Y)\ge0$. Then for a true expert with threshold
$t$ and slots $s,s'$ in two of its positions:
(i) if $d_s(Y)>t$ then $s$ is active at $y$;
(ii) if $d_s(Y)>d_{s'}(Y)$ then $s$ beats $s'$ at $y$;
(iii) if $s$ is active at $y$ then $d_s(Y)\ge t$.
\end{lemma}

\begin{proof}
If ground beat $s$ at $y$, then $A_{0i}(y)\ge0$ for the position $i$ of $s$,
hence $A_{0i}(Y)\ge0$, that is $d_s(Y)\le t$ by \eqref{sg:true-comparisons}. This
proves (i), and (ii) is the same argument for two inside options. For (iii),
activity gives $A_{i0}(y)\ge0$, hence $d_s(Y)-t=A_{i0}(Y)\ge0$.
\end{proof}

In particular, a set of slots with $d_s(Y)>t$ that is an upper set for $d(Y)$,
with strict inequality towards every slot outside it, occupies an initial
interval of the layout at $y$ and consists of active slots. Indeed by (ii) each
of its slots beats each outside slot at $y$; with \eqref{sg:true-comparisons}
this means larger surplus at $y$ or equal surplus and earlier slot order, which
is the layout order. Lemma~\ref{sg:retention} applies to any two slots $s,s'$,
since descriptors may carry any tuple of slots (Definition~\ref{ex:descriptor})
and every row has $q\ge2$, so the class contains a true expert with threshold
$t$ having $s$ and $s'$ in two of its positions. Slots outside the support of
$\mu$ have empty intervals and play no role in the layout.

\subsection{What pricing must deliver}\label{sg:sec-contract}

Winner markets are priced to the market contract~\eqref{ex:contract}, uniformly
over all feedback. For signed classes we need a different interface, since the
test price may be chosen after the feedback and since a pricing attempt may
instead produce a correction.

\begin{definition}[Signed pricing contract]\label{sg:signed-contract}
Let a signed class with rule $(w,\varphi,\theta)$ and learning rate $\eta$ be
given, together with an allowance $\varepsilon_{\rm sg}\in(0,1)$, a correction
gain $\xi\in(0,1]$ and a floor $\kappa_{\min}\in(0,1)$. Put
$K_{\rm c}=\lceil3\chi/\xi\rceil$. Pricing at a probe meets the contract if it
first applies at most $K_{\rm c}$ corrections and then performs one of the two
alternatives (P) and (E).
\begin{itemize}[leftmargin=*]
\item A \emph{correction} multiplies the current weight of each expert $e$ of
the class by a positive rational $\kappa_e\ge\kappa_{\min}$ such that
$\sum_ew_e\kappa_e\le\sum_ew_e$ for the current pricing weights $w_e$, and such
that $\int\log\kappa_e\,d\sigma\ge\xi\,\sigma(\text{total})$ for every true local
reference $\sigma$ of the class (Definition~\ref{sg:reference}, any consistent
hypothesis, threshold, slot law and marked tuple law).
\item (P) \emph{Post.} It posts $Y$ before the child is called. After the
feedback $f$ is known it selects a test price $y$ such that $A_{ij}(y)\ge0$
implies $A_{ij}(Y)\ge0$ for every expert of the class. It applies the factors
$(1+\eta g'_e)/(1+\eta\varepsilon_{\rm sg})$, where the gains satisfy
$g'_e\ge g_e(y;f)$ on true experts, $\eta|g'_e|<1$, and
$\sum_ew_eg'_e\le\varepsilon_{\rm sg}\sum_ew_e$.
\item (E) \emph{Exhaustion.} It has applied exactly $K_{\rm c}$ corrections. It
posts the price $Y=0$, or the grid price of Lemma~\ref{ex:posting} at any
test price, and applies no further factor.
\end{itemize}
\end{definition}

For the fixed-point rows the gains are $g'_e=g_e(y;f)$ and the test price is
a price at which the comparisons are read. In the linear-programming row the
comparisons are read at a perturbed point and $g'_e$ is a gain with an
ambiguity credit; Lemma~\ref{pc:lp-signed} gives the details. The number of
corrections per probe is at most $K_{\rm c}$, which depends only on $\chi$ and $\xi$
(a constant for linear programming, Lemma~\ref{pc:lp-signed}; $\softO(L_d)$ for
fixed points, Lemma~\ref{pc:fp-signed}).

\begin{lemma}[Consequences of the contract]\label{sg:contract-use}
Suppose pricing meets Definition~\ref{sg:signed-contract} at a probe, and
$\eta\chi(S_w+\varphi)<1$.
\begin{enumerate}[label=(\alph*)]
\item Every factor applied at the probe is positive and has mean at most
one under the weights it multiplies, so it is priced on those weights in
the sense of Lemma~\ref{ex:wealth}(a). If pricing meets the contract at
every probe of the class, Lemma~\ref{ex:wealth}(b),(c) apply to the class.
\item Let $\sigma$ be a true local reference of the class with mass parameter
$M$, and let $N_e$ be the local log numerator of expert $e$ at the probe. In
case (P), $\int N_e\,d\sigma\ge\int\log(1+\eta g_e(y;f))\,d\sigma$. In case (E),
$\int N_e\,d\sigma\ge3M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each correction and the ordinary update have pricing mean at most one, by
the definition, and they are positive since $\kappa_e>0$ and $\eta|g'_e|<1$. (b) A
true expert has $|g_e(y;f)|\le\theta_e(S_w+\varphi)$ by \eqref{sg:true-bid},
so $1+\eta g_e(y;f)>0$ and the logarithms are defined. Every
correction contributes at least $\xi\sigma(\text{total})\ge0$, and in case (P)
$\log(1+\eta g'_e)\ge\log(1+\eta g_e(y;f))$ on true experts. In case (E) the
corrections contribute at least $K_{\rm c}\xi\,\sigma(\text{total})\ge
(3\chi/\xi)\xi M/\chi=3M$.
\end{proof}

In all rows below, every local target is at most $M\eta(2S_w+1)<3M$, so case
(E) meets each lower bound required of a probe. Lemma~\ref{pc:fp-signed} and
Lemma~\ref{pc:lp-signed} show that the pricing procedures meet the contract.

\subsection{Signed rows}\label{sg:sec-rows}

A signed row is a certified row in the format of Definition~\ref{pr:row}. Its
data are the arity $q$, an odd number $r$ of probes, a rule as in
Definition~\ref{sg:rule}, a learning rate $\eta$, states $0,\ldots,K$, and
rationals
\[
 B>1,\quad 0<\omega<1,\quad 0<\rho<1,\quad \bar f>0,\quad
 1=g_0<g_1<\cdots<g_K,\quad M_i>0,\quad 0<F_{ij}\le1 .
\]
A median row also has charges $c_i>0$. A list row has scales $\gamma_i>0$ and
a trimming fraction $0<\alpha<1/2$, as in Lemma~\ref{pr:charge-test}. All exit
fractions of a signed row are $1/r$, so its largest single-exit floor
(Section~\ref{pr:analysis}) is $\bar{\mathcal L}=-\log(1-1/r)$. The certificates
use the rational upper bound $\bar L_{\rm sg}=1/(r-1)\ge\bar{\mathcal L}$. Put
\[
 Z=1+(B-1)\omega,\quad \beta=B/Z,\quad A_*=\sqrt B/Z,\quad x_0=\rho/\beta,
\]
and for states $i,j$
\begin{gather*}
 \bar w_{ij}=\frac{Zg_i/g_j-1}{B-1},\quad u_{ij}=\bar w_{i,j+1}\ (\bar w_{i,K+1}=0),\quad
 b_{ij}=\beta\frac{g_j}{g_i},\\
 f_{ij}=F_{ij}\frac{\bar f}{g_i},\quad
 \lambda_{ij}=\frac{x_0}{b_{ij}^q},\quad T_{ij}=\frac{1/b_{ij}-u_{ij}}{1-u_{ij}},
\end{gather*}
together with $h_i=\bar w_{i0}$ and $p_j=(B-\beta g_j/g_K)/(B-1)$. The certificates
check $0\le u_{ij}<\bar w_{ij}<1$, $b_{ij}>1$, $0<T_{ij}<1$ and the identity
$b_{ij}(1+(B-1)\bar w_{ij})=B$. Since $\bar w_{ij}$ decreases in $j$, the bands
$(u_{ij},\bar w_{ij}]$, $j=K,\ldots,0$, partition $(0,h_i]$. The \emph{row rate} is a rational $\varpi<\log A_*/\log r$.

These are the quantities of Section~\ref{pr:analysis}, specialized to signed rows.
The parameter $\omega$ is the initial rank cutoff, called $\kappa$ there, $\beta$
is the boost in state zero, $x_0$ bounds the transfer multiplier, and $A_*$ is
the expansion of one level. The scale $g_i$ of state $i$ records how far the
boosts along the current run have advanced. The bands are the cells: a
transferred rank in $(u_{ij},\bar w_{ij}]$ leads to child state $j$, its boosted
slots are multiplied by $b_{ij}$, and its cell multiplier is $\lambda_{ij}$. The
transferred ranks have density at most $f_{ij}$ on band $j$, where $F_{ij}$ is
a certified fraction of the common density scale $\bar f/g_i$. The number
$T_{ij}$ bounds the factor, relative to $b_{ij}$, that an unboosted draw receives
under full boosts (under strict boosts it bounds the unboosted value after the
refinement in the proof of Lemma~\ref{sg:envelope}),
$h_i$ is the largest transferred rank, and $p_j$ bounds the mark probability in
state $j$ (Lemma~\ref{sg:bands}). The masses $M_i$ are those of the local
references below. The numerical values are in the certificate data
(Appendix~\ref{as:certificates}).

\paragraph{Transfers.}
The following transitions occur only in the analysis. At a probe in state $i$
with posted price $Y$, lay out $\mu$ by decreasing $d_s(Y)$ and let $s(w)$ be the
surplus at rank $w$. A rank $w\in(u_{ij},\bar w_{ij}]$ leads to child state $j$ and
child threshold $t'=\max(t,s(w))$, with a pivot at the slot of rank $w$ when
$t'>t$. The boosted part has mass $a_0\le w$. With \emph{full boosts} it is the
initial interval $(0,w]$. With \emph{strict boosts} it consists of the slots
with $d_s(Y)>t'$; these lie before the slot of rank $w$, so $a_0\le w$. The
boosted part is multiplied by $b=b_{ij}$ and the rest by $(1-ba_0)/(1-a_0)$,
giving the child law $\mu'$ after aggregation to slots. A child draw is marked
if it comes from the boosted part. Rows with rule (L) use full boosts and rows
with rule (B) use strict boosts.

\begin{lemma}[Bands]\label{sg:bands}
On a transfer from state $i$ to state $j$ the unboosted multiplier lies in
$[b_{ij}/B,1]$, every slot strictly above the child threshold receives the
full boost $b_{ij}$, and the child mark probability is at most $p_j$. With
strict boosts the marks are those of Definition~\ref{sg:reference} for the
child, with $Y^{\rm prev}=Y$.
\end{lemma}

\begin{proof}
The multiplier $(1-ba_0)/(1-a_0)$ decreases in $a_0$. At $a_0=\bar w_{ij}$ the identity
$b(1+(B-1)\bar w_{ij})=B$ gives $1-b\bar w_{ij}=(b-1)/(B-1)$ and
$1-\bar w_{ij}=B(b-1)/(b(B-1))$, so the multiplier is $b/B$. A slot strictly above
$t'\ge s(w)$ lies before rank $w$, so it is boosted in both variants. The mark
probability is $ba_0\le b_{ij}\bar w_{ij}=(B-b_{ij})/(B-1)\le p_j$, since
$g_i\le g_K$. With strict boosts a child draw is marked exactly when its slot
has $d_s(Y)>t'$, and $t'$ is the threshold of the child's true experts.
\end{proof}

\paragraph{References.}
The local reference of a call in state $i$ is the true local reference
$\sigma_i$ of Definition~\ref{sg:reference} with mass parameter $M_i$, the
incoming slot law and the marks produced by the preceding transfer. Later
classes are carried by a deep reference. As in
Appendix~\ref{app:envelopes}, we use a nominal deep reference, which depends
only on the incoming data and is common to all trials, and an executed deep
reference, which is built after the probes of the call and is smaller. The
nominal reference consists of product measures with constant coefficients at
each depth offset $\ell\ge1$ (activation $\ell$ levels below the call), with one
extra independent slot draw for a pivot born $k$ edges ahead, $0\le k<\ell$. Put
\begin{gather*}
 o_1=\max_{i,j}M_jT_{ij},\quad o_\chi=\max_jM_j/\chi,\quad
 F_i^*=\max_jF_{ij}\qquad\text{(rule (L))},\\
 m_{ijk}=\frac{M_jb_{ij}^{k-q}}{\theta_k},\quad O_i=\max_{j,k}m_{ijk},\quad
 D_i^*=\max_{j,k}F_{ij}m_{ijk}\qquad\text{(rule (B))},\\
 o=\max_iO_i,\quad o'=\max_iD^*_i\qquad\text{(rule (B))},
\end{gather*}
and, for rule (L), $o=o_1+o_\chi$. The coefficients of the nominal reference
and the eight lists that bound the executed reference are given in
Appendix~\ref{as:envelopes}.

\begin{lemma}[Domination]\label{sg:nominal}
In each state $i$ the nominal deep reference has total mass at most
\[
 R_i^*=\frac{ox_0}{1-x_0}\Big(1+\frac{\bar f}{g_i(1-\rho)}\Big),
\]
and its mass at offset $\ell\ge1$ is at most $o(1+\bar f)(1+\ell)\rho^\ell$.
Each of its components is a constant multiple of a product of at most $q+1$
independent draws from the incoming slot law, with fixed threshold data. These
are the offset bound and the product form required by (R2) of
Definition~\ref{pr:row}. On every probe, for every subprobability $\pi$ on ranks in $(0,h_i]$ with
density at most $f_{ij}$ on band $j$, the nominal deep reference dominates the
integral against $\lambda_{ij}\,d\pi(w)$ of the child's local and nominal deep
references, carried to the corresponding later classes of the parent.
\end{lemma}

\begin{lemma}[Executed envelope]\label{sg:envelope}
For each call in state $i$ there is a deep reference, dominated by the nominal
one, that dominates on each of the $r$ probes the transfer of
Lemma~\ref{sg:nominal} for the subprobability used on that probe, and whose
mass is at most the quantity $R_i$ of Appendix~\ref{as:envelopes}. The
reference may be chosen after the probe outcomes are known.
\end{lemma}

Both proofs are in Appendix~\ref{as:envelopes}. Only the local transfers
involve the expert rates $\theta_e$. A transferred local measure of the child
has density $M_j/\theta_e$ with respect to the child's tuple law, and that law
has density up to $b_{ij}^q$ on the all-boosted event. Dividing by
$\theta_e=\chi$ on this event keeps $o_\chi$, respectively the coefficients
$m_{ijq}$, small.

\paragraph{Median rows.}
A median row returns the coordinatewise median of its child prices, and its
feedback is \eqref{eq:common-feedback}. Its certificate uses the margin
$\upsilon_{\rm m}=10^{-3}$ per unit of transferred mass, as in
Lemma~\ref{pr:charge-median}. Any smaller positive value would serve as well;
it enlarges the slacks of \eqref{sg:credit} and \eqref{sg:floor} but lowers
the margin $\upsilon\le\upsilon_{\rm m}$ of (R3). For $0\le z\le h_i$ let $V_i(z)$ be the
largest integral of $\lambda_{ij}(c_j-\upsilon_{\rm m})$ over
subprobabilities $\pi$ on $(z,h_i]$ with density at most $f_{ij}$ on band $j$.
A \emph{local profile} of state $i$ is a function
$l_i^{\rm med}:[0,h_i]\to\R$ such that $M_il_i^{\rm med}$ bounds the integrated
local log numerator of a probe from below, in the sense of the hypothesis of
Lemma~\ref{sg:median-induction}. Lemmas~\ref{sg:rows-fp}(iii)
and~\ref{sg:row-lp} give the profiles of the two median rows. Put
\[
 K_i=M_i(\log r+r\eta\varepsilon_{\rm sg})+R_i(r\bar L_{\rm sg}+\log r).
\]
This is the expense $K$ of Lemma~\ref{pr:accounting} for a call in state $i$:
all exit fractions are $1/r$, every floor is at most $\bar L_{\rm sg}$, and the
normalization allowance of a probe is $M_i\eta\varepsilon_{\rm sg}\ge
M_i\log(1+\eta\varepsilon_{\rm sg})$. The certificate of a median row checks, in
each state,
\begin{align}
 c_i+K_i&<\frac r2\big\{M_il^{\rm med}_i(z)+V_i(z)\big\}\qquad(0\le z\le h_i),
 \label{sg:credit}\\
 c_i&>2(M_i+R_i^*)\bar L_{\rm sg}+\upsilon_{\rm m} .\label{sg:floor}
\end{align}
It suffices to test $z=0$ and $z=\bar w_{ij}$ for all $j$, when $l_i^{\rm med}$ is
concave on $[0,h_i]$. At a test value fill bands in decreasing order of
credit per unit mass up to their capacities and total mass one. Between two
consecutive test values interpolate the two allocations and spread each
uniformly over the available part of its band. This is feasible since the
capacity of the partly available band is affine in $z$, so $V_i$ dominates the
chord of its endpoint values. Since $l_i^{\rm med}$ also dominates its chords,
the slack of \eqref{sg:credit} at any $z$ is at least the least slack at the
two neighbouring test values. We write $\upsilon_i>0$ for the least slack of
\eqref{sg:credit} over $[0,h_i]$.

\begin{lemma}[Failed calls of a median row]\label{sg:median-induction}
Consider a call in state $i$ of a median signed row whose certificate gives
\eqref{sg:credit} and \eqref{sg:floor}, and suppose pricing meets
Definition~\ref{sg:signed-contract} at each probe of the call. Suppose that on
every probe with child maximum surplus $d^*>t$ the integrated local log
numerator is at least $M_il^{\rm med}_i(\min(z,h_i))$, where
$z=\mu\{s:d_s(Y)\ge d^*\}$, and that it is nonnegative on every probe with
$d^*\le t$. Suppose that every child that fails, in any state $j$, has
executed score at least $c_j-\upsilon_{\rm m}$.

Let the nominal reference of the call be its local reference together with
the nominal deep reference of Lemma~\ref{sg:nominal}, possibly enlarged by further deep components of total mass at most $U_{\rm f}$,
and let the executed reference be that of Lemma~\ref{sg:envelope}, built
for the subprobabilities chosen in the proof below, together
with further deep components, below the nominal ones, which dominate on each
probe the transfer with multipliers $\lambda_{ij}$, against the subprobability
used there, of the further components of the children's nominal references.
Let $\xi_{\rm def}$ be the deficit of the call on its executed reference plus
$U_{\rm f}(r\bar{\mathcal L}+\log r)$, and suppose $\xi_{\rm def}\le\upsilon_i$. Then:
\begin{enumerate}[label=(\alph*)]
\item if the returned price fails, the executed score is at least
$c_i+\upsilon_i-\xi_{\rm def}\ge c_i$;
\item the score on the nominal reference is at least
$c_i-(R_i^*+U_{\rm f})\bar L_{\rm sg}$ if the returned price fails, and at least
$-(M_i+R_i^*+U_{\rm f})\bar L_{\rm sg}$ always.
\end{enumerate}
For $U_{\rm f}=0$, \eqref{sg:floor} shows that the first bound in (b) exceeds
$(M_i+R_i^*)\bar L_{\rm sg}+\upsilon_{\rm m}$; in state zero this gives the entry gap (R4)
of Definition~\ref{pr:row}. Since $s_\infty=1/r$, the quantity $\xi_{\rm def}$
is the one of (R3).
\end{lemma}

\begin{proof}
(a) We apply Lemma~\ref{pr:accounting}. The local reference has mass at most
$M_i$. The executed deep reference consists of the part of
Lemma~\ref{sg:envelope}, of mass at most $R_i$, and the further components,
of mass at most $U_{\rm f}$. All exit fractions of a signed row are $1/r$,
including the far fraction used for classes of later runs, so every return at
the call and at its children, also after a modification, is at least $1-1/r$,
and every floor is at most $\bar{\mathcal L}\le\bar L_{\rm sg}$. Hence the expense of
Lemma~\ref{pr:accounting} is at most $K_i+U_{\rm f}(r\bar{\mathcal L}+\log r)$. On each
probe the child's nominal reference is the transfer of Lemma~\ref{sg:nominal}
plus the child's further components. The first part is dominated by the part
of Lemma~\ref{sg:envelope}, and the second by the further components of the
call, so the domination hypothesis of Lemma~\ref{pr:accounting} holds. With
the allowance $n=M_i\eta\varepsilon_{\rm sg}$ the local log numerator of
Lemma~\ref{pr:accounting} is at least the integrated local log numerator of
Section~\ref{sg:sec-lognum}. Thus the executed score is at least
\begin{equation}\label{sg:median-sum}
 \sum_{k=1}^r\Bigl(\mathcal N_k+\int\lambda(w)\,\mathrm{Sc}_{k,w}\,d\pi_k(w)\Bigr)
 -K_i-U_{\rm f}(r\bar{\mathcal L}+\log r)-\text{deficit}
\end{equation}
where $\pi_k$ are the subprobabilities, with density at most $f_{ij}$ on
band $j$, chosen below after the probe outcomes and the children's returns
are known; the executed reference is built for these choices, as
Lemma~\ref{sg:envelope} allows. Here $\mathcal N_k$ is the integrated local log numerator of probe $k$,
$\lambda(w)=\lambda_{ij}$ for $w$ in band $j$, and $\mathrm{Sc}_{k,w}$ is the
score of the child as in Lemma~\ref{pr:accounting}.

Let the returned price fail. A failing median has a violating signed
coordinate, and by Lemma~\ref{lem:common-feedback} at least $(r+1)/2$ probes
have $d^*>t$. On such a probe put $\bar z=\min(z,h_i)$. If $z<h_i$, every rank
$w\in(z,h_i]$ lies in a slot with $d_s(Y)<d^*$, so the child threshold
$t'=\max(t,s(w))$ is below $d^*$ and the child fails in the state $j$ of the
band of $w$. Take for $\pi_k$ the maximizing subprobability in the definition
of $V_i(z)$. Since each such child has executed score at least
$c_j-\upsilon_{\rm m}$, the transfer term of probe $k$ is at least $V_i(z)$.
If $z\ge h_i$ take $\pi_k=0$; then the transfer term is $0=V_i(h_i)$. In both
cases the probe contributes at least
$M_il^{\rm med}_i(\bar z)+V_i(\bar z)\ge(2/r)(c_i+K_i+\upsilon_i)$, by the
definition of $\upsilon_i$; this is positive. On the other probes take
$\pi_k=0$; they contribute at least zero. Hence the sum in
\eqref{sg:median-sum} is at least $\frac{r+1}2\cdot\frac2r(c_i+K_i+\upsilon_i)
\ge c_i+K_i+\upsilon_i$, and the executed score is at least
$c_i+\upsilon_i-\xi_{\rm def}$.

(b) The executed reference lies below the nominal one and has the same local
part, so the difference has mass at most $R_i^*+U_{\rm f}$, and its integrand
is at least $-\bar L_{\rm sg}$. With (a) this gives the bound on failure. The
unconditional bound holds since every log return is at least $-\bar L_{\rm sg}$ and
the nominal mass is at most $M_i+R_i^*+U_{\rm f}$. For $U_{\rm f}=0$,
\eqref{sg:floor} gives $c_i-R_i^*\bar L_{\rm sg}>(M_i+R_i^*)\bar L_{\rm sg}+\upsilon_{\rm m}$.
\end{proof}

\paragraph{The rows of the fixed-point schedule.}
The fixed-point schedule uses three signed rows: $\mathsf S_6$ and
$\mathsf S_5$, list rows with rule (B), and $\mathsf S_4$, a median row with
rule (L). Their rank weights are constructed by Lemma~\ref{sg:shape}(b),(c)
from the roots in the data, with perturbation weight $\zeta=10^{-10}$, so that
the strict inequalities \eqref{sg:strict} hold with $\delta_q=2\zeta/(q(q+1))$.
Pricing needs only $\delta_q>0$ (through Lemma~\ref{sg:monotone}(b)), so
$\zeta$ is chosen small enough to have a negligible effect on the profiles.
For $\mathsf S_6$ and $\mathsf S_5$ the analysis weights $w^\circ$ are the
unperturbed weights, and the cost of the perturbation in
Lemma~\ref{sg:lognum}(b) is at most $e_\zeta=10^{-9}$. Table~\ref{sg:tab-rows} lists the
main data; the complete data are in the files cited in
Appendix~\ref{as:certificates}. For a list row put
\[
 l_i(z)=B_0\big(\min(z,h_i)\big)-e_\zeta-\sum_{k=1}^q(C_k-C_{k-1})\Lambda_k(p_i),
 \qquad S(z)=\max\big(0,A_+H_{w^\circ}(z)-e_\zeta\big),
\]
with the rational constants $C_k$ and $A_+$ computed by the certificate.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lcccccccc}
\toprule
row&$q$&$r$&return&rates $\theta$&$qw_1$&$\eta$&row rate $\varpi$&certified slack\\
\midrule
$\mathsf S_6$ (fixed point)&6&58619&list&$(1,1.679,6.453)$&8.80&.0243&.046915&.004939\\
$\mathsf S_5$ (fixed point)&5&20355&list&$(1,1,3.343)$&6.41&.0475&.041910&.004978\\
$\mathsf S_4$ (fixed point)&4&16229&median&$\chi=2.067$&4.70&.0454&.032045&.004977\\
$\mathsf S_6$ (LP)&6&155001&median&$\chi=8.698$&9.29&.0162&.04407&.004948\\
\bottomrule
\end{tabular}
\caption{The signed rows. For rule (B) the rates listed are
$\theta_{q-2},\theta_{q-1},\theta_q$, and $\theta_k=1$ for $k\le q-3$.
The weight $w_1$ is that of the unperturbed weights. The slack is the
certified lower bound on $r$ times the margin in \eqref{as:dual} for list
rows and on the margin in \eqref{sg:credit} for median rows. All values are
rounded.}
\label{sg:tab-rows}
\end{table}

\begin{lemma}[Signed rows for fixed points]\label{sg:rows-fp}
Suppose the signed classes are priced according to
Definition~\ref{sg:signed-contract} with $\varepsilon_{\rm sg}=10^{-12}$. Then
the rows $\mathsf S_6,\mathsf S_5,\mathsf S_4$ of Table~\ref{sg:tab-rows} are
certified rows in the format of Definition~\ref{pr:row}, with the row rates
listed there. Specifically:
\begin{enumerate}[label=(\roman*)]
\item On every transfer the multipliers lie in $[b'/B,b']$ with
$b'=\beta g_j/g_i>1$, slots strictly above the new threshold receive $b'$,
$\lambda_{ij}=(\rho/\beta)/b'^{\,q}$ with $\rho<1$, and rank densities are at
most $f_{ij}$.
\item For $\mathsf S_6$ and $\mathsf S_5$, with list length $J=10^9+1$, the
hypotheses of Lemma~\ref{pr:charge-test} hold with the profiles $l_i$ and $S$,
the cells $(u_{ij},\bar w_{ij}]$ with multipliers $\lambda_{ij}$ and density caps
$f_{ij}$, the expense bounds $P_i$ of Appendix~\ref{as:certificates} and the
nominal masses $M_i+R_i^*$.
\item For $\mathsf S_4$, \eqref{sg:credit} and \eqref{sg:floor} hold with
$l^{\rm med}_i(z)=\eta(2H_w(z)-1)-b(1)-p_i^4(b(\chi)-b(1))$, where $b$ is as in
Lemma~\ref{sg:lognum}(a) with $S=S_w$ and $V'=(1-\zeta)V_{w^\circ}+\zeta$, and
the hypotheses of Lemma~\ref{sg:median-induction} on local log numerators
hold.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is Lemma~\ref{sg:bands} with the definitions of $b_{ij}$ and
$\lambda_{ij}$. The row rates are certified as described in
Appendix~\ref{as:certificates}.

Conditions (R1)--(R5) of Definition~\ref{pr:row} follow from (i)--(iii).
(R1) is (i). (R2) holds with $U_i=M_i+R_i^*$ by
Lemmas~\ref{sg:nominal} and~\ref{sg:envelope}. (R3) follows from (ii) and
Lemma~\ref{pr:charge-test} for $\mathsf S_6,\mathsf S_5$, and from (iii) and
Lemma~\ref{sg:median-induction}(a) for $\mathsf S_4$. Both lemmas allow a
deficit and further deep components whose total expense is at most the least
slack $\upsilon_i$ of the state. Hence (R3) holds with margin $\upsilon$, the
least $\upsilon_i$ over the states, decreased if necessary to at most $.002$
for the list rows and to at most $\upsilon_{\rm m}$ for $\mathsf S_4$. (R4) is
the floor test $\gamma_0/2-P_0>2(M_0+R_0^*)\bar L_{\rm sg}+.002$ verified in the
proof of (ii), respectively \eqref{sg:floor}, in state zero, since
$T_0^{\rm mid}\ge\gamma_0/2-P_0$ and $\bar{\mathcal L}\le\bar L_{\rm sg}$.
(R5) holds with the row rates of Table~\ref{sg:tab-rows} and any positive slope
below $\log(\beta^{q+1}/\rho)/\log r$, which is positive since $\beta>1>\rho$.

(ii) Fix a probe in state $i$, with posted price $Y$, selected test price $y$
and child fraction function $p(\cdot)$ as in Lemma~\ref{pr:coupling}. By
Lemma~\ref{sg:contract-use}(b), case (E) gives local log numerator at least
$3M_i$, which exceeds $M_i$ times both profiles. In case (P), for the fixed realized test price, the gain $g_e(y;\cdot)$ of a
true expert is the restriction of an affine function on the slot cube
$[-1,1]^S$, namely \eqref{sg:true-bid} with $f_s$ replaced by a coordinate
$u_s$. Concavity of the logarithm therefore allows the averaging of
Lemma~\ref{pr:coupling}(d): it suffices to prove the profile bounds for the
auxiliary sign vectors $\varsigma\in\{-1,1\}^S$, conditionally on the
auxiliary uniform $U'$. The layout and Lemma~\ref{sg:lognum} use the feedback
only through the values $f_s$, $s\in S$, so they apply verbatim with
$\varsigma$ in place of these values. The
earlier corrections contribute nonnegatively.

On $\{U'\le p\}$ the protected set of Lemma~\ref{pr:coupling} has mass $z$,
consists of slots with $d_s(Y)>t$ and positive auxiliary signs, and is an
initial segment for $d(Y)$ including whole ties. By Lemma~\ref{sg:retention}
and the remark following it, it occupies $(0,z]$ in the layout at $y$ and is
active, so the profile $\hat f$ of the auxiliary signs equals one on $(0,z]$. By
Lemma~\ref{sg:bands} the mark probability is at most $p_i$. The certificate
checks that the ratios $\tau_j$ of $w^\circ$ are nonincreasing, that
$w^\circ_j=0$ implies $w^\circ_{j+1}=0$, that the prefix sums are nonnegative,
that the polynomial \eqref{sg:tangent-pol} with $C=C_0$ is nonnegative on
$[0,1]$, that $C_k$ is nondecreasing, that $\eta\chi S_*<1$ and
$\eta\zeta(S_*+1)/(1-\eta\chi S_*)<e_\zeta$, and that $\Lambda_k$ is
nondecreasing on $[0,p_i]$. Lemma~\ref{sg:lognum}(b) with $z'=\min(z,h_i)$
gives the bound $M_il_i(z)$. The certificate checks that $B_0$ is nondecreasing
and concave on $[0,h_K]\supseteq[0,h_i]$, so $l_i$ is nondecreasing and concave
on $[0,h_i]$.

On $\{U'>p\}$ every slot with $d_s(Y)\ge t$ has positive auxiliary sign. By
Lemma~\ref{sg:retention}(iii) every slot active at $y$ has $d_s(Y)\ge t$, so
$\hat f=1$ on $(0,a]$, and by Lemma~\ref{sg:retention}(i) the slots with
$d_s(Y)>t$ are active, so $a\ge z_t=\mu\{s:d_s(Y)>t\}$. The certificate checks
that $A_+\le\log(1+\eta\chi W_*)/(\chi W_*)$, and $H_{w^\circ}$ is
nondecreasing by Lemma~\ref{sg:shape}. Lemma~\ref{sg:lognum}(c) gives at least
$M_iS(a)\ge M_iS(z_t)$, and $S$ is nonnegative and nondecreasing.

Domination of the transferred child references with multipliers $\lambda_{ij}$
and density caps $f_{ij}$ is Lemma~\ref{sg:envelope}, and the nominal masses
are bounded by Lemma~\ref{sg:nominal}. The expense $K_i$ of
Lemma~\ref{pr:accounting} consists of the exits, at most $(M_i+R_i)\log r$, the
floor shifts of the child returns, at most $rR_i\bar L_{\rm sg}$, and the normalization,
at most $rM_i\eta\varepsilon_{\rm sg}$. The certificate computes an upper
estimate $P_i$ of their sum plus $.002$, which serves as the constant $P_i$ in
the target~\eqref{pr:target}, and checks $\gamma_i/(2\cdot10^9)<.0005$. Since
$J=10^9+1$, this gives (H5) of Lemma~\ref{pr:charge-test} with slack above
$.0015$. It also checks the strict floor test
$\gamma_i/2-P_i>2(M_i+R_i^*)\bar L_{\rm sg}+.002$, the cutoff test and the dual tests
\eqref{as:dual} of Lemma~\ref{pr:charge-test} at all their test values. The
exact statements are in Appendix~\ref{as:certificates}. The values $J=10^9+1$,
$.002$ and $.0005$ have no special role: any odd list length $J$ and
positive slacks for which the certified inequalities hold would serve, and
these were chosen to keep the slacks well above the rounding of the
certificate.

(iii) The weights satisfy Lemma~\ref{sg:shape}(a), so $P_w\ge0$ and
$\int|P_w|=1$. By convexity of the square and $|\sum_\ell u_\ell\hat f(U_{(\ell)})|\le1$,
the second moment of $G$ for $w=(1-\zeta)w^\circ+\zeta u$ is at most
$(1-\zeta)V_{w^\circ}+\zeta$, with $V_{w^\circ}$ from Lemma~\ref{sg:moment}(b).
Fix a probe with $d^*>t$ in case (P), and let $Z'$ be the set of slots with
$d_s(Y)\ge d^*$, of mass $z$. For $s\in Z'$, $d_s(x)\le d^*\le d_s(Y)$, so
$x_s\ge Y_s$; at equality $s$ maximizes surplus at $x$ with value $d^*>t\ge0$,
so its label and hence its feedback are positive. Since $d^*>t$ and slots
outside $Z'$ have surplus below $d^*$ at $Y$, Lemma~\ref{sg:retention} places
$Z'$ in $(0,z]$ of the layout at $y$, as active slots. Lemma~\ref{sg:lognum}(a)
with $z$ replaced by $\min(z,h_i)$ and Lemma~\ref{sg:contract-use}(b) give the
local bound. On probes with $d^*\le t$, every slot active at $y$ has
$d_s(Y)\ge t\ge d^*$ by Lemma~\ref{sg:retention}(iii), hence positive feedback
by the same argument: if $d_s(Y)>d^*$ then $x_s>Y_s$, and if
$d_s(Y)=d^*$ then $d^*=t\ge0$, and either $x_s>Y_s$ or $s$ maximizes surplus at
$x$ with value $t\ge0$, so that its label is positive. Then
Lemma~\ref{sg:lognum}(c) gives a nonnegative local term, since the prefix sums
are nonnegative. The concavity of $l^{\rm med}_i$ follows from that of $H_w$.
The certificate verifies \eqref{sg:credit} at its test values with the stated
slack, and \eqref{sg:floor}.
\end{proof}

The two rate mechanisms reflect a difference between list rows and median
rows. A list row must be analyzed through the coupled signs of
Lemma~\ref{pr:coupling}, which requires the profile to be proved for every
sign pattern of the protected type. The tangent bound of
Lemma~\ref{sg:moment}(d) gives this for any payoff in $[-1,1]$, and its constant
$C_k$ depends on the rate. Rule (B) then lets the rate grow gradually with the
number of boosted entries, at the price of one maximum over $k$ in the
coefficient $O_i$. A median row needs only the event of a hit, for which rule
(L) with its two copies is simpler.

\paragraph{The row of the linear-programming schedule.}
The linear-programming schedule uses one signed row, a median row of arity six
with rule (L), full boosts and explicit weights
\[
 w=(1.5477421,\,-.7978869,\,.3336303,\,-.1009181,\,.0190893,\,-.0016567)
\]
(exact decimals), found by a numerical search; any weights that pass the
checks below would serve. Its coverage $H_w$ is not concave on $[0,1]$, and the
market charges the activation fee $\varphi=.049$. Put $\nu=.0018$ and
$c_9=1.04$. The constant $\nu$ bounds the excess of $\int_0^1|P_w|$ over one,
which the local profile pays as $\eta\nu$; the fee $\varphi$ absorbs the error
of the comparison \eqref{sg:lp-approx}; and $c_9$ is the comparison factor that
pricing uses through Lemma~\ref{sg:active-prefix}. The certificate checks
\begin{gather}
 W_6=1,\qquad W_j\ge\varphi\quad(1\le j\le6),\label{sg:lp-prefix}\\
 P_w>0\ \text{and nonincreasing on }[0,1/4],\qquad
 \int_0^1|P_w(z)|\,dz\le1+\nu,\label{sg:lp-shape}\\
 \int_0^a\big|P_w(z)-9c_9(1-z)^8\big|\,dz\le\varphi\big(1-(1-a)^6\big)
 \qquad(0\le a\le1).\label{sg:lp-approx}
\end{gather}
The second line makes $H_w$ increasing and concave on $[0,1/4]$, and the
certificate checks $\bar w_{ij}\le1/4$ for all bands. The bound
$\log(\beta^{q+1}/\rho)/\log r=\log(\beta^7/\rho)/\log r$ on the slope in (R5) of
Definition~\ref{pr:row} is certified to exceed $.836$, so the row has a
rational slope $\hat\varpi>.836$, which the history cost of
Theorem~\ref{hs:lp-cost} uses.

\begin{lemma}[Signed row for linear programming]\label{sg:row-lp}
Suppose the signed class is priced according to
Definition~\ref{sg:signed-contract} with $\varepsilon_{\rm sg}=10^{-8}$, where
on true experts $g'_e$ dominates the gain of Definition~\ref{sg:rule} at the
selected test price. Then the row is a certified median row in the format of
Definition~\ref{pr:row}, with row rate $\varpi=.04407$ and a slope $\hat\varpi>.836$.
Inequalities \eqref{sg:credit} and \eqref{sg:floor} hold with
\[
 l^{\rm med}_i(z)=\eta\big(2H_w(z)-1-\nu-\varphi\big)-b(1)-p_i^6\big(b(\chi)-b(1)\big),
\]
where $b$ is as in Lemma~\ref{sg:lognum}(a) with $S=S_w+\varphi$ and
$V'=(s+\varphi)^2$, $s$ being $\sqrt{V_w}$ rounded up to a multiple of $10^{-6}$,
and the hypotheses of Lemma~\ref{sg:median-induction} on local log
numerators hold.
\end{lemma}

\begin{proof}
Property (i) of Lemma~\ref{sg:rows-fp} holds as before, and (R1)--(R5)
follow from it, from Lemmas~\ref{sg:nominal}, \ref{sg:envelope}
and~\ref{sg:median-induction}, and from \eqref{sg:floor}, exactly as for
$\mathsf S_4$ in the proof of Lemma~\ref{sg:rows-fp}. By
Lemma~\ref{sg:moment}(b) and the triangle inequality in $L^2$, $V'$ bounds the
second moment of $G(\hat f')-\varphi\mathbf 1\{m>0\}$ for every slot law and
profile. Fix a probe with $d^*>t$ in case (P), let $Z'$ be as in the proof of
Lemma~\ref{sg:rows-fp}(iii) and $z=\min(\mu(Z'),h_i)\le1/4$. As there, the
slots of $Z'$ have positive feedback and occupy an initial interval of active
slots in the layout at the test price. By \eqref{sg:lp-shape}, $P_w>0$ on
$[0,z]$, and Lemma~\ref{sg:lognum}(a) gives the local bound with
$\int|P_w|\le1+\nu$. On probes with $d^*\le t$ every active slot has positive
feedback as before, and Lemma~\ref{sg:lognum}(c) with \eqref{sg:lp-prefix}
gives nonnegative true gains, also when no slot is active. The function
$l^{\rm med}_i$ is concave on $[0,h_i]\subseteq[0,1/4]$. The certificate checks
$\eta\chi S<1$, \eqref{sg:credit} at its test values and \eqref{sg:floor};
see Appendix~\ref{as:certificates}.
\end{proof}

\subsection{Comparison with nine draws}\label{sg:sec-nine}

The signed market of the linear-programming row is not monotone, and
Lemma~\ref{pc:lp-signed} prices it through temporary winner markets on nine
slots. The next lemma is the comparison that makes this possible. For a slot
law $\mu$, a test price, a threshold $t$ and a feedback $f$, the \emph{nine-draw
winner payoff} is the expectation, over nine independent draws from $\mu$, of
$f_s$ for the slot $s$ that comes first in the layout order among the drawn
active slots, and of $0$ if no drawn slot is active.

\begin{lemma}[Active prefix]\label{sg:active-prefix}
Let $w,\varphi,c_9$ satisfy \eqref{sg:lp-approx}. For every true local reference
$\sigma$ of the row with mass parameter $M$, every test price and every
feedback $f\in[-1,1]^N$,
\[
 \frac1M\int g_e(y;f)\,d\sigma(e)\le c_9\cdot\big(\text{nine-draw winner payoff}\big).
\]
\end{lemma}

\begin{proof}
Let $a,\hat f$ be the layout. The least of nine independent uniform points has
density $9(1-z)^8$, and the first drawn active slot is the slot containing the
least point when that point lies in $(0,a]$. Hence the nine-draw payoff is
$\int_0^a9(1-z)^8\hat f(z)\,dz$. By \eqref{sg:mean-gain} the left side minus $c_9$
times this payoff equals
\[
 \int_0^a\big(P_w(z)-9c_9(1-z)^8\big)\hat f(z)\,dz-\varphi\big(1-(1-a)^6\big),
\]
which is nonpositive by $|\hat f|\le1$ and \eqref{sg:lp-approx}.
\end{proof}

The bound holds for every test price and every feedback, and the rate has
canceled. In particular it holds with the feedback replaced by any vector of
$[-1,1]^N$, which is how Lemma~\ref{pc:lp-signed} uses it.

\providecommand{\exshift}{\vartheta}
\providecommand{\desc}{\mathfrak d}
\providecommand{\Zr}{Z_R}
\providecommand{\clip}{\operatorname{clip}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\Bin}{\operatorname{Bin}}

\section{Pricing the markets}\label{pc:sec}

A probe must post its price before it learns the feedback. A winner probe
also fixes its test price before the feedback; a signed probe may select its
test price after the feedback, subject to the retention condition of
Definition~\ref{sg:signed-contract}. This section gives the algorithms that make this choice and bounds
their cost. There are four markets: winner types and signed types,
each in the fixed-point model and in the linear-programming model.
For winner types the requirement is the market
contract~\eqref{ex:contract}; for signed types it is the signed contract of
Definition~\ref{sg:signed-contract}. The weights handed to pricing are
the pricing weights of Section~\ref{ex:blocks-sub}: virtual weights
inside a block. Every factor that pricing applies to the experts is
determined, in the sense of Definition~\ref{ex:cuts}, by a bounded
number of cuts per axis; we state this in each lemma, since the
restarts of Lemma~\ref{ex:restart} rely on it. The requirement that the
posted price be fixed before the feedback is revealed follows the price
selection rule of OpenAI~\cite{openai2026}.

The section is organized as follows. Section~\ref{pc:tools-sub}
collects the tools: a derandomized coloring, a deterministic matrix
selection by trace powers, fast matrix multiplication, projected
gradient ascent, and the regret of multiplicative weights. Section~\ref{pc:sparse-sub} uses the first
two to replace a list of winner games by a much shorter list with
nearly the same mean gain at every test price and every feedback.
Section~\ref{pc:fpw-sub} prices the fixed-point winner types by an
exact balanced assignment (Lemma~\ref{pc:fp-winner}).
Section~\ref{pc:fps-sub} treats the fixed-point signed types, whose
bids are not monotone for every expert. Monotonicity holds in
expectation on every true reference, and a failed test of it is
converted into a correction that raises the true log wealth
(Lemma~\ref{pc:fp-signed}). Section~\ref{pc:scale-sub} prices a short
list in the linear-programming model by a sequence of strongly monotone
variational inequalities, solved with a volumetric cutting-plane
method; this proves Lemma~\ref{pc:lp-winner}. Section~\ref{pc:lps-sub} treats the
linear-programming signed type, where even the expected monotonicity
used in Section~\ref{pc:fps-sub} fails. There we compare the signed market with a temporary winner
market on nine slots and play the two against each other
(Lemma~\ref{pc:lp-signed}). The proof of the cutting-plane lemma is
in Section~\ref{pc:volume-sub}.

Throughout, $N$ is the dimension of the price problem and
$\mathbf e_s$, $\bot$, $f_s$, $\exshift$ and $\Zr$ are as in
Section~\ref{ex:sec}. In the fixed-point sections $N=d$ and we write
$L$ for $L_d$. Constants named in this section are fixed rationals
depending only on the arity, the rule and the certified rows, except
where their definition shows a dependence on $N$ or $L$, as for the
search parameters of Section~\ref{pc:fps-sub}. Some of them are very
large or very small, such as the number of rounds of a temporary
market; none affects an exponent. They are always chosen in the order
in which they are introduced.

\subsection{Tools}\label{pc:tools-sub}

\paragraph{A derandomized coloring.}
The first tool chooses a coloring of indexed objects whose collision
statistics are at most their expectation under a pairwise independent
random coloring.

\begin{lemma}[Coloring by conditional expectations]\label{pc:hash}
Let polynomially many objects carry distinct binary indices of length
$\beta$, and let a list of groups of objects be given, with no
repetition inside a group. Write $l$ for the total size of the input,
counting objects, groups and memberships. Let $H$ be a power of two
of polynomial size. For a matrix $M$ over $\mathbb F_2$ with
$\log_2H$ rows and $\beta+1$ columns, color the object with index $x$
by $Mx'$, where $x'$ is $x$ with a one appended. Write $n_{gc}$ for
the number of objects of color $c$ in group $g$, and $n_0$ for the
number of objects of color zero. For given rationals
$\alpha,\gamma,\beta_0$ of polynomial height, one can compute
deterministically a matrix $M$ for which the statistic
\[
 \Sigma_1:=\sum_{g,c}n_{gc}^2
 \qquad\text{or}\qquad
 \Sigma_2:=\alpha\sum_g(n_{g0}-\gamma)^2+\beta_0n_0
\]
is at most its expectation for a uniformly random $M$. The work is
$\softO(l)$, in the sequential exact-scalar model and in bit work.
\end{lemma}

\begin{proof}
Two distinct extended indices $x',x''$ are nonzero and distinct, so
they are linearly independent over $\mathbb F_2$. For uniform $M$ the
pair $(Mx',Mx'')$ is therefore uniform on pairs of colors; the colors
are pairwise independent and uniform. We fix the entries of $M$ one at
a time, row by row, each time choosing the value of the next entry
that does not increase the conditional expectation of the statistic.
Since the conditional expectation before a choice is the average of
the two values after it, the final statistic is at most the initial
expectation. It remains to compute conditional expectations.

Suppose rows $1,\ldots,r-1$ are fixed, the first $k$ entries of row
$r$ are fixed, and the rest is uniform. For an object $x$ let its
\emph{prefix} be its first $r-1$ color bits, its \emph{parity} the
partial sum of row $r$ over the fixed columns, and its \emph{suffix}
the part $\sigma_x$ of $x'$ in the unfixed columns of row $r$. The
remaining $b:=\log_2H-r$ rows are uniform and independent of row $r$.
For distinct $x,x''$, the colors agree with conditional probability
$2^{-b}$ times the probability that the bits in row $r$ agree, if the
prefixes agree, and zero otherwise. The bits in row $r$ agree with
probability one or zero according to the parities if
$\sigma_x=\sigma_{x''}$, and with probability $1/2$ otherwise, since
then the difference of the two bits is the product of a uniform vector
with the nonzero vector $\sigma_x+\sigma_{x''}$. Similarly an object
has color zero with probability $2^{-b}$ times $\mathbf 1$[prefix zero]
times the probability of a zero bit in row $r$, which is determined by
the parity if $\sigma_x=0$ and is $1/2$ otherwise; two distinct objects
both have color zero with probability $4^{-b}$ times $\mathbf 1$[both
prefixes zero] times a factor that is $0$ or $1$ when both suffixes
vanish or are equal, $1/2$ times a parity indicator when exactly one
vanishes, and $1/4$ when they are distinct and nonzero.

Expanding the squares, both statistics are sums over single objects
and ordered pairs of distinct objects in a common group of these
probabilities. Sort the memberships by group, prefix, suffix and
parity. The number of ordered pairs with equal prefix, with equal
prefix and suffix, and with equal prefix, suffix and parity follow from
the class sizes; pairs with different suffixes are obtained by
subtraction. The same counts with the zero-prefix and zero-suffix
restrictions give $\Sigma_2$. Thus each trial value costs $\softO(l)$.
There are $\log_2H\,(\beta+1)$ entries, a polylogarithmic number. All
numbers are counts of polynomial size times powers of two of
logarithmic length, times the given rationals.
\end{proof}

\paragraph{Selection by trace powers.}
The second tool chooses a few matrices from a family whose average
approximates the family mean in operator norm. A random choice of
$O(\log p/\delta^2)$ matrices would do by a matrix Chernoff bound; we
derandomize it with an even trace moment. The idea of choosing
matchings by a deterministic potential of this kind goes back to
Li and Vaughn~\cite{LiVaughn2026}.

\begin{lemma}[Trace selection]\label{pc:trace}
Let $X_1,\ldots,X_H$ be symmetric real matrices of order $p\ge1$ with
$\sum_cX_c=0$ and $\|X_c\|_2\le2$ for all $c$. Put
$k:=\lceil\log_2(2p)\rceil$. Starting from $P_0=0$, let
$P_{t}=P_{t-1}+X_{c_t}$, where $c_t$ minimizes
$\tr(P_{t-1}^{2k-1}X_c)$ over $c$, ties broken by index. Then
$\|P_J\|_2\le4k\sqrt J$ for every $J\ge0$.
\end{lemma}

\begin{proof}
Fix a step, write $P=P_{t-1}$ and $X=X_{c_t}$, and let
$F(z)=\tr((P+zX)^{2k})$ for real $z$. Then
$F'(0)=2k\tr(P^{2k-1}X)\le 2kH^{-1}\sum_c\tr(P^{2k-1}X_c)=0$ by the
choice of $c_t$ and $\sum_cX_c=0$. Write $Y=P+zX$ and $m=2k-2$. The
second derivative is
\[
 F''(z)=2k\sum_{j=0}^{m}\tr(XY^jXY^{m-j})
       =2k\sum_{a,b}X_{ab}^2\sum_{j=0}^{m}\lambda_a^j\lambda_b^{m-j},
\]
where $\lambda_a$ are the eigenvalues of $Y$ and $X_{ab}$ the entries
of $X$ in an orthonormal eigenbasis of $Y$. The inner sum is the
divided difference of the increasing function $\lambda\mapsto
\lambda^{2k-1}$ at $\lambda_a,\lambda_b$ (its derivative if they
coincide), hence nonnegative, and $F$ is convex. By the weighted
arithmetic--geometric mean inequality the inner sum is at most
$(m+1)(|\lambda_a|^m+|\lambda_b|^m)/2$. Since each row of $X$ has
squared Euclidean norm at most $\|X\|_2^2\le4$,
\[
 F''(z)\le 2k(2k-1)\cdot4\sum_a|\lambda_a|^{2k-2}
       \le8k(2k-1)\,p^{1/k}F(z)^{1-1/k},
\]
by H\"older's inequality. If $F(1)>F(0)$, convexity gives
$F\le F(1)$ on $[0,1]$, and Taylor's formula gives
$F(1)\le F(0)+4k(2k-1)p^{1/k}F(1)^{1-1/k}$. With $A=F(0)^{1/k}$ and
$B=F(1)^{1/k}\ge A$ we have $B^k-A^k\ge(B-A)B^{k-1}$, hence
$B-A\le4k(2k-1)p^{1/k}\le16k^2$, using $p^{1/k}\le2$. The same bound
holds trivially if $F(1)\le F(0)$. After $J$ steps
$\tr(P_J^{2k})^{1/k}\le16k^2J$, and $\|P_J\|_2^2\le\tr(P_J^{2k})^{1/k}$.
\end{proof}

\paragraph{Matrix multiplication.}
Alman and Vassilevska Williams~\cite{AlmanVW2021} proved $\omega<2.37286$.
Put $\omega_0:=2.373$. Hence there are a fixed integer $b\ge2$ and a
bilinear algorithm with rational coefficients of rank less than
$b^{\omega_0}$ for multiplying $b\times b$ matrices. Applying it
recursively to blocks, after padding to a power of $b$, multiplies two
matrices of order $n$ with $O(n^{\omega_0})$ arithmetic operations. In
the sequential model the linear combinations and block rearrangements
at a node of order $n'$ take $\softO(n'^2)$ operations by sorting and
copying (Lemma~\ref{aq:tapes}), and the recursion is traversed depth first. For inputs of
polynomial height all intermediate numbers have polynomial height: the
recursion has logarithmic depth and each level applies linear
combinations with fixed rational coefficients. We use this only in the
linear-programming model; in the bit model we use cubic
multiplication.

\paragraph{Projected gradient ascent.}
The third tool is the regret bound of online gradient ascent on the
cube~\cite{Zinkevich2003}, with an explicit rounding to a grid.

\begin{lemma}[Projected ascent with rounding]\label{pc:ascent}
Let $\delta>0$, let $g\ge0$ with $g=0$ or $1/g\in\Z$, and let
$\mathcal R_g$ round each coordinate to a nearest multiple of $g$
(the identity if $g=0$). Let $v_1\in[-1,1]^N$ lie on the grid, and
let $a_1,a_2,\ldots\in\R^N$ be chosen adaptively, $a_j$ depending on
$v_1,\ldots,v_j$, with $\|a_j\|_2\le\Lambda_a$. Put
$v_{j+1}:=\mathcal R_g(\clip_{[-1,1]^N}(v_j+\delta a_j))$. Then for
every $f\in[-1,1]^N$ and $L_a\ge1$,
\[
 \sum_{j=1}^{L_a}a_j^\top(f-v_j)\le
 \frac{\|f-v_1\|_2^2}{2\delta}+\frac{\delta L_a\Lambda_a^2}{2}
 +\frac{3L_aNg}{2\delta}.
\]
\end{lemma}

\begin{proof}
Clipping to the cube does not increase the distance to $f$. Rounding a
coordinate $w\in[-1,1]$ to $v$ with $|v-w|\le g/2$ keeps it in
$[-1,1]$, and $(v-f_i)^2-(w-f_i)^2=(v-w)^2+2(v-w)(w-f_i)\le
g^2/4+2g\le3g$ for $g\le1$. Hence
\[
 \|v_{j+1}-f\|_2^2\le\|v_j+\delta a_j-f\|_2^2+3Ng
 =\|v_j-f\|_2^2-2\delta a_j^\top(f-v_j)+\delta^2\|a_j\|_2^2+3Ng .
\]
Summing over $j$ and dividing by $2\delta$ gives the claim.
\end{proof}

\paragraph{Multiplicative weights.}
The last tool is the standard regret bound for a learner that is
priced in every round.

\begin{lemma}[Regret of a priced learner]\label{pc:mw}
Let $\mathcal B$ be a finite set, $0<\lambda\le1/2$ and $\varepsilon_1\ge0$.
Start with unit weights on $\mathcal B$. In rounds $k=1,\ldots,J$ let
$g^{(k)}:\mathcal B\to[-1,1]$ be functions whose mean under the
normalized current weights is at most $\varepsilon_1$, and multiply
the weight of $b$ by $1+\lambda g^{(k)}_b$. Then for every $b$,
\[
 \frac1J\sum_{k=1}^Jg^{(k)}_b\le
 \frac{\log|\mathcal B|}{\lambda J}+\lambda+\varepsilon_1 .
\]
\end{lemma}

\begin{proof}
Each round multiplies the total weight by at most $1+\lambda\varepsilon_1$,
so the final total is at most $|\mathcal B|e^{\lambda\varepsilon_1J}$.
The final weight of $b$ is at least
$\exp\sum_k(\lambda g^{(k)}_b-\lambda^2)$, by $\log(1+x)\ge x-x^2$ for
$|x|\le1/2$. Comparing the two and dividing by $\lambda J$ proves the
bound.
\end{proof}

\subsection{Simultaneous sparsification of winner games}\label{pc:sparse-sub}

The pricing weights of a winner class are spread over
$\softO(N^{q+1})$ descriptors and all their guesses. Quantile samples
(Lemma~\ref{pc:samples}) and group partitions (Lemma~\ref{pc:labels})
reduce them to a weighted list of $O(N^q)$ distinct \emph{games}, and
Lemma~\ref{pc:sparsify} reduces such a list further. The reduction must hold for every test price and
every feedback simultaneously, because the price is computed from the
reduced list and the feedback is revealed afterwards.

\begin{definition}[Winner games and lists]\label{pc:game}
A \emph{winner game} of arity $q$ consists of a slot tuple
$(s_1,\ldots,s_q)$, with $s_0:=\bot$, and a rational skew-symmetric
matrix $(A_{ij})_{0\le i,j\le q}$. Its comparisons, the beating
relation at $(y,f)$, and its payoff $G(y,f)$ are defined by
Definitions~\ref{ex:descriptor} and~\ref{ex:winner-gain} with this
matrix. A \emph{list} is a finite family of games with nonnegative
weights of total one; its \emph{mean gain} at $(y,f)$ is the weighted
mean of the payoffs. For a position pair $i>j$ and slots $a,b$, the
\emph{group} $(i,j,a,b)$ of the list consists of its games with
$s_i=a$ and $s_j=b$. The \emph{affine comparisons} of the list are the
distinct functions $y\mapsto A_{ij}-(\mathbf e_{s_i}-\mathbf e_{s_j})^\top y$,
counted up to sign.
\end{definition}

At a probe, every expert of a winner class is a winner game: its
matrix is the comparison matrix of Definition~\ref{ex:descriptor} at
the current historical price. A list approximates the normalized
pricing weights when the two mean gains are close for every $(y,f)$.

For the sparsification we write the payoff as a sum of products. A
\emph{labelling} of a list assigns to every entry $A_{ij}$, $i>j$, of
every game a label; unless said otherwise the label is the value
$A_{ij}$ itself. A \emph{star rule} $\beta$ assigns to each game, each
ordered pair of distinct positions $i,j$, and each pair $(y,f)$ a
number $\beta_{ij}\in[0,1]$ that depends on the game only through its
group for $\{i,j\}$ and the label of the entry on $\{i,j\}$. Its
\emph{star sum} is
\begin{equation}\label{pc:star-sum}
 \Phi_\beta(y,f):=\sum_{i=0}^q(1+f_{s_i})\prod_{j\ne i}\beta_{ij}(y,f)
 \in[0,2(q+1)] .
\end{equation}
For the indicators $\beta_{ij}=\mathbf 1_{\{i\text{ beats }j\}}$ this is
$1+G(y,f)$ by~\eqref{ex:winner-payoff}. Other star rules are used in
Section~\ref{pc:fpw-sub}.

\begin{lemma}[Group partitions]\label{pc:labels}
Let $\xi'\in(0,1]$ be rational and $d':=\lceil1/\xi'\rceil$. Given a
weighted list of games of arity $q$, one can partition the real line,
separately for every group, into at most $2d'-1$ intervals, called the
\emph{labels} of the group, with the following properties. Each label
is either a singleton $\{Q\}$, where $Q$ is an entry of the group, or
an open interval, possibly unbounded, whose entries carry at most
$\xi'$ times the mass of the group.
\begin{enumerate}[label=(\alph*)]
\item Assign to every group a real threshold. A label \emph{straddles}
its threshold if its points do not all have the same sign relative to
it. Then at most one label of each group straddles, and the total
weight of the games having, on some axis, an entry in a straddling
label is at most $\binom{q+1}2\xi'$.
\item Replace every entry lying in an open label by the least entry of
the group in that label, and complete by skew symmetry. Then every
group has at most $2d'-1$ distinct values of each entry, the list has
$O(N^2)$ affine comparisons, and the mean gain changes by at most
$2\binom{q+1}2\xi'$ at every $(y,f)$.
\end{enumerate}
The work is that of sorting the entries of each group with their
weights.
\end{lemma}

\begin{proof}
Fix a position pair $i>j$ and a group of mass $m_g$. Sort its entries
$A_{ij}$ with their weights. For $1\le l<d'$ let $Q_l$ be the least
entry whose cumulative mass reaches $lm_g/d'$. The labels are the
distinct singletons $\{Q_l\}$ and the nonempty open intervals between
consecutive distinct values $Q_l$, including the two unbounded ones.
The entries strictly between $Q_l$ and $Q_{l+1}$ have mass less than
$(l+1)m_g/d'-lm_g/d'$, and the two unbounded intervals carry at most
$m_g/d'\le\xi'm_g$ each. A singleton never straddles, and an open
interval straddles only if it contains the threshold in its interior,
so at most one label of a group straddles. Summing its mass over the
groups of a position pair gives at most $\xi'$ times the total weight,
and summing over the $\binom{q+1}2$ position pairs proves (a).

For (b), fix $(y,f)$. In the group $(i,j,a,b)$ the comparison at
$y+\exshift f$ is the sign of $A_{ij}-\theta$ with the common threshold
$\theta=(\mathbf e_a-\mathbf e_b)^\top(y+\exshift f)$. If no label
containing an entry of a game straddles its threshold, the replacement
keeps every comparison sign of that game, hence its beating relation
and its payoff. The other games change their payoff by at most two,
and their weight is bounded by (a). The number of values per group is
at most $(d'-1)+d'$. An affine comparison is determined by the two
slots and the value, giving $O(N^2)$ of them.
\end{proof}

The lists that pricing starts from are built from the block
representation of Section~\ref{hs:queries}, where fresh cells and
fresh boxes are defined; the history directions of the axes are defined
in Section~\ref{hs:records-sec}. Inside a block the pricing
weights are the virtual weights; on every fresh box of a descriptor
they are a common multiplier times the entry measure restricted to the
box, a product over the axes of entry measures restricted to fresh
cells (Lemma~\ref{hs:block-rep}). For an integer $k_{\rm qu}\ge1$ and a
fresh cell of mass $m>0$, the \emph{quantile list} of the cell consists
of the least integers $z$ whose entry mass up to $z$ within the cell
reaches $(l-\frac12)m/k_{\rm qu}$, for $1\le l\le k_{\rm qu}$.

\begin{lemma}[Quantile samples]\label{pc:samples}
Let $k_{\rm qu}\ge1$. For every descriptor $\desc$ and every fresh box
$F$ of positive mass, form the $k_{\rm qu}^{\binom{q+1}2}$ experts
$(\desc,z)$ whose coordinate on each axis runs through the quantile
list of the cell of $F$ on that axis, each with weight equal to the
multiplier of $F$ times the mass of $F$ divided by
$k_{\rm qu}^{\binom{q+1}2}$. Let $F'$ be a function on the experts of
the class with $|F'|\le1$ such that, for every descriptor, $F'$ is
determined by a partition of each of its axes into at most $C$
intervals. Then the normalized means of $F'$ under the virtual weights
and under these samples differ by at most $\binom{q+1}2C/k_{\rm qu}$.
\end{lemma}

\begin{proof}
On a box both measures are products over the axes, with the same total
mass. Fix an axis and a cell of mass $m$ with entry distribution
function $\Psi$ within the cell. The quantile $z_l$ satisfies $z_l\le x$
exactly when $\Psi(x)\ge(l-\frac12)m/k_{\rm qu}$, so the fraction of the
list at most $x$ is within $1/(2k_{\rm qu})$ of $\Psi(x)/m$, for every
integer $x$. The probability of an integer interval $[\alpha,\beta]$ is
a difference of the values at $\beta$ and $\alpha-1$, so it changes by
at most $1/k_{\rm qu}$, and the law of the interval containing the
coordinate changes in $\ell_1$ by at most $C/k_{\rm qu}$. Replacing the
axes one at a time, the joint law of the intervals changes by at most
$\binom{q+1}2C/k_{\rm qu}$ in $\ell_1$ on every box, and $F'$ is a function
of these intervals with absolute value at most one.
\end{proof}

Next we split each product in~\eqref{pc:star-sum} into two halves.
For a central position $i$, the factors $\beta_{ij}$ for the other
positions $j$ are divided between a left and a right side. A
\emph{vertex} records the slots and entry values on its side, and the
product over that side is a function of the vertex. We call a family
of bipartite multigraphs on a common set of edges \emph{blocked with
parameters $(s_0,D)$} if the vertex set of each family is partitioned
into blocks of at most $s_0$ vertices, every edge joins two vertices of
one block, and every vertex has degree at most $D$ in its family.

\begin{lemma}[Simultaneous selection]\label{pc:select}
Fix constants $m\ge1$, $C_p\ge1$ and $\varepsilon_2>0$. Let $\Omega$
be a multiset of $L_{\rm o}$ edges forming $m$ bipartite families, blocked with
parameters $(s_0,D)$, with $p$ vertices in total and $pD\le C_pL_{\rm o}$.
One can compute a multiset $\Omega'\subseteq\Omega$ with
$|\Omega'|=O(p\log^2(2p))$ and a probability vector $w'$ on it such
that, for each family $\phi$ and all functions $u,v$ on its left and
right vertices with $|u|\le2$ and $|v|\le1$,
\[
 \Bigl|\sum_{\omega\in\Omega'}w'_\omega\,u(\ell_\phi(\omega))v(r_\phi(\omega))
 -\frac1{L_{\rm o}}\sum_{\omega\in\Omega}u(\ell_\phi(\omega))v(r_\phi(\omega))\Bigr|
 \le\varepsilon_2 ,
\]
where $\ell_\phi(\omega)$ and $r_\phi(\omega)$ are the endpoints of
$\omega$ in family $\phi$. Let $\mathsf M(s_0)$ be the cost of
multiplying two matrices of order $s_0$ with entries of polylogarithmic
length, and $n_{\rm bl}$ the number of blocks. The work is
$\softO(L_{\rm o}+n_{\rm bl}\mathsf M(s_0)+n_{\rm bl}s_0^2)$, both in the
sequential exact-scalar model and in bit work.
\end{lemma}

\begin{proof}
Let $H$ be the power of two with $D\le H<2D$, and let $D_0$ be a large
constant chosen below. Apply Lemma~\ref{pc:hash} to the objects
$\Omega$, indexed by position in a fixed order, with one group for each
vertex of each family, consisting of its incident edges, and the
statistic $\Sigma_1$. A vertex of degree $d_v\le D\le H$ contributes
expectation $d_v+d_v(d_v-1)/H\le2d_v$, so the computed coloring has
$\Sigma_1\le4mL_{\rm o}$. Delete every edge that, in some family, is incident
to a vertex with more than $D_0$ incident edges of its own color. The
number of deleted edges is at most $\Sigma_1/D_0\le4mL_{\rm o}/D_0$. Let
$\Omega_1$ be the survivors and $L_{\rm s}=|\Omega_1|$.

For a color $c$ let $B_c$ be the symmetric matrix of order $p$ that is
the direct sum, over all blocks of all families, of
$\left(\begin{smallmatrix}0&M\\M^\top&0\end{smallmatrix}\right)$, where
$M$ counts the surviving edges of color $c$ between left and right
vertices of the block. Every row of $B_c$ has sum at most $D_0$, so
$\|B_c\|_2\le D_0$. Let $\bar B=H^{-1}\sum_cB_c$ and
$X_c=(B_c-\bar B)/D_0$. Then $\sum_cX_c=0$ and $\|X_c\|_2\le2$. Run
Lemma~\ref{pc:trace} for
$J=\lceil(256C_pkD_0m/\varepsilon_2)^2\rceil$ steps, with
$k=\lceil\log_2(2p)\rceil$, and let $c_1,\ldots,c_J$ be the chosen
colors. Then $\|J^{-1}\sum_tB_{c_t}-\bar B\|_2\le4kD_0/\sqrt J$.
Let $\Omega'$ be the union of the color classes $c_t$, an edge
counted once for each $t$, and give each occurrence the weight
$H/(JL_{\rm s})$. In each family a color class has at most $D_0$ edges at
every vertex, so $|\Omega'|\le JD_0p$.

Fix a family and functions $u,v$, extended by zero to all vertices.
Since every surviving edge has exactly one color, the survivors give
\[
 \frac1{L_{\rm s}}\sum_{\omega\in\Omega_1}u(\ell_\phi(\omega))v(r_\phi(\omega))
 =\frac H{L_{\rm s}}u^\top\bar Bv,
\]
while the weighted selection gives $(H/(JL_{\rm s}))\sum_tu^\top B_{c_t}v$. Since
$\|u\|_2\le2\sqrt p$ and $\|v\|_2\le\sqrt p$, their difference is at most
\[
 \frac H{L_{\rm s}}\|u\|_2\|v\|_2\frac{4kD_0}{\sqrt J}\le\frac{8pHkD_0}{L_{\rm s}\sqrt J}.
\] Taking
$u=v=1$ on one family shows that the total weight $m'$ of the selection
satisfies $|m'-1|\le4pHkD_0/(L_{\rm s}\sqrt J)$. Let $w'$ be the normalized
weights. Since $pH\le2C_pL_{\rm o}$ and $L_{\rm s}\ge L_{\rm o}/2$ for $D_0\ge8m$, these
errors are at most $\varepsilon_2/(8m)$ by the choice of $J$, and
normalization adds at most $2|m'-1|/m'\le\varepsilon_2/(2m)$. Deletion
changes the normalized sum by at most $2\cdot2\cdot4m/D_0$. Choosing $D_0\ge64m/\varepsilon_2$
gives the total bound $\varepsilon_2$.

For the work, the coloring costs $\softO(L_{\rm o})$. In a selection step the
matrix $P=\sum_tX_{c_t}$ is block diagonal with the blocks above; we
compute $P^{2k-1}$ block by block with $O(\log p)$ products, and then
$\tr(P^{2k-1}B_c)$ for all colors at once by adding the entries of
$P^{2k-1}$ over the edges of each color; the term with $\bar B$ is
common to all colors. All entries of $HD_0P$ are integers of absolute
value $O(HD_0J)$, so the powers have polylogarithmic length. Updating
$P$ costs $O(n_{\rm bl}s_0^2+pD_0)$. There are $J=O(\log^2(2p))$
steps.
\end{proof}

\begin{lemma}[Simultaneous sparsification]\label{pc:sparsify}
Fix $q\ge3$, a label bound $k_{\rm lab}$ and a rational
$\varepsilon_2>0$. Let a list of $O(N^q)$ games of arity $q$ be given,
with a labelling that uses at most $k_{\rm lab}$ labels in every group. Put $c_q:=\max(1,q-4)$. One can compute a sublist with new
weights such that, for every star rule $\beta$ and every pair
$(y,f)$ with $f\in[-1,1]^N$, the weighted means of $\Phi_\beta(y,f)$ differ by at
most $\varepsilon_2$; in particular the mean gains differ by at most
$\varepsilon_2$ at every $(y,f)$. The selected games are games of the
given list, with their own entries.
\begin{enumerate}[label=(\alph*)]
\item In the sequential exact-scalar model the sublist has
$\softO(N^{2+c_q})$ games and the work is
$\softO(N^{c_q+2\omega_0}+N^q)\subseteq\softO(N^{5+c_q})$.
\item In bit work the sublist has $\softO(N^{q-1})$ games and the work
is $\softO(N^{q+1})$.
\end{enumerate}
Both constructions use only the groups and the label indices of the
entries, and preserve polynomial heights.
\end{lemma}

\begin{proof}
Let $\Pi$ be the number of distinct games; $\Pi=O(N^q)$. Replace the
weights by $L_{\rm o}:=C_1N^q$ equal occurrences: give each game the floor of
$L_{\rm o}$ times its weight and distribute the remaining occurrences to
distinct games in a fixed order. The $\ell_1$ error is at most
$\Pi/L_{\rm o}$, and since $\Phi_\beta\le2(q+1)$ the means change by at most
$2(q+1)\Pi/L_{\rm o}\le\varepsilon_2/2$ for a suitable constant $C_1$.

\emph{Families.} For every position $i\in\{0,\ldots,q\}$ form one
family, in which each occurrence is an edge. Suppose first $i\ge1$.
Put $\sigma_1:=\lceil(q-1)/2\rceil$ and $\sigma_2:=\lfloor(q-1)/2\rfloor$,
and split the positions other than $0$ and $i$ into a left set of
$\sigma_1$ positions and a right set of $\sigma_2$ positions, in a
fixed way. The left endpoint of an occurrence records the central
slot $s_i$, the slots at the left positions, and the labels of
the entries $A_{ij}$ for $j$ on the left and for $j=0$; the right
endpoint records $s_i$ and the corresponding data for the right
positions. Then the $i$th summand of~\eqref{pc:star-sum} is
$u(\ell)v(r)$ with
\[
 u=(1+f_{s_i})\beta_{i0}\prod_{j\text{ left}}\beta_{ij}\in[0,2],
 \qquad v=\prod_{j\text{ right}}\beta_{ij}\in[0,1],
\]
functions of the endpoints and of $(y,f)$. For $i=0$ split the
positions $1,\ldots,q$ into sets of sizes $\tau_1:=\lceil q/2\rceil$ and
$\tau_2:=\lfloor q/2\rfloor$ and record slots and the labels of
their entries with position $0$. For a fixed central slot there are
$O(N^{\sigma_1})$ left and $O(N^{\sigma_2})$ right vertex labels, and
for $i=0$ there are $O(N^{\tau_1})$ and $O(N^{\tau_2})$.

\emph{Blocks.} Fix a group size $G$ and a degree bound $D$. On each
side and for each central slot, partition the vertex labels into parts
of at most $G$, and make one block for each pair of a left part and a
right part, with its own copies of their vertices. Let $n_0$ be the
number of these blocks. Divide the edges of each block into chunks of
at most $GD$ edges, each chunk with its own copies of the incident
vertices, and within a chunk replace a vertex of degree $d_v$ by
$\lceil d_v/D\rceil$ copies, distributing its edges in consecutive
groups of at most $D$. The chunks are the final blocks. There are at
most $n_{\rm bl}\le n_0+(q+1)L_{\rm o}/(GD)$ of them; each has at most $G$
vertex labels and at most $GD/D=G$ extra copies per side, hence order
at most $s_0=4G$, and every degree is at most $D$. Thus
$p\le4G(n_0+(q+1)L_{\rm o}/(GD))$ and $pD\le4GDn_0+4(q+1)L_{\rm o}$. Copies inherit
the vertex functions, so the summand of every occurrence is unchanged.
Every step is a sort.

\emph{Parameters.} For (a) take $G=N^2$ and $D=N^{q-2-c_q}$; note
$q-2-c_q=\min(q-3,2)\ge0$. Then
\[
 n_0=O\bigl(N^{1+(\sigma_1-2)_++(\sigma_2-2)_+}+N^{(\tau_1-2)_++(\tau_2-2)_+}\bigr)
   =O(N^{c_q}).
\]
Indeed, for $q\ge5$ both pairs $\sigma$ and $\tau$ have entries at least
two and the exponents are $1+(q-1)-4$ and $q-4$; for $q=4$ they are
$1$ and $0$, and for $q=3$ they are $1$ and $0$. Hence
$GDn_0=O(N^q)$, $p=O(N^{2+c_q})$, and Lemma~\ref{pc:select} applies with
$m=q+1$ and accuracy $\varepsilon_2/(2(q+1))$. The block products cost
$\softO(N^{c_q}\cdot N^{2\omega_0})$ by the fast multiplication above,
and $n_{\rm bl}s_0^2=O(N^{c_q+4})$. Since $2\omega_0<5$ and $c_q\ge q-4$,
the work is in $\softO(N^{5+c_q})$. For (b) take $G=D=N$. Then
$n_0=O(N\cdot N^{\sigma_1-1}N^{\sigma_2-1}+N^{\tau_1-1}N^{\tau_2-1})
=O(N^{q-2})$, since all four numbers are at least one, so $GDn_0=O(N^q)$,
$p=O(N^{q-1})$, and cubic multiplication gives
$\softO(N^{q-2}\cdot N^3)$ bit work.

By Lemma~\ref{pc:select}, for every family and all vertex functions
the selected weighted sum is within $\varepsilon_2/(2(q+1))$ of the
uniform mean. Summing over the $q+1$ families gives the bound for
$\Phi_\beta$. For the mean gains take the indicator rule and subtract
one from both normalized means.
\end{proof}

The output of Lemma~\ref{pc:sparsify} is a list of games of the input
list. For the linear-programming winner types it inherits the
$O(N^2)$ affine comparisons of Lemma~\ref{pc:labels}.

\subsection{Winner types for fixed points}\label{pc:fpw-sub}

For fixed points we price winner lists directly in the bit model. The
scaling method used for linear programming
(Section~\ref{pc:scale-sub}), which solves regularized matrix games
on successive scales by a cutting-plane method, would be too expensive
there, since these solves manipulate numbers with many bits. We use instead a gain that is slightly larger than the winner
payoff on some experts, chosen so that the market only has to be priced
on \emph{additive} games. A list of additive games has a convex potential,
and we minimize it exactly by a balanced assignment computed by cost
scaling. In this subsection $N=d$, all bit lengths are counted in bit
operations, and $\kappa_{\rm g}:=2k_0$ is the denominator of the posting
grid of Lemma~\ref{ex:posting}.

An \emph{additive record} of arity $q$ consists of a slot tuple
$(s_1,\ldots,s_q)$ and bids $b_1,\ldots,b_q\in\kappa_{\rm g}^{-1}\Z$,
with $s_0=\bot$ and $b_0=0$. It is the winner game with entries
$A_{ij}=b_i-b_j$. At $(y,f)$ its options are totally preordered by the
utilities $b_i-\mathbf e_{s_i}^\top(y+\exshift f)$, so with the priority
$i<j$ it always has a winner, and its payoff is $f_{s_i}$ for that
winner $i$.

\begin{lemma}[Balanced assignments]\label{pc:assign}
Let a list of $K'\ge N$ additive records of arity at most a fixed $q$
be given, with bids of binary length at most $B'$. One can compute
$y\in\Q^N$, with coordinates of binary length $\softO(B')$, such that
the mean payoff of the records at $(y,f)$ is at most zero for every
$f\in[-1,1]^N$. The cost is $\softO(K'(NB'+B'^2))$ bit operations.
\end{lemma}

\begin{proof}
Write $a_{ei}$ for the slot of option $i$ of record $e$, with
$a_{e0}=\bot$. It suffices to compute a minimizer $y$ of the convex
function
\[
 F(y):=\sum_e\max_{0\le i\le q}\bigl(b_{ei}-\mathbf e_{a_{ei}}^\top y\bigr).
\]
Indeed, fix $f$ and let $i_e$ be the winner of record $e$ at $(y,f)$.
Substituting the options $i_e$ in the maximum at $y$ and at
$y+\exshift f$ gives
\[
 F(y)\le F(y+\exshift f)=\sum_e\bigl(b_{ei_e}-\mathbf e_{a_{ei_e}}^\top
 (y+\exshift f)\bigr)\le F(y)-\exshift\sum_ef_{a_{ei_e}},
\]
and the last sum is the total payoff.

\emph{Reduction to a balanced assignment.} There are $d_{\rm h}:=2N+1$
\emph{hubs}: the signed slots and $\bot$, where the opposite of slot
$s=(i,\sigma)$ is $-s=(i,-\sigma)$ and $-\bot=\bot$. Let
$C_{ei}:=(d_{\rm h}+1)\kappa_{\rm g}b_{ei}$, a multiple of
$d_{\rm h}+1$, and use hub prices $P\in\R^{d_{\rm h}}$ that are a priori
unrelated. Every record has a \emph{left bidder}, who chooses an option
$i$ at hub $a_{ei}$ with score $C_{ei}-P_{a_{ei}}$, and a \emph{right
bidder}, who chooses an option $i$ at hub $-a_{ei}$ with score
$C_{ei}+P_{-a_{ei}}$. The \emph{excess} of a hub is the number of left
bidders choosing it minus the number of right bidders choosing it, and an
assignment is \emph{balanced} if every excess is zero. Let $\Phi(P)$ be
the sum of the maximal scores of all bidders. If a balanced assignment
consists of maximizing choices at $P$, then $P$ minimizes $\Phi$: by
balance the sum of the chosen scores is $\sum C$ at every price, and it
is at most $\Phi$. The reflection $P'_u:=-P_{-u}$ exchanges the scores of
the two bidders of every record, so $\Phi(P')=\Phi(P)$, and by convexity
$\bar P:=(P+P')/2$ is a minimizer as well. It is antisymmetric and
vanishes at $\bot$, so $\bar P_{s}=(d_{\rm h}+1)\kappa_{\rm g}\mathbf e_s^\top y$
for a unique $y$, and on such prices $\Phi=2(d_{\rm h}+1)\kappa_{\rm g}F(y)$.
Every antisymmetric price has this form, so $y$ minimizes $F$. It remains
to compute a balanced assignment of maximizing choices.

\emph{Switches.} For a fixed assignment, a left bidder at hub $u$ can
switch to an option at hub $v$, and a right bidder at hub $v$ can switch
to an option at hub $u$; both moves transfer one unit of excess from $u$
to $v$, and we call them \emph{arcs} $u\to v$. The loss of score of an
arc is its \emph{reduced cost}
$C_{\rm chosen}-C_{\rm new}+P_v-P_u$. The prices and the assignment are
\emph{accurate} if every reduced cost is at least $-1$, that is, every
bidder is within one of its best score.

\emph{Scaling.} We build the rewards bit by bit in $\softO(B')$ steps.
Initially all rewards and prices are zero and every bidder chooses
$\bot$, which is balanced and accurate. A step doubles every reward and
adds a digit in $\{-1,0,1\}$ from a signed binary expansion, and sets
the base prices $P^0$ to twice the old prices. Every reduced cost of the
old assignment at the new rewards and $P^0$ is at least $-4$. The step
gives every bidder a best option at $P^0$, sets $P=P^0$, and repeats the
following until no hub has positive excess: take a hub $u$ of positive
excess; if some arc leaving $u$ has negative reduced cost, perform it,
and otherwise increase $P_u$ by one. An increase lowers only the costs
of arcs leaving $u$, which were nonnegative, so accuracy is kept. A
performed arc has integral negative cost, so it raises the bidder's
score by at least one to its best score. A switch leaves its tail with
nonnegative excess, so hubs of negative excess are never created and
never increased.

Write $h_u:=P_u-P^0_u\ge0$. We claim $h_u\le5d_{\rm h}$ throughout. For
each bidder whose choice differs from its choice in the old balanced
assignment, consider the arc that returns it to the old choice. At every
hub, the number of these arcs leaving minus the number entering equals
the current excess. Hence from a hub of positive excess some hub of
negative excess is reachable by these arcs, since otherwise the
reachable set would have positive total excess and no leaving arc. Such
an arc reverses a move from the old choice, so its reduced cost at $P^0$
is at most $4$, and at $P$ it is at least $-1$; along an arc $u\to v$
this gives $h_u\le h_v+5$. A simple path ends at a hub with $h=0$, which
proves the claim for hubs of positive excess, and only these are ever
increased. Consequently there are $O(d_{\rm h}^2)$ increases per step.
A bidder's score is at most its initial best score plus $5d_{\rm h}$,
every switch raises it by one, and increases lower it by at most
$5d_{\rm h}(q+1)$ in total; so every bidder switches $O(d_{\rm h})$ times,
and the step terminates with a balanced and accurate assignment.

\emph{Work within a step.} The score of every option changes by at most
$5d_{\rm h}$ during the step, and a bidder is always within one of its
best score. An option whose score at $P^0$ is more than $20d_{\rm h}$
below the best score of its bidder is therefore never chosen and never
the target of a performed arc, and we discard it. The remaining gaps
and price changes have $O(\log(2d_{\rm h}))$ bits. Computing the gaps
costs $\softO(K'B')$ per step. Each hub keeps a list of the arcs leaving
it, and a list of arcs still to be tested. The test list is reset to all
leaving arcs at an increase of the hub, and new arcs are added as they
are created. A tested arc of nonnegative cost is dropped, since without
an increase at its tail its cost cannot decrease. The number of arcs
over all hubs is $O(K')$, every hub is reset $O(d_{\rm h})$ times, and
every switch changes $O(q)$ arcs. Hence a step costs
$\softO(d_{\rm h}K'+K'B'+d_{\rm h}B')$, using a queue of the hubs with
positive excess and computing the long base prices once.

\emph{Exact support.} At the final rewards every reduced cost is an
integer and the sum of the reduced costs around a directed cycle is a
sum of differences of rewards, a multiple of $d_{\rm h}+1$. It is at least
$-d_{\rm h}$ by accuracy, hence nonnegative. Let $D_u$ be the shortest
distance to $u$ from an added source with zero arcs to every hub; then
$-d_{\rm h}\le D_u\le0$, and arcs of cost more than $2d_{\rm h}$ lie on
no shortest path. Bellman--Ford with $d_{\rm h}$ passes costs
$\softO(d_{\rm h}K'+K'B')$. The prices $P_u-D_u$ make every reduced cost
nonnegative, so every bidder chooses a best option, and symmetrization
gives $y$. Summing over the $\softO(B')$ steps, and using $d_{\rm h}=O(N)$,
gives the bound. The prices have $\softO(B')$ bits by the doubling rule
and the bound on $h_u$.
\end{proof}

The scaling scheme is the cost scaling method of Goldberg and
Tarjan~\cite{GoldbergTarjan1990}. The work is linear in the number of
records because $h_u$ is bounded by the number of hubs.

We now describe the gain and the list. Fix a winner class of arity
$q\in\{2,\ldots,6\}$ at a fixed-point probe, and constants $\xi'\in(0,1]$,
$k_{\rm qu}$, $C_{\rm oc}$ and $C$ to be chosen. Let $a=\binom{q+1}2$.

\emph{Samples.} Form the quantile samples of Lemma~\ref{pc:samples},
with the multipliers and with relative approximations of the masses to
accuracy $(d+L+2)^{-C}$ (Lemma~\ref{hs:fp-winner}). Round every sample
weight down to a multiple of $2^E/\lceil n_{\rm samp}/\xi'\rceil$, where
$n_{\rm samp}$ is the number of samples and $2^E$ is the largest weight up
to a factor of two. Sort the entries of all samples in each history
direction and replace them by short ranks.

\emph{Labels and types.} Apply Lemma~\ref{pc:labels} to the samples with
parameter $\xi'$. The labels are intervals on the axis of entries; on a
ground axis of a descriptor with historical price $h$ they pull back to
intervals of guesses by subtracting $h$. Every expert $e$ has, on each
axis, the label containing its entry. Its \emph{type} is its slot tuple
together with these labels. There are at most $C_{\rm ty}N^q$ types, with
$C_{\rm ty}=2^q(2d')^a$.

\emph{Records.} For every type, choose an additive record whose
differences $b_i-b_j$ lie in the labels of the type, if one exists, and
call the type \emph{feasible}. Multiplying by $\kappa_{\rm g}$, the
labels become integer difference constraints on $q+1$ unknowns, which
are feasible exactly when the constraint graph has no negative cycle;
then shortest distances from an added source, shifted so that option $0$
gets zero, give the record. For an infeasible type take the record with
all bids zero.

\begin{definition}[Fixed-point winner gain]\label{pc:fp-gain}
Let $e$ be an expert of type $T$ with record $r_T$, and let $(y,f)$ be
given. If $T$ is feasible and some label of $T$ straddles the key
$(\mathbf e_{s_i}-\mathbf e_{s_j})^\top(y+\exshift f)$ of its axis, put
$g_e(y,f):=1$. Otherwise put $g_e(y,f):=G_{r_T}(y,f)$, the payoff of the
record.
\end{definition}

\begin{lemma}[The fixed-point winner gain]\label{pc:records}
The gain of Definition~\ref{pc:fp-gain} is a gain rule of winner type
(Definition~\ref{ex:winner-gain}): it takes values in $[-1,1]$ and
$g_e\ge G_e$ for every additive expert $e$. For fixed $(y,f)$ it is a
function of the type, and it is determined by the cut family consisting
of the endpoints of the labels, at most $4d'$ cuts per axis.
\end{lemma}

\begin{proof}
The values lie in $[-1,1]$, since record payoffs do. An additive expert
has entries $A_{ij}=u_i-u_j$ with $u_0=0$ and $u_i\in\kappa_{\rm g}^{-1}\Z$,
since guesses are integers and historical prices are grid points; so
its type is feasible. If some label straddles its key, the gain is $1\ge
G_e$. Otherwise each entry of $e$ and the corresponding difference of
the record lie in the same label, which does not straddle the key, so
they have the same sign relative to it; the beating relations at
$y+\exshift f$ coincide and $G_e=G_{r_T}=g_e$. The type, and with it the
gain, is constant on products of the gaps between consecutive label
endpoints. A label has at most two endpoints, and an endpoint $Q$ of a
singleton or open interval is separated from its neighbours by the cuts
$\lceil Q-h\rceil-1$ and $\lfloor Q-h\rfloor$ of Lemma~\ref{ex:keys}(a).
\end{proof}

\begin{lemma}[Fixed-point winner types]\label{pc:fp-winner}
Consider a fixed-point probe of a winner class of arity
$q\in\{2,\ldots,6\}$, with the gain of Definition~\ref{pc:fp-gain}, and suppose the block
representation is given as in Lemma~\ref{hs:fp-winner}. One can compute
a test price $y$ satisfying~\eqref{ex:contract} on the pricing weights,
with $\softO(L)$ bits per coordinate, in
\[
 \softO\bigl(d^{q+1}+d^{q-1}L^2\bigr)\quad(3\le q\le6),\qquad
 \softO\bigl(d^3L+d^2L^2\bigr)\quad(q=2)
\]
bit operations, together with the stored data of the gain: the label
endpoints and the table of record payoffs at the realized feedback,
computed in $\softO(d^qL)$ bit operations. The gain at the realized
feedback is determined by $O(1)$ cuts per axis.
\end{lemma}

\begin{proof}
\emph{Accuracy.} At fixed $(y,f)$ the gain is a function of the type,
that is, of the labels on the $a$ axes, each from a partition into at
most $C_3:=2d'-1$ intervals. By Lemma~\ref{pc:samples} the law of the
types under the samples is within $aC_3/k_{\rm qu}$ in $\ell_1$ of their law
under the pricing weights, for these data-dependent partitions as for
any others. Approximating the masses and rounding the weights down loses
a fraction at most $2a\xi'$ of the total weight once $C$ is large
enough, which
changes normalized means of functions in $[-1,1]$ by at most $4a\xi'$.
Coalesce the samples by type and replace them by $C_{\rm oc}N^q$ equally
weighted occurrences, flooring the scaled weights and distributing the
remaining occurrences one per type in a fixed order. This changes the
normalized law in $\ell_1$ by at most $C_{\rm ty}/C_{\rm oc}$. Let $\mathcal L$ be the
resulting uniform list of occurrences of types, each carrying its record
and its labels.

For fixed $(y,f)$, call an occurrence \emph{ambiguous} if some label of
its type straddles the key of its axis. By Lemma~\ref{pc:labels}(a),
applied before coalescing, and the rounding, the ambiguous fraction of
$\mathcal L$ is at most $\alpha_{\rm a}:=a(\xi'+C_{\rm ty}/C_{\rm oc})$. On $\mathcal L$, the
gain is at most the record payoff plus two on ambiguous occurrences.
So far, for all $(y,f)$,
\begin{equation}\label{pc:fp-budget}
 \text{mean gain of the pricing weights}\le
 \text{mean record payoff on }\mathcal L+2\alpha_{\rm a}
 +\frac{aC_3}{k_{\rm qu}}+4a\xi'+\frac{C_{\rm ty}}{C_{\rm oc}}.
\end{equation}

\emph{Sparsification for $q\ge3$.} Give every record of $\mathcal L$ the
labels of its type; for an infeasible type use the singleton labels
$\{0\}$, which contain its differences. Define two star rules: the
\emph{lower} rule sets $\beta_{ij}=1$ if $i$ beats $j$ at every point of
the label of the axis, and the \emph{upper} rule if $i$ beats $j$ at some
point of it. Since every factor $1+f_{s_i}$ is nonnegative, the payoff
of a record is between the two star sums minus one, and the two differ
only on ambiguous occurrences, by at most $2(q+1)$. Apply
Lemma~\ref{pc:sparsify}(b) with $\varepsilon_2$; it selects
$\softO(d^{q-1})$ records of $\mathcal L$ with new weights, and the
lower and upper star sums change by at most $\varepsilon_2$ each. Hence
the mean record payoff on $\mathcal L$ exceeds the mean record payoff of
the selection by at most $\varepsilon_2+2(q+1)\alpha_{\rm a}$, for every $(y,f)$.
For $q=2$ keep $\mathcal L$ itself. Repeat the selection, if necessary,
to have at least $d$ records without changing its mean.

\emph{Pricing.} Lemma~\ref{pc:assign} gives $y$ at which the selection
has mean record payoff at most zero for every $f$. Choose $\xi'$ so
small, and then $k_{\rm qu}$, $C_{\rm oc}$ and $C$ so large, that with
$\varepsilon_2=\varepsilon_*/4$ the total error is at most
$\varepsilon_*$; this proves~\eqref{ex:contract}.

\emph{Cost.} There are $\softO(d^{q+1})$ samples, since each of the
$\softO(d^{q+1})$ descriptors has polylogarithmically many fresh boxes.
Their weights are short floating-point numbers, and the rounding to
integer counts of $O(\log(d+L))$ bits uses short divisions and shifts,
with weights far below the maximum giving zero directly. The entries
have $\softO(L)$ bits; sorting them by direction, where each direction
has polylogarithmically many cells and $k_{\rm qu}$ quantiles per cell,
costs $\softO(d^2L)$, after which all comparisons use short ranks. The
labels cost $\softO(d^{q+1})$ by sorting short records, and their
$O(d^2)$ endpoints per class, pulled back to the $\softO(d^2)$
directions, cost $\softO(d^2L)$. The records cost $\softO(L)$ per type,
$\softO(d^qL)$ in total, and the payoff table at the realized feedback
costs the same. The sparsification costs $\softO(d^{q+1})$ by
Lemma~\ref{pc:sparsify}(b). The records have bids of $\softO(L)$ bits,
since the label endpoints are entries of the samples, so
Lemma~\ref{pc:assign} costs $\softO(d^{q-1}(dL+L^2))$ for $q\ge3$ and
$\softO(d^2(dL+L^2))$ for $q=2$. Finally
$d^qL\le d^{q+1}+d^{q-1}L^2$ and, for $q=2$, $d^3\le d^3L$.
\end{proof}

\subsection{Signed types for fixed points}\label{pc:fps-sub}

For a signed class the gain of an expert is $g_e(y;f)=f^\top b_e(y)$,
with the bid of Definition~\ref{sg:rule}; the fixed-point rows have no
activation fee. The pricing weights define a mean bid, but this field
need not be monotone, so we cannot locate a good price by a cutting-plane
argument as in Section~\ref{pc:scale-sub}. Lemma~\ref{sg:monotone}(b) shows that the mean bid of every true
local reference is monotone in a quantitative sense. We search for a
price by projected ascent on successively smaller cubes, and test along
the way the two monotonicity inequalities that the search relies on. If
all tests pass, the search ends at a price whose mean gain is small for
every feedback. If a test fails, the failure is a direction in which the
pricing weights violate monotonicity substantially, while every true
reference satisfies it; a factor proportional to the defect then raises
the log wealth of every true reference and does not raise the total
pricing weight.

Fix a signed class of arity $q\in\{4,5,6\}$ with weights $w$ satisfying
\eqref{sg:strict} for some $\delta_q>0$, no activation fee, and either
rate rule, and fix an allowance $\varepsilon_{\rm sg}\in(0,1)$. Let $D$
be the least power of two with $D\ge\max(1,\chi S_w^+)$, so that
$\|b_e(y)\|_1\le D$ for every expert and price by~\eqref{sg:norm}, and
let $A_0$ be a power of two with $A_0\ge R$. Every consistent hypothesis
has $a_s-t\le R\le A_0$ for every slot and threshold $t\ge0$, as required
in Lemma~\ref{sg:monotone}. Put
\[
 c_{\rm m}:=\frac{\delta_q}{2D},\qquad
 m_{\rm s}:=128+\Bigl\lceil\log_2\frac{16dD(1+A_0)}{\varepsilon_{\rm sg}}
 \Bigr\rceil,\qquad J_{\rm sc}:=3m_{\rm s},
\]
\[
 R_j:=2^{2m_{\rm s}-j}\quad(0\le j\le J_{\rm sc}),
\]
let $\tau$ be the largest power of two with
$\tau\le\varepsilon_{\rm sg}/(100(J_{\rm sc}+1))$, and let $T_{\rm s}$ be the least
power of two with $T_{\rm s}\ge dD^2/\tau^2$. Then $DA_0\le\tau R_0$ and
$R_{J_{\rm sc}}\le\exshift$. Since $\log A_0=O(L)$, $J_{\rm sc}$ and
$1/\tau$ are $\softO(L)$, and $T_{\rm s}=\softO(dL^2)$. The additive
constant $128$ in $m_{\rm s}$ and the factor $100$ in the choice of $\tau$
only provide slack for the rounding estimates below; any larger constants
would do. Finally put
\[
 \gamma_0:=\frac{\tau}{16D},\qquad\alpha:=\frac{c_{\rm m}}4,\qquad
 \xi:=\alpha\gamma_0,\qquad K_{\rm c}:=\Bigl\lceil\frac{3\chi}{\xi}\Bigr\rceil .
\]
Here $1/\xi=\softO(L)$, so the number of corrections in a probe is
$\softO(L)$ and not a constant.

\paragraph{One attempt.} An attempt fixes the current pricing weights
and a probability distribution on experts whose normalized mean bid
$\widehat b(y)$ satisfies
\begin{equation}\label{pc:approx}
 \|\widehat b(y)-\bar b(y)\|_1\le\tau/100\qquad\text{for every }y\in\Q^d,
\end{equation}
where $\bar b(y)$ is the normalized mean bid of the pricing weights
(Lemma~\ref{hs:fp-signed}). It runs through the scales $j=0,1,\ldots,J_{\rm sc}$.
At scale $j$ it has a center $c_j$, with $c_0=0$, and it performs
$T_{\rm s}$ rounds of projected ascent in the cube of radius $R_j$
about $c_j$: starting from $u_1=0$, it queries $x_t:=c_j+R_ju_t$, sets
$a_t:=\widehat b(x_t)$, and puts
$u_{t+1}:=\clip_{[-1,1]^d}(u_t+(\tau/D^2)a_t)$. Every query is tested.
At scale zero the \emph{radial test} is
\[
 x_t^\top a_t\le DA_0+\tau R_0 .
\]
At a scale $j\ge1$ the \emph{pair test} compares $x_t$ with the uniform
average over the queries $z$ of scale $j-1$:
\begin{equation}\label{pc:pairtest}
 \EE_z\,(x_t-z)^\top\bigl(a_t-\widehat b(z)\bigr)\le\tau R_{j-1}.
\end{equation}
If a test fails, the attempt ends with a correction, described below;
for a failed pair test it first scans the queries of scale $j-1$ for one
$z$ with $(x_t-z)^\top(a_t-\widehat b(z))>\tau R_{j-1}$, which exists
since the average exceeds this bound. If all rounds of scale $j<J_{\rm sc}$
pass, the next center $c_{j+1}$ is the average of the queries of the
scale. If all rounds of scale $J_{\rm sc}$ pass, the attempt \emph{posts}.

\begin{lemma}[Successful search]\label{pc:search}
If all tests of an attempt pass, then the queries $x_1,\ldots,x_{T_{\rm s}}$
of the last scale, with $a_t=\widehat b(x_t)$, satisfy
$\|x_t-c_{J_{\rm sc}}\|_\infty\le R_{J_{\rm sc}}$ and
\[
 \min_t f^\top a_t\le\frac{\varepsilon_{\rm sg}}{20}
 \qquad\text{for every }f\in[-1,1]^d .
\]
\end{lemma}

\begin{proof}
Fix a scale $j$ whose rounds all pass, and let $\bar a$ and $\bar u$ be
the averages of $a_t$ and $u_t$ over its rounds. Apply
Lemma~\ref{pc:ascent} with $\delta=\tau/D^2$, $g=0$, $v_t=u_t$, and the
sign vector $f$ of $\bar a$; since $\|a_t\|_2\le\|a_t\|_1\le D$ and
$\|f\|_2^2\le d$,
\begin{equation}\label{pc:regret}
 \|\bar a\|_1-\frac1{T_{\rm s}}\sum_tu_t^\top a_t\le
 \frac{dD^2}{2\tau T_{\rm s}}+\frac\tau2\le\tau .
\end{equation}
We claim that every query of scale $j$ satisfies
$(x_t-c_j)^\top a_t\le b_jR_j$ with $b_j:=(2+5j)\tau$. At scale zero this
is the radial test, since $c_0=0$ and $DA_0\le\tau R_0$. Suppose the claim
holds at scale $j$. Then $u_t^\top a_t\le b_j$, and~\eqref{pc:regret}
gives $\|\bar a\|_1\le b_j+\tau$. Also
$T_{\rm s}^{-1}\sum_t(c_{j+1}-x_t)^\top a_t
=R_j(\bar u^\top\bar a-T_{\rm s}^{-1}\sum_tu_t^\top a_t)\le\tau R_j$, by
\eqref{pc:regret} and $\|\bar u\|_\infty\le1$. For a query $x$ of scale
$j+1$ with $a=\widehat b(x)$, write $\EE_z$ for the average over the
queries of scale $j$, whose average is $c_{j+1}$. Then
\[
 (x-c_{j+1})^\top a=\EE_z(x-z)^\top(a-\widehat b(z))
 +(x-c_{j+1})^\top\bar a+\EE_z(c_{j+1}-z)^\top\widehat b(z).
\]
The three terms are at most $\tau R_j$ by~\eqref{pc:pairtest}, at most
$R_{j+1}(b_j+\tau)$ since $\|x-c_{j+1}\|_\infty\le R_{j+1}$, and at most
$\tau R_j$. With $R_j=2R_{j+1}$ the sum is at most $R_{j+1}(b_j+5\tau)$,
which proves the claim. At the last scale $\|\bar a\|_1\le(3+5J_{\rm sc})\tau$,
so for every $f$ the least value of $f^\top a_t$ is at most
$f^\top\bar a\le(3+5J_{\rm sc})\tau\le5(J_{\rm sc}+1)\tau\le\varepsilon_{\rm sg}/20$.
\end{proof}

\paragraph{Posting.} After a successful attempt, post $Y$ by
Lemma~\ref{ex:posting} at $c_{J_{\rm sc}}$. Every query of the last scale lies within
$R_{J_{\rm sc}}\le\exshift$ of $c_{J_{\rm sc}}$ in maximum norm, so every comparison that is
nonnegative at one of them is nonnegative at $Y$. After the feedback $f$
is known, select a query $x_t$ of the last scale minimizing $f^\top a_t$,
take it as the test price $y$, and apply the factors
$(1+\eta g_e(y;f))/(1+\eta\varepsilon_{\rm sg})$. By
Lemma~\ref{pc:search} and~\eqref{pc:approx}, the mean gain under the
pricing weights is $f^\top \bar b(y)\le\varepsilon_{\rm sg}/20+\tau/100<
\varepsilon_{\rm sg}$.

\paragraph{Corrections.} After a failed test at the query $x$, define for
every expert
\[
 V_e:=\frac{x^\top b_e(x)-DA_0}{8DR_0}
 \quad\text{(radial test)},\qquad
 V_e:=\frac{(x-z)^\top\bigl(b_e(x)-b_e(z)\bigr)}{8DR_{j-1}}
 \quad\text{(pair test)},
\]
and multiply the weight of every expert by
\begin{equation}\label{pc:correction}
 \kappa_e:=\frac{1-\alpha V_e}{1-\alpha\gamma_0}.
\end{equation}
Then start a new attempt on the corrected weights. After $K_{\rm c}$
corrections in one probe, post a price as allowed by
alternative~(E) of Definition~\ref{sg:signed-contract}, call the child,
and apply no ordinary update.

\begin{lemma}[Fixed-point signed types]\label{pc:fp-signed}
Pricing by attempts as above meets the signed contract
(Definition~\ref{sg:signed-contract}) with allowance
$\varepsilon_{\rm sg}$, correction gain $\xi=\alpha\gamma_0$, floor
$\kappa_{\min}=1/2$ and gains $g'_e=g_e(y;f)$, provided
$\eta\chi S_w^+<1$. Moreover:
\begin{enumerate}[label=(\alph*)]
\item A probe makes at most $K_{\rm c}+1=\softO(L)$ attempts. Each attempt
uses one distribution satisfying~\eqref{pc:approx}, with
$1/\tau=\softO(L)$; makes at most $(J_{\rm sc}+1)T_{\rm s}=\softO(dL^3)$ mean-bid
queries; performs $\softO(d^2L^4)\subseteq\softO(d^{q+1}L^4)$ further bit
operations; and ends with one ordinary update or one correction.
\item The update factor and each correction are determined by $O(1)$
cuts per axis: the cuts of Lemma~\ref{ex:keys}(a) for the keys at the
one or two test prices involved, and, under rule~(B), for the keys of
the ground directions at $Y^{\rm prev}$. Every event thus adds $O(1)$
cuts per direction.
\item Together with the history operations of Lemma~\ref{hs:fp-signed},
a probe costs $\softO(d^{q+1}L^{q+1})$ bit operations, excluding the
child; with posting, which costs $\softO(d^3L)$, the bound is unchanged.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Corrections.} Consider a failed radial test at $x$. Since
$\|x\|_\infty\le R_0$ and $\|b_e\|_1\le D$, $|V_e|\le(DR_0+DA_0)/(8DR_0)
\le1/4$. The mean of $V_e$ under the normalized pricing weights is
$(x^\top \bar b(x)-DA_0)/(8DR_0)$, and by~\eqref{pc:approx} and the failure
it exceeds $(\tau R_0-R_0\tau/100)/(8DR_0)\ge\gamma_0$. Consider a failed
pair test at scale $j$ with the scanned query $z$. The query $z$ lies in
the cube of radius $R_{j-1}$ about $c_{j-1}$, and $c_j$ is an average of
such queries, so $\|x-z\|_\infty\le R_j+2R_{j-1}=\frac52R_{j-1}$ and
$|V_e|\le\frac52R_{j-1}\cdot2D/(8DR_{j-1})=\frac58$. By~\eqref{pc:approx}
at $x$ and at $z$, the mean of $V_e$ under the normalized pricing
weights exceeds $(\tau-\frac52\cdot\frac{2\tau}{100})R_{j-1}/(8DR_{j-1})
\ge\gamma_0$.

In both cases, the pricing mean of $\kappa_e$ is at most
$(1-\alpha\gamma_0)/(1-\alpha\gamma_0)=1$. Since $\delta_q\le1$ and
$D\ge1$, $\alpha\le1/8$, so $\kappa_e\ge1-\frac58\alpha\ge\frac12$ and
$|\alpha V_e|\le\frac1{12}$. Let $\sigma$ be a true local reference,
normalized. By Lemma~\ref{sg:monotone}(b) applied to $X=8DR\,V_e$,
\[
 \EE_\sigma V_e\le-c_{\rm m}\EE_\sigma|V_e| .
\]
With $\log(1+u)\ge u-u^2$ for $|u|\le\frac12$, $V_e^2\le|V_e|$ and
$-\log(1-\alpha\gamma_0)\ge\alpha\gamma_0$,
\[
 \EE_\sigma\log\kappa_e\ge-\alpha\EE_\sigma V_e-\alpha^2\EE_\sigma V_e^2
 +\alpha\gamma_0\ge\alpha(c_{\rm m}-\alpha)\EE_\sigma|V_e|+\alpha\gamma_0
 \ge\xi .
\]
Thus every correction meets Definition~\ref{sg:signed-contract}.

\emph{The contract.} A probe applies at most $K_{\rm c}$ corrections. If
an attempt succeeds before the $K_{\rm c}$th correction, the probe is in
case (P): the post retains every comparison that holds weakly at the
test price, the gains are the gains of Definition~\ref{sg:rule} at the
test price, $\eta|g_e|\le\eta\chi S_w^+<1$, and the mean gain is below
$\varepsilon_{\rm sg}$ by the paragraph on posting. Otherwise the probe
is in case (E).

\emph{Cuts.} The gain $g_e(y;f)$ is a function of the comparison signs of
the expert at $y$ and of its rate, and a correction is a function of
the signs at $x$ and at $z$ (or at $x$ alone) and of the rate. Under
rule (L) the rate is part of the descriptor; under rule (B) it is a
function of the signs of the ground comparisons at $Y^{\rm prev}$.
Lemma~\ref{ex:keys} gives (b).

\emph{Cost of an attempt.} The number of queries is
$(J_{\rm sc}+1)T_{\rm s}$, and $T_{\rm s}=O(dD^2/\tau^2)=\softO(dL^2)$. The
coordinates of $u_t$ are multiples of $\tau/(D^2Z)$ of absolute value at
most one, where $Z$ is the common denominator of the distribution, an
integer of polylogarithmic length; so they have polylogarithmic length.
The centers are averages of queries, $c_{j+1}=c_j+R_j\bar u$, so each
scale adds $O(\log(dL))$ bits to their denominators, and the coordinates
of all queries have $\softO(L)$ bits. Keep, for the queries of the
preceding scale, the averages of $z$, of $\widehat b(z)$ and of
$z^\top\widehat b(z)$. Then a test and an ascent step take $O(d)$
operations on numbers of $\softO(L)$ bits, $\softO(dL)$ bit operations,
and the scan after a failed pair test takes $\softO(T_{\rm s}dL)$ once.
This gives $\softO(dL^3\cdot dL)=\softO(d^2L^4)$ further operations per
attempt, in addition to the queries.

\emph{Cost of a probe.} By Lemma~\ref{hs:fp-signed}, the distribution of
an attempt is built in $\softO(d^{q+1}L^q+d^2L^3)$ bit operations and a
query costs $\softO(d^qL)$. An attempt therefore costs
$\softO(d^{q+1}L^q+d^2L^3+dL^3\cdot d^qL+d^2L^4)=\softO(d^{q+1}L^q+d^{q+1}L^4)$,
and the $\softO(L)$ attempts cost $\softO(d^{q+1}L^{q+1})$, since $q\ge4$.
Each event adds $O(1)$ cuts per direction by (b), and inserting them
into the old cuts costs $\softO(d^2L)$ per event, $\softO(d^2L^2)$ per
probe. Posting costs $\softO(d^3L)$ by Lemma~\ref{ex:posting}, since $c_{J_{\rm sc}}$
has $\softO(L)$ bits. All these terms are within
$\softO(d^{q+1}L^{q+1})$.
\end{proof}

The cost bound of Theorem~\ref{hs:fp-cost}(b) is part (c).

\subsection{Pricing winner lists in the linear-programming model}
\label{pc:scale-sub}

The finite optimizers of the previous version of this paper minimized
a convex function of the price. A list of winner games has no such
potential, since its games may prefer options cyclically. We replace
each game by a skew-symmetric matrix game regularized by a small
multiple of the squared norm of the strategy; the aggregate demand of
the regularized games is strongly monotone in the price, and its zero
can be located by a cutting-plane method. A single regularized solve
would require a precision growing with the magnitudes of the entries.
We avoid this by solving on successive scales: after each solve the
comparisons that are large at the current scale are decided forever,
and the remaining ones are rescaled.

The cutting-plane method is Vaidya's volumetric center
method~\cite{Vaidya1996}, with a quadratic regularization of the
barrier in the spirit of Lee, Sidford and Wong~\cite{LSW2015}. We need
an implementation whose stored numbers have polynomial height in the
exact-scalar model, which the published analyses do not address, and
the oracle cuts need not come from a convex function. We prove the
following statement in Section~\ref{pc:volume-sub}.

\begin{lemma}[Volumetric cutting planes]\label{pc:volumetric}
Let $R_0\ge2$ be a power of two with $\log R_0=\softO(N^4)$ and let
$\zeta\ge1/\poly(N)$. Suppose a deterministic oracle, given
$x\in\Q^N$, either accepts or returns a rational vector $a$ with
$\|a\|_\infty=1$ such that $a^\top(z-x)\ge0$ for all $z$ in a fixed
Euclidean ball $\mathcal Z$ of radius $\zeta$ contained in
$\{\|z\|_2\le R_0\}$. Suppose the oracle's outputs and intermediate
numbers have binary length bounded by a fixed polynomial in $N$, the
length of its fixed data and the length of the query. Then an
accepted point is found after $O(N(\log R_0+\log(2N)))$ iterations,
each making at most one oracle call and $\softO(N^3)$ further
operations in the sequential exact-scalar model. All numbers have
polynomial height.
\end{lemma}

The pricing lemma below has no iteration cost proportional to the
binary length of the entries. Its precision parameters are
\[
 \Upsilon:=2^{100\lceil\log_2(2N)\rceil},\qquad
 J_{\rm s}:=\lceil c_{\rm s}\log_2(2N)\rceil,\qquad
 \tau_{\rm s}:=\Upsilon^{-J_{\rm s}-4},
\]
where $c_{\rm s}$ is a constant fixed in the proof. Here $\Upsilon$ is
the ratio between consecutive comparison scales, $J_{\rm s}$ the number
of scales examined at one separation, and $\tau_{\rm s}$ the strength of
the regularization; $\log(1/\tau_{\rm s})=O(\log^2(2N))$. The factor $100$
in $\Upsilon$ and the fixed powers of $N$ in the proof (such as $N^{-10}$
and $N^{12}$) are convenient choices that leave room in every comparison;
they are not optimized and affect only constant factors.

\begin{lemma}[Pricing on successive scales]\label{pc:scale}
Fix an option bound $a\ge2$ and a rational $\varepsilon'>0$. Consider a
list of $L_*$ winner games with at most $a$ options each, polynomial in
$N$ in number, with $H_*=O(N^2)$ affine comparisons and rational data
of polynomial height, and let $\exshift>0$ be rational of polynomial
height. In $\softO((1+H_*)N(L_*+N^3))$ operations of the sequential
exact-scalar model one can compute a rational $y$ of polynomial height
with
\[
 \text{mean gain at }(y,f)\le\varepsilon'/2\qquad
 \text{for every }f\in[-1,1]^N .
\]
\end{lemma}

\begin{proof}
It suffices to treat $N$ larger than a constant depending on $a$ and
$\varepsilon'$. For smaller $N$ append unused coordinates up to that
constant; the games ignore them, and restricting the result to the
original coordinates preserves all payoffs. Write $V_b$ for the matrix
whose columns are the option vectors $\mathbf e_{s_i}$ of game $b$, of
$\ell_1$ norm at most one, and $w_b$ for its weight. We suppress $b$ in
formulas for a single game. Put $b_0:=\binom a2$ and fix a rational
$\xi\in(0,1)$ with $4(b_0+1)\xi\le\varepsilon'/4$. Fix $c_{\rm s}$ so
that $(1+\xi)^{J_{\rm s}}N^{-10}>b_0+1$ for all $N$.

\emph{Step 1: a normalized solve.} Let some games be \emph{active}, each
with a nonempty option set $S$, a distribution $p$ on $S$ and a skew
matrix $D$ on $S$ with entries in $[-1,1]$. For a price $z$ put
$D(z)_{ij}:=D_{ij}-(\mathbf e_{s_i}-\mathbf e_{s_j})^\top z$. We claim
that one can compute $z\in\tau_{\rm s}\Z^N$ and distributions $u$ on
the sets $S$ with
\begin{equation}\label{pc:normalized}
 \|z\|_\infty\le5N^{12},\qquad
 \Bigl\|\sum_{b\ \rm active}w_bV_b(u_b-p_b)\Bigr\|_1\le N^{-10},\qquad
 (D(z)u)_i\le3\tau_{\rm s}\quad(i\in S),
\end{equation}
in every active game, using $\softO(N(L_*+N^3))$ operations.

For a price $z$ let $u(z)$ be the distribution on $S$ with
\begin{equation}\label{pc:vi}
 (v-u)^\top\bigl(D(z)u-\tau_{\rm s}u\bigr)\le0
 \qquad\text{for every distribution }v\text{ on }S .
\end{equation}
It exists by Brouwer's theorem applied to the map
$u\mapsto\operatorname{proj}(u+D(z)u-\tau_{\rm s}u)$ onto the simplex, whose
fixed points are exactly the solutions of~\eqref{pc:vi}. For two prices
$z,z'$ with solutions $u,u'$, test~\eqref{pc:vi} at $z$ with $v=u'$ and
at $z'$ with $v=u$ and add. Skew symmetry kills $u^\top D(z)u$ and
$u'^\top D(z')u'$, and
$D(z)-D(z')=-(V^\top\delta)\mathbf 1^\top+\mathbf1(V^\top\delta)^\top$
with $\delta=z-z'$, so $u'^\top(D(z)-D(z'))u=\delta^\top V(u-u')$.
Therefore
\begin{equation}\label{pc:mono}
 -(z-z')^\top V\bigl(u(z)-u(z')\bigr)\ge\tau_{\rm s}\|u(z)-u(z')\|_2^2 .
\end{equation}
This gives uniqueness and continuity. To compute $u(z)$, try every
support $T\subseteq S$: solve $(D(z)u-\tau_{\rm s}u)_i=\kappa$ for
$i\in T$, $\sum_{i\in T}u_i=1$, and test $u\ge0$ and
$(D(z)u-\tau_{\rm s}u)_j\le\kappa$ off $T$. The square system is
nonsingular: a homogeneous solution $(x,\kappa)$ has $\sum x=0$, hence
$0=\kappa\sum x=x^\top(D(z)x-\tau_{\rm s}x)=-\tau_{\rm s}\|x\|^2$. This is
a constant amount of work per game.

Put $e:=N^{-12}$, $\lambda:=e^2/(1+\tau_{\rm s})$,
$d(z):=\sum_{\rm active}w_bV_b(u_b(z)-p_b)$ and $F(z):=d(z)-\lambda z$.
Testing~\eqref{pc:vi} with $v=p$ gives $p^\top D(z)u\le\tau_{\rm s}$, and
$p^\top D(z)u=p^\top Du+z^\top V(u-p)$; hence $z^\top V(u-p)\le1+\tau_{\rm s}$ and
$z^\top d(z)\le1+\tau_{\rm s}$, the total active weight being at most one.
If $\|F(z)\|_2\le e$, then $t:=\lambda\|z\|_2$ satisfies
$\lambda\|z\|^2-e\|z\|\le z^\top d(z)\le1+\tau_{\rm s}$, that is
$t^2-et\le e^2$, so $t\le2e$, $\|d(z)\|_2\le3e$ and
$\|d(z)\|_1\le3\sqrt Ne\le N^{-10}$; also $\|z\|_2\le2(1+\tau_{\rm s})/e$.
Testing~\eqref{pc:vi} with a pure strategy gives
$(D(z)u)_i\le\tau_{\rm s}(u_i-\|u\|^2)\le\tau_{\rm s}$. Rounding $z$ to
$\tau_{\rm s}\Z^N$ while keeping $u$ changes each $(D(z)u)_i$ by at most
$2\tau_{\rm s}$. This proves~\eqref{pc:normalized} at an accepted point.

A zero $z^*$ of $F$ exists, by Brouwer's theorem for $z\mapsto
d(z)/\lambda$ on the ball of radius $2/\lambda$, since $\|d\|_2\le2$.
At a point with $\|F(z)\|_2>e$, by~\eqref{pc:mono},
\[
 (z^*-z)^\top F(z)
 \ge\tau_{\rm s}\sum w_b\|u_b(z)-u_b(z^*)\|_2^2+\lambda\|z-z^*\|_2^2
 \ge\frac{\tau_{\rm s}}{2a}\|F(z)\|_2^2 ,
\]
where the last step uses $\|F(z)\|_2=\|F(z)-F(z^*)\|_2$,
$\|V_b\|_2\le\sqrt a$, Jensen's inequality, and $\tau_{\rm s}\lambda\le a$.
Hence $F(z)^\top(z'-z)\ge0$ on the ball of radius $\tau_{\rm s}e/(2a)$
about $z^*$. In the variables $z/\tau_{\rm s}$, with the normal $F(z)$
scaled to maximum norm one, this is an oracle as in
Lemma~\ref{pc:volumetric} with $\zeta=e/(2a)$ and $R_0$ the power of two
in $[(2/\lambda+1)/\tau_{\rm s},2(2/\lambda+1)/\tau_{\rm s})$;
$\log R_0=O(\log^2(2N))$. One oracle call computes all $u_b$ and sums
by coordinate, in $\softO(L_*+N)$ operations, with heights polynomial in
the data and the query. Lemma~\ref{pc:volumetric} gives the claimed
cost.

\emph{Step 2: the state.} We keep a current price $y$, initially zero.
Each game has nested sets $\emptyset\ne C\subseteq S$ of options and a
distribution $p$ on $S$. Initially $C=S$ is the set of all options and
$p$ is concentrated on the outside option. A comparison $\{i,j\}$ of a
game is \emph{tracked} if $i,j\in S$ and at least one of them is in
$C$. A game is active until it is \emph{ignored} or \emph{retired};
then its last distribution is frozen. The aggregate
$\sum_bw_bV_bp_b$ over all games, with frozen distributions for
inactive ones, starts at zero, since $\mathbf e_\bot=0$.

\emph{Step 3: translation.} List the tracked comparisons, one
orientation each, with their current residuals
$A_{ij}-(\mathbf e_{s_i}-\mathbf e_{s_j})^\top y$ as a vector $a_0$ and
their rows $(\mathbf e_{s_i}-\mathbf e_{s_j})^\top$ as a matrix $B_{\rm tr}$.
Every row is $\pm\mathbf e_k\pm\mathbf e_l$, $\pm\mathbf e_k$,
$\pm2\mathbf e_k$ or zero, and equal affine comparisons give equal
rows. We construct a linear map $T_0$, depending only on $B_{\rm tr}$, with
\begin{equation}\label{pc:pseudo}
 B_{\rm tr}T_0B_{\rm tr}=B_{\rm tr},\qquad\|T_0\|_{\infty\to\infty}\le3N .
\end{equation}
Consider the graph on coordinates whose edges are the rows with two
coordinates, and fix a spanning forest. In each tree with root $r$,
the equations of the tree edges express every coordinate as $\pm z_r$
plus a signed sum of at most $N-1$ right sides. Substituting into any
other row of the component gives a coefficient of $z_r$ in
$\{0,\pm1,\pm2\}$. If some row has a nonzero coefficient, solve it for
$z_r$; otherwise set $z_r=0$. Set coordinates in no row to zero. If
$B_{\rm tr}z=a_0$ is solvable, every solution satisfies the tree equations and
the chosen row, hence agrees with ours on the root and thus everywhere,
and in a component without such a row the other equations do not
involve $z_r$. This proves the first identity. The root value is at
most $(2N-1)\|a_0\|_\infty$ in absolute value and every other coordinate
adds at most $(N-1)\|a_0\|_\infty$, which proves the norm bound. Since
$(I-B_{\rm tr}T_0)B_{\rm tr}=0$ and rows have $\ell_1$ norm at most two, the residual
after the translation $y\leftarrow y+T_0a_0$ satisfies, with
$\ell_{\rm r}$ its maximum absolute value and $R'=\|a_0\|_\infty$,
\begin{equation}\label{pc:translation}
 \ell_{\rm r}\le(1+6N)R',\qquad \ell_{\rm r}\le(1+6N)\|a_0-B_{\rm tr}z'\|_\infty\quad\text{for all }z' .
\end{equation}
The rule uses $\softO(H_*+N)$ operations on the distinct rows.

\emph{Step 4: a stage.} After the translation, if $\ell_{\rm r}=0$ we finish with
the present distributions. Otherwise let $D$ be the matrix of tracked
residuals divided by $\ell_{\rm r}$, completed by skew symmetry and with zeros on
untracked pairs of $S$, and apply Step 1. Add $\ell_{\rm r}z$ to $y$. Every
tracked residual becomes $\ell_{\rm r}D(z)_{ij}$. By~\eqref{pc:translation} with
$z'=\ell_{\rm r}z$, some tracked pair has $|D(z)_{ij}|\ge1/(1+6N)\ge\Upsilon^{-1}$.
If $\ell_{\rm r}\le\exshift\Upsilon^{J_{\rm s}+1}$, we finish with $p:=u$ in every
active game. Otherwise, for $1\le j\le J_{\rm s}$ use the threshold
$t_j:=\Upsilon^{-1-j}$; note $t_j\ell_{\rm r}>\exshift$. At threshold $t$ a tracked
pair is \emph{small} if $|D(z)_{ij}|\le t$, \emph{large} if
$|D(z)_{ij}|\ge\Upsilon t$, and \emph{intermediate} otherwise. Let
$m_j$ and $l_j$ be the total game weight of intermediate and of large
tracked pairs at $t_j$, counting each pair once. A pair large at
$t_j$ or intermediate at $t_j$ is large at $t_{j+1}$, so
$l_{j+1}\ge l_j+m_j$. If $m_j>\xi(l_j+N^{-10})$ for every $j$, then
$l_{J_{\rm s}+1}+N^{-10}>(1+\xi)^{J_{\rm s}}N^{-10}>b_0+1$, which is
impossible since a game has at most $b_0$ pairs. Choose a $j$ with
$m_j\le\xi(l_j+N^{-10})$, put $t:=t_j$, and do the following.
\begin{enumerate}[label=(\roman*)]
\item Ignore every active game with an intermediate tracked pair,
freezing its $u$. Their weight is at most $m_j$.
\item In every remaining game remove from $C$ every option that loses a
large comparison, that is, has $D(z)_{ki}\le-\Upsilon t$ for some
tracked $\{i,k\}$. If $C$ becomes empty, retire the game, freezing
its $u$. Let $C'$ be the remaining candidates.
\item Let $S'$ be the set of options of $S$ whose comparisons with every
member of $C'$ are small. Then $C'\subseteq S'$, since two candidates
cannot have a large mutual comparison. An option of $S\setminus S'$
loses a large comparison to some $i\in C'$. All comparisons of such an
$i$ with $S$ are tracked and at least $-t$, so by~\eqref{pc:normalized}
$\Upsilon t\sum\{u_k:D(z)_{ik}\ge\Upsilon t\}-t\le3\tau_{\rm s}$, and the
mass of $u$ outside $S'$ is at most $a(3\tau_{\rm s}+t)/(\Upsilon t)\le4a/\Upsilon$.
Restrict $u$ to $S'$, renormalize, and round to a distribution on the
grid $N^{-20}\Z$ by flooring and distributing the remaining units. This
is the new $p$; replace $C,S$ by $C',S'$.
\end{enumerate}
Afterwards all tracked pairs are small. Every tracked copy of an affine
comparison has the same residual, so the copies of a large comparison
all become untracked; some comparison was large, so each stage removes
at least one affine comparison from the tracked set, which only
shrinks. Thus there are at most $H_*$ stages before the final one.
Each tracked occurrence is counted in some $l_j$ at most once, so these
masses sum to at most $b_0$, and the ignored weight is at most
$\xi(b_0+H_*N^{-10})\le2\xi b_0$ for large $N$.

\emph{Step 5: irreversibility.} A stage starting with residual bound
$R'$ moves $y$ by at most $3NR'+5N^{12}(1+6N)R'\le N^{14}R'$ in maximum
norm, by~\eqref{pc:pseudo}, \eqref{pc:translation}
and~\eqref{pc:normalized}. The next stage starts with residual bound at
most $t\ell_{\rm r}\le\Upsilon^{-2}(1+6N)R'\le R'/2$. Hence after a separation at
threshold $t$ the price moves by at most $2N^{14}t\ell_{\rm r}$ in total, and a
comparison changes by at most $4N^{14}t\ell_{\rm r}$; the shift $\exshift f$
changes it by at most $2\exshift<2t\ell_{\rm r}$. A comparison that was large at
the separation has absolute value at least $\Upsilon t\ell_{\rm r}>(4N^{14}+2)t\ell_{\rm r}$, so
its sign at the final $y+\exshift f$ is the same, for every $f$. In
particular an option removed from $C$ or from $S$ loses to some option
at the final price, and cannot be a winner. Retired games have no
winner.

\emph{Step 6: the gain.} Per stage the aggregate changes in $\ell_1$ by
at most $N^{-10}+8a/\Upsilon+2aN^{-20}$, from the solve, the
restriction and the rounding, and the final solve adds $N^{-10}$; so its
final $\ell_1$ norm is $o(1)$. Fix $f$. A game without a winner has
gain $-1\le f^\top V_bp_b$. A final active game with a winner $i$ has
$i\in C$, so all comparisons from $i$ to $S\supseteq\operatorname{supp}p$
are tracked. Since $i$ beats every $k$ at $y+\exshift f$,
$A(y)_{ik}\ge\exshift(\mathbf e_{s_i}-\mathbf e_{s_k})^\top f$; averaging
over $k\sim p=u$,
\[
 \exshift\,(f_{s_i}-f^\top V_bp_b)\le(A(y)u)_i=\ell_{\rm r}(D(z)u)_i\le3\tau_{\rm s}\ell_{\rm r}
 \le3\tau_{\rm s}\exshift\Upsilon^{J_{\rm s}+1},
\]
so the gain exceeds $f^\top V_bp_b$ by at most $3\Upsilon^{-3}$; this
also holds if $\ell_{\rm r}=0$. An ignored game exceeds $f^\top V_bu_b$ by at most
two. Summing, the mean gain is at most
$\|\sum_bw_bV_bp_b\|_1+3\Upsilon^{-3}+4\xi b_0<\varepsilon'/2$ for large $N$.

\emph{Costs and heights.} There are at most $H_*+1$ stages, each
dominated by its solve. Store prices on a common denominator: the data
have one of polynomial length, a translation multiplies it by at most
two, and a move $\ell_{\rm r}z$ by $2/\tau_{\rm s}$. Thus each stage adds
$O(\log^2(2N))$ bits to the denominator, and by Step 5 the numerators
stay polynomial, since the total motion is at most $2N^{14}$ times the
largest entry. Each normalized solve starts from these data and short
distributions, and its internal values are not carried over.
\end{proof}

The proof also bounds the size of the output. The total motion of the
price is at most $2N^{14}$ times the largest residual at the first
stage, by Step~5, and the first residuals are entries of the input.
Hence
\begin{equation}\label{pc:scale-size}
 \|y\|_\infty\le2N^{14}\max_{b,i,j}|A^{(b)}_{ij}|+1,
\end{equation}
and the common denominator of $y$ is the denominator of the data times
an integer of $O(H_*\log^2(2N))$ bits.

The linear-programming winner types are now priced as follows.

\begin{lemma}[Linear-programming winner types]\label{pc:lp-winner}
Let $q\ge3$, and consider a probe of a winner class of arity $q$ with
the basic winner rule, in the linear-programming model. Suppose the
block representation of the probe is given, with the quantile lists of
a fixed length $k_{\rm qu}$ for every fresh cell
(Section~\ref{hs:queries}). In
\[
 \softO\bigl(N^{5+\max(1,q-4)}\bigr)
\]
operations of the sequential exact-scalar model one can compute a
rational test price $y$ satisfying~\eqref{ex:contract} on the pricing
weights. If the historical prices and $R$ are at most $2^{B}$ in
absolute value, then $\|y\|_\infty\le2^{B+O(\log N)}$ and the
denominator of $y$ has $O(B+N^2\log^2(2N))$ bits; with $B=\softO(N^4)$
the coordinates of $y$ and of $y+\exshift f$ have magnitude
$2^{\softO(N^4)}$ and polynomial height. The post is then given by
Lemma~\ref{ex:posting}. The gain at the realized feedback is determined
by the two cuts of Lemma~\ref{ex:keys}(a) per axis, for the key at
$y+\exshift f$. This applies to $\mathsf W_q$ and to
$\mathsf W_6^{\rm ord}$, whose averaged feedback lies in $[-1,1]^N$.
\end{lemma}

\begin{proof}
Let $a=\binom{q+1}2$. By Lemma~\ref{ex:keys}(b), at every fixed $(y,f)$
the winner payoff is determined, on every descriptor, by a partition of
each axis into three intervals. Lemma~\ref{pc:samples} with $C=3$ and
$3a/k_{\rm qu}\le\varepsilon_*/4$ shows that the normalized mean gain
of the quantile samples is within $\varepsilon_*/4$ of that of the
pricing weights, at every $(y,f)$. There are
$\softO(N^{q+1})k_{\rm qu}^a$ samples, since a class has $\softO(N^{q+1})$
descriptors and each has polylogarithmically many fresh boxes; each is
a winner game in the sense of Definition~\ref{pc:game}, with entries
$z_{ij}+\mathbf 1_{\{j=0\}}h$. Apply Lemma~\ref{pc:labels}(b) with
$2a\xi'\le\varepsilon_*/8$. The resulting games are determined by their
slot tuple and one of at most $2d'-1$ values per axis, so after
coalescing equal games by sorting there are $O(N^q)$ of them, with
$O(N^2)$ affine comparisons. Apply Lemma~\ref{pc:sparsify}(a) with
$\varepsilon_2=\varepsilon_*/8$; this gives $\softO(N^{2+c_q})$ games,
$c_q=\max(1,q-4)$, whose mean gain is within $\varepsilon_*/2$ of the
pricing weights at every $(y,f)$. Lemma~\ref{pc:scale} with
$\varepsilon'=\varepsilon_*$ gives $y$ with mean gain at most
$\varepsilon_*/2$ on the sparse list for every $f$, hence at most
$\varepsilon_*$ on the pricing weights.

The costs are $\softO(N^{q+1})$ for forming and sorting the samples,
$\softO(N^{5+c_q})$ for the sparsification, and
$\softO(N^2\cdot N\cdot(N^{2+c_q}+N^3))=\softO(N^{5+c_q})$ for the
pricing, since $c_q\ge1$; and $N^{q+1}\le N^{5+c_q}$. The entries of the
games are guesses plus historical prices, at most $4R+2^B$ in absolute
value, so~\eqref{pc:scale-size} gives the bound on $\|y\|_\infty$, and
the denominator bound follows from $H_*=O(N^2)$. The weights of the
samples are products of multipliers and entry masses, which have
polynomial height (Theorem~\ref{hs:lp-cost} and the remark on heights
after it), and the later steps only sort, add and normalize them.
\end{proof}

\subsection{The signed type for linear programming}\label{pc:lps-sub}

The signed row of the linear-programming schedule has a coverage that is
not concave on $[0,1]$, so even the mean bid of a true reference need not
be monotone, and the search of Section~\ref{pc:fps-sub} has nothing to
test. Instead we use Lemma~\ref{sg:active-prefix}: the mean signed gain of
every true reference is at most $c_9$ times the payoff of a winner game on
nine draws. Winner games can be priced (Section~\ref{pc:scale-sub}). We
let a learner over nine-slot winner games play against the signed market.
In each round the learner's distribution is priced, which fixes a test
price $y$, and projected ascent searches for a perturbation $v$ at which
the signed market gains at $y+\exshift v$. If the ascent finds none, the
round posts. Otherwise the perturbation is a loss for the learner, and
after enough rounds the regret bound of the learner shows that the signed
gains on the witnessed perturbations have small mean on every true
reference while their pricing mean is substantial. The difference is
turned into a correction.

We first state the argument abstractly. Let $E$ be a finite set of
experts with nonnegative pricing weights of positive total, and write $\EE_{\rm p}$ for the
normalized pricing mean. Let $\mathcal S$ be a family of probability
measures on $E$, the \emph{true laws}. Let $\mathcal B$ be a finite set
of \emph{test games}. For every $y\in\Q^N$ and $v\in[-1,1]^N$ suppose
given numbers $g_b(y,v)\in[-1,1]$ for $b\in\mathcal B$, and for every
expert an affine function $f\mapsto G_e(y,v;f)$ on $\R^N$ and a number
$V_e(y,v)$, the \emph{penalized gain}.

\begin{lemma}[Temporary markets]\label{pc:temporary}
Let $\varepsilon_{\rm sg}\in(0,1)$ and constants $\Lambda_1,\Lambda_V\ge1$,
$c_9>0$ and $\chi\ge1$ be given, and assume the following for all $y,v$.
\begin{enumerate}[label=(\roman*)]
\item (Bounds.) $\|\nabla_fG_e(y,v;\cdot)\|_1\le\Lambda_1$ and
$|V_e(y,v)|\le\Lambda_V$ for every expert.
\item (Small penalty.) $\EE_{\rm p}\bigl[G_e(y,v;v)-V_e(y,v)\bigr]\le
\varepsilon_{\rm sg}/4$.
\item (Domination.) For every true law $\sigma$ there are a probability
distribution $\pi_\sigma$ on $\mathcal B$ and a number
$\rho_\sigma\in(0,\chi]$, neither depending on $y$ and $v$, with
$\EE_\sigma V_e(y,v)\le\rho_\sigma c_9\,\EE_{\pi_\sigma}g_b(y,v)$.
\item (Test pricing.) For all positive weights on $\mathcal B$ one can
compute $y$ such that the normalized mean of $g_b(y,v)$ is at most
$\varepsilon_1$ for every $v\in[-1,1]^N$, where
$\varepsilon_1:=\gamma_0/(12\chi c_9)$ and $\gamma_0:=\varepsilon_{\rm sg}/4$; we
assume $\varepsilon_1\le\frac12$.
\end{enumerate}
Put $\theta_{\rm w}:=\varepsilon_{\rm sg}/2$,
$\delta:=\theta_{\rm w}/(2\Lambda_1^2)$, $L_{\rm a}:=\lceil2N/(\delta\theta_{\rm w})\rceil$,
let $g_{\rm a}$ be the largest power of two with
$g_{\rm a}\le\delta\theta_{\rm w}/(6N)$, and put
$\lambda:=\varepsilon_1$, $J_{\rm w}:=\max(1,\lceil\lceil\log_2|\mathcal B|\rceil/\lambda^2\rceil)$, a
computable upper bound for $\log|\mathcal B|/\lambda^2$, and
$\alpha:=\min\bigl(1/(2\Lambda_V),\gamma_0/(4\Lambda_V^2)\bigr)$. The
following attempt ends either with a post or with a correction.

Start a learner with unit weights on $\mathcal B$. In each round, compute
$y$ by (iv) for the learner's weights, and let
$F(v;f):=\EE_{\rm p}G_e(y,v;f)$. Starting at $v_1=0$, run the ascent
$v_{k+1}:=\mathcal R(\clip_{[-1,1]^N}(v_k+\delta a_k))$ with
$a_k:=\nabla_fF(v_k;\cdot)$, where $\mathcal R$ rounds every coordinate to
a nearest multiple of $g_{\rm a}$, for $k\le L_{\rm a}$. If some
$F(v_k;v_k)>\theta_{\rm w}$, the first such $v_k$ is the round's
\emph{witness}; multiply the weight of every $b$ by
$1+\lambda g_b(y,v_k)$ and start the next round. Otherwise the round
\emph{posts}.
\begin{enumerate}[label=(\alph*)]
\item If a round posts with price $y$ and ascent points
$v_1,\ldots,v_{L_{\rm a}}$, then for every $f\in[-1,1]^N$ some $k$ has
$F(v_k;f)\le\varepsilon_{\rm sg}$.
\item If $J_{\rm w}$ rounds have witnesses $(y_k,v_k)$, let $X_e$ be the
average of $V_e(y_k,v_k)$ over these rounds. Then the factors
$\kappa_e:=(1-\alpha X_e)/(1-\alpha\gamma_0)$ have pricing mean at most
one, lie in $[1-\alpha\Lambda_V,(1+\alpha\Lambda_V)/(1-\alpha\gamma_0)]$,
and satisfy $\EE_\sigma\log\kappa_e\ge\alpha\gamma_0/2$ for every true
law $\sigma$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $F(\cdot;f)$ is affine in $f$ with gradient $a_k$ at
$v_k$, so $F(v_k;f)-F(v_k;v_k)=a_k^\top(f-v_k)$, and
$\|a_k\|_2\le\|a_k\|_1\le\Lambda_1$. Lemma~\ref{pc:ascent} with
$\|f-v_1\|_2^2\le N$ gives
\[
 \frac1{L_{\rm a}}\sum_k\bigl(F(v_k;f)-F(v_k;v_k)\bigr)\le
 \frac N{2\delta L_{\rm a}}+\frac{\delta\Lambda_1^2}2+\frac{3Ng_{\rm a}}{2\delta}
 \le\frac{3\theta_{\rm w}}4 .
\]
Every $F(v_k;v_k)$ is at most $\theta_{\rm w}$ in a posting round, so the
least $F(v_k;f)$ is at most $\frac74\theta_{\rm w}<\varepsilon_{\rm sg}$.

(b) In every witness round, by (ii),
$\EE_{\rm p}V_e(y_k,v_k)\ge F(v_k;v_k)-\varepsilon_{\rm sg}/4>
\theta_{\rm w}-\varepsilon_{\rm sg}/4=\gamma_0$, so
$\EE_{\rm p}X_e\ge\gamma_0$ and the pricing mean of $\kappa_e$ is at most
one. The bounds on $\kappa_e$ follow from $|X_e|\le\Lambda_V$. The learner
receives in each round losses $g_b(y_k,v_k)\in[-1,1]$ whose mean under its
normalized weights is at most $\varepsilon_1$, by (iv). By
Lemma~\ref{pc:mw}, every $b$ has average
$\bar g_b\le\log|\mathcal B|/(\lambda J_{\rm w})+\lambda+\varepsilon_1\le3\lambda$.
For a true law $\sigma$, (iii) in each round and averaging give
$\EE_\sigma X_e\le\rho_\sigma c_9\EE_{\pi_\sigma}\bar g_b\le3\chi c_9\lambda
=\gamma_0/4$, since $\pi_\sigma$ and $\rho_\sigma$ are the same in all
rounds. With
$|\alpha X_e|\le\frac12$ and $\log(1-u)\ge-u-u^2$ for $|u|\le\frac12$,
\[
 \EE_\sigma\log\kappa_e\ge-\alpha\EE_\sigma X_e-\alpha^2\Lambda_V^2+\alpha\gamma_0
 \ge\alpha\gamma_0-\frac{\alpha\gamma_0}4-\frac{\alpha\gamma_0}4 .
\]
\end{proof}

Hypothesis (iii) is used only after averaging over the rounds, which is
why $\pi_\sigma$ and $\rho_\sigma$ must not depend on the round.

We now instantiate the lemma for the signed class of
Lemma~\ref{sg:row-lp}: arity six, rule~(L) with rates $\theta_e\in\{1,\chi\}$,
weights $w$ and fee $\varphi$ satisfying \eqref{sg:lp-prefix} and
\eqref{sg:lp-approx}, and $c_9$ as there. Write $S_w=\sum_\ell|w_\ell|$
and $\bar S:=S_w+\varphi$, and put
\[
 c_{\rm pen}:=\bigl\lceil2\bar S+90c_9\bigr\rceil,\qquad
 \Lambda_1:=\chi\bar S,\qquad \Lambda_V:=\chi(\bar S+c_{\rm pen}).
\]
For the certified row, $c_{\rm pen}=100$.

\emph{Bins.} The entries are oriented by slots. For an axis $\{i,j\}$,
$i>j$, of an expert, the \emph{oriented entry} is $A_{ij}$ if $s_j$
precedes $s_i$ in the fixed order of slots with $\bot$ first, or if
$s_i=s_j$, and $A_{ji}$ otherwise; its \emph{slot pair} is the
corresponding ordered pair of slots. Fix a rational $\xi_{\rm b}>0$ and
an integer $k_{\rm qu}$, chosen below. Form the quantile samples of
Lemma~\ref{pc:samples}. For every slot pair pool the oriented entries of
all samples with that slot pair, over all axes, descriptors and pivots,
with the sample weights. Partition the line for each slot pair as in
Lemma~\ref{pc:labels}, with $\xi_{\rm b}$ in place of $\xi'$ (a slot pair with
no pooled entry, or with pooled mass zero, gets the single bin formed by
the whole line), into at most
$2\lceil1/\xi_{\rm b}\rceil-1$ \emph{bins}: singletons and open intervals
carrying at most $\xi_{\rm b}$ of the pooled mass. Choose in every bin a
fixed rational representative, its element for a singleton and the least
pooled entry in it for an open bin that contains one; an unbounded open bin
without pooled entries gets its finite endpoint shifted by one into the bin;
an open bin without pooled entries and with two finite endpoints gets its
exact midpoint, and the whole line gets $0$. An expert has, on each axis, the bin
of its oriented entry.

At $(y,v)$, the \emph{key} of a slot pair $(a,b)$ is
$(\mathbf e_b-\mathbf e_a)^\top(y+\exshift v)$, with $\mathbf e_\bot=0$, so that
an oriented entry $A$ with this slot pair has comparison sign
$\sgn(A-(\mathbf e_b-\mathbf e_a)^\top(y+\exshift v))$ at $y+\exshift v$. The key
is common to all experts and pivots. An expert is \emph{ambiguous} if one of
its bins straddles the key of its slot pair. The \emph{representative order} of
an expert orders its options by the signs of the representatives at
$y+\exshift v$, with the priority of Definition~\ref{sg:rule}.

\begin{definition}[Signed gain with ambiguity credit]\label{pc:lp-gain}
For an expert $e$ at $(y,v)$ and $f\in\R^N$, let $G_e(y,v;f):=\theta_e\bar S$
if $e$ is ambiguous. Otherwise, if the representative order is
transitive, let $G_e(y,v;f)$ be the gain~\eqref{sg:bid} computed with this
order and feedback $f$; if it is cyclic, let $G_e(y,v;f):=0$. Put
$V_e(y,v):=G_e(y,v;v)-c_{\rm pen}\theta_e\mathbf 1\{e\text{ ambiguous}\}$.
\end{definition}

The \emph{test games} are the winner games with nine slots
$s_1,\ldots,s_9$ in the fixed slot order, with entries chosen among the
representatives: for every pair of positions $0\le j<i\le9$ the entry
$A_{ij}$ is a representative of a bin of the slot pair $(s_j,s_i)$, where
$s_0=\bot$. Their gains are the winner payoffs
$g_b(y,v):=G_b(y,v)$ of~\eqref{ex:winner-payoff}, with the feedback
replaced by $v$. There are $O(N^9)$ test games, and their entries take
$O(1)$ values per slot pair, hence $O(N^2)$ affine comparisons.

\begin{lemma}[The linear-programming signed type]\label{pc:lp-signed}
Choose $\xi_{\rm b}$ and $k_{\rm qu}$ with
$\binom72(\xi_{\rm b}+C_{\rm int}/k_{\rm qu})\le\varepsilon_{\rm sg}/(8\chi(\bar S+c_{\rm pen}))$,
where $C_{\rm int}=2\lceil1/\xi_{\rm b}\rceil-1$, and suppose
$\eta\chi\bar S<1$. Run attempts of Lemma~\ref{pc:temporary}, with new
bins and test games at each attempt; after a post, select after the
feedback $f$ a $k$ minimizing $F(v_k;f)$, take the test price
$y+\exshift v_k$, and apply the factors
$(1+\eta G_e(y,v_k;f))/(1+\eta\varepsilon_{\rm sg})$; after a correction,
start a new attempt; after $K_{\rm c}:=\lceil6\chi/(\alpha\gamma_0)\rceil$
corrections, post a price as allowed by alternative~(E) of
Definition~\ref{sg:signed-contract} and apply no update.
This meets Definition~\ref{sg:signed-contract} with allowance
$\varepsilon_{\rm sg}$, correction gain $\alpha\gamma_0/2$, floor
$1-\alpha\Lambda_V\ge\frac12$, and gains $g'_e=G_e(y,v_k;f)$, which
satisfy $g'_e\ge g_e(y+\exshift v_k;f)$ on true experts. Moreover:
\begin{enumerate}[label=(\alph*)]
\item a probe makes at most $K_{\rm c}+1=O(1)$ attempts, each with at most
$J_{\rm w}+1=O(\log N)$ rounds;
\item the update and every correction are functions of the slot tuple,
the copy and the bins of the expert; they lie between two positive
constants and are determined by the cuts of Lemma~\ref{ex:keys}(a) at the
bin endpoints pulled back to the guess axis. These thresholds are a
bounded number per direction, each stored as an integer or an integer
plus $\frac12$ in $[-4R,4R]$, with two integer cuts; thresholds with a
constant outcome on $[-4R,4R]$ are not stored;
\item the block representation is requested at a bounded number of
quantiles and subinterval masses per fresh cell, in a bounded number of
passes per attempt;
\item a probe costs $\softO(N^{10})$ operations of the sequential
exact-scalar model, apart from the history operations, and all numbers
have polynomial height.
\end{enumerate}
\end{lemma}

\begin{proof}
We verify the hypotheses of Lemma~\ref{pc:temporary}, with $E$ the
experts of the class and $\mathcal S$ the normalized true local
references of Definition~\ref{sg:reference}.

\emph{Bounds and dominance on true experts.} If an expert is not
ambiguous, its gain is $\theta_e$ times a sum of distinct weights with
feedback coordinates, minus the fee, so $|G_e|\le\theta_e\bar S$ and the
gradient has $\ell_1$ norm at most $\chi S_w$. Hence (i) holds. On a true
expert that is not ambiguous, every representative and the true entry
lie in a common bin that does not straddle the key, so they have the
same signs at $y+\exshift v$; the representative order is the true order
at $y+\exshift v$, which is transitive, and $G_e(y,v;f)=g_e(y+\exshift v;f)$.
On an ambiguous true expert, $G_e=\theta_e\bar S\ge|g_e|$, since the
ranks of a true expert are distinct. So $G_e\ge g_e(y+\exshift v;\cdot)$
on true experts.

\emph{Small penalty.} By Lemma~\ref{pc:labels}(a), applied to the pooled
slot pairs, the sample weight of the experts having some entry in a
straddling bin is at most $\binom72\xi_{\rm b}$: at most one bin per slot
pair straddles, and the pooled masses of the slot pairs add up to
$\binom72$ times the total. The indicator that the entry on a given axis
lies in a straddling bin is determined by a partition of that axis into
at most $C_{\rm int}$ intervals, so by Lemma~\ref{pc:samples} the pricing
probability of ambiguity is at most
$p_{\rm amb}:=\binom72(\xi_{\rm b}+C_{\rm int}/k_{\rm qu})$. Since
$G_e(y,v;v)-V_e(y,v)=c_{\rm pen}\theta_e\mathbf 1\{\text{ambiguous}\}$, the
penalty has pricing mean at most $c_{\rm pen}\chi p_{\rm amb}\le\varepsilon_{\rm sg}/4$.

\emph{Domination.} Fix a true local reference $\sigma$ with mass
parameter $M$, a consistent hypothesis, threshold $t$ and slot law $\mu$.
Let $\pi_\sigma$ be the law of the test game obtained from nine
independent draws from $\mu$, sorted in the slot order, whose entries are
the representatives of the bins of the true entries
\eqref{sg:true-comparisons} with threshold $t$. Let $p$ be the
probability that the true expert of six independent draws is ambiguous;
this event depends on the slots only, not on the marks. Index the
comparisons of the nine draws by the draws themselves, before sorting:
nine with ground and $36$ between pairs of draws. Each has the law of a
comparison of the first draw with ground, respectively of the first two
draws, among six independent draws, so it straddles with probability at most
$p$. Since bins are attached to oriented entries, sorting does not change
which comparisons straddle. If none straddles, the test
game orders the drawn options as the true order at $y+\exshift v$, its
winner is the first drawn active slot in layout order, or $\bot$, and
its payoff equals the realized payoff $v_s$ of that slot, or $0$; otherwise
the two payoffs differ by at most two. Taking expectations, the nine-draw
winner payoff of Section~\ref{sg:sec-nine} with feedback $v$ is at most
$\EE_{\pi_\sigma}g_b(y,v)+90p$. By Lemma~\ref{sg:active-prefix}, with test
price $y+\exshift v$ and feedback $v$,
\[
 \frac1M\int g_e(y+\exshift v;v)\,d\sigma\le c_9\EE_{\pi_\sigma}g_b(y,v)+90c_9p .
\]
Under the marked tuple law, $\sigma$ has density $M/\theta_e$, so
$M^{-1}\int\theta_e\mathbf 1\{\text{ambiguous}\}\,d\sigma=p$, and on
ambiguous true experts $G_e-g_e\le2\theta_e\bar S$. Therefore
\[
 \frac1M\int V_e(y,v)\,d\sigma\le c_9\EE_{\pi_\sigma}g_b(y,v)
 +(90c_9+2\bar S-c_{\rm pen})p\le c_9\EE_{\pi_\sigma}g_b(y,v).
\]
The total mass of $\sigma$ lies in $[M/\chi,M]$, so (iii) holds for the
normalized reference with $\rho_\sigma=M/\sigma(\text{total})\le\chi$.

\emph{Test pricing.} Hypothesis (iv) is Lemma~\ref{pc:scale} with option
bound ten, after the reductions of Lemma~\ref{pc:lp-winner}: the test
games are winner games of arity nine with at most $C_{\rm int}$ entry
values per slot pair. Normalize the learner's weights, apply
Lemma~\ref{pc:sparsify}(a) with $q=9$, for which $c_q=5$, and accuracy
$\varepsilon_1/2$, which gives $\softO(N^7)$ games in
$\softO(N^{10})$ operations, and apply Lemma~\ref{pc:scale} with
$\varepsilon'=\varepsilon_1$, in $\softO(N^2\cdot N\cdot N^7)=\softO(N^{10})$
operations.

\emph{The contract.} By Lemma~\ref{pc:temporary}(a), after a post the
selected $k$ has pricing mean gain $F(v_k;f)\le\varepsilon_{\rm sg}$. The
post $Y$ of Lemma~\ref{ex:posting} at $y$ retains every comparison that
holds weakly at $y+\exshift v_k$. The factors are positive since
$\eta|G_e|\le\eta\chi\bar S<1$. By Lemma~\ref{pc:temporary}(b), every
correction has pricing mean at most one, floor
$1-\alpha\Lambda_V\ge\frac12$, and log gain $\alpha\gamma_0/2$ on every
normalized true reference. With $K_{\rm c}=\lceil3\chi/(\alpha\gamma_0/2)\rceil$
this is Definition~\ref{sg:signed-contract}. The number of attempts is at
most $K_{\rm c}+1$, a constant, and an attempt has at most $J_{\rm w}+1$
rounds, with $J_{\rm w}=O(\log N)$ since $|\mathcal B|$ is polynomial.
This proves (a).

\emph{Cuts.} The update and the corrections depend on the expert only
through its slot tuple, its copy, and its bins: the ambiguity and the
representative order at the finitely many pairs $(y,v)$ of the attempt
are functions of the bins. A bin is determined by its endpoints, which
are pooled sample entries, that is, quantiles plus historical prices.
Pulled back to the guess axis of a descriptor, whose ground entries carry
its own pivot price $h$, a boundary $z'+h'$ becomes $z'+h'-h$, which need
not be an integer and need not lie in $[-4R,4R]$. Only its outcomes against
integer guesses matter, so we record it as an integer, or as its floor
plus $\frac12$, with the flag of a constant outcome outside $[-4R,4R]$, as
for winner keys (Section~\ref{hs:lp}); Lemma~\ref{ex:keys}(a) then gives two
cuts per endpoint. The bins are pooled per slot pair, so the history
directions of a signed class are refined by the ordered slot pair and the
orientation, and, for comparisons with the ground option only, by the
pivot description, as in Section~\ref{hs:section}; there are still
$\softO(N^2)$ directions, each with $O(1)$ boundaries per probe. The
factors are between the constants of Lemma~\ref{pc:temporary}(b) and
$(1\pm\eta\chi\bar S)/(1+\eta\varepsilon_{\rm sg})$. This proves (b).

\emph{Requests and cost.} An attempt requests $k_{\rm qu}$ quantiles per
fresh cell for the samples and, after the bins are fixed, the masses of
the intersections of each fresh cell with the $O(1)$ bins of its
direction. By Lemma~\ref{hs:block-rep}, the pricing weights of the
experts with a given descriptor, fresh box and tuple of bins are the
multiplier of the box times the product of these masses; there are
$\softO(N^7)$ such \emph{cells}, and $G_e$ and $V_e$ are constant on each.
Forming the samples, the bins and the cells costs $\softO(N^7)$. An
evaluation of $F(v;\cdot)$ and its gradient computes the
$\softO(N^2)$ keys at $y+\exshift v$ and visits every cell once, in
$\softO(N^7)$ operations; a round makes $L_{\rm a}=O(N)$ of them, and
rounding to the grid of step $g_{\rm a}$ takes $O(\log N)$ comparisons
per coordinate. Updating the learner's weights costs $O(N^9)$. Test
pricing costs $\softO(N^{10})$ per round. With $O(\log N)$ rounds per
attempt and $O(1)$ attempts, a probe costs $\softO(N^{10})$; posting
adds $\softO(N^6)$. The learner's weights are products of $O(\log N)$
factors $1+\lambda g_b$, where $g_b$ is a coordinate of a grid vector, so
they have polynomial height, and so do the $X_e$, which are averages of
$O(\log N)$ values of $V_e$ at grid vectors. Test prices have polynomial
height by Lemma~\ref{pc:scale} and are discarded after their comparisons
have been read.
\end{proof}

\subsection{Proof of the cutting-plane lemma}\label{pc:volume-sub}

We prove Lemma~\ref{pc:volumetric}. The method keeps a list of strict
inequalities $a_i^\top x>b_i$, all valid on the hidden ball $\mathcal Z$,
and a point $x$ near the minimizer of a regularized volumetric
potential. It queries the oracle only when the potential is nearly
minimized and all rows are significant. Each cut raises the minimum of
the potential by a fixed amount, each deletion lowers it by much less,
and the potential is bounded above as long as the oracle rejects. We use
three named constants,
\[
 u_{\rm v}:=10^{-24},\qquad\tau_{\rm v}:=u_{\rm v}^2,\qquad
 \theta_{\rm v}:=10^{-6}u_{\rm v}.
\]
The proof uses only the relations $\tau_{\rm v}=u_{\rm v}^2$ and
$u_{\rm v}^2\le\theta_{\rm v}\le10^{-6}u_{\rm v}$, together with the
smallness of $u_{\rm v}$; other constants with these relations would do.

\emph{Padding.} It suffices to prove the lemma for $N$ larger than an
absolute constant $N_{\rm v}$. For smaller $N$ append $N_{\rm v}-N$
coordinates, which the oracle ignores, and return the normal with zeros
appended. The ball of radius $\zeta/2$ about the center of $\mathcal Z$
with zeros appended satisfies all cuts, and lies in the ball of radius
$R_0$.

\emph{Local quantities.} Put $\sigma:=R_0^{-2}$. At a point $x$ that
satisfies all current rows strictly, let
\[
 r_i:=\frac{a_i}{a_i^\top x-b_i},\quad H:=\sigma I+\sum_ir_ir_i^\top,\quad
 p_i:=r_i^\top H^{-1}r_i,\quad Q:=\sigma I+\sum_ip_ir_ir_i^\top,
\]
and $m_{\rm v}:=\min(\{1\}\cup\{p_i\})$. Then $0<p_i<1$, $\sum_ip_i\le N$ and
$m_{\rm v}H\preceq Q\preceq H$. Write $\|z\|_P^2:=z^\top Pz$ for positive
definite $P$. Since $Q\succeq m_{\rm v}H$ and $Q\succeq p_ir_ir_i^\top$,
\begin{equation}\label{pc:row}
 \|r_i\|_{Q^{-1}}^2\le\min(p_i/m_{\rm v},1/p_i)\le m_{\rm v}^{-1/2}.
\end{equation}
The potential and its gradient are
\[
 V(x):=\tfrac12\log\det H+\tfrac\sigma2\|x\|_2^2,\qquad
 g(x):=\sigma x-\sum_ip_ir_i .
\]
For a displacement $h$ put $d_i:=r_i^\top h$. Differentiating twice
gives the quadratic form
$\sigma\|h\|_2^2+3\sum_ip_id_i^2-2\sum_{i,l}d_id_l(r_i^\top H^{-1}r_l)^2$.
The double sum is the squared Frobenius norm of
$\sum_id_iH^{-1/2}r_ir_i^\top H^{-1/2}$, hence nonnegative, and it is at
most $\sum_ip_id_i^2$, by $2d_id_l\le d_i^2+d_l^2$ and
$\sum_l(r_i^\top H^{-1}r_l)^2=r_i^\top H^{-1}(H-\sigma I)H^{-1}r_i\le p_i$.
Therefore $Q\preceq\nabla^2V\preceq3Q$.

\emph{The iteration.} Initially there are no rows and $x=0$. We keep the
invariant $\|g\|_{Q^{-1}}\le\min(m_{\rm v},\tau_{\rm v})/1000$. If
$m_{\rm v}<\tau_{\rm v}$, delete a row of least score. Otherwise query the
oracle at $x$. If it rejects with normal $a$, add the row
$a^\top z>a^\top x-s$, where $s>0$ is chosen so that
$\theta:=(a/s)^\top H^{-1}(a/s)\in[\theta_{\rm v},2\theta_{\rm v}]$. The
row is valid on $\mathcal Z$ and strict at $x$. After each change,
recenter as described below. Write $H_0$, $Q_0$, $m_1$ and $g_0$ for the
quantities at the same point just after the change.

\emph{Changes.} We claim the following bounds, with
$E:=10\theta_{\rm v}^{3/2}/u_{\rm v}$ for an insertion and $E:=6m_{\rm v}$ for a
deletion:
\begin{align*}
 &\text{insertion:}&m_1&\ge\tau_{\rm v}/2,&\|g_0\|_{Q_0^{-1}}&\le E,&\Delta V&\ge0.4\theta_{\rm v};\\
 &\text{deletion:}&m_1&\ge m_{\rm v},&\|g_0\|_{Q_0^{-1}}&\le E,&\Delta V&\ge-m_{\rm v},
\end{align*}
and $H/2\preceq H_0\preceq2H$ and $Q_0\succeq Q/2$ in both cases. For an
insertion with $r:=a/s$, the Sherman--Morrison formula shows that the
old scores decrease by $e_i=(r_i^\top H^{-1}r)^2/(1+\theta)$, where
$e_i\le p_i\theta/(1+\theta)$ and $\sum_ie_i\le\theta$, and the new score
is $\theta/(1+\theta)$. Hence $m_1\ge\min(m_{\rm v}/(1+\theta),\theta/2)\ge\tau_{\rm v}/2$
and $Q_0\succeq Q/(1+\theta)$. For a deletion of $r$ with score $m_{\rm v}$, the
other scores increase by $e_i=(r_i^\top H^{-1}r)^2/(1-m_{\rm v})$, where
$e_i\le p_im_{\rm v}/(1-m_{\rm v})$ and $\sum_ie_i\le m_{\rm v}/(1-m_{\rm v})$; and
$m_{\rm v}rr^\top\preceq m_{\rm v}^2H\preceq m_{\rm v}Q$, so $Q_0\succeq Q/2$. The change of
the gradient consists of $\sum_ie_ir_i$ and the term of the changed row.
By Cauchy--Schwarz, $\|\sum_ie_ir_i\|_{Q^{-1}}\le(\sum_ie_i^2/p_i)^{1/2}$,
which is at most $\theta$, respectively $m_{\rm v}/(1-m_{\rm v})$. The changed row
contributes $\frac\theta{1+\theta}\|r\|_{Q^{-1}}\le\theta\sqrt{\theta/\tau_{\rm v}}$
on insertion, by $Q\succeq\tau_{\rm v}H$, and $m_{\rm v}\|r\|_{Q^{-1}}\le m_{\rm v}$ on
deletion, by~\eqref{pc:row}. Adding the invariant bound and a factor
$\sqrt2$ for the change of metric gives the bounds on $g_0$, since
$\sqrt2(\tau_{\rm v}/1000+2\theta_{\rm v}+(2\theta_{\rm v})^{3/2}/u_{\rm v})\le
10\theta_{\rm v}^{3/2}/u_{\rm v}$ and
$\sqrt2(m_{\rm v}/1000+m_{\rm v}/(1-m_{\rm v})+m_{\rm v})\le6m_{\rm v}$. The log determinant changes
by $\log(1+\theta)$, respectively $\log(1-m_{\rm v})$, which gives the bounds
on $\Delta V$.

\emph{Recentering.} Assume for the moment that $m_{\rm v}\ge N^{-10}$ throughout;
we verify this below. On the ball of $Q_0$-radius $10E$ about the
current point, every slack changes by a relative amount at most
$\xi_{\rm v}:=10E\,m_1^{-1/4}$, by~\eqref{pc:row}. For an insertion
$\xi_{\rm v}\le100\theta_{\rm v}^{3/2}u_{\rm v}^{-1}(\tau_{\rm v}/2)^{-1/4}<10^{-4}$,
and for a deletion $\xi_{\rm v}\le60m_{\rm v}^{3/4}<10^{-4}$. On this ball $H$ lies
between $(1+\xi_{\rm v})^{-2}H_0$ and $(1-\xi_{\rm v})^{-2}H_0$, the scores change
by factors in $[((1-\xi_{\rm v})/(1+\xi_{\rm v}))^2,((1+\xi_{\rm v})/(1-\xi_{\rm v}))^2]$,
and $Q$ lies between $0.99Q_0$ and $1.01Q_0$; so
$Q_0/2\preceq\nabla^2V\preceq4Q_0$. Starting from the current point,
apply $k_{\rm v}:=\lceil1000\log_2(2N)\rceil$ steps (any number with
$(7/8)^{k_{\rm v}}\le(2N)^{-190}$ would do)
$y\mapsto y-\frac14Q_0^{-1}\nabla V(y)$, each rounded with error at most
$N^{-40}$ in the $Q_0$-norm. Conjugated by $Q_0^{-1/2}$, the average
Hessian along a step has spectrum in $[\frac12,4]$, so the exact step
multiplies the gradient by a matrix of norm at most $\frac78$, and the
rounding adds at most $4N^{-40}$ in the dual norm. By induction, after
$j$ steps $\|\nabla V\|_{Q_0^{-1}}\le(\frac78)^jE+32N^{-40}$, and the total
step length is at most $2E+9k_{\rm v}N^{-40}<10E$, so all steps stay in the
ball. At the end the gradient is at most $(2N)^{-190}E+32N^{-40}$, which
gives the invariant at the new point for large $N$, by $m_1\ge N^{-10}$
and the comparison of $Q$ with $Q_0$. By convexity on the ball, $V$
decreases during recentering by at most $\|g_0\|_{Q_0^{-1}}\cdot10E\le10E^2$.
So an insertion with its recentering raises $V$ by at least
$0.4\theta_{\rm v}-10E^2\ge\theta_{\rm v}/3$, and a deletion with its
recentering lowers it by at most $m_{\rm v}+360m_{\rm v}^2\le2\tau_{\rm v}$.

After an insertion the least score is at least $\tau_{\rm v}/4$. After a
deletion it is at least $m_{\rm v}(1-240m_{\rm v}^{3/4})$, by the score comparison
with $\xi_{\rm v}\le60m_{\rm v}^{3/4}$. Thus a deletion increases $m_{\rm v}^{-3/4}$ by at
most an absolute constant, and insertions restore $m_{\rm v}\ge\tau_{\rm v}/4$.
Over at most $N^6$ iterations this gives $m_{\rm v}\ge N^{-10}$ for large $N$,
which justifies the assumption. Rows are inserted only when every score
is at least $\tau_{\rm v}$, so there are at most $1+N/\tau_{\rm v}$ rows.

\emph{Termination.} At a point after recentering take any $z\in\mathcal Z$,
and put $h:=z-x$, $d_i:=r_i^\top h$, $W:=\sum_ip_i|d_i|$ and
$l:=\sqrt\sigma\|h\|_2$. Validity of the rows at $z$ gives $d_i\ge-1$, so
$W\le2N+\sum_ip_id_i=2N+\sigma x^\top h-g^\top h$. Since
$\|z\|_2\le R_0$, $\sigma x^\top h\le\frac12-\frac12l^2$. Also
$\sum_ip_id_i^2\le W^2/m_{\rm v}$, so $\|h\|_Q\le l+W/\sqrt{m_{\rm v}}$ and
$-g^\top h\le(m_{\rm v}/1000)(l+W/\sqrt{m_{\rm v}})$. Hence $W=O(N)$ and
$l=O(\sqrt N)$, so $\sqrt\sigma\|x\|_2=O(\sqrt N)$ and
$\|h\|_H\le l+W/m_{\rm v}=O(N/m_{\rm v})$. Applying this to the two ends of every
diameter of $\mathcal Z$ gives $\|H\|_2=O((N/(m_{\rm v}\zeta))^2)$, and therefore
$V\le O(N\log(2N))$ at every such point, using $m_{\rm v}\ge N^{-10}$ and
$\zeta\ge1/\poly(N)$. Initially $V=-N\log R_0$. Deletions do not
outnumber insertions, and $\theta_{\rm v}/3>2\tau_{\rm v}$. Hence the
oracle accepts within $O(N(\log R_0+\log(2N)))$ iterations, which is
less than $N^6$ for large $N$, since $\log R_0=\softO(N^4)$.

\emph{Arithmetic.} We keep a nonsingular rational matrix $S$, initially
$R_0I$, with $\frac12I\preceq S^\top HS\preceq2I$ at every point after
recentering. During a change and its recentering $S$ is fixed. By the
factor two at a change and the bounds on the ball, $S^\top HS$ stays
between $I/5$ and $5I$, so $S^\top Q_0S$ lies between $(m_1/5)I$ and $5I$.
We compute each step in these coordinates as
$-\frac14(S^\top Q_0S)^{-1}S^\top\nabla V(y)$. Its Euclidean norm is
polynomial in $N$, and we round its entries to a dyadic mesh of size at
most $N^{-50}$, which gives the error $N^{-40}$ after mapping by $S$. The
point is updated by adding $S$ times the rounded vector. After the
recentering, let $C:=S^\top HS$ and factor $C=L_{\rm f}D_{\rm f}L_{\rm f}^\top$
with $L_{\rm f}$ unit lower triangular; the pivots lie in $[\frac15,5]$.
Compute a dyadic matrix $F$ within $N^{-10}$ of $L_{\rm f}^{-\top}D_{\rm f}^{-1/2}$
entrywise, with $O(\log(2N))$ bits per entry, by bisection for the
inverse square roots; then $\|F^\top CF-I\|_2<\frac12$, and $SF$ is the new
$S$. Centers and matrices thus change by coefficients on short dyadic
grids, and with a common power-of-two denominator their lengths grow by
$O(\log(2N))$ bits per update. The slack $s$ of a new row is taken to be
a power of $\frac43$; consecutive powers change $\theta$ by a factor
$\frac{16}9<2$, and the exponent is $O(\log R_0+\log(2N))$ in absolute
value since $\|a\|_\infty=1$ and $\sigma I\preceq H\preceq\poly(N)R_0^2I$.
It is found by exponential and binary search on the exponent, with
powering by squaring. The stored rows consist of oracle normals, these
slacks and rounded points, so their heights are bounded by the oracle
assumption, independently of earlier linear solves. All other matrices
are recomputed from the rows and from $S$ at every step.

Each step uses $O(1)$ products, inverses and triangular factorizations of
matrices of order $N$ and sums over at most $1+N/\tau_{\rm v}$ rows, which
take $\softO(N^3)$ operations in the sequential model (Lemma~\ref{aq:tapes}): products by
replication, sorting by index triples and summation, and elimination by
fraction-free pivoting, in which the scaled entries are updated by
$(a_{kk}a_{ij}-a_{ik}a_{kj})/d$ with $d$ the preceding leading minor. All
pivots are nonzero by positive definiteness, and Cramer's rule bounds the
entries by minors of polynomial height. Rounding a coefficient to the
dyadic mesh takes logarithmically many comparisons and doublings.
\qed

\providecommand{\exshift}{\vartheta}
\providecommand{\desc}{\mathfrak d}
\providecommand{\Zr}{Z_R}

\section{Maintaining price histories}\label{hs:section}

A probe updates the weights of its activation class by factors that
are determined by a few cuts on each axis (Lemma~\ref{ex:keys}).
Pricing a later probe needs the current weights, and these depend on
all earlier cuts of the class. This section shows how to keep the cuts
and how to answer the queries that pricing needs. Two facts from
Section~\ref{ex:sec} keep the cost small. First, the comparisons of an
expert are guessed independently (Definition~\ref{ex:descriptor}), so
all cuts lie on one-dimensional axes, and many descriptors share each
axis. Second, inside a block of Definition~\ref{ex:blocks} pricing
starts from the entry measure of Definition~\ref{ex:entry}, which
depends only on the positions of old cuts. For linear programming we
also discard old cuts. An old comparison may be replaced by an interval
containing it, at a controlled cost in the analysis, and a class is not
retained above the level where its influence on the root becomes small.

Section~\ref{hs:models} fixes the two computational models and proves
the packed-integer access lemma used in the linear-programming
implementation. Section~\ref{hs:records-sec} defines interval records
and proves the widening lemmas. Section~\ref{hs:retention-sec} states
the retention rule. Section~\ref{hs:queries} describes the queries on
the entry measure. Sections~\ref{hs:fp} and~\ref{hs:lp} give the costs
for fixed points and for linear programming.

\subsection{Computational conventions}\label{hs:models}

\paragraph{The fixed-point model.}
For fixed points we use the finite-word random-access machine of
Section~\ref{sec:results}. Words have $O(\log(d+L_d+2))$ bits, storage
is polynomial, and every operation is charged by the bit lengths of
its operands. Integer multiplication and division with remainder of
$h$-bit integers cost $\softO(h)$ bit operations~\cite{harvey2021}.
Inside Section~\ref{hs:fp} we write $L$ for $L_d$.

\paragraph{The linear-programming model.}
We make the model of Section~\ref{sec:results} explicit. Every number,
whether part of the input or formed by the algorithm, is a scalar.
Addition, subtraction, multiplication, division by a nonzero scalar,
comparison, and copying of scalars each cost one operation, whatever
the lengths of the scalars involved. Integers formed from bits, such
as packed lists of fields, are scalars like any other. No unit-cost
operation returns the integer part of a scalar, a remainder, or a bit
of a binary expansion. These are computed from the field operations
and comparisons, and charged accordingly (Lemma~\ref{hs:arith}).
Discrete control, such as indices, counters and record tags of
$O(\log(N+2))$ bits, is charged at bit cost. Data reside on a constant
number of sequential tapes, so a collection of records is read by
scanning it. Lemma~\ref{aq:tapes} in Appendix~\ref{aq:section} shows
that polylogarithmically many logical tapes, used as stacks, can be
simulated with polylogarithmic overhead, and that a list of $n$
records of bounded size can be sorted in $O(n\log(n+2))$ operations.
Every integer formed in this section has binary length polynomial in
$N$, so all heights remain polynomial, as Theorem~\ref{thm:lp-main}
requires.

The packed lists below gain from unit-cost arithmetic on long
integers: one scan of a few packed integers replaces many separate
reads. This is a property of the arithmetic model, and the bound of
Theorem~\ref{thm:lp-main} counts charged operations in this model.
Each charged operation on our integers costs a polynomial number of bit
operations in the bit model. Appendix~\ref{app:model} compares this
choice with models that charge such integers by their length.

\begin{lemma}[Charged conversions]\label{hs:arith}
Let $b$ be a positive integer given in binary.
\begin{enumerate}[label=(\alph*)]
\item If $x$ is a scalar with $|x|<2^b$, then $\lfloor x\rfloor$ can be
computed in $O(b)$ operations.
\item If $x\ge0$ and $m\ge1$ are integers with $x<2^b$, then
$\lfloor x/m\rfloor$ and $x\bmod m$ can be computed in $O(b)$
operations.
\item An integer $x$ with $0\le x<2^b$ can be converted to its $b$
binary digits, and conversely, in $O(b)$ operations.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), form $2^0,\ldots,2^b$ by doubling. If $x\ge0$, start with
$s=0$ and for $j=b,b-1,\ldots,0$ replace $s$ by $s+2^j$ whenever
$s+2^j\le x$; then $s=\lfloor x\rfloor$. For $x<0$ apply this to $-x$
and subtract one when $-x$ is not an integer, which one comparison
decides. For (b), double $m$ until it exceeds $x$, at most $b+1$ times,
and then subtract the multiples $2^jm$ in decreasing order of $j$
whenever possible. The subtracted exponents give the quotient, and the
final value is the remainder. For (c), the digits are those found in
(a). Conversely, Horner's rule doubles and adds $b$ times.
\end{proof}

We use two packing schemes. The first stores short fields in a few
long integers. The second stores long fields so that a batch of
requests to different fields is answered by one long remainder
computation.

\begin{lemma}[Packed access]\label{hs:packed}
Work in the linear-programming model, and let $F,Q,b$ be positive
integers bounded by a fixed power of $N$.
\begin{enumerate}[label=(\alph*)]
\item A list of $F$ fields of $b$ bits each can be stored in
$\softO(Fb)$ operations so that a batch of at most $Q$ requests,
each naming the index of a field, is answered in
$\softO(\sqrt{FQb}+Qb+1)$ operations.
\item If $Q\le b$, a list of $F$ fields of $b$ bits each can be stored
in $\softO(Fb)$ operations so that a batch of at most $Q$ requests is
answered in
\[
                 \softO\bigl(\sqrt{Fb}+Qb\bigr)
\]
operations.
\end{enumerate}
In both cases the requests of a batch are supplied together, and a
later batch may depend on the answers to earlier ones. The stored
representation does not change between batches, the whole list can
be recovered in $\softO(Fb)$ operations, and every integer formed has
binary length polynomial in $N$.
\end{lemma}

We use part (a) for short index fields, where $b$ is polylogarithmic
and the bound becomes $\softO(\sqrt{FQ}+Q)$, and part (b) for long
fields. The cost in (b) equals that of reading $\sqrt{Fb}$ bits plus
$b$ bits per request, as if blocks of $\sqrt{Fb}$ bits could be accessed
directly.

\begin{proof}
For (a), put $g=\max\{1,\lceil\sqrt{F/(Qb)}\rceil\}$ and store each
group of $g$ consecutive fields as one integer whose base-$2^b$ digits
are the fields. Forming it costs $O(gb)$ by Lemma~\ref{hs:arith}(c).
To answer a batch, sort the requests by group, scan the
$\lceil F/g\rceil$ group integers once, copying each, and open the
requested groups by Lemma~\ref{hs:arith}(c) at cost $O(gb)$ each.
Restoring the request order is a sort. The total is
$\softO(F/g+Qgb+Q)$, which is $\softO(\sqrt{FQb}+Qb+1)$ for our choice
of $g$.

For (b) we use the Chinese remainder theorem with pairwise coprime
moduli, one for each field. Write $X_1,\ldots,X_F$ for the fields.

\emph{Moduli.} We first find $F$ distinct primes $p_1,\ldots,p_F$ of
$O(\log(F+2))$ bits each. For $n\ge1$ we have
$4^n/(2n+1)\le\binom{2n}{n}\le(2n)^{\pi(2n)}$, where $\pi(u)$ counts
the primes at most $u$. The lower bound holds because $\binom{2n}{n}$
is the largest of the $2n+1$ terms of $(1+1)^{2n}$. For the upper
bound, the exponent of a prime $p$ in $\binom{2n}{n}$ is
$\sum_{j\ge1}(\lfloor 2n/p^j\rfloor-2\lfloor n/p^j\rfloor)$, a sum of
terms in $\{0,1\}$ that vanish for $p^j>2n$. Hence $\pi(2n)$ is at
least of order $n/\log n$, and doubling a limit $u$, starting from
$u=2$, yields $F$ primes once $u=O(F\log(F+2))$. Up to a limit $u$,
list the products $ij\le u$ with $i,j\ge2$ by repeated addition, sort
the $O(u\log u)$ records, and delete them from the list $2,\ldots,u$
by one merge. Put $m_i=p_i^b$, so that $0\le X_i<m_i$. Each $m_i$ has
$O(b\log(F+2))$ bits.

\emph{Products, remainders and inverses.} For a set $S$ of $h$ indices
write $P_S=\prod_{i\in S}m_i$. A balanced binary product tree on $S$,
with $P_S$ at the root, is formed by $h-1$ multiplications. Given an
integer $Z$ with $0\le Z<P_S$, its remainders modulo all $m_i$,
$i\in S$, are obtained by reducing modulo the products stored at the
children of the root and continuing down the tree. By
Lemma~\ref{hs:arith}(b) a reduction costs $O(1)$ plus the length of its
argument. The arguments at one level of the tree have total length
$O(hb\log(F+2))$, and there are $O(\log(h+1))$ levels, so this costs
$\softO(hb)$. The same tree gives $c_i=(P_S/m_i)\bmod m_i$ for all
$i\in S$ in $\softO(hb)$ operations: store $1$ at the root, and at a
child with product $P'$ and sibling product $P''$ store the parent's
value times $P''$, reduced modulo $P'$. By induction the value at a node
with product $P'$ is $(P_S/P')\bmod P'$. To invert $c_i$ modulo $m_i$,
compute $d=c_i^{p_i-2}\bmod p_i$ by repeated squaring. Since $p_i$ does
not divide $c_i$, Fermat's theorem gives $c_id\equiv1\pmod{p_i}$. If
$c_id\equiv1\pmod{p_i^j}$, then $d'=d(2-c_id)\bmod p_i^{\min\{2j,b\}}$
satisfies $c_id'\equiv1\pmod{p_i^{\min\{2j,b\}}}$, because
$1-c_id(2-c_id)=(1-c_id)^2$. After $O(\log b)$ such steps we have
$c_i^{-1}\bmod m_i$, at cost $\softO(b)$ per index.

\emph{Storage.} Put $W=\lceil\sqrt{Fb}\,\rceil+Qb$ and
$t=\min\{F,\lceil W/b\rceil\}$. Divide the fields into packets of
$t$ consecutive indices, the last possibly shorter. For a packet with
index set $I$ put $d_i=((P_I/m_i)\bmod m_i)^{-1}\bmod m_i$ and form
the integer
\[
                Y_I=\sum_{i\in I}X_i\,d_i\,(P_I/m_i).
\]
For $i\in I$ every other term is divisible by $m_i$, so
$Y_I\equiv X_i\pmod{m_i}$. We form $Y_I$ up the product tree of $I$
without division: a leaf holds $X_id_i$, and a node holds the sum of
the values of its two children, each multiplied by the product of the
other child. The integer $Y_I$ has $\softO(tb)=\softO(W)$ bits. Next
to $Y_I$ store one integer that lists the primes of the packet in
fixed-width binary fields. Preprocessing costs $\softO(Fb)$. The whole
list is recovered by unpacking each prime list, rebuilding the product
tree, and reducing $Y_I$ down the tree.

\emph{A batch.} Sort the requests, remove repetitions, and let $S$ be
the resulting set of indices, so $|S|\le Q$. Scan the packet list once,
copying each packet record, and attach to each $i\in S$ the integer
$Y_{I(i)}$ of its packet and that packet's prime list. There are at
most $1+Fb/W\le1+\sqrt{Fb}$ packets. Unpacking a prime list costs
$\softO(t)$, so this costs $\softO(Qt)=\softO(QW/b+Q)=\softO(W)$ in
total, using $Q\le b$. Form $m_i$ for $i\in S$, and in one pass up the
product tree of $S$ form
\[
            P_S=\prod_{i\in S}m_i,\qquad
            Z=\sum_{i\in S}Y_{I(i)}\,(P_S/m_i),
\]
again without division, by the rule used in storage. This takes
$O(Q)$ operations on integers of $\softO(W)$ bits. Reduce $Z$ modulo
$P_S$ once, at cost $\softO(W)$, and descend the product tree of $S$.
For $i\in S$, every term of $Z$ other than the $i$th is divisible by
$m_i$, because the moduli of $S$ are distinct, and
$Y_{I(i)}\equiv X_i\pmod{m_i}$. Thus $Z\bmod m_i=X_i(P_S/m_i)\bmod m_i$.
Multiplying by the inverse of $(P_S/m_i)\bmod m_i$ and reducing gives
$X_i$, because $0\le X_i<m_i$. These steps cost $\softO(Qb)$. Restoring
repetitions and the request order costs two sorts. The total is
$\softO(\sqrt{Fb}+W+Qb)=\softO(\sqrt{Fb}+Qb)$.

All lists in this proof are processed by sorts, merges and scans, and
the product trees use logarithmically many sequential lists, one per
level. Every integer formed has $\softO(W+Fb)$ bits.
\end{proof}

\subsection{Interval records and widening}\label{hs:records-sec}

Fix an activation class of arity $q$. For an axis $\{i,j\}$, $i>j$, of
a descriptor $\desc$, put $w=\mathbf e_{s_i}-\mathbf e_{s_j}$. The
\emph{history direction} of the axis is $w$ together with, when
$j=0$, the threshold description of $\desc$; for the signed class of
linear programming it also records the ordered slot pair and the
orientation of the axis (Lemma~\ref{pc:lp-signed}). At a price $y$ we have
$A_{ij}(y)=z_{ij}-\kappa$ with $\kappa=w^\top y-\mathbf 1_{\{j=0\}}h$,
and $\kappa$ depends only on the history direction and on $y$. We call
$\kappa$ the \emph{key} of the direction at $y$. There are
$O(N^2D)=\softO(N^2)$ history directions, where $D=O(\log(N+2))$ bounds
the number of depths, and every descriptor has $\binom{q+1}2$ axes.
Below, ``direction'' always means history direction.

The local factors of the history procedures have the following form,
which is how Lemma~\ref{ex:keys} and the pricing lemmas
(Lemmas~\ref{pc:lp-winner}, \ref{pc:fp-winner}, \ref{pc:lp-signed}
and~\ref{pc:fp-signed}) produce them. We group the local steps of a
probe, that is, its update and its corrections, into one \emph{event}.

\begin{definition}[Thresholds, events and interval records]
\label{hs:record}
A \emph{threshold} in a direction is a rational number $a$. Its
\emph{outcome} at a guess $z$ on an axis of that direction is
$\sgn(z-a)\in\{-1,0,+1\}$. An event owns a list of thresholds, at most
a fixed number $c_{\rm t}$ in each direction, and for each descriptor
a \emph{factor function} $\Phi$ from the outcome patterns of the
thresholds of its directions to an interval
$[\lambda_{\rm f}^{-1},\lambda_{\rm f}]$, where $\lambda_{\rm f}\ge1$ is
a fixed constant. The factor of the event at an expert $(\desc,z)$ is
$\Phi$ at the outcomes of the thresholds at the coordinates of $z$.
Patterns realized by no guess vector are assigned the value
$\lambda_{\rm f}^{-1}$.

An \emph{interval record} of a threshold $a$ is an interval $J$ of the
extended line, with an open or closed flag at each finite endpoint,
such that $a\in J$. The record $\{a\}$ is \emph{exact}. The
\emph{allowed set} of $J$ at an integer $z$ is
$\{\sgn(z-a'):a'\in J\}$. A record $J'$ \emph{widens} $J$ if
$J\subseteq J'$.
\end{definition}

A winner probe has one threshold per direction, the key at the shifted
price $y+\exshift f$ (Lemma~\ref{ex:keys}(b)). A signed probe of the
linear program has the boundaries of its common bins, pulled back to
the guess axis, as thresholds (Lemma~\ref{pc:lp-signed}). A signed
probe of the fixed-point algorithm has the keys at its one or two test
prices, and under the boosted-count rule of Definition~\ref{sg:rule}
also the keys of the ground directions at the parent's posted price
$Y^{\rm prev}$, which fix the rate; we let each probe of the call own a
copy of these. In each case the gain and every correction depend on
the guesses only through the outcomes of the probe's own thresholds,
as Definition~\ref{hs:record} requires. Every update and correction of
a linear-programming probe lies between two positive constants, and a
probe has at most $K_{\rm c}$ corrections, a constant for linear
programming (Definition~\ref{sg:signed-contract}). Hence a fixed
$\lambda_{\rm f}$ bounds the factors of linear-programming events. For
fixed points we never widen, and the bound $\lambda_{\rm f}$ is not
needed.

The weight of an expert is its initial weight times a \emph{return
expression} in the event factors. Such an expression is built from
event factors and positive constants by products and by maps
$x\mapsto a+bx$ with $a,b\ge0$. Affine exits $1-s_u+s_uP$, the
discounted exits $1-s_u+s_uP/\Gamma$ and group discounts $P/\Gamma$ of
Lemma~\ref{ex:restart}, and repetition returns $(1+P)/2$ are of this
form. Each event occurs at most once in the expression, since a
completed subtree enters its ancestors only through its return.

Given an interval record for each threshold, the \emph{conservative
factor} of an event at $z$ is the least value of $\Phi$ over all
outcome patterns whose outcome for each threshold lies in its allowed
set at $z$. With exact records it is the factor itself. The
conservative value of a return expression replaces every event factor
by its conservative factor.

\begin{lemma}[Conservative evaluation]\label{hs:conservative}
Fix a descriptor of the class, and put
$C_{\rm w}=2\binom{q+1}{2}\log\lambda_{\rm f}$.
\begin{enumerate}[label=(\alph*)]
\item If every record of one family widens the corresponding record of
another family, then every conservative factor, and the conservative
value of every return expression, under the first family is at most
that under the second.
\item The conservative factor of an event is determined, in the sense
of Definition~\ref{ex:cuts}, by the cut family consisting of the cuts
$\lceil a\rceil-1$ and $\lfloor a\rfloor$ in $[-4R,4R-1]$ for all
finite endpoints $a$ of the event's records, on the axes of the
corresponding directions.
\item Suppose the records $J'$ widen the records $J$, and at a guess
vector $z$ at most $k'$ thresholds in each direction have a larger
allowed set under $J'$ than under $J$. Then for every return
expression $E$ the conservative values satisfy
\[
            \log E^{J'}(z)\ \ge\ \log E^{J}(z)-C_{\rm w}k'.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
A larger allowed set can only lower a minimum, and the maps that build
return expressions are nondecreasing in each argument. This proves (a).
For (b), the allowed set of $J$ at an integer $z$ is fixed by three
facts: whether $J$ has a point below $z$, whether $z\in J$, and whether
$J$ has a point above $z$. For a finite endpoint $a$ these facts can
change only between integers separated by one of the cuts
$\lceil a\rceil-1$, $\lfloor a\rfloor$, by Lemma~\ref{ex:keys}(a). When
$a$ is an integer the two cuts isolate $z=a$, which accounts for the
flags.

For (c), each threshold belongs to one event, so at most
$\binom{q+1}{2}k'$ events have a threshold whose allowed set changes,
and the other conservative factors are unchanged. For an affected event
both conservative factors lie in $[\lambda_{\rm f}^{-1},\lambda_{\rm f}]$,
so the factor drops by a ratio of at most $\lambda_{\rm f}^2$. These
ratios multiply through a return expression. Indeed, let $E'$ and $E$
be the values of a subexpression under the two families, and suppose
$E'\ge e^{-c}E$, where $c\ge0$ is the sum of the logarithmic drops of
the events inside it. For a product these sums add. For a map
$x\mapsto a+bx$ with $a,b\ge0$ we have $a+bE'\ge a+be^{-c}E\ge
e^{-c}(a+bE)$. Since each event occurs at most once, the total drop is
at most $\binom{q+1}2k'\cdot2\log\lambda_{\rm f}=C_{\rm w}k'$.
\end{proof}

A \emph{widening} of a completed part of the history replaces the
interval records of its thresholds by records that widen them, and
replaces the record of each event, in the sense of
Definition~\ref{ex:actual}, by its conservative factor with the cut
family of Lemma~\ref{hs:conservative}(b). The algorithm never evaluates
conservative factors; it keeps only the endpoints, which give the cuts
of the entry measure. Lemmas~\ref{hs:widening}
and~\ref{hs:simultaneous} choose the new records.

\begin{lemma}[Widening]\label{hs:widening}
Consider the interval records of all thresholds of one direction in a
completed part of a history, and let $n$ be the total number of their
finite endpoints, counted with multiplicity. Fix an integer $k\ge1$.
Order the endpoints by value, breaking ties by a fixed rule, and mark
the endpoints at positions $k,2k,3k,\ldots$ in this order. Replace every
unmarked lower endpoint by the value of the nearest marked endpoint
preceding it, and every unmarked upper endpoint by the value of the
nearest marked endpoint following it, using $-\infty$ or $+\infty$ when
there is none. An endpoint whose value changes becomes open, and the
others keep their flags. Then:
\begin{enumerate}[label=(\alph*)]
\item every new record widens the old one, so every factor of the
widened history is pointwise at most the factor it replaces, and it is
determined by the cuts of the new endpoints
(Lemma~\ref{hs:conservative}(a),(b));
\item at every integer $z$, fewer than $2k$ thresholds have a larger
allowed set under the new records;
\item the new records have $n$ endpoints, of which at most
$\lfloor n/k\rfloor$ distinct values are finite;
\item the operation costs $O(n\log(n+2))$ operations plus one copy of
each endpoint value, in either model.
\end{enumerate}
The operation may be applied again to the new records, with the
endpoint multiplicities kept.
\end{lemma}
\begin{proof}
Lower endpoints move down and upper endpoints move up, and an endpoint
becomes open only at a new value, so the new records widen the old
ones. For (b), a threshold whose allowed set grows at $z$ gains an
outcome realized by a point of $J'\setminus J$. Suppose the gain comes
from the lower side, where the endpoint moved from $a$ to $a'<a$, so the
new points lie in $(a',a]$. A new outcome at $z$ requires $a'<z\le a$.
Indeed, for $z>a$ every new point realizes the outcome $+1$, which
points of $J$ at or just above $a$ already realize, and for $z\le a'$
every new point realizes $-1$, which the same points of $J$ already
realize. Let $p$ be the
last marked position whose value is less than $z$, or the beginning of
the order if there is none. A lower endpoint with $a'<z\le a$ is
unmarked; its nearest marked predecessor has value $a'<z$ and therefore
lies at or before $p$; and its own value is at least $z$, so it lies
after $p$. Hence it lies strictly between $p$ and the next marked
position, and there are fewer than $k$ such endpoints. The upper side
is symmetric, which gives fewer than $2k$ thresholds in total. Part (c)
holds because every new finite value is the value of a marked endpoint,
and (d) is a sort and a scan.
\end{proof}

Linear-programming winner probes store all their keys as short
combinations of a few long numbers shared by all directions
(Section~\ref{hs:lp}). Widening each direction separately would select
different probe times in different directions and lose this sharing.
The next lemma widens all directions at once and selects few times.
Here each probe time $\tau$ has a key $\kappa_\omega(\tau)$ in every
direction $\omega$, and each finite endpoint in direction $\omega$
refers to a time whose key in direction $\omega$ equals the endpoint.
Initially both endpoints of an exact record refer to the probe of the
threshold. If $m_\omega$ endpoints refer to $\tau$ in direction
$\omega$, give $\tau$ exactly $\max_\omega m_\omega$ \emph{copies}, and
assign its endpoints in each direction injectively to its copies.
Write $L'$ for the total number of copies.

\begin{lemma}[Simultaneous widening]\label{hs:simultaneous}
Let $k\ge1$ be an integer. One can widen all records so that at every
guess fewer than $4k$ thresholds per direction have a larger allowed
set, every new finite endpoint refers to a time whose key in that
direction equals it, the new finite endpoints refer to
$O((L'/k)\log(N+2))$ copies, and the new total number of copies is
$O(L'\log(N+2))$. With $\softO(N^2)$ directions the cost is
$\softO(N^2L')$ operations on records of polylogarithmic length, plus
one copy of each endpoint value, in either model. The factors of the
widened history are pointwise at most those they replace.
\end{lemma}
\begin{proof}
In each direction order the endpoints by value, breaking ties by a
fixed rule, and cut the order into consecutive blocks of $k$ endpoints,
the last possibly shorter. A full block contains endpoints of $k$
different copies, since the assignment to copies is injective in each
direction. We select a set of copies meeting every full block. If
$k<32$ select all copies. Otherwise let $H$ be the power of two with
$16\le k/H<32$ and put $\gamma=k/H$. With the copies as objects and the
full blocks not yet met as groups, Lemma~\ref{pc:hash} gives a coloring
for which
\[
 \Sigma_2=\gamma^{-2}\sum_g(n_{g0}-\gamma)^2+\frac{mH}{8L'}\,n_0
\]
is at most its expectation, where $m$ is the number of groups. For a
uniformly random coloring, $\EE n_{g0}=\gamma$ and, by pairwise
independence, $\EE(n_{g0}-\gamma)^2\le\gamma$, and $\EE n_0=L'/H$.
Hence $\EE\Sigma_2\le m/\gamma+m/8\le3m/16$. Select the copies of color
zero. Every group with $n_{g0}=0$ contributes one to the first sum, so
fewer than $m/2$ groups remain unmet, and $n_0\le3L'/(2H)<48L'/k$.
After $O(\log(N+2))$ rounds every full block is met, since the number of
blocks is polynomial.

Call an endpoint selected if its copy is selected. In each direction
move every unselected lower endpoint to the value of the nearest
selected endpoint preceding it, and every unselected upper endpoint to
the nearest selected endpoint following it, as in
Lemma~\ref{hs:widening}, and let it refer to the time of that endpoint.
Between consecutive selected endpoints of a direction there are fewer
than $2k$ endpoints, since every full block contains a selected one.
The argument of Lemma~\ref{hs:widening}(b), with runs of fewer than
$2k$ unselected endpoints, shows that fewer than $4k$ thresholds per
direction gain an allowed outcome at any guess. A selected endpoint
receives the moved endpoints of the two adjacent runs and keeps its
own, so each selected copy is referred to at most $4k$ times in each
direction, which bounds the new number of copies. The cost consists of
sorts and scans of the $\softO(N^2L')$ endpoint records and the
$O(\log(N+2))$ applications of Lemma~\ref{pc:hash}, whose objects have
$O(\log(N+2))$-bit indices. The last assertion is
Lemma~\ref{hs:conservative}(a).
\end{proof}

\subsection{Retention}\label{hs:retention-sec}

For linear programming the expert count has logarithm $B_0=\softO(N^4)$
and the root needs $T=\Theta(B_0)$ trials. Keeping every comparison
would make each history as long as the number of probes of its class.
The analysis of Section~\ref{pr:sec} transports progress downward with
geometrically decaying mass, so the returns of a class matter less and
less as one moves up from its activation. We use this in two ways. A
class is not retained above the level where its mass bound becomes
too small. Below that level its completed records are widened with an
allowance that grows as the mass bound shrinks.

Write $l_u$ for the number of probes of a fixed class in the subtree of
a call $u$ on the path from its activation upward, in one root trial,
counting a probe once regardless of its corrections. We use the
following facts from the other sections.
\begin{enumerate}[label=(F\arabic*)]
\item\label{hs:R1} For each class and each such call $u$ there is a
public number $U_u>0$ such that the analysis of Section~\ref{pr:sec}
integrates the logarithms of the return factors of the class at $u$
against nonnegative measures on true experts of total mass at most
$U_u$, for every consistent hypothesis. Moving upward, $U_u$ does not
increase.
\item\label{hs:R2} Every event factor of the class is at least
$\lambda_{\rm f}^{-1}$, every affine return is at least a fixed positive
constant, every initial weight lies in $[e^{-B_0},1]$, the class has at
most $e^{B_0}$ experts, and the actual weights obey Lemma~\ref{ex:restart}(d) with a
bound $\Gamma$ satisfying $\log\Gamma=O(\log(N+2))$.
\end{enumerate}

\begin{lemma}[Live log bound]\label{hs:live-bound}
Under~\ref{hs:R2} there is a constant $C_1$ such that, for every expert
and every call $u$ whose children pass returns of the class to $u$,
the logarithm of the return factor at $u$ is at most
\[
            V_0:=C_1\bigl(1+B_0+D+T\log(N+2)\bigr).
\]
\end{lemma}
\begin{proof}
The return factor is the weight at the exit of $u$ divided by the
weight at its entry. By Lemma~\ref{ex:restart}(d) the exit weight is at
most $\Gamma e^{B_0}$. The entry weight is the initial weight, at least $e^{-B_0}$, times
the returns of the completed siblings along the path, at most a
constant number per level, times the returns of the completed trials of
the epoch and at most $1+T$ group discounts of
Lemma~\ref{ex:restart}. Each return is at least a fixed positive
constant, and each discount is at least $1/\Gamma$ times such a return.
Hence the entry weight is at least $e^{-B_0-O(T+D)}\Gamma^{-(1+T)}$. Since
$\log\Gamma=O(\log(N+2))$ and $B_0\ge\log(N+2)$, the ratio has logarithm
$O(1+B_0+D+T\log(N+2))$.
\end{proof}

\begin{lemma}[Retention cutoff]\label{hs:retention}
Assume~\ref{hs:R1} and~\ref{hs:R2}, and fix a constant
$\delta_{\rm ret}\in(0,1)$. A class is \emph{retained} at a call $u$ on
the path from its activation if
\begin{equation}\label{hs:eq:keep}
                  U_uV_0\ge\frac{\delta_{\rm ret}}{1+D},
\end{equation}
and then $u$ passes the return of the class to its parent. At the
first ancestor $u'$ where~\eqref{hs:eq:keep} fails, the class starts at
unit weights at the entry of $u'$, receives the returns of the
children of $u'$, and its result is \emph{dropped}: $u'$ returns the factor
one for it. The subtree of $u'$ is an \emph{epoch} of the class. If the
class is retained at the root, all trials form one epoch. At a retained
call $u$ at which a widening is scheduled, widen the completed records
of the class by Lemma~\ref{hs:widening} or Lemma~\ref{hs:simultaneous}
with allowance
\[
     k_u=\left\lfloor\frac{\delta_{\rm ret}}{4C_{\rm w}(1+D)U_u}\right\rfloor ,
\]
and skip the widening if $k_u=0$. For a class retained at the root,
merge its completed trial batches in binary fashion, and at a scheduled
merge of $b'$ trials widen with allowance
$\lfloor b'k^{\circ}/(1+\lceil\log_2T\rceil)\rfloor$, where $k^{\circ}$ is
the quantity in the floor defining $k_u$ for the root. Then:
\begin{enumerate}[label=(\alph*)]
\item \emph{Omission.} At the first nonretaining ancestor $u'$, the
positive part of the integrated logarithm of the dropped return is
less than $\delta_{\rm ret}/(1+D)$.
\item \emph{Widening.} A widening at a retained call $u$ lowers the
logarithm of the return of every expert at $u$ by at most
$\delta_{\rm ret}/((1+D)U_u)$, hence lowers its integral in~\ref{hs:R1}
by at most $\delta_{\rm ret}/(1+D)$. The merges of a class retained at
the root lower the integrated logarithm of the product of its trial
returns by at most $\delta_{\rm ret}T/(1+D)$ in total.
\item \emph{Size.} After a widening at $u$ by Lemma~\ref{hs:widening},
each direction of the class has $O(1+l_uU_u(1+D))$ distinct finite
endpoints. After a widening by Lemma~\ref{hs:simultaneous} with $L'$
copies, $O((1+L'U_u(1+D))\log(N+2))$ copies are referred to.
For a merge of $b'$ trials the same bounds hold with $l_u$ replaced by
$b'l_{\rm root}$ and with an additional factor $\log(T+2)$.
\item \emph{Exponent.} Suppose there are constants $a,b,c\ge0$ and
$0<h\le1$ such that $U_u\le N^al_u^{-h}\log^c(N+2)$ for every call $u$
on the path and $V_0\le N^b\log^c(N+2)$. Then every retained call $u$
satisfies $l_uU_u=\softO\bigl(N^{(a+b)/h-b}\bigr)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), the children of $u'$ pass their returns to $u'$, so
Lemma~\ref{hs:live-bound} applies at $u'$: the logarithm of the
dropped return is at most $V_0$ for every expert. Integrating against
a measure of mass at most $U_{u'}$ gives at most
$U_{u'}V_0<\delta_{\rm ret}/(1+D)$.

For (b), a scheduled widening enlarges allowed sets for fewer than
$4k_u$ thresholds per direction at every guess, by
Lemmas~\ref{hs:widening} and~\ref{hs:simultaneous}.
Lemma~\ref{hs:conservative}(c), applied to the records before and
after this widening, lowers the logarithm of each return by at most
$4C_{\rm w}k_u\le\delta_{\rm ret}/((1+D)U_u)$, and the measures
of~\ref{hs:R1} have mass at most $U_u$. At the root the same
computation gives at most
$\delta_{\rm ret}b'/((1+D)(1+\lceil\log_2T\rceil))$ for a merge of
$b'$ trials, applied to the logarithm of the product of their returns.
Merges of the same size are disjoint, their sizes sum to at most $T$,
and there are at most $1+\lceil\log_2T\rceil$ sizes.

For (c), each probe contributes at most $2c_{\rm t}$ endpoints per
direction, so the records of $u$ have $O(l_u)$ endpoints per direction.
If $k_u\ge1$ then $k_u\ge\delta_{\rm ret}/(8C_{\rm w}(1+D)U_u)$, and
Lemma~\ref{hs:widening}(c) gives $O(l_u/k_u)=O(l_uU_u(1+D))$ distinct
finite values. If $k_u=0$ then $4C_{\rm w}(1+D)U_u>\delta_{\rm ret}$, and the
trivial bound $O(l_u)$ has the same form. The other bounds follow in
the same way from Lemma~\ref{hs:simultaneous}.

For (d), a retained call satisfies
$N^{a+b}l_u^{-h}\log^{2c}(N+2)\ge\delta_{\rm ret}/(1+D)$, so
$l_u=\softO(N^{(a+b)/h})$. Hence
$l_uU_u\le N^al_u^{1-h}\log^c(N+2)=\softO(N^{a+(1-h)(a+b)/h})$, and
$a+(1-h)(a+b)/h=(a+b)/h-b$.
\end{proof}

Section~\ref{pr:sec} charges the losses of (a) and (b) at the call or
merge where they occur. At most $1+D$ classes are active along a path,
so the losses at one call sum to $O(\delta_{\rm ret})$, and those at the
root to $O(\delta_{\rm ret}T)$. A sufficiently small constant
$\delta_{\rm ret}$ is absorbed by the margins of
Theorem~\ref{pr:schedule}.

\subsection{Queries on the entry measure}\label{hs:queries}

Inside a block, pricing uses the virtual weights of
Section~\ref{ex:blocks-sub}: the entry measure $\psi_{\mathcal K}$ of
the old cuts, multiplied by the factors and affine exits of the events
of the block so far. On each axis the entry measure has the form of
Definition~\ref{ex:entry}. With cuts and walls $c_0\le\cdots\le c_{m+1}$,
the gap $\{c_{l-1}+1,\ldots,c_l\}$ carries one unit, spread uniformly if
it is nonempty and as an atom at $c_l$ otherwise.

\begin{lemma}[Mass and quantiles]\label{hs:gap-queries}
Let $F(z)$ be the entry mass of the integers at most $z$ on one axis.
Let $\rho(z)$ be the number of indices $l\in\{0,\ldots,m+1\}$ with
$c_l\le z$. If $c_0\le z<c_{m+1}$, let $c$ be the largest and $c'$ the
smallest element of the list with $c\le z<c'$. Then
\[
             F(z)=\rho(z)-1+\frac{z-c}{c'-c},
\]
while $F(z)=0$ for $z<c_0$ and $F(z)=m+1$ for $z\ge c_{m+1}$. For
$0<\theta\le m+1$, put $l=\lceil\theta\rceil$. The least integer $z$
with $F(z)\ge\theta$ is $c_{l-1}+\lceil(\theta-l+1)(c_l-c_{l-1})\rceil$
if $c_l>c_{l-1}$, and $c_l$ otherwise. Consequently the mass of an
integer interval, and the conditional quantile of the entry measure on
it at a given fraction, cost $O(1)$ arithmetic operations in addition
to a constant number of rank queries (computing $\rho$) and selection
queries (computing $c_l$ from $l$) in the sorted multiset of cuts.
\end{lemma}
\begin{proof}
The unit of the gap ending at $c_l$ contributes one to $F(z)$ if
$c_l\le z$, contributes $(z-c_{l-1})/(c_l-c_{l-1})$ if
$c_{l-1}\le z<c_l$, and contributes zero otherwise. The gaps of the
first kind are those with $1\le l\le\rho(z)-1$, and at most one gap is
of the second kind. For the inverse, the gaps before the $l$th
contribute exactly $l-1<\theta$ at every $z\ge c_{l-1}$, and within the
$l$th gap $F(c_{l-1}+j)-(l-1)=j/(c_l-c_{l-1})$; an atom reaches its full
value at $c_l$.
\end{proof}

When the old cuts of a direction are stored as several sorted arrays,
the rank of a value in their union is the sum of its ranks, with ties
broken by array index. The element of a given rank in the union is
found by a binary search in each array for its first element whose rank
in the union is at least the given one, followed by taking the least
candidate. With polylogarithmically many arrays, a rank or selection
query therefore takes polylogarithmically many accesses to single array
entries, in polylogarithmically many rounds, and the accesses of one
round can be issued together.

The thresholds of the events of the current block are exact, since no
record made inside a block is widened before it ends. In each direction
their cuts divide the axis into \emph{fresh cells}. The \emph{fresh
boxes} of a descriptor are the products of fresh cells over its axes.

\begin{lemma}[Block representation]\label{hs:block-rep}
On every fresh box of a descriptor, the virtual weights equal a
multiplier, common to the whole box, times the entry measure
restricted to the box. In particular their restriction to the box is a
product over the axes of entry measures restricted to cells. The
multiplier is the value of the return expression of the events of the
block so far, at the outcomes of their thresholds on the box.
\end{lemma}
\begin{proof}
Each event of the block applies a factor determined by the outcomes of
its thresholds, which are constant on fresh cells. An affine exit mixes
the current value with the value at the entry of its frame, which on
the box is again a common multiple of the entry measure.
\end{proof}

Pricing a probe thus needs the \emph{block representation}: the
multiplier of every fresh box of every descriptor, the entry mass of
every fresh cell of every direction, and conditional quantiles of the
entry measure on fresh cells, or masses of subintervals of fresh cells,
at points requested by pricing. The pricing procedures of
Section~\ref{pc:sec} request a bounded number of such points per fresh
cell, in a bounded number of passes, for winner types and for the
linear-programming signed type.

\subsection{Bit cost for fixed points}\label{hs:fp}

For fixed points we keep every class to the root and never widen.
Guesses, keys and cuts have $\softO(L)$ bits, and random access makes
the old cuts of a direction available by binary search.

\paragraph{Old cuts.}
For each direction keep its old cuts as a list of sorted arrays whose
lengths are distinct powers of two, as in a binary counter. At the end
of a block insert the cuts of the block as a new array and merge arrays
of equal length. Each cut is merged $O(\log(d+L))$ times, so insertion
costs $\softO(L)$ per cut, amortized. Rank and selection in the union
of the arrays take polylogarithmically many accesses and comparisons of
$\softO(L)$-bit integers.

\begin{lemma}[Winner histories for fixed points]\label{hs:fp-winner}
For a winner type of arity $q\in\{2,\ldots,6\}$, the block
representation of a probe, with exact masses and with relative
approximations of the masses to accuracy $(d+L+2)^{-C}$ for any fixed
$C$, can be produced, and the history maintained, in
$\softO(d^{q+1}+d^2L)$ bit operations per probe, amortized, when pricing
requests a bounded number of quantiles per fresh cell.
\end{lemma}
\begin{proof}
A probe adds $O(1)$ cuts per direction, so insertion costs
$\softO(d^2L)$ per probe. Each of the $\softO(d^2)$ directions has
polylogarithmically many fresh cells, and each mass or quantile costs
polylogarithmically many accesses and $\softO(L)$ bit operations by
Lemma~\ref{hs:gap-queries}. A relative approximation of a positive
rational with $\softO(L)$-bit numerator and denominator is obtained by
locating its leading binary position and keeping $O(\log(d+L))$ digits,
in $\softO(L)$ bit operations. The multipliers are values of return
expressions with polylogarithmically many factors and exits from fixed
rational alphabets, so they have polylogarithmic bit length. Evaluating
them on the polylogarithmically many fresh boxes of each of the
$\softO(d^{q+1})$ descriptors costs $\softO(d^{q+1})$.
\end{proof}

For signed types a block has more fresh cuts, since a probe may make
$\softO(L)$ corrections, and pricing evaluates many mean bids. We use
three devices. Fresh boxes that no additive expert can occupy are
discarded. Multipliers are kept as short floating-point numbers. A
mean bid is computed one option at a time, using that the term of
option $i$ in the bid~\eqref{sg:bid} depends only on the $q$
comparisons involving position $i$, and a range-sum index over the
pivots.

\paragraph{Live boxes.}
A fresh box of a descriptor, with cell $I_{ij}$ on the axis $\{i,j\}$,
is \emph{live} if there are integers $z_1,\ldots,z_q$, with $z_0=0$,
such that $z_i-z_j\in I_{ij}$ for all $0\le j<i\le q$. Every additive
expert, in particular every true expert, lies in a live box. After each
event, apply the factor zero to the experts of every newly nonlive box,
both in the virtual and in the actual weights, including their shares
of the values saved at entries of frames inside the block. This
\emph{discard} factor takes the values zero and one and is determined
by the fresh cuts. It has mean at most one under any weights, so it is
priced on the weights it multiplies by Lemma~\ref{ex:wealth}(a), which
admits nonnegative factors. It is not a pricing factor:
Definition~\ref{sg:signed-contract} and Lemma~\ref{sg:contract-use}
concern only the update and the corrections, which stay positive. The
proofs of Lemma~\ref{ex:wealth}(b),(c) and Lemma~\ref{ex:restart} use
only that every factor is nonnegative, determined by the cuts of its
record, and priced on the weights it multiplies, so they apply
unchanged. Discards occur only in the fixed-point algorithm, which never
widens, so the lower bound $\lambda_{\rm f}^{-1}$ of
Definition~\ref{hs:record} and~\ref{hs:R2} is not needed for them.
A discard never touches a true expert. Hence no true score changes, and
the return floors of Section~\ref{pr:sec}, which are used only on true
experts, still hold.

\begin{lemma}[Live boxes]\label{hs:live}
Let a block have at most $K$ fresh cuts in each direction. Each
descriptor of arity $q$ has $O((q^2K)^q)$ live boxes. If
$K=\softO(L)$ and $q\ge4$, the live boxes of one descriptor can be
updated after an event that adds $O(1)$ cuts per direction in
$\softO(L^q)$ bit operations.
\end{lemma}
\begin{proof}
A cell is an integer interval $\{c+1,\ldots,c'\}$ between consecutive
cuts, and $z_i-z_j\in\{c+1,\ldots,c'\}$ says that the point
$(z_1,\ldots,z_q)$ lies on prescribed sides of the hyperplanes
$z_i-z_j=c+\frac12$ and $z_i-z_j=c'+\frac12$, which contain no integer
point. Hence distinct live boxes contain integer points in distinct
regions of the arrangement of the $k\le\binom{q+1}2(K+2)$ hyperplanes
$z_i-z_j=c+\frac12$. Inserting the hyperplanes one at a time shows that
$k$ hyperplanes in $\RR^q$ have at most $\sum_{i\le q}\binom ki$
regions: a new hyperplane splits only the regions it meets, and these
correspond to the regions of the arrangement it induces on itself.

An event adds $O(1)$ cuts per direction, so each live box splits into
$O(1)$ candidate boxes. A candidate prescribes integer bounds
$\alpha_{ij}\le z_i-z_j\le\beta_{ij}$. It is live if and only if the
graph on $\{0,\ldots,q\}$ with an arc of length $\beta_{ij}$ from $j$ to
$i$ and an arc of length $-\alpha_{ij}$ from $i$ to $j$ has no negative
cycle. Indeed, without a negative cycle the integer shortest-path
distances from an added source, shifted so that vertex $0$ gets zero,
give a solution, and with one, adding the bounds around it gives a
contradiction. There are $O(1)$ simple cycles. Split each cycle into two
paths of at most $\lceil(q+1)/2\rceil$ arcs. For every choice of cells
on the arcs of a path compute its length. This gives
$\softO(L^{\lceil(q+1)/2\rceil})$ numbers of $\softO(L)$ bits per path.
Sorting the lengths of the first path together with the negated lengths
of the second assigns short ranks, and a cycle test then compares two
ranks. The preparation costs
$\softO(L^{\lceil(q+1)/2\rceil+1})\le\softO(L^q)$ for $q\ge4$. Cells are
identified by short indices after the cuts of each direction are sorted
once, so each of the $\softO(L^q)$ candidates costs polylogarithmic work.
\end{proof}

\paragraph{Multipliers.}
On each live box keep the multiplier of Lemma~\ref{hs:block-rep},
together with the values saved at the entries of the open frames, a
stack of $O(\log(d+L))$ entries copied when the box splits. At an event,
compute once per descriptor the factor for each of the boundedly many
outcome patterns of the event's thresholds, in $\softO(L)$ bit
operations, and give each box the index of its pattern. Store all these
numbers as positive floating-point numbers with $O(\log(d+L))$ digits
and short exponents. Round each product, and each sum of two positive
terms, downward to relative error $(d+L+2)^{-C}$ for a large constant
$C$. In a sum whose leading exponents differ by more than the number of
retained digits plus three, drop the smaller term, which loses a
relative error of the same order. Products add relative errors, and
sums of positive terms do not increase them. Each multiplier depends on
polylogarithmically many roundings, and every factor and affine exit
lies between two positive constants, so exponents stay polylogarithmic
and the accumulated relative error is at most $(d+L+2)^{-C+O(1)}$.
These approximations serve pricing only; the factors applied to the
experts are the exact ones.

\begin{lemma}[Signed histories for fixed points]\label{hs:fp-signed}
Consider a signed type of arity $q\in\{4,5,6\}$, let $\tau>0$ with
$1/\tau=\softO(L)$, and let $D_{\rm b}$ be a bound on $\|b_e(y)\|_1$ for
all experts and prices~\eqref{sg:norm}. Suppose a block has
$\softO(L)$ fresh cuts per direction. In each pricing attempt one can
build, in $\softO(d^{q+1}L^q+d^2L^3)$ bit operations including the
update of the live boxes after the preceding event, one fixed
probability distribution on experts whose normalized mean bid differs
in $\ell_1$ from the normalized mean bid of the virtual weights by at
most $\tau$, simultaneously at every test price. One can also build an
index that answers each query for this mean bid at a given test price
in $\softO(d^qL)$ bit operations.
\end{lemma}
\begin{proof}
\emph{Weights.} Give each live box the weight equal to its multiplier
times the product of short relative approximations of the entry masses
of its cells. Round these weights down to integer counts on a common
scale with $O(\log(d+L))$ more bits than the logarithm of the number of
boxes. This loses at most a fraction $\tau/(8D_{\rm b})$ of the total,
and for $C$ large the relative errors in the multipliers and masses
contribute at most another $\tau/(8D_{\rm b})$. Losing a fraction
$\lambda$ of a positive measure changes a normalized expectation of a
vector function of $\ell_1$ norm at most $D_{\rm b}$ by at most
$2\lambda D_{\rm b}$ in $\ell_1$. These two steps cost at most $\tau/2$.

\emph{Quantile lists.} By rule (B) of Definition~\ref{sg:rule} the rate
of an expert is determined by its cells on the ground axes, since the
keys at $Y^{\rm prev}$ are among the thresholds; under rule (L) the
rate is part of the descriptor. Group the boxes of each descriptor by
rate. For a group and an axis, let $m_I$ be the fraction of the group's
count on boxes whose cell on that axis is $I$. On $I$ replace the
conditional entry measure by $K_I$ equally weighted conditional
quantiles at the midpoints of $K_I$ equal-mass parts, where $K_I$ is
the least power of two at least $1+16\binom{q+1}2D_{\rm b}m_I/\tau$.
The strict and weak cumulative probabilities of the quantile list
differ from those of the conditional measure by at most $1/K_I$ at
every point, so the law of the outcome against any fixed key changes
in $\ell_1$ by at most $4/K_I$. At a fixed test price, at most one
fresh cell of an axis contains the key, and on every other cell the
outcome is constant. Replacing the axes one at a time, conditionally on
the box, changes the joint law of the outcomes of the group in $\ell_1$
by at most $\sum_{\{i,j\}}4m_{I_{ij}}/K_{I_{ij}}\le\tau/(4D_{\rm b})$,
where $I_{ij}$ is the cell containing the key. The bid is a function of
these outcomes and the rate, so the normalized mean bid moves by at
most $\tau/4$. The total error is at most $\tau$. On each axis
\[
           \sum_IK_I\le\sum_I\Bigl(2+32\tbinom{q+1}2D_{\rm b}\,m_I/\tau\Bigr)
                     =\softO(L),
\]
since there are $\softO(L)$ cells and $\sum_Im_I=1$. For each direction
and fresh cell, compute the conditional quantile lists of all dyadic
lengths up to the largest possible one, $\softO(L)$ quantiles per cell,
by Lemma~\ref{hs:gap-queries}, at $\softO(L)$ bit operations each. Add
the current pivot price to the entries of ground directions, sort
together the entries of all directions with the same $w$, and replace
them by short ranks. This costs $\softO(d^2L^3)$.

\emph{Projected samples.} For each descriptor, rate group and inside
position $i$, add the counts of boxes that agree on the cells of the
$q$ axes involving $i$. For each resulting projected box enumerate the
product of its $q$ quantile lists, and give each sample the projected
count divided by the product of the list lengths. The projected boxes
are distinct tuples of cells, so the number of samples is at most the
product over the $q$ axes of $\sum_IK_I$, that is $\softO(L^q)$ per
descriptor. The weights have a common denominator, a product of powers
of two and the count total. For each slot tuple, rate and position $i$,
put the samples of all pivots and birth depths into a $q$-dimensional
range-sum index on their comparison entries, shifted by the pivot
price: a balanced tree on the first coordinate whose nodes carry the
same structure on the remaining coordinates, with weight sums at the
last level. Every sample is copied polylogarithmically often, and an
orthogonal box with open, closed or degenerate sides decomposes into
polylogarithmically many canonical nodes. Building all indices costs
$\softO(d^{q+1}L^q)$ on short records. With Lemma~\ref{hs:live} for the
preceding event, this proves the construction cost.

\emph{Queries.} At a test price $y$, compute the $\softO(d^2)$ keys and
locate them in the sorted entry tables by binary search, in
$\softO(d^2L)$ bit operations. For each slot tuple, rate and inside
position $i$, and each outcome pattern of the $q$ comparisons involving
$i$, one range query returns the weight of the samples with that
pattern. The pattern determines whether $i$ is active and the value
$k_i(y)$, hence the term $\theta_ew_{k_i(y)}\mathbf e_{s_i}$ of the
bid~\eqref{sg:bid}, with the ties broken by the priority order of
Definition~\ref{sg:rule}. Summing over the $\softO(d^q)$ triples and
normalizing by the total count costs $\softO(d^qL)$.
\end{proof}

We use the following facts about the signed pricing procedure of
Lemma~\ref{pc:fp-signed}. A probe makes $\softO(L)$ pricing attempts.
Each attempt uses one distribution with the accuracy of
Lemma~\ref{hs:fp-signed} for some $\tau$ with $1/\tau=\softO(L)$, makes
$\softO(dL^3)$ mean-bid queries, performs $\softO(d^{q+1}L^4)$ further
bit operations, and ends with one update or one correction, whose
thresholds are $O(1)$ keys per direction.

\begin{theorem}[History cost for fixed points]\label{hs:fp-cost}
In the fixed-point model, per probe and exclusive of child calls, with
amortization:
\begin{enumerate}[label=(\alph*)]
\item for a winner type of arity $q$, the history operations cost
$\softO(d^{q+1}+d^2L)$ bit operations, and together with the pricing of
Lemma~\ref{pc:fp-winner} the probe costs $\softO(d^{q+1}+d^{q-1}L^2)$
for $3\le q\le6$ and $\softO(d^3L+d^2L^2)$ for $q=2$;
\item for a signed type of arity $q\in\{4,5,6\}$, history and pricing
together cost $\softO(d^{q+1}L^{q+1})$ per probe.
\end{enumerate}
\end{theorem}
\begin{proof}
Part (a) is Lemma~\ref{hs:fp-winner} together with the bound of
Lemma~\ref{pc:fp-winner}, since $d^{q+1}+d^2L\le d^{q+1}+d^{q-1}L^2$ for
$q\ge3$ and $d^3+d^2L\le d^3L+d^2L^2$.

For (b), every event adds $O(1)$ cuts per direction, a probe has
$\softO(L)$ events, and a block has polylogarithmically many probes, so
a block has $\softO(L)$ fresh cuts per direction. Lemma~\ref{hs:fp-signed}
therefore applies in every attempt, and with the facts about
Lemma~\ref{pc:fp-signed} an attempt costs
\[
 \softO\bigl(d^{q+1}L^q+d^2L^3+dL^3\cdot d^qL+d^{q+1}L^4\bigr)
   =\softO\bigl(d^{q+1}L^q+d^{q+1}L^4\bigr).
\]
Over $\softO(L)$ attempts this is $\softO(d^{q+1}L^{q+1})$ for $q\ge4$.
Each event inserts $O(1)$ old cuts per direction at the end of its
block, at $\softO(L)$ each, which adds $\softO(d^2L^2)$ per probe. The
recording of the factors of an event costs $\softO(L)$ per descriptor
by the paragraph on multipliers, which is within the bound.
\end{proof}

\subsection{Sequential cost for linear programming}\label{hs:lp}

We now implement the history of a linear-programming class in the
charged sequential model. A block has fewer than $L_{\rm b}^2$ probes of
the class, where $L_{\rm b}$ is the polylogarithmic block length of
Definition~\ref{ex:blocks}. So each direction has polylogarithmically
many fresh cells, and each descriptor has polylogarithmically many
fresh boxes.

\paragraph{Batches.}
A \emph{batch} is the completed history of the class in one subtree:
the records of all its probes, in the format below. When a call
completes, the batches of its children and the records of its block, if
it is a block, are merged into one batch. When a trial is completed for
a class retained at the root, its batch joins the binary merges of
Lemma~\ref{hs:retention}. At a probe, the old cuts of a direction come
from the batches of the completed children of all ancestors within the
epoch, at most $r_{\max}$ per level, and from the merged trial batches.
This is $O(\log(N+2))$ batches.

\paragraph{Records of winner probes.}
For a winner probe the threshold of a direction is the key
$\kappa=(\mathbf e_{s_i}-\mathbf e_{s_j})^\top(y+\exshift f)
-\mathbf 1_{\{j=0\}}h$, where $h$ is a coordinate of the price posted at
the birth depth. Since $\mathbf e_{s_i}$ is a signed unit vector,
$\kappa$ is a signed sum of at most three of the following numbers: the
coordinates of $y+\exshift f$ and the coordinates of the posted prices
on the ancestral stack. By Lemmas~\ref{ex:posting}
and~\ref{pc:lp-winner}, all these numbers have absolute value
$2^{\softO(N^4)}$. The \emph{time record} of the probe stores their
integer parts. These are $\softO(N)$ \emph{long} fields of
$\softO(N^4)$ bits, computed in $\softO(N^5)$ operations by
Lemma~\ref{hs:arith}(a). Only the outcomes against integer guesses
matter, so the threshold may be replaced by $\hat\kappa=\kappa$ if
$\kappa$ is an integer and by $\hat\kappa=\lfloor\kappa\rfloor+\frac12$
otherwise. The difference between $\hat\kappa$ and the corresponding
signed sum of integer parts is one of $-3,-\frac52,\ldots,\frac52$,
which a constant number of comparisons determines. The time record
stores this \emph{correction} for each direction, together with a flag
that replaces $\hat\kappa$ by $\pm\infty$ when it lies outside
$[-4R,4R]$. These are $\softO(N^2)$ \emph{short} fields. Every key of
the probe is thus reconstructed from at most three long fields and one
short field by $O(1)$ operations.

In a batch, the records of a direction are kept, after the most recent
widening, as the sorted list of their distinct finite endpoint values.
An entry of the list stores the index of a time copy whose key equals
the value, which determines the long fields that reconstruct it, the
correction, the multiplicities of the value among lower and among upper
endpoints, and the cumulative count of endpoints up to it. All these are
short fields. The batch also keeps its time records and, on a separate
tape, the full endpoint lists needed for later merges and widenings.

\paragraph{Records of signed probes.}
For a signed probe of the linear program the thresholds of a direction
are a bounded number of integers or half-integers in $[-4R,4R]$
(Lemma~\ref{pc:lp-signed}). They are stored directly as long fields of
$\softO(N^4)$ bits, and a batch keeps for each direction the sorted
distinct values with multiplicities and cumulative counts. Signed
classes are widened by Lemma~\ref{hs:widening} at every retained call
above the block level.

\paragraph{Thinning.}
Lemma~\ref{hs:simultaneous} multiplies the number of copies by a
logarithmic factor, so winner classes are widened on a thinned
schedule. Fix a constant $\xi_{\rm t}>0$. Moving upward along retained
calls, widen at the block level, then at the first call where $l_u$
has grown by a factor at least $N^{\xi_{\rm t}}$ since the preceding
scheduled widening, and also at the highest retained call. Schedule the
binary trial merges of a class retained at the root in the same way,
measuring length by the number of probes in the merged batch. Lengths
are polynomial in $N$, so every endpoint passes through
$O(1/\xi_{\rm t})$ scheduled widenings, and the number of copies in a
batch with $l$ probes stays $\softO(l)$. Between scheduled widenings the
records only accumulate. Hence a batch at an unscheduled call has at
most $r_{\max}N^{\xi_{\rm t}}$ times as many copies as the batches at
the last scheduled calls below it, taken together.

\begin{theorem}[History cost for linear programming]\label{hs:lp-cost}
Fix a run type of the linear-programming schedule, of arity $q$, and
let $\mathcal M\ge N^4$ satisfy $l_uU_u\le\mathcal M$ at every retained
call $u$ at which a widening is scheduled, for every class activated in
runs of this type, and also at the scheduled merges of a class retained
at the root, with $l_u$ replaced by $l_{\rm root}$. Maintaining the
histories of such a class, including widening, rebuilding and disposal,
and producing the block representation requested at a probe, costs the
following numbers of charged operations per probe, amortized:
\begin{enumerate}[label=(\alph*)]
\item for the winner types $\mathsf W_4$, $\mathsf W_5$ and
$\mathsf W_6^{\rm ord}$,
\[
   \softO\Bigl(N^{q+1}+N^6+N^{5/2}\sqrt{\mathcal MN^{\xi_{\rm t}}}\,\Bigr);
\]
\item for the signed type $\mathsf S_6$, whose probes make a bounded
number of pricing attempts,
\[
   \softO\Bigl(N^{7}+N^3\sqrt{\mathcal M}\,\Bigr).
\]
\end{enumerate}
If the cut family of a class also contains a static family, never
widened, with at most $\mathcal M_{\rm s}$ cuts per direction, the cost
of a probe of that class increases by
$\softO(N^6+N^3\sqrt{\mathcal M_{\rm s}})$, and building the static
family costs $\softO(N^6\mathcal M_{\rm s})$ once.
\end{theorem}
\begin{proof}
\emph{Sizes.} Let $u$ be a call at which a widening is scheduled. By
Lemma~\ref{hs:retention}(c) and the thinning, the batch at $u$ refers
to $\softO(1+l_uU_u)=\softO(\mathcal M)$ copies for winner classes and
has $\softO(\mathcal M)$ distinct values per direction for signed
classes. By the last remark on thinning, every winner batch refers to
$\softO(\mathcal M')$ copies, where $\mathcal M'=\mathcal MN^{\xi_{\rm t}}$.
If a class has fewer than $L_{\rm b}$ probes per trial, its blocks are
groups of trials and it is never widened. Then every batch has
$\softO(TL_{\rm b})=\softO(N^4)\le\softO(\mathcal M)$ records per
direction, since $T=\softO(N^4)$.

\emph{Queries.} At a probe the block representation requires, for each
of the $\softO(N^2)$ directions, the masses and requested quantiles of
polylogarithmically many fresh cells, in a bounded number of passes. By
Lemma~\ref{hs:gap-queries} and the remark after it, each pass consists
of polylogarithmically many rounds, each with $Q=\softO(N^2)$ requests
to array entries over all directions and batches. For a winner batch a
request reads an entry of a directional list and then up to three long
fields. The short fields of a batch number $F'=\softO(N^2\mathcal M')$,
and Lemma~\ref{hs:packed}(a) reads them in
$\softO(\sqrt{F'Q}+Q)=\softO(N^2\sqrt{\mathcal M'})$ per round. The long
fields number $F=\softO(N\mathcal M')$ and have $b=\softO(N^4)\ge Q$
bits, and Lemma~\ref{hs:packed}(b) reads them in
$\softO(\sqrt{N^5\mathcal M'}+N^6)$ per round. For a signed batch the
long fields are the values themselves, $F=\softO(N^2\mathcal M)$, and a
round costs $\softO(\sqrt{N^6\mathcal M}+N^6)$. The final steps of
Lemma~\ref{hs:gap-queries}, including one ceiling of a rational of
$\softO(N^4)$ bits by Lemma~\ref{hs:arith}, cost $\softO(N^4)$ per
requested point, hence $\softO(N^6)$ per pass. The requests of a round
are collected by sorting the work lists of all directions, at cost
$\softO(Q)$. A signed probe has a bounded number of attempts, each with
a bounded number of passes.

\emph{Multipliers.} For each of the $\softO(N^{q+1})$ descriptors,
enumerate its fresh boxes and evaluate the return expression of the
events of the block on each box. A descriptor has polylogarithmically
many boxes and the block polylogarithmically many events, and each
factor is evaluated in $O(1)$ operations once the outcomes on the box
are known. These are read from the fresh cut lists of the directions,
joined to the descriptors by sorting. This costs $\softO(N^{q+1})$ per
probe, and $\softO(N^7)$ per attempt for signed probes.

\emph{Recording and rebuilding.} Forming the time record of a winner
probe costs $\softO(N^5)$. Recording the bounded number of signed
thresholds per direction, including their pull-back to the guess axis
by Lemma~\ref{hs:arith}(a), costs $\softO(N^6)$. When a batch with $l$
probes is formed, its endpoint lists are merged and sorted in
$\softO(N^2l)$ operations, since by the thinning a direction has
$\softO(l)$ endpoints. A scheduled widening costs $\softO(N^2l)$ by
Lemmas~\ref{hs:widening} and~\ref{hs:simultaneous}. Storing the batch
for queries costs, by Lemma~\ref{hs:packed}, $\softO(Fb)$ for its long
fields and $\softO(F')$ for its short fields, that is $\softO(N^5l)$
for winner batches and $\softO(N^6l)$ for signed batches. Disposing of
the batches of the children costs at most the work of writing them.
Each probe belongs to one batch per level of its epoch and to
$O(\log(T+2))$ merged trial batches, so it pays for $O(\log(N+2))$
formations. This gives $\softO(N^6)$ per probe.

The polylogarithmically many logical tapes, a bounded number per depth
plus temporary lists, are simulated by Lemma~\ref{aq:tapes}. Summing
the three parts, and using $N^2\sqrt{\mathcal M'}\le
N^{5/2}\sqrt{\mathcal M'}$, gives (a) and (b). A static family is stored
by Lemma~\ref{hs:packed}(b) with $F=\softO(N^2\mathcal M_{\rm s})$ and
is queried in the same rounds.
\end{proof}

\paragraph{Heights.}
All long fields are integer parts of prices of polynomial height, and
packed integers have polynomial length by Lemma~\ref{hs:packed}. The
multipliers of fresh boxes are values of return expressions with
polylogarithmically many events whose factors have polynomial height
(Lemmas~\ref{pc:lp-winner} and~\ref{pc:lp-signed}), so they have
polynomial height. They are recomputed at every probe and never carried
forward. Entry masses are rationals with numerators and denominators
bounded by $8R+1$ and the number of cuts.

\section{Fixed points of contractions in the maximum norm}
\label{sec:fixedpoints}

The price problem captures fixed-point computation.  Its advantage
here is that it uses signs of movement at coordinates of greatest error;
it does not repeatedly apply a map whose contraction gap may be
exponentially small.  We first give the reduction with explicit precision.
The preceding sections supply certified runs of eight types, the pricing
of their markets, and the maintenance of their histories.  Here we choose
how many levels of each type to execute.  This choice depends on the
ratio of $\log L_d$ to $\log d$, and it balances the cost of branching
against the cost of maintaining experts.

Let $d$ be a positive integer, let $b,k$ be nonnegative integers, and let
$C$ denote the cube $[-1,1]^d$.  An evaluation oracle for a self-map $f$
of $C$ accepts a dyadic point of $C$ and an integer precision $s$ and
returns a point of $C$ with $s$ fractional bits in every coordinate and
maximum-norm error at most $2^{-s}$.  Dimensions and the precision
parameters are given in unary, as in OpenAI's contraction theorem (Section~8)
\cite{openai2026}.  Write $v$ for the unique fixed point when $f$ is a
contraction, and recall the precision length
\begin{equation}
 L_d=2+b+k+\lceil\log_2(d+2)\rceil.
 \label{eq:fp-length}
\end{equation}
This definition includes the requested accuracy, the logarithm of the
inverse contraction gap, and the length of a coordinate index.
Throughout this section we abbreviate $L=L_d$.

Suppose $f$ has Lipschitz constant at most $1-2^{-b}$ in the maximum norm.
Write $T_{\rm ext}$ for the work of our algorithm outside the oracle, $Q_f$
for its number of evaluations, and $T_f(d,s)$ for a bound on the internal
work of one evaluation at precision at most $s$. Every evaluation below
uses precision $b+k+4$, so the total work, including evaluations, is at most
\[
 T_{\rm total}\le T_{\rm ext}+Q_f T_f(d,b+k+4).
\]

\subsection{A tie-sensitive reduction to signed prices}

The following reduction is the one in OpenAI's Section~8, with its
rounding margins retained explicitly.  Let $\Pi$ be coordinatewise
clipping to $C$.  Set the contraction gap, target error, and price scale by
\begin{equation}
 \gamma=2^{-b},\qquad \varepsilon=2^{-k},\qquad
 s=b+k+4,\qquad \Delta=2^{-s}=\gamma\varepsilon/16,
 \qquad R=2/\Delta.
 \label{eq:fp-scale}
\end{equation}
Here $R$ is the integer demand bound supplied to the price problem; note
that $\log_2R=b+k+5=O(L)$.  At a queried price $p$, set $x$ to $\Delta p$, round $\Pi x$ to a nearest
$\Delta$-grid point $z$ of $C$, and query $f$ at $z$ to precision $s$.
If $w$ is the answer, label coordinate $i$ by the sign of $w_i-x_i$,
with any fixed rule at zero.  The unrounded $x_i$ is used in this sign
test.

\begin{lemma}[Finite-precision price reduction]
\label{lem:fp-label-reduction}
The labels just defined admit one consistent integer-demand hypothesis
supported on both signs of every coordinate.  If the price search returns
a price with nonpositive surplus for this hypothesis, clipping and
rounding its scaled price to the same grid gives a point within
$\varepsilon$ of $v$.
\end{lemma}
\begin{proof}
Input rounding and the oracle error give
\[
 \|w-f(\Pi x)\|_\infty
       \le \Delta+(1-\gamma)\Delta/2\le 3\Delta/2.
\]

For each signed slot $(i,\sigma)$, define its hidden demand and surplus by
\[
 a_{i,\sigma}=\left\lfloor
       \frac{\sigma v_i-\varepsilon/2}{\Delta}\right\rfloor,
 \qquad
 d_{i,\sigma}=a_{i,\sigma}-\sigma p_i.
\]
The demands are integers in
the declared range $[-R,R]$, since both the fixed-point coordinates and
the target error have absolute value at most one.  The elementary floor
bounds imply
\begin{equation}
 \sigma(v_i-x_i)-\Delta
       <\Delta d_{i,\sigma}+\varepsilon/2
       \le\sigma(v_i-x_i).
 \label{eq:fp-floor}
\end{equation}

Take any slot maximizing the surplus, with nonnegative maximum, and
write $u$ for its signed error $\sigma(v_i-x_i)$.  The right inequality
in the preceding display shows that $u$ is at least
$\varepsilon/2$.  Applying both sides of that display to all other
signed slots shows that the largest coordinate error is at most
$u+\Delta$.  Clipping cannot increase distance to $v$.  By $f(v)=v$, contractivity and $\Delta=\gamma\varepsilon/16$,
\[
 \sigma\bigl(f_i(\Pi x)-x_i\bigr)
   \ge u-(1-\gamma)(u+\Delta)
   \ge \gamma\varepsilon/2-\Delta
   =7\Delta.
\]
The evaluation error is less than this
margin.  Thus every maximizing slot has its required positive label,
including all maximizing ties.

At successful prices, both signed surpluses at every coordinate are
nonpositive.  The left inequality of \eqref{eq:fp-floor}, applied to both
signs of each coordinate, gives
\[
 \|\Delta p-v\|_\infty\le\varepsilon/2+\Delta.
\]
Clipping is nonexpansive relative to $v$,
and nearest-grid rounding adds at most half a grid step, so, since
$\Delta\le\varepsilon/16$, the rounded point $\widehat x$ satisfies
\[
 \|\widehat x-v\|_\infty
   \le\varepsilon/2+3\Delta/2
   \le19\varepsilon/32<\varepsilon.
\]
\end{proof}

The schedule below measures branching in powers of $d$, so it needs
$d\ge2$.  A one-dimensional instance is first padded to dimension two:
the padded map applies $f$ to the first coordinate and returns zero in
the second.  Its Lipschitz constant is unchanged, its fixed point is
$(v,0)$, and one padded evaluation costs one evaluation of $f$ and
$O(s)$ additional bits.  Since $\lceil\log_23\rceil=\lceil\log_24\rceil$,
the padding does not change $L$.

\begin{algorithm}[t]
\caption{Fixed-point approximation from signed prices}
\label{alg:fp-reduction}
\begin{enumerate}
\item Form the public parameters in \eqref{eq:fp-length} and
\eqref{eq:fp-scale}.  If $d=1$, pad the map to dimension two.  Compute
the schedule of Definition~\ref{fx:schedule}, or the single-run schedule
of Theorem~\ref{fx:evaluations} when few evaluations are preferred.
\item Run the signed-price recursion of Algorithm~\ref{alg:price-recursion}
with this schedule and demand bound $R$.  Answer each of its label queries
by clipping, rounding, evaluating $f$, and taking the signs described
above.
\item Clip the returned scaled price to $C$, round it to the nearest
$\Delta$-grid point, and return the resulting dyadic vector (its first
coordinate after padding).
\end{enumerate}
\end{algorithm}

\subsection{Run types and their costs}
\label{fx:runs}

The recursion executes runs of the eight types listed in
Table~\ref{fx:types}, in the order of the table; types of zero width
are omitted.  The signed types $\mathsf S_6,\mathsf S_5,\mathsf S_4$
are the certified rows of Lemma~\ref{sg:rows-fp}; $\mathsf S_6$ and
$\mathsf S_5$ return lists of oriented quantiles.  The winner type
$\mathsf W_6^{\rm list}$ is the list row of Lemma~\ref{pr:list-row}.
The median types $\mathsf W_5,\ldots,\mathsf W_2$ are the rows of
Lemma~\ref{pr:median-rows}.  Each type $\mathsf T$ has an odd branching
number $r_{\mathsf T}$, the number of probes made by each of its
ordinary calls, and a per-level expansion $A_{\mathsf T}>1$
(Definition~\ref{pr:row}).  Its \emph{rate} $\varpi_{\mathsf T}$ is the
rational number in the table.  It is a strict lower bound for
$\log A_{\mathsf T}/\log r_{\mathsf T}$, so that
\begin{equation}
 A_{\mathsf T}^h\ge r_{\mathsf T}^{\varpi_{\mathsf T}h}
 \qquad(h\ge0).
 \label{fx:rate}
\end{equation}
Thus a run whose product of branching numbers is $d^\omega$ multiplies
the expansion by at least $d^{\varpi_{\mathsf T}\omega}$.  We call
$\omega$ the \emph{width} of the run.  This normalization by powers of
$d$ differs from the normalization by $(4N)^w$ in Section~\ref{pr:root};
Lemma~\ref{fx:valid} verifies the expansion hypothesis of
Lemma~\ref{pr:leaf} directly.

\begin{table}[t]
\centering
\begin{tabular}{llrlll}
\toprule
Type & Row & $r_{\mathsf T}$ & Rate $\varpi_{\mathsf T}$ & Cost exponent $C_{\mathsf T}$ & Width $\omega_{\mathsf T}$\\
\midrule
$\mathsf S_6$ & Lemma~\ref{sg:rows-fp} & 58619 & $.046915$ & $7+7t$ & $\omega_{\mathsf S_6}$\\
$\mathsf W_6^{\rm list}$ & Lemma~\ref{pr:list-row} & 9943 & $.0412466$ & $7+2u$ & $\omega_{\mathsf W_6}$\\
$\mathsf S_5$ & Lemma~\ref{sg:rows-fp} & 20355 & $.041910$ & $6+6t$ & $v_5$\\
$\mathsf W_5$ & Lemma~\ref{pr:median-rows} & 7227 & $.036957$ & $6+2u$ & $1-v_5$\\
$\mathsf S_4$ & Lemma~\ref{sg:rows-fp} & 16229 & $.032045$ & $5+5t$ & $v_4$\\
$\mathsf W_4$ & Lemma~\ref{pr:median-rows} & 6519 & $.029353$ & $5+2u$ & $1-v_4$\\
$\mathsf W_3$ & Lemma~\ref{pr:median-rows} & 6955 & $.019343$ & $4+2u$ & $1$\\
$\mathsf W_2$ & Lemma~\ref{pr:median-rows} & 18023 & $.007887$ & $3+t+u$ & $v_2$\\
\bottomrule
\end{tabular}
\caption{The run types of the fixed-point schedule in execution order.
The rate is a certified lower bound for $\log A_{\mathsf T}/\log r_{\mathsf T}$.
A probe of type $\mathsf T$ costs $\softO(d^{C_{\mathsf T}})$ bit work,
excluding its child.  The widths are defined in Definition~\ref{fx:schedule},
with $t=\log_dL$, $u=(t-1)_+$, $v_5=(1-6t)_+$, $v_4=(1-5t)_+$ and
$v_2=(1-t)_+$.}
\label{fx:types}
\end{table}

\paragraph{Per-probe costs.}
For $d\ge2$ write $t=\log_dL$ and $u=(t-1)_+$, so that $L=d^t$.
A probe posts a price, calls its child, reads the child's return,
queries labels, forms feedback and updates its local class.  Excluding
the work inside the child, its amortized bit work has four parts.
Posting costs $\softO(d^3L)$ by Lemma~\ref{ex:posting}.  For a winner
type $\mathsf W_q$ with $3\le q\le6$, including $\mathsf W_6^{\rm list}$,
pricing and history maintenance cost $\softO(d^{q+1}+d^{q-1}L^2)$, and
for $\mathsf W_2$ they cost $\softO(d^3L+d^2L^2)$
(Lemma~\ref{pc:fp-winner} and Theorem~\ref{hs:fp-cost}).  For a signed
type $\mathsf S_q$ they cost $\softO(d^{q+1}L^{q+1})$
(Lemma~\ref{pc:fp-signed} and Theorem~\ref{hs:fp-cost}).  Finally,
medians, quantile lists, label queries and the copying of prices cost
$\softO(dL)$ per visit, since the list lengths and branching numbers
are fixed constants.  Each visit makes at most a constant number of
label queries, hence of evaluations, and the pricing algorithms make
none.

These bounds take the form $\softO(d^{C_{\mathsf T}})$ with the
exponents of Table~\ref{fx:types}.  For signed types this is
$(q+1)(1+t)$.  For winner types with $q\ge3$ we use
$d^{q+1}+d^{q-1}L^2\le2d^{q+1+2u}$, which holds because $2t-2\le2u$.
For $\mathsf W_2$ we use $d^3L+d^2L^2\le2d^{3+t+u}$, since
$2+2t\le3+t+u$.  The posting term $d^{3+t}$ and the per-visit term
$d^{1+t}$ are at most $d^{C_{\mathsf T}}$ in every row: for
$\mathsf W_3$ this uses $3+t\le4+2u$, and the other rows are
immediate.

\subsection{The width schedule}

The schedule assigns each type a width that is an explicit piecewise
affine function of $t$.  Arities five, four and three each receive width
one, and $\mathsf W_2$ receives width $1-t$ when $L<d$.  Within an
arity the signed run is used only while its extra factor $L^{q+1}$ is
cheap.
The two arity-six runs then supply the remaining expansion.  The width
of $\mathsf W_6^{\rm list}$ is chosen so that the probes of the
expensive signed run $\mathsf S_6$ and those of $\mathsf W_6^{\rm list}$
have the same total cost.

\begin{definition}[Width schedule]
\label{fx:schedule}
Let $d\ge2$, and let $t,u,v_5,v_4,v_2$ be as in Table~\ref{fx:types}.
The expansion exponent contributed by the last six types is
\[
 \Lambda(t)=\varpi_{\mathsf S_5}v_5+\varpi_{\mathsf W_5}(1-v_5)
 +\varpi_{\mathsf S_4}v_4+\varpi_{\mathsf W_4}(1-v_4)
 +\varpi_{\mathsf W_3}+\varpi_{\mathsf W_2}v_2 .
\]
Its part that does not depend on $t$ is
$\Lambda_0=\varpi_{\mathsf W_5}+\varpi_{\mathsf W_4}+\varpi_{\mathsf W_3}$.
The widths of the two arity-six runs and their sum are
\[
 \omega_{\mathsf W_6}=\min\Bigl\{7t-2u,\ \frac{1-\Lambda(t)}{\varpi_{\mathsf W_6^{\rm list}}}\Bigr\},
 \qquad
 \omega_{\mathsf S_6}=\frac{1-\Lambda(t)-\varpi_{\mathsf W_6^{\rm list}}\omega_{\mathsf W_6}}{\varpi_{\mathsf S_6}},
 \qquad
 \Omega(t)=\omega_{\mathsf S_6}+\omega_{\mathsf W_6}.
\]
The remaining widths are those in Table~\ref{fx:types}.  A type of
positive width $\omega$ is executed as one run of $h$ ordinary levels,
where $h$ is the least positive integer with
$r_{\mathsf T}^h\ge d^{\omega}$; for $\mathsf W_3$ the right side is
replaced by $2^{60}d$.  The factor $2^{60}$ only adds a constant number
of levels, which make the total expansion exceed $2d$
(Lemma~\ref{fx:valid}); any constant factor $c$ with
$c^{\varpi_{\mathsf W_3}}>2$ would serve.  Consecutive runs are joined by the boundary
pairs of Lemma~\ref{pr:concat}, and the leaves are those of
Lemma~\ref{pr:leaf}.
\end{definition}

All widths are nonnegative.  For $\omega_{\mathsf W_6}$ this holds
because $7t-2u$ equals $7t$ for $t\le1$ and $5t+2$ for $t\ge1$, with
$t>0$, and the second argument of the minimum is positive because
$\Lambda(t)<1$.  For $\omega_{\mathsf S_6}$ it follows from the
minimum defining $\omega_{\mathsf W_6}$.  The definition of
$\omega_{\mathsf S_6}$ is equivalent to
\begin{equation}
 \sum_{\mathsf T}\varpi_{\mathsf T}\omega_{\mathsf T}=1,
 \label{fx:sum-one}
\end{equation}
where the sum is over all eight types.  When the minimum is attained
by its second argument, $\mathsf S_6$ has width zero and the schedule
starts with $\mathsf W_6^{\rm list}$; this happens only for
$t>4$.  The run $\mathsf S_5$ is present only for $t<1/6$, the run
$\mathsf S_4$ only for $t<1/5$, and the run $\mathsf W_2$ only for
$t<1$.

\begin{lemma}[Validity of the schedule]
\label{fx:valid}
For every $d\ge2$ and $L$, the schedule of Definition~\ref{fx:schedule}
has $O(\log d)$ ordinary levels, its product of per-level expansions
exceeds $2d$, and it can be computed with polylogarithmic bit work.
\end{lemma}
\begin{proof}
Let $h_{\mathsf T}$ be the depth of the run of type $\mathsf T$.  By
\eqref{fx:rate} and the choice of $h_{\mathsf T}$, this run contributes
expansion at least $(d^{\omega_{\mathsf T}})^{\varpi_{\mathsf T}}$, and
$\mathsf W_3$ contributes at least $(2^{60}d)^{\varpi_{\mathsf W_3}}$.
Multiplying over the runs and using \eqref{fx:sum-one}, the total
expansion is at least $2^{60\varpi_{\mathsf W_3}}d>2d$, because
$60\varpi_{\mathsf W_3}=1.16058>1$.

The widths are bounded uniformly in $t$.  Every width other than
$\omega_{\mathsf S_6},\omega_{\mathsf W_6}$ is at most one.  Since
$\varpi_{\mathsf S_6}>\varpi_{\mathsf W_6^{\rm list}}$ and the numerator
defining $\omega_{\mathsf S_6}$ is nonnegative,
\begin{equation}
 \Omega(t)\le\omega_{\mathsf W_6}
 +\frac{1-\Lambda(t)-\varpi_{\mathsf W_6^{\rm list}}\omega_{\mathsf W_6}}{\varpi_{\mathsf W_6^{\rm list}}}
 =\frac{1-\Lambda(t)}{\varpi_{\mathsf W_6^{\rm list}}}
 \le\frac{1-\Lambda_0}{\varpi_{\mathsf W_6^{\rm list}}}<22.168 ,
 \label{fx:omega-bound}
\end{equation}
since $\Lambda(t)\ge\Lambda_0$ (the coefficients of $v_5,v_4,v_2$ in
$\Lambda(t)-\Lambda_0$ are positive; see Section~\ref{fx:exponents}).  Since $h_{\mathsf T}$ exceeds
$\omega_{\mathsf T}\log d/\log r_{\mathsf T}$ by less than one (plus
$60\log2/\log r_{\mathsf W_3}$ for $\mathsf W_3$), there are $O(\log d)$
ordinary levels.

Each width is an affine function $\alpha+\beta t$ with fixed rational
coefficients on each of finitely many intervals of $t$, whose endpoints
are rational.  A comparison $\alpha+\beta t\le\alpha'+\beta' t$ is
equivalent to $d^{\alpha}L^{\beta}\le d^{\alpha'}L^{\beta'}$.  After
multiplying the exponents by a common denominator and moving negative
powers to the other side, it becomes a comparison of integer powers of
$d$ and $L$.  The test $r_{\mathsf T}^h\ge d^{\alpha}L^{\beta}$ that
defines a depth is treated in the same way.  The denominators are fixed
constants, so these integers have $O(\log(d+L))$ bits.  The depths are
$O(\log d)$, and doubling followed by binary search finds each of them
with polylogarithmic work.
\end{proof}

By Lemma~\ref{fx:valid}, the schedule satisfies the hypotheses of
Theorem~\ref{pr:schedule} with $N=d$.  Pricing meets the market contract
\eqref{ex:contract} for the winner types by Lemma~\ref{pc:fp-winner},
and Definition~\ref{sg:signed-contract} for the signed types by
Lemma~\ref{pc:fp-signed}.  Lemma~\ref{lem:fp-label-reduction}
shows that the labels are consistent with one integer-demand hypothesis
with demand bound $R$, and the logarithm of the number of experts is
$B_0=O(L)$: there are $\softO(d^7)$ descriptors, each with
$\binom{q+1}2\le21$ guess coordinates in $[-4R,4R]$, $\log R=O(L)$
by~\eqref{eq:fp-scale}, and $\log d=O(L)$ because $L$ contains the
term $\lceil\log_2(d+2)\rceil$.  Hence
the coordinatewise median of $O(L)$ root trials has nonpositive surplus,
and Lemma~\ref{lem:fp-label-reduction} turns it into a point within
$2^{-k}$ of $v$.  It remains to count work and evaluations.

\begin{theorem}[Cost of the width schedule]
\label{fx:schedule-cost}
Let $d\ge2$ and $t=\log_dL$.  Algorithm~\ref{alg:fp-reduction} with the
schedule of Definition~\ref{fx:schedule} uses
$\softO\bigl(d^{\mathcal E(t)}\bigr)$ external bit work and
$O\bigl(L\,d^{\Omega(t)+3+v_2}\bigr)$ evaluations, where
\begin{equation}
 \mathcal E(t)=t+\Omega(t)+7+2u .
 \label{fx:exponent}
\end{equation}
\end{theorem}
\begin{proof}
For a run of type $\mathsf T$, let $x_{\mathsf T}$ be its
\emph{cumulative width}, the sum of the widths of all runs up to and
including it.  We first show that one trial makes $O(d^{x_{\mathsf T}})$
probes of type $\mathsf T$.  The calls at an ordinary level are counted
by the product of the branching numbers of the levels above it, times
the factors introduced by the boundary pairs.  Each boundary pair
multiplies the number of calls below it by a constant depending only on
the rows, and there are at most seven of them.  Summing the probes of
one run over its levels is a geometric sum, dominated up to a factor
$r_{\mathsf T}/(r_{\mathsf T}-1)\le2$ by the last level.  By the
minimality of the depths, $r_{\mathsf T}^{h_{\mathsf T}}<r_{\mathsf
T}d^{\omega_{\mathsf T}}$, and $r_{\mathsf W_3}^{h_{\mathsf
W_3}}<2^{60}r_{\mathsf W_3}d$.  Multiplying these bounds through the
run gives $O(d^{x_{\mathsf T}})$ probes, with a constant independent of
$d$ and $L$.

Next we show that every executed run satisfies
\begin{equation}
 x_{\mathsf T}+C_{\mathsf T}\le\Omega(t)+7+2u .
 \label{fx:row-bound}
\end{equation}
If $\mathsf S_6$ is executed, its width is positive, so
$\omega_{\mathsf W_6}=7t-2u$ and
$x_{\mathsf S_6}+C_{\mathsf S_6}=\Omega(t)-\omega_{\mathsf W_6}+7+7t$
equals the right side.  For $\mathsf W_6^{\rm list}$ the cumulative
width is $\Omega(t)$ and equality holds.  Each of the arities five and
four, and $\mathsf W_3$, adds one unit of cumulative width, counting
the signed and the winner run of the same arity together.  Hence the
winner runs $\mathsf W_5,\mathsf W_4,\mathsf W_3$ have
$x_{\mathsf T}+C_{\mathsf T}=\Omega(t)+7+2u$.  When $\mathsf S_5$ is
executed, $v_5=1-6t$ and
$x_{\mathsf S_5}+C_{\mathsf S_5}=\Omega(t)+(1-6t)+6+6t=\Omega(t)+7$.
In the same way $x_{\mathsf S_4}+C_{\mathsf S_4}=\Omega(t)+1+(1-5t)+5+5t
=\Omega(t)+7$.  Finally $\mathsf W_2$ is executed only for $t<1$, where
$u=0$ and $x_{\mathsf W_2}+C_{\mathsf W_2}=\Omega(t)+3+(1-t)+3+t
=\Omega(t)+7$.

There are $O(L)$ root trials.  By the per-probe costs of
Section~\ref{fx:runs}, the first claim, and \eqref{fx:row-bound}, the
probes of each run cost $\softO(L\,d^{\Omega(t)+7+2u})
=\softO(d^{\mathcal E(t)})$ in total.  Every visit other than a root
call is either the child call of a probe or one of the $m_0$ lower
entries called by a repetition frame, which is itself the child call of
a probe of a boundary market (Section~\ref{pr:join}).  With $m_0$ the
largest of the constants of Lemma~\ref{pr:concat}, one trial therefore
has at most $1+(m_0+1)P_{\rm tot}$ visits, where $P_{\rm tot}$ is its total number of
probes, those of boundary markets included.  By the first claim and
Lemma~\ref{pr:concat}(e), each run accounts for $O(d^{x_{\mathsf T}})$
of them.  The cumulative widths increase along the schedule, so
$P_{\rm tot}=O(d^{x})$ for the cumulative width $x=\Omega(t)+3+v_2$ of the last
run.  Since $t+x+(1+t)\le\mathcal E(t)$, the per-visit costs
$\softO(dL)$ over the $O(L)$ trials are covered by the same bound.  Computing the schedule is polylogarithmic by
Lemma~\ref{fx:valid}, and decoding the output costs $\softO(dL)$.

Each visit makes at most a constant number of evaluations
(Lemma~\ref{pr:concat}(e) for the frames).  By the visit count above,
one trial makes $O(d^{x})$ evaluations, and multiplying by the $O(L)$
trials gives the evaluation bound.
\end{proof}

\subsection{The exponents}
\label{fx:exponents}

We now convert \eqref{fx:exponent} into explicit monomials.  Put
$\varpi_{\rm s}=\varpi_{\mathsf S_6}$ and $\varpi_{\rm w}=\varpi_{\mathsf W_6^{\rm list}}$, and
recall that $\Lambda_0=\varpi_{\mathsf W_5}+\varpi_{\mathsf W_4}+\varpi_{\mathsf
W_3}=.085653$ is the part of $\Lambda$ that does not depend on $t$.
Then
\[
 \Lambda(t)=\Lambda_0+(\varpi_{\mathsf S_5}-\varpi_{\mathsf W_5})v_5
 +(\varpi_{\mathsf S_4}-\varpi_{\mathsf W_4})v_4+\varpi_{\mathsf W_2}v_2,
\]
and all three coefficients are positive.

\paragraph{Precision length at most the dimension.}
For $t\le1$ we have $u=0$, $v_2=1-t$, and $7t\le7<(1-\Lambda(t))/\varpi_{\rm w}$, so
$\omega_{\mathsf W_6}=7t$ and
\[
 \mathcal E(t)=7+8t+\frac{1-\Lambda(t)-7\varpi_{\rm w}t}{\varpi_{\rm s}}.
\]
Since $\Lambda$ enters with a negative sign, replacing $v_5$ by $0$ or
by $1-6t$, and $v_4$ by $0$ or by $1-5t$, can only increase this
expression.  Each such replacement makes it affine in $t$.  At $t=0$ the
runs $\mathsf S_5$, $\mathsf S_4$ and $\mathsf W_2$ have width one,
$\mathsf W_5$ and $\mathsf W_4$ have width zero, and
\[
 \mathcal E(0)=7+\frac{1-\Lambda(0)}{\varpi_{\rm s}}
 =7+\frac{1-.101185}{.046915}=26.158372\ldots .
\]
This is the dimension exponent: at polylogarithmic precision length
the probes of $\mathsf S_6$ cost $\softO(d^7)$, and its width supplies
all the expansion not provided by the lower runs.

\paragraph{Precision length at least the dimension.}
For $t\ge1$ we have $v_5=v_4=v_2=0$, hence $\Lambda(t)=\Lambda_0$, and
$7t-2u=2+5t$.  The total width
$\Omega(t)=(1-\Lambda_0)/\varpi_{\rm s}+\omega_{\mathsf W_6}(1-\varpi_{\rm w}/\varpi_{\rm s})$ increases with
$\omega_{\mathsf W_6}$, because $\varpi_{\rm s}>\varpi_{\rm w}$.  Therefore each argument of the
minimum defining $\omega_{\mathsf W_6}$ gives an upper bound on
$\mathcal E(t)=3t+5+\Omega(t)$, namely
\[
 \mathcal E(t)\le7+\frac{1-\Lambda_0-2\varpi_{\rm w}}{\varpi_{\rm s}}+\Bigl(8-\frac{5\varpi_{\rm w}}{\varpi_{\rm s}}\Bigr)t
 \qquad\text{and}\qquad
 \mathcal E(t)\le5+\frac{1-\Lambda_0}{\varpi_{\rm w}}+3t .
\]
At $t=1$ the width of $\mathsf W_6^{\rm list}$ is seven.  This width
pays for the factor $L^7$ in the cost of $\mathsf S_6$, and
\[
 \mathcal E(1)=15+\frac{1-\Lambda_0-7\varpi_{\rm w}}{\varpi_{\rm s}}=28.335198\ldots .
\]

Table~\ref{fx:lines} lists the resulting affine upper bounds with their
exact coefficients and the rounded coefficients used in
Theorem~\ref{thm:fp-main}.  The middle line for $t\le1$ improves the
minimum of the other two by less than $0.008$ in the exponent, and we
do not use it in the theorem.

\begin{table}[t]
\centering
\begin{tabular}{lllll}
\toprule
Range & Choice & Exact line & Stated line & Slack\\
\midrule
$t\le1$ & $v_5=1-6t$, $v_4=1-5t$ & $26.158372+2.934217t$ & $26.159+2.935t$ & at $t=0,1$\\
        & $v_5=0$, $v_4=1-5t$ & $26.263945+2.300774t$ & $26.264+2.301t$ & at $t=0,1$\\
        & $v_5=v_4=0$ & $26.321326+2.013872t$ & $26.322+2.014t$ & at $t=0,1$\\
$t\ge1$ & $\omega_{\mathsf W_6}=2+5t$ & $24.731084+3.604114t$ & $24.731+3.605t$ & at $t=1$, slope\\
        & $\omega_{\mathsf W_6}=(1-\Lambda_0)/\varpi_{\rm w}$ & $27.167815+3t$ & $27.168+3.001t$ & at $t=1$, slope\\
\bottomrule
\end{tabular}
\caption{Affine upper bounds for the bit-work exponent $\mathcal E(t)$.
The exact lines are rational; their coefficients are shown to six
decimals.  Each stated line exceeds the exact line strictly at the
indicated points, or at $t=1$ and in the coefficient of $t$.}
\label{fx:lines}
\end{table}

\paragraph{Certificate.}
The script \path{certificates/schedule/fp_exponent.py} verifies these
statements in exact rational arithmetic.  It first checks each rate in
Table~\ref{fx:types}: from the boost and cutoff parameters of the row,
copied from the data of the corresponding row certificate,
it computes outward-rounded rational bounds on $\log A_{\mathsf T}$ and
$\log r_{\mathsf T}$, and confirms that the rate is strictly below
their quotient.  It then confirms $60\varpi_{\mathsf W_3}>1$ and
$(1-\Lambda(t))/\varpi_{\rm w}>7$ for $t\le1$, computes the exact coefficients of
the five lines, and checks that each stated line exceeds the exact one
strictly at the endpoints listed in Table~\ref{fx:lines}.  As an
independent check of the derivation, it evaluates the schedule at the
rational points $t=j/100$, $0<j\le800$, and confirms \eqref{fx:sum-one},
the bound \eqref{fx:row-bound} for every executed run with equality for
the largest, the evaluation exponents, $\Omega(t)\le(1-\Lambda_0)/\varpi_{\rm w}$, and that
$\mathcal E(t)$ lies below the exact lines.  Finally it confirms
$\mathcal E(0)<26.159$, $\mathcal E(1)<28.336$, $(1-\Lambda_0)/\varpi_{\rm w}<22.168$,
$1/\varpi_{\rm s}<21.316$, and $26.322+2.014=24.731+3.605=28.336$.  It runs in under
a second.

\begin{proof}[Proof of Theorem~\ref{thm:fp-main}]
Pad the instance if $d=1$; this changes neither $L$ nor the bounds by
more than a constant factor.  Correctness was shown before
Theorem~\ref{fx:schedule-cost}, and every oracle request uses $s=b+k+4$
fractional bits by construction.  Fix $d\ge2$ and $t=\log_dL$, and let
$P+P't$ be one of the stated lines whose range contains $t$.  The exact
line $p+p't$ lies below it, and the difference $(P-p)+(P'-p')t$ is affine
and positive at both endpoints of its range, or positive at $t=1$ with
positive slope.  In either case it is at least $m(1+t)$ for a fixed
$m>0$ throughout the range.  The factors hidden by $\softO$ are powers
of $\log(d+L+2)$, and $d+L+2\le2dL$; hence they are $O((dL)^m)
=O(d^{m(1+t)})$.  Theorem~\ref{fx:schedule-cost} therefore bounds the
bit work by $O(d^{P}L^{P'})$.  For $t\le1$ the first and third lines give
the first term of the theorem, and for $t\ge1$ the two lines for that
range give the second term.  The theorem's bound is the sum of the two
terms, so it holds in both ranges.

For the evaluations, $t\le1$ gives $L\,d^{\Omega(t)+3+v_2}=d^{\Omega(t)+4}
=d^{\mathcal E(t)-3-t}$; dividing either stated line for that range by
$d^3L$ gives the corresponding term of the first minimum in the
evaluation bound of the theorem.  For $t\ge1$ we have
$L\,d^{\Omega(t)+3}=d^{\mathcal E(t)-2-2t}$, and dividing either stated
line for that range by $d^2L^2$ gives the second minimum.

When $L$ is polylogarithmic in $d$, the bound is
$d^{26.159}\,(\log d)^{O(1)}=d^{26.159+o(1)}$.  When $L\le c\,d$ for a
constant $c$, the third line of the first term and the first line of
the second term are at most $c^{2.014}d^{28.336}$ and
$c^{3.605}d^{28.336}$.  The separate evaluation bound is
Theorem~\ref{fx:evaluations} below.
\end{proof}

The bound of Theorem~\ref{fx:schedule-cost} is slightly sharper than
its rounded form: the bit work is $d^{\mathcal E(\log_dL)+o(1)}$ for
the explicit piecewise affine function $\mathcal E$, with
$\mathcal E(0)=26.158372\ldots$ and $\mathcal E(1)=28.335198\ldots$.  Also,
the number of evaluations is always $O(d^{25.168}L)$, that is, the
evaluation exponent $\Omega(t)+3+v_2$ of Theorem~\ref{fx:schedule-cost}
is below $25.168$.  For $t\ge1$ we have $v_2=0$ and $\Omega(t)<22.168$
by \eqref{fx:omega-bound}.  For $t<1$ we have $\omega_{\mathsf W_6}=7t$
and $\Lambda(t)\ge\Lambda_0+\varpi_{\mathsf W_2}(1-t)$, so
\[
 \Omega(t)+v_2\le 1+6t+\frac{1-\Lambda_0-\varpi_{\mathsf W_2}(1-t)-7\varpi_{\rm w}t}{\varpi_{\rm s}} .
\]
The right side is affine in $t$, and it equals $20.3214\ldots$ at $t=0$
and $20.3352\ldots$ at $t=1$; hence $\Omega(t)+3+v_2<23.34$.

\subsection{A schedule with fewer evaluations}

The evaluation count of Theorem~\ref{fx:schedule-cost} grows with the
width of the cheaper runs.  If evaluations are expensive, a single run
of the type with the largest rate uses fewer of them.

\begin{theorem}[Evaluation-count schedule]
\label{fx:evaluations}
Let $d\ge2$.  Run Algorithm~\ref{alg:fp-reduction} with a single run of
$\mathsf S_6$ whose depth $h$ is the least integer with
$r_{\mathsf S_6}^h\ge(4d)^{1/\varpi_{\mathsf S_6}}$, followed by the
leaves of Lemma~\ref{pr:leaf}.  It locates the fixed point to accuracy
$2^{-k}$ with $O(d^{21.316}L)$ evaluations and $O(d^{28.316}L^{8.001})$
external bit work.
\end{theorem}
\begin{proof}
By \eqref{fx:rate} the expansion of the run is at least $4d>2d$, so
Theorem~\ref{pr:schedule} applies as before; there are no boundary
pairs.  One trial makes
$O(r_{\mathsf S_6}^h)=O(d^{1/\varpi_{\mathsf S_6}})$ probes, and there are
$O(L)$ trials.  The certificate confirms
$1/\varpi_{\mathsf S_6}=21.315144\ldots<21.316$, which gives the
evaluation count.  Each probe costs $\softO(d^7L^7)$, so the bit work is
$\softO(d^{7+1/\varpi_{\mathsf S_6}}L^8)$.  Since
$7+1/\varpi_{\mathsf S_6}<28.316$, the factors hidden by $\softO$ are
absorbed by the slack $d^{0.0008}L^{0.001}$.
\end{proof}

\subsection{Nonexpansive maps}
\label{fx:nonexpansive}

For completeness, a general nonexpansive map has the corresponding
residual guarantee.  Write $\varepsilon=2^{-k}$ for the requested
residual and define the perturbed map by
\[
 g=(1-\varepsilon/2)f.
\]
This definition makes $g$ a contraction of the cube with gap
$\varepsilon/2$.  Apply Theorem~\ref{thm:fp-main} with target
location error $\varepsilon/4$.  At its fixed point $v_g$,
the difference between $v_g$ and $f(v_g)$ has norm at most
$\varepsilon/2$, since the range lies in the unit cube.  The residual
of a nonexpansive map changes by at most twice the distance between
inputs.  Consequently the returned point satisfies
\[
 \|\widehat x-f(\widehat x)\|_\infty
       \le\varepsilon/2+2(\varepsilon/4)=\varepsilon.
\]
One evaluation of $g$ to precision $s$ is simulated by an evaluation of
$f$ to precision $s+1$, followed by exact scaling and nearest-dyadic
rounding.  The two error contributions are at most half the permitted
error each.  Thus the bounds of Theorem~\ref{thm:fp-main} hold with
precision length $2k+5+\lceil\log_2(d+2)\rceil$ in place of $L_d$, and
with at most $2k+8$ fractional bits in each original-oracle request.
In particular the residual problem takes $d^{26.159+o(1)}$ bit work when
$k$ is polylogarithmic in $d$, and $O(d^{28.336})$ when $k=O(d)$.  This
is a residual statement; it does not locate a specified fixed point of
a nonexpansive map.

\section{Consequences for games and tropical optimization}
\label{sec:game-consequences}

The importance of polynomial-time fixed-point computation extends beyond
continuous optimization.  Discounted games give contraction maps whose
contraction gap can be exponentially small in the binary input length.
An algorithm polynomial in the logarithm of the inverse gap therefore
supports exact algorithms for several discrete games.  Soleymani and
Farina~\cite[Section~1 and Figure~1]{SoleymaniFarina2026} describe the
reduction hierarchy from max-norm fixed points to these problems.
Their algorithm gives quasipolynomial time; the polynomial fixed-point
theorem of OpenAI~\cite[Theorem~8]{openai2026} makes the same hierarchy
polynomial.  The present paper supplies explicit quantitative bounds for
the common search procedure underlying the latter result.

\subsection{Why the precision dependence matters}

Consider a finite discounted stochastic game with state set $[n]$.
At state $i$, the maximizing and minimizing players choose actions from
finite nonempty sets $A_i$ and $B_i$, respectively.  Let
$r_i(a,b)\in[0,1]$ be the reward, let $P_i(a,b,j)$ be the probability
of moving to state $j$, and let $\beta\in[0,1)$ be the discount factor.
Thus $P_i(a,b,j)\ge0$ and $\sum_jP_i(a,b,j)=1$.
For a real matrix $M$, write $\operatorname{val}(M)$ for the value of
the zero-sum matrix game with payoff matrix $M$.
The normalized discounted value is the fixed point of the Shapley
operator~\cite{Shapley1953}
\[
 T_i(x)=\operatorname{val}\!\left(
  \left[(1-\beta)r_i(a,b)+\beta\sum_{j=1}^nP_i(a,b,j)x_j
  \right]_{a\in A_i,\ b\in B_i}\right).
\]
Each entry belongs to $[0,1]$ when $x\in[0,1]^n$, since it is a
convex combination of a reward and an expected continuation value.
Consequently $T$ preserves the cube.  If two continuation vectors
differ by at most $d$ in max norm, each payoff-matrix entry changes
by at most $\beta d$.  Taking a mixed-strategy expectation and then
a minimum and a maximum preserves these bounds.  It follows that
$\|T(x)-T(y)\|_\infty\le\beta\|x-y\|_\infty$.
Thus the contraction gap is $1-\beta$, including when both players
have simultaneous choices.  For a turn-based game, one of $A_i,B_i$
is a singleton at every state and the matrix-game value reduces to
a minimum or a maximum.

For binary rational data, the logarithm of $(1-\beta)^{-1}$ is
bounded by the input length.  A matrix-game value at a rational
query can be evaluated to the requested accuracy by rational linear
programming.  The bit lengths of the query and the requested answer
must be charged in addition to the number of calls.  This gives
polynomial-time approximation of simultaneous-move discounted values;
the same conclusion does not assert exact algebraic values or cover
undiscounted simultaneous-move games.

\subsection{Exact consequences and their scope}

Andersson and Miltersen~\cite[Theorem~1]{AnderssonMiltersen2009}
prove polynomial-time Turing equivalence among simple stochastic,
stochastic parity, stochastic terminal-payoff, stochastic mean-payoff,
and stochastic discounted-payoff games.  Their equivalences include
both computing values and finding optimal strategies.  The arenas are
finite, turn-based, and of perfect information; numerical input is
given in binary.  Together with the fixed-point reduction for simple
stochastic games, this gives the exact consequences in
Table~\ref{tab:game-consequences}.

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{p{.29\linewidth}p{.37\linewidth}p{.25\linewidth}}
\hline
Problem & Output and input model & Consequence\\
\hline
Simple stochastic reachability games & Exact values and optimal
positional strategies & Polynomial bit time
\cite{Condon1992,AnderssonMiltersen2009}\\
Turn-based stochastic discounted, terminal-payoff, mean-payoff,
and parity games & Exact values and optimal positional strategies;
binary rational data & Polynomial bit time
\cite{AnderssonMiltersen2009}\\
Deterministic discounted and mean-payoff games & Exact values and
optimal positional strategies; explicit arena and real rewards &
Strongly polynomial via the LP and game framework
\cite[Theorem~11]{openai2026}\\
Deterministic parity games & Winning regions and positional
winning strategies & Polynomial time
\cite{Jurdzinski1998,AnderssonMiltersen2009}\\
Modal $\mu$-calculus model checking & Truth of a formula in an
explicit finite transition system & Polynomial time in the model
and formula sizes \cite{EmersonJutlaSistla2001}\\
One-dimensional energy games & Whether some finite initial credit
suffices; binary integer weights & Polynomial bit time
\cite{BrimEtAl2011}\\
Tropical linear feasibility & A solution finite wherever any solution
can be finite; explicit max-plus inequalities & Polynomial bit time; strongly
polynomial over real scalars \cite{AkianGaubertGuterman2012,openai2026}\\
Tropical hyperplane regression & Exact optimal value for the Hilbert-metric
regression problem; binary integer data & Polynomial bit time
\cite[Corollary~25]{AkianEtAl2023}\\
Max-atom satisfiability & Satisfiability of
$x\le\max\{y,z\}+c$; binary integer constants & Polynomial bit
time \cite{AtseriasManeva2010}\\
Discounted Shapley games with simultaneous actions & Value vector
to error $2^{-k}$; binary rational input of length $L$ & Polynomial
in $L$ and $k$ \cite{Shapley1953,EtessamiYannakakis2010}\\
\hline
\end{tabular}
\caption{Computational implications of the fixed-point and LP framework.
The table records the guarantees justified by the respective reductions.
It does not assign the fixed-point dimension exponent to the size of every
reduced game.}
\label{tab:game-consequences}
\end{table}

The remaining reductions have different meanings and are useful to
distinguish.  Parity games reduce to deterministic mean-payoff games,
and finite-state modal $\mu$-calculus model checking reduces to parity
games~\cite{Jurdzinski1998,EmersonJutlaSistla2001}.
The energy-game equivalence concerns existence of a sufficient initial
credit~\cite{BrimEtAl2011}.
Akian, Gaubert, and Guterman~\cite{AkianGaubertGuterman2012}
relate tropical linear inequalities to mean-payoff games.  For a
homogeneous system, the nontrivial decision asks whether some coordinate
can be finite: the all-minus-infinity vector is always a solution.
The stronger output in the table also handles prescribed finite
coordinates and constant terms by homogenization
\cite[Corollary~12]{openai2026}.  In addition,
Akian, Gaubert, Qi, and Saadi~\cite[Corollary~25]{AkianEtAl2023}
establish the corresponding equivalence for the precise tropical
hyperplane regression problem in the table.
Atserias and Maneva~\cite[Section~3]{AtseriasManeva2010}
give the max-atom equivalence.

The strong-polynomial statement for deterministic games uses more than
approximate contraction evaluation: OpenAI's game algorithm combines
fixed-point computations with exact one-player evaluation by LP and
a bound on the possible scales of a policy error
\cite[Section~9]{openai2026}.
For stochastic games, the transition-probability encoding length
remains part of the polynomial bound.  In all these compositions,
an explicit degree in the original input size also requires accounting
for the number and sizes of the reduced instances, their precision
parameters, and the evaluation cost of their operators.

Finally, the priority objective in OpenAI's Theorem~11 takes the
limit inferior of weighted average rewards over outcomes having the
least priority visited infinitely often~\cite[Section~9]{openai2026}.
It specializes to parity. This differs from requiring both an ordinary
mean-payoff objective and a parity condition, which is not an additional
consequence asserted here.

\section{Linear programming: exact signs from short logarithmic data}
\label{lp:section}

The linear-programming application has two tasks that do not arise in the
bounded fixed-point application: replacing unbounded numerical data by short
comparison data, and recovering exact certificates after the price search.
We develop these tasks together. Throughout this section, $N$ denotes a
slack-space dimension, and $\widetilde O$ suppresses fixed powers of
$\log(N+2)$.

\subsection{The exact subspace problem}

For a subspace $C\subseteq\mathbb R^N$, a \emph{side decision} identifies,
for every coordinate $i$, whether $C$ or $C^\perp$ contains a nonnegative
vector whose $i$th entry is positive. Exactly one side has such a vector.
Two such vectors cannot coexist, since they would be orthogonal nonnegative
vectors that are both positive at $i$. If no $v\in C$ satisfies $v\ge0$ and
$v_i>0$, Farkas' lemma gives such a vector in $C^\perp$. A witness
with inclusion-minimal support is a \emph{circuit}: the vectors on its
support form a line. Indeed, an independent direction on that support
would permit a coordinate to be eliminated while preserving nonnegativity
and positivity at $i$.

The paired subspace
\[
 W=C\times C^\perp\subseteq\mathbb R^{2N}
\]
places the first factor in positive slots and the second in negative slots.
Its dimension is $N$, because the dimensions of the two factors add to
$N$. Fix an ordered row basis $B_W$ of $W$, an $N\times2N$ matrix whose
columns are indexed by slots. A \emph{reciprocal scaling} is a positive
diagonal matrix $D$ indexed by slots with $D_{(i,+)}D_{(i,-)}=1$ for every
$i$. Consequently every vector $y\in WD$ satisfies
$\sum_i y_{(i,+)}y_{(i,-)}=0$: scaling preserves each paired product, and
the unscaled factors are orthogonal.

We shall implement the signed-price oracle so that every nonnegative
circuit is a consistent hypothesis with positive integer demands. The
returned price then identifies every side. The next three subsections
provide the tools. Section~\ref{lp:dictionary} bounds how many logarithms
of minors must be learned, Section~\ref{lp:anisotropic} compresses
comparisons among them to $\widetilde O(N^4)$ bits, and
Section~\ref{lp:calibration} turns approximate logarithms of minors into a
well-conditioned basis of a rescaled paired space.
Section~\ref{ls:section} combines them.

\subsection{Dissociated logarithms}
\label{lp:dictionary}

The algorithm of Section~\ref{ls:section} works with logarithms of the
magnitudes of finitely many nonzero real numbers, the leading coefficients
of certain minors (Lemma~\ref{ls:leading}). They are used only in the
analysis. The algorithm uses \emph{proxies}, rational numbers close to
them on which bounded-coefficient sign tests are evaluated by exact scalar
operations, as in the fixed-proxy construction of
OpenAI~\cite[Section~5]{openai2026}. A new logarithm is learned only when
it is not close to a signed sum of logarithms already learned. The learned
proxies then have the following property. Call a finite set of reals
\emph{dissociated} if its distinct subset sums differ by more than two.

\begin{lemma}[A shared dissociation bound]
\label{lp:dissociation}
Let $x\in\mathbb R^t$, and let $x_1,\ldots,x_s$ be nonzero numbers of the
form $x_u=P_u(x)/Q_u(x)$, where $P_u,Q_u$ are integer polynomials in $t$
variables of degree at most $d$ and coefficient one-norm at most $H\ge1$.
Let $\delta>0$ with $s\delta<1$, and let $v_1,\ldots,v_s$ form a dissociated
set with $|v_u-\log_2|x_u||\le\delta$ for all $u$. Then
\begin{equation}
 s\le t\log_2(ds+1)+\log_2\bigl(2+s(1+\log_2H)\bigr).
 \label{lp:dissociation-count}
\end{equation}
In particular, if $t\le N^2$, $d\le(N+1)^4$ and $\log_2H\le(N+1)^6$, then
every such dissociated set has fewer than
\[
 D_*=128(N+1)^2\lceil\log_2(N+2)\rceil
\]
members, provided $\delta\le1/(8D_*)$.
\end{lemma}
\begin{proof}
For a set $A\subseteq\{1,\ldots,s\}$ put $p_A:=\prod_{u\in A}|x_u|$. For
distinct sets $A,A'$ the two subset sums of the proxies differ by more
than two, and the corresponding sums of the true logarithms differ from
them by at most $|A\triangle A'|\delta\le s\delta<1$ in total. Hence the
logarithms $\log_2p_A$ differ pairwise by more than one. In increasing
order each $p_A$ is therefore more than twice its predecessor, and so
larger than the sum of all smaller ones. Consequently the $2^{2^s}$ sums
$\sum_{A\in\mathcal A}p_A$, over all families $\mathcal A$ of subsets, are
pairwise distinct: two families are separated by the largest product in
which they differ.

Let $\sigma_u$ and $\sigma'_u$ be the signs of $P_u(x)$ and $Q_u(x)$. Then
\[
 \prod_{u=1}^s|Q_u(x)|\cdot\sum_{A\in\mathcal A}p_A=F_{\mathcal A}(x),
 \qquad
 F_{\mathcal A}:=\sum_{A\in\mathcal A}\ \prod_{u\in A}\sigma_uP_u
 \prod_{u\notin A}\sigma'_uQ_u .
\]
Each $F_{\mathcal A}$ is an integer polynomial of degree at most $ds$ and
coefficient one-norm at most $2^sH^s$. Distinct values require distinct
polynomials. There are at most
$(ds+1)^t$ monomials of degree at most $ds$, and hence at most
$(2^{s+2}H^s)^{(ds+1)^t}$ such polynomials. Thus
$2^{2^s}\le(2^{s+2}H^s)^{(ds+1)^t}$, and taking two logarithms
gives~\eqref{lp:dissociation-count}.

For the second assertion, suppose a dissociated set has at least $D_*$
members, and apply~\eqref{lp:dissociation-count} to $D_*$ of them, so that
$s=D_*$ and $s\delta\le1/8$. Write $\lambda=\lceil\log_2(N+2)\rceil\ge2$.
Then $ds+1\le2^8(N+1)^6\lambda$, so $\log_2(ds+1)\le8+6\log_2(N+1)+
\log_2\lambda\le11\lambda$. Also $2+s(1+\log_2H)\le2^9(N+1)^8\lambda$, whose
logarithm is at most $14\lambda$. The right side
of~\eqref{lp:dissociation-count} is therefore at most
$(11N^2+14)\lambda<D_*$, a contradiction.
\end{proof}

Section~\ref{ls:stages-sub} keeps a dissociated learned list of proxies and
enlarges it only when a request cannot be answered from it. By
Lemma~\ref{lp:dissociation} this happens fewer than $D_*$ times.
Section~\ref{ls:section} shows how one price search continues across
these changes, so that the linear program needs only a constant number
of searches.

\subsection{Anisotropic sign compression}
\label{lp:anisotropic}

We state the lattice step for general $t$; Section~\ref{ls:section}
applies it in dimension $t\le D_*+1$, where $D_*=\softO(N^2)$ is the
dissociation bound defined there.
The vector $w$ below is accessed only through a \emph{sign oracle}, which
receives a vector $c\in\mathbb Q^t$ and returns the sign of $c^\top w$.

\begin{theorem}[Anisotropic integer comparison compression]
\label{lp:anisotropic-theorem}
Let $w\in\mathbb R^t$ be accessible through a sign oracle, and let
$T_1,\ldots,T_t$ be positive integers. One can construct
$F\in\mathbb Z^t$ such that
\[
 \operatorname{sgn}(a^\top F)=\operatorname{sgn}(a^\top w)
 \quad\text{whenever }a\in\mathbb Z^t\text{ and }|a_i|\le T_i,
\]
with
\begin{equation}
 \log_2(2+\|F\|_\infty)
 =O\left(t^2+\sum_i\log_2(2T_i)\right).
 \label{lp:anisotropic-bound}
\end{equation}
The number of rational operations and oracle queries is polynomial in $t$
and $\sum_i\log_2(2T_i)$, and every query vector, scaled to an integer
vector, has entries of $O(t^2+\sum_i\log_2(2T_i))$ bits.
\end{theorem}

We use the following standard facts. For a lattice $\mathcal L\subset\mathbb
R^t$ with span $V(\mathcal L)$, its \emph{dual} is $\mathcal L^*:=\{y\in
V(\mathcal L):y\cdot x\in\mathbb Z\text{ for all }x\in\mathcal L\}$, and
$\det\mathcal L$ is the square root of the Gram determinant of a basis; the
lattice $\{0\}$ has determinant one. A sublattice $\mathcal M$ of
$\mathcal L$ is \emph{primitive} if $\mathcal M=\mathcal L\cap V(\mathcal
M)$, equivalently if a basis of $\mathcal M$ extends to a basis of
$\mathcal L$. If $b_1,\ldots,b_r$ is a basis of $\mathcal L$, the dual basis
$b^\vee_1,\ldots,b^\vee_r\in V(\mathcal L)$ with $b^\vee_i\cdot b_j=\delta_{ij}$ is a
basis of $\mathcal L^*$, and its Gram matrix is the inverse of that of
$b_1,\ldots,b_r$; in particular $\det\mathcal L^*=1/\det\mathcal L$. The
LLL algorithm with parameter $3/4$~\cite{lll1982} returns a basis
$b_1,\ldots,b_n$ of a lattice of rank $n$ whose Gram--Schmidt vectors
satisfy $\|b^*_j\|^2\le2\|b^*_{j+1}\|^2$ and whose coefficients
$\mu_{ij}$ satisfy $|\mu_{ij}|\le1/2$. Then $\|b_1\|\le2^{(n-1)/2}
\lambda_1$, where $\lambda_1$ is the length of a shortest nonzero lattice
vector, and $\|b_1\|\le2^{(n-1)/4}(\det)^{1/n}$. Minkowski's theorem gives
$\lambda_1\le\sqrt n(\det)^{1/n}$.

\begin{proof}
\emph{Setup.} Put $Q=\prod_iT_i$, $\mathcal L_0=\operatorname{diag}(T_i^{-1})
\mathbb Z^t$, and $w'=\operatorname{diag}(T_i)w$. For an admissible $a$ the
vector $a'=\operatorname{diag}(T_i^{-1})a$ lies in $\mathcal L_0$, satisfies
$\|a'\|_\infty\le1$, hence $\|a'\|_2\le\sqrt t\le t$, and $a^\top
w=a'\cdot w'$. We call these vectors $a'$ \emph{relevant}. Put
$\epsilon=1/(8t)$ and $\beta_{\rm lat}=2^{2t}t^2$, and fix a power of two
$C_{\max}\ge Q(2^t/\epsilon)^{t+1}$.

\emph{Two facts on determinants.} (D1) Every sublattice $\mathcal L$ of
$\mathcal L_0$ of rank $r\ge1$ has $\det\mathcal L\ge1/Q$. Indeed, a basis
has the form $\operatorname{diag}(T_i^{-1})A$ with $A$ integral of rank $r$,
and by the Cauchy--Binet formula $(\det\mathcal L)^2=\sum_I(\det A_I)^2
\prod_{l\in I}T_l^{-2}$ over the sets $I$ of $r$ rows; some term is
nonzero, and each nonzero term is at least $Q^{-2}$. (D2) Let $\mathcal M$
be a primitive sublattice of $\mathcal L$ of rank $r-k$, where $\mathcal L$
has rank $r$. Then $\mathcal Z:=\mathcal L^*\cap V(\mathcal M)^\perp$ has
rank $k$ and $\det\mathcal Z=\det\mathcal M/\det\mathcal L$, and if
$\mathcal L$ has a basis of vectors of norm at most $\beta_{\rm lat}$, then
$\det\mathcal L/\det\mathcal M\le\beta_{\rm lat}^k$. For the first claim extend a
basis $b_1,\ldots,b_{r-k}$ of $\mathcal M$ to a basis of $\mathcal L$. A
vector $\sum_ic_ib^\vee_i$ of $\mathcal L^*$ is orthogonal to $\mathcal M$ if
and only if $c_i=0$ for $i\le r-k$, so $b^\vee_{r-k+1},\ldots,b^\vee_r$ is a basis
of $\mathcal Z$. Its Gram matrix is a principal submatrix of the inverse
Gram matrix of $b_1,\ldots,b_r$, and by Jacobi's identity for complementary
minors its determinant is $(\det\mathcal M)^2/(\det\mathcal L)^2$. For the
second claim let $\pi$ be the orthogonal projection onto $V(\mathcal
L)\cap V(\mathcal M)^\perp$. Then $\det\mathcal L=\det\mathcal M\cdot
\det\pi(\mathcal L)$. The lattice $\pi(\mathcal L)$ is generated by the
projections of the given short basis; $k$ independent ones among them
generate a sublattice of determinant at least $\det\pi(\mathcal L)$ and,
by Hadamard's inequality, at most $\beta_{\rm lat}^k$.

\emph{Short prefixes.} The \emph{short prefix} of a lattice $\mathcal M$ is
obtained by LLL-reducing a basis $b_1,\ldots,b_m$ of $\mathcal M$ and
keeping $b_1,\ldots,b_p$, where $p$ is the last index with $\|b^*_p\|\le t$
($p=0$ if there is none). The prefix lattice is primitive in $\mathcal M$
and contains every vector $x\in\mathcal M$ with $\|x\|\le t$: if the last
nonzero coefficient of $x$ had index $k>p$, then
$\|x\|\ge\|b^*_k\|>t$. Moreover, for $j\le p$ we have
$\|b^*_j\|^2\le2^{p-j}t^2$, so $\|b_i\|^2\le\sum_{j\le i}\|b^*_j\|^2\le
2^pt^2\le\beta_{\rm lat}^2$ for $i\le p$.

\emph{The iteration.} We maintain a primitive sublattice $\mathcal L$ of
$\mathcal L_0$ with a basis of vectors of norm at most $\beta_{\rm lat}$, and a
list of recorded vectors. A relevant vector is \emph{unresolved} if it is
orthogonal to every recorded vector. We keep the invariant that every
unresolved relevant vector lies in $\mathcal L$. Initially $\mathcal
L=\mathcal L_0$, with the basis $T_i^{-1}\mathbf e_i$, and nothing is
recorded. Let $V=V(\mathcal L)$, $r=\operatorname{rank}\mathcal L$, and let
$p'$ be the orthogonal projection of $w'$ onto $V$.

If $p'=0$, stop. Otherwise put $u=p'/\|p'\|_\infty$, so that $1\le\|u\|_2
\le\sqrt t$, and compute a rational $\widetilde u\in V$ with
$\|u-\widetilde u\|_2\le\epsilon/(2C_{\max})$. Both steps use the oracle.
With the rational orthogonal projector $\Pi_V$ onto $V$, the coordinates
$p'_i=(\operatorname{diag}(T_i)\Pi_V\mathbf e_i)^\top w$ are values of
rational linear forms in $w$. The test $p'=0$, an index $i^*$ maximizing
$|p'_i|$, and, by bisection, dyadic approximations $\rho_j$ of
$u_j=p'_j/|p'_{i^*}|\in[-1,1]$ within $\epsilon/(2\sqrt tC_{\max})$ are
obtained from signs of such forms. Put $\widetilde u=\Pi_V\rho$; since
$u\in V$, $\|u-\widetilde u\|_2\le\|u-\rho\|_2$.

For $C=1,2,4,\ldots,C_{\max}$ consider the lattice
\[
 \mathcal A_C:=\{(q\widetilde u-z,\,q/C):q\in\mathbb Z,\ z\in\mathcal
 L^*\}\subset\mathbb R^{t+1}
\]
of rank $r+1$. Its determinant is $\det\mathcal L^*/C=1/(C\det\mathcal
L)\le Q/C$ by (D1). LLL-reduce it and let $\lambda_C$ be the length of the
first basis vector. At $C=C_{\max}$ the LLL bound gives
$\lambda_C\le2^{t/4}(\epsilon/2^t)^{(t+1)/(r+1)}\le\epsilon$. Take the
least $C$ with $\lambda_C\le\epsilon$, and write the first basis vector as
$(q\widetilde u-z,q/C)$, of length $\lambda:=\lambda_C$, with $q\ge0$
after a change of sign.

If $q=0$ (a \emph{silent step}), then $z\in\mathcal L^*$ is nonzero and
$\|z\|\le\epsilon$. For an unresolved relevant $a'\in\mathcal L$ the number
$z\cdot a'$ is an integer of absolute value at most $\epsilon t<1$, hence
zero. If $q>0$ (a \emph{digit step}), then $q\le C\lambda\le C_{\max}
\epsilon$, so
\[
 \|qu-z\|_2\le\lambda+q\|u-\widetilde u\|_2\le2\epsilon,\qquad
 \|z\|_2\le q\sqrt t+2\epsilon\le3tq ,
\]
and $z\neq0$ because $\|qu\|\ge1>2\epsilon$. For an unresolved relevant
$a'\in\mathcal L$ we have $u\cdot a'=(w'\cdot a')/\|p'\|_\infty$, since
$a'\in V$, and $|z\cdot a'-q\,u\cdot a'|\le2\epsilon t=1/4$. Hence, if the
integer $z\cdot a'$ is nonzero, it has the sign of $a^\top w$. In both
cases record $z$, and in a digit step also record the pair $(z,q)$ as a
\emph{digit}. Replace $\mathcal L$ by the short prefix
$\mathcal L_+$ of $\mathcal L\cap z^\perp$. Its basis is computed from the
integral row $z^\top B$, where $B$ is the basis matrix of $\mathcal L$: a
unimodular matrix from the extended Euclidean algorithm maps this row to
$(g,0,\ldots,0)$, and its last $r-1$ columns, applied to $B$, give a basis
of $\mathcal L\cap z^\perp$. Unresolved relevant vectors have norm at most
$t$, so they lie in $\mathcal L_+$, and the invariant is kept. The rank
drops by some $k\ge1$, so there are at most $t$ steps.

\emph{The rank-drop estimate.} Consider one step, with rank drop $k$, and
put $\Delta:=\det\mathcal L_+/\det\mathcal L$. We claim
\begin{equation}
 q\le\Delta P_0^k\ \text{ in a digit step},\qquad
 \Delta\ge\beta_{\rm lat}^{-k}\ \text{ in a silent step},\qquad
 P_0=2^{2t+5}t(t+1).
 \label{lp:rank-drop}
\end{equation}
The silent case is (D2), since $\mathcal L_+$ is primitive in $\mathcal L$.
In a digit step let $\mathcal Z:=\mathcal L^*\cap V(\mathcal L_+)^\perp$,
of rank $k$ and determinant $\Delta$ by (D2). It contains $z$, because
$\mathcal L_+\subseteq z^\perp$. Decompose $\widetilde u=\widetilde
u_1+\widetilde u_2$ with $\widetilde u_1\in V(\mathcal L_+)$ and
$\widetilde u_2\in V(\mathcal Z)$, which is the orthogonal complement of
$V(\mathcal L_+)$ in $V$. The sublattice $\mathcal A':=\{(q'\widetilde
u-y,q'/C):q'\in\mathbb Z,\ y\in\mathcal Z\}$ of $\mathcal A_C$ has rank
$k+1$ and contains the vector found. Its determinant is $\det\mathcal Z$
times the distance of $(\widetilde u,1/C)$ from the span of
$\mathcal Z\times\{0\}$, that is,
$\det\mathcal A'=\Delta(\|\widetilde u_1\|^2+C^{-2})^{1/2}$. The component
of the vector found in $V(\mathcal L_+)$ is $q\widetilde u_1$, so
$q\|\widetilde u_1\|\le\lambda$, and also $q/C\le\lambda$. Hence
$\det\mathcal A'\le\sqrt2\,\Delta\lambda/q$. Minkowski's theorem in
$\mathcal A'$ and the LLL bound in $\mathcal A_C$ give
\[
 \lambda\le2^{t/2}\sqrt{k+1}\,(\sqrt2\,\Delta\lambda/q)^{1/(k+1)}.
\]
On the other hand $q/C\le\lambda\le\epsilon<1$ excludes $C=1$, so the scale
$C/2$ was tested and failed. The vector $(q\widetilde u-z,2q/C)$ of
$\mathcal A_{C/2}$ has length at most $2\lambda$, so the LLL bound gives
$\epsilon<\lambda_{C/2}\le2^{t/2}\cdot2\lambda$, that is,
$\lambda>\epsilon2^{-t/2-1}$. Raising the previous display to the power
$k+1$ and using this lower bound,
\[
 q\le\sqrt2\,\Delta\,2^{t(k+1)/2}(k+1)^{(k+1)/2}\lambda^{-k}
 \le\Delta\bigl(2\cdot2^t(t+1)\cdot2^{t/2+4}t\bigr)^k\le\Delta P_0^k ,
\]
because $1\le k\le t$ gives $(k+1)/2\le k$ and $\sqrt2\le2^k$.

\emph{The product of the digits.} The product of $\Delta$ over all steps is
the determinant of the final lattice $\mathcal L_{\rm fin}$ divided by
$\det\mathcal L_0=1/Q$. The final lattice has a basis of norms at most
$\beta_{\rm lat}$, so by Hadamard's inequality this product is at most
$Q\beta_{\rm lat}^t$. By~\eqref{lp:rank-drop}, the product of $1/\Delta$ over the
silent steps is at most $\beta_{\rm lat}^t$, and the rank drops sum to at most
$t$. Therefore
\[
 \prod_{\text{digits}}q\le P_0^t\prod_{\text{digit steps}}\Delta
 \le P_0^t\,\beta_{\rm lat}^{2t}\,Q .
\]

\emph{Combining the digits.} Process the digits in reverse order, starting
with $f=0$ and $U=1$, and replace
\[
 f\leftarrow(2tU+1)z+f,
 \qquad U\leftarrow10t^3qU .
\]
Since $\|z\|_1\le\sqrt t\|z\|_2\le3t^2q$ and $tU\ge1$, the bound
$\|f\|_1\le U$ is preserved. Let $a'$ be relevant. If some digit has
$z\cdot a'\ne0$, let $(z,q)$ be the first one, and let $U$ be the value
reached just before $z$ was processed, which bounds the one-norm of the
contribution $f_{\rm tail}$ of the later digits. All earlier recorded
vectors are orthogonal to $a'$, so $a'$ was unresolved at that step and
$z\cdot a'$ has the sign of $a^\top w$. The earlier digits contribute
nothing to $f\cdot a'$, and $\|a'\|_\infty\le1$, so
\[
 |f\cdot a'-(2tU+1)z\cdot a'|=|f_{\rm tail}\cdot a'|\le U<|(2tU+1)z\cdot a'|-1,
\]
so $f\cdot a'$ has the sign of $a^\top w$ and $|f\cdot a'|\ge1$. If every
digit has $z\cdot a'=0$, then $a'$ is never resolved, so it lies in
$\mathcal L_{\rm fin}$. At the stop the projection of $w'$ onto
$V(\mathcal L_{\rm fin})$ vanishes, so $a^\top w=a'\cdot w'=0$, and
$f\cdot a'=0$ as well. Finally,
$\log_2(2+\|f\|_1)\le\log_2(2U)=O(t\log(2t)+\log\prod q)=O(t^2+\log_2Q)$.

\emph{An integral vector.} Let $Z_0=V(\mathcal L_{\rm fin})$ and let $\Pi$ be
the orthogonal projector onto $Z_0^\perp$. Every recorded vector is
orthogonal to $Z_0$, so $\Pi f=f$. Round $f$ coordinatewise to the grid
$G^{-1}\mathbb Z$ with $G=8t^2$, obtaining $\widetilde f$. For relevant $a'$,
\[
 |a'\cdot\Pi\widetilde f-a'\cdot f|=|(\Pi a')\cdot(\widetilde f-f)|
 \le\sqrt t\cdot\frac{\sqrt t}{2G}<\frac12 ,
\]
and $a'\cdot\Pi\widetilde f=0$ if $a'\in Z_0$. Hence $a'\cdot\Pi\widetilde f$
has the sign of $a^\top w$ for every relevant $a'$. Let
$B_{\rm fin}=\operatorname{diag}(T_i^{-1})A$, with $A$ integral, be a basis matrix
of $\mathcal L_{\rm fin}$ of rank $r_0$, and put
$D_0=Q^2\det(B_{\rm fin}^\top B_{\rm fin})$, or $D_0=1$ if $r_0=0$. By (D1) and its proof,
$D_0$ is a positive integer, and $D_0\le Q^2\beta_{\rm lat}^{2t}$ by Hadamard's
inequality. Moreover $D_0\Pi$ is integral. Indeed, the Schur complement
formula gives
$\det\bigl([B_{\rm fin},\mathbf e_i]^\top[B_{\rm fin},\mathbf e_j]\bigr)
=\det(B_{\rm fin}^\top B_{\rm fin})\,\Pi_{ij}$, and by the Cauchy--Binet formula for
$[B_{\rm fin},\mathbf e_i]=\operatorname{diag}(T_l^{-1})[A,T_i\mathbf e_i]$ and
$[B_{\rm fin},\mathbf e_j]$ the left side is a sum of integers times products
$\prod_{l\in I}T_l^{-2}$, each of which becomes an integer after
multiplication by $Q^2$. Put
\[
 F:=Q\,\operatorname{diag}(T_i^{-1})\,D_0\Pi\,(G\widetilde f)\in\mathbb Z^t .
\]
Then $a^\top F=QD_0G\,(a'\cdot\Pi\widetilde f)$ has the sign of $a^\top w$
for every admissible $a$. Since $\|\Pi\widetilde f\|_2\le\|f\|_1+1$, we get
$\log_2(2+\|F\|_\infty)\le3\log_2Q+2t\log_2\beta_{\rm lat}+\log_2G
+\log_2(2+\|f\|_1)+1$, which is~\eqref{lp:anisotropic-bound}.

\emph{Cost.} All stored bases, dual bases and projections are rational of
polynomial length. There are at most $t$ steps, each with at most
$\log_2C_{\max}+1=O(t^2+\log_2Q)$ lattice reductions of rank at most
$t+1$, one extended Euclidean computation, and $O(t\log(tC_{\max}/
\epsilon))$ oracle queries. Each query is a sign of a form
$\bigl(\operatorname{diag}(T_i)\Pi_V(\alpha\mathbf e_j+\alpha'\mathbf e_k)\bigr)^\top w$
with dyadic $\alpha,\alpha'$ of $O(\log_2(\sqrt tC_{\max}/\epsilon))=O(t^2+\log_2Q)$
bits. As for $D_0$, the projector $\Pi_V$ of a sublattice of $\mathcal L_0$
with a basis of norms at most $\beta_{\rm lat}$ becomes integral after
multiplication by a positive integer at most $Q^2\beta_{\rm lat}^{2t}$, and its
entries have absolute value at most one. Since
$\log_2\beta_{\rm lat}=O(t)$, the integer query vectors have entries of
$O(t^2+\log_2Q)$ bits. LLL runs
in polynomial time~\cite{lll1982}. No magnitude bound on $w$ is needed.
\end{proof}

\subsection{Logarithmic-precision calibration}
\label{lp:calibration}

The labels of Section~\ref{ls:section} need a basis of a reciprocally
scaled paired space whose entries are known to logarithmic precision. The
algorithm cannot compute the scaling: it only knows approximate
logarithms of the magnitudes of minors of $B_W$, and their exact signs and
zeros. This subsection shows that such data suffice, for every scaling
that is compatible with them. Put
\[
 P=2\lceil\log_2N\rceil+10,\qquad E=40\lceil\log_2(4N+4)\rceil,\qquad
 e=2^{-E}.
\]
Here $2^{-P}$ is the accuracy that the label tests need, and $E$ is the
working precision; $100e\le2^{-P}$.

\paragraph{Cofactor lists and data.}
Let $B_W$ be a real $N\times2N$ matrix of rank $N$ whose columns are
indexed by slots, and let $W$ be its row space. For $1\le j\le N$ and an
ordered list $T'$ of $j-1$ slots, the \emph{cofactor list} $(j,T')$ is the
vector $c\in\mathbb R^{2N}$ with
\[
 c_s:=\det B_W\bigl[[j],(T',s)\bigr],
\]
the minor on the first $j$ rows and the columns $T'$ followed by $s$. By
expansion along the last column, $c$ is a combination of the first $j$ rows
of $B_W$, and it vanishes on $T'$. A \emph{request} for a cofactor list is
answered by the set of slots with $c_s\ne0$, the signs of these entries,
and a real \emph{data value} $\rho_s$ for each of them. The algorithm then
chooses the first slot $u$ maximizing $\rho_s$ among the nonzero entries,
the \emph{maximizer} of the list, and forms the \emph{clipped differences}
$\omega_s:=\rho_s-\rho_u\le0$.

For $z\in\mathbb R^N$ let $D_z$ be the reciprocal scaling with
$(D_z)_{(i,\sigma)}=2^{-\sigma z_i}$, and write $z_s=\sigma z_i$ for
$s=(i,\sigma)$. Let $\ell_s:=\log_2|c_s|$ for a nonzero entry. Then
$\log_2|(cD_z)_s|=\ell_s-z_s$, so the logarithm of the ratio of scaled
magnitudes of $s$ and the maximizer $u$ is
\[
 \delta_s(z):=(\ell_s-z_s)-(\ell_u-z_u).
\]
We say that $z$ is \emph{compatible} with a set of requested lists if for
every such list, with maximizer $u$, and every nonzero entry $s$,
\[
 |\delta_s(z)-\omega_s|\le3e\quad\text{if }\omega_s\ge-E,\qquad
 \delta_s(z)\le-E+2e\quad\text{if }\omega_s<-E .
\]
For each nonzero entry the algorithm computes a \emph{ratio estimate}
$r_s$: if $\omega_s<-E$ it puts $r_s=0$, and otherwise it computes a dyadic
$r_s$ with $E+2$ fractional bits and $|r_s-2^{\omega_s}|\le2e$. It does so
in $O(\log(N+2))$ operations: it rounds $\omega_s/e$ down to an integer
with Lemma~\ref{hs:arith}(a) and evaluates a truncated exponential series,
using a dyadic approximation of $\ln2$ computed once from the series
$\sum_{j\ge1}1/(j2^j)$. The error budget is as follows. Since $\omega_s\le0$,
rounding $\omega_s/e$ down to an integer $n$ changes $2^{\omega_s}$ by at most
$1-2^{-e}\le e\ln2$. As $|ne|\le E+1$, an approximation of $\ln2$ within
$e/(4E+4)$ and $O(E)$ terms of the exponential series each contribute at most
$e/4$, and rounding to $E+2$ fractional bits adds at most $e/4$. In total
$|r_s-2^{\omega_s}|\le(\ln2+3/4)e\le2e$.

\begin{lemma}[Calibration for every compatible scaling]
\label{lp:calibration-lemma}
There is an algorithm that, using only the answers to its requests,
computes a dyadic $N\times2N$ matrix $B$ whose entries are multiples of
$e$ of absolute value less than three, and an ordered set $\mathcal T$ of
$N$ slots with $B[:,\mathcal T]=I$. It requests $O(N\log(2N))$ cofactor
lists, hence $O(N^2\log(N+2))$ minors, performs $O(N\log^2(2N))$ solves
of the form $X^{-1}Y$ with a dyadic $X$ of order at most $N$, and
$\softO(N^3)$ further operations. For every $z$ compatible with the
requested lists there is a row basis $M$ of $WD_z$ with
\[
 M[:,\mathcal T]=I,\qquad \|M\|_{\max}\le2,
 \qquad\|B-M\|_{\max}\le100e\le2^{-P}.
\]
\end{lemma}

We first collect two estimates for one requested list. Fix $z$ compatible
with it.

\begin{claim}[Ratio estimates]
For every nonzero entry $s$ of the list,
\begin{equation}
 \bigl|2^{\delta_s(z)}-r_s\bigr|\le5e .
 \label{lp:ratio-approx}
\end{equation}
\end{claim}
\begin{proof}
If $\omega_s\ge-E$, then $\delta_s(z)\le\omega_s+3e\le3e$, and the mean
value theorem gives $|2^{\delta_s(z)}-2^{\omega_s}|\le3e\ln2\cdot2^{3e}
\le3e$; add $|2^{\omega_s}-r_s|\le2e$. If $\omega_s<-E$, then $r_s=0$ and
$2^{\delta_s(z)}\le2^{-E+2e}\le2e$.
\end{proof}

\begin{claim}[Pivot division]
Let $v$ be a slot with $c_v\ne0$ and $|(cD_z)_v|\ge\frac12\max_s|(cD_z)_s|$,
and let $x:=(cD_z)/(cD_z)_v$. Define $\widehat x$ by $\widehat x_s=0$ if
$c_s=0$, $\widehat x_v=1$, and otherwise by rounding
$\operatorname{sgn}(c_sc_v)\,r_s/r_v$ to the nearest multiple of $e$. Then
$r_v>1/3$, $\|x\|_\infty\le2$ and $\|\widehat x-x\|_\infty\le46e$.
\end{claim}
\begin{proof}
For nonzero entries, $|x_s|=2^{\delta_s(z)}/2^{\delta_v(z)}$, and the sign
of $x_s$ is that of $c_sc_v$, because $D_z$ is positive. The hypothesis on
$v$ gives $\|x\|_\infty\le2$ and $2^{\delta_v(z)}\ge\frac12$, since the
maximizer $u$ has $2^{\delta_u(z)}=1$. Hence $r_v\ge\frac12-5e>\frac13$
by~\eqref{lp:ratio-approx}, and
\[
 \Bigl|\frac{r_s}{r_v}-|x_s|\Bigr|
 =\frac{\bigl|(r_s-2^{\delta_s(z)})-|x_s|\,(r_v-2^{\delta_v(z)})\bigr|}{r_v}
 \le3(5e+2\cdot5e)=45e .
\]
Rounding adds at most $e/2$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lp:calibration-lemma}]
Fix a compatible $z$ for the analysis and put $A=B_WD_z$. The algorithm
never uses $z$; all its choices depend only on the answers and on the
dyadic matrices it computes. Since $D_z$ is a positive diagonal matrix,
$\det A[I,J]$ and $\det B_W[I,J]$ have the same sign and vanish together,
and the cofactor list $(j,T')$ of $A$ is $\prod_{f\in T'}(D_z)_f$ times
$cD_z$.

\emph{Subproblems.} A subproblem is given by an integer $j_0\ge0$, an
ordered set $F$ of $j_0$ slots with $A[[j_0],F]$ nonsingular, and an
integer $k\ge1$ with $j_0+k\le N$. Its subspace is
\[
 S:=\{x\in\operatorname{rowspan}A[[j_0+k],:]:\ x_F=0\}.
\]
It has dimension $k$. Indeed, for $x$ in the row span of the first
$j_0+k$ rows there is a unique combination $y$ of the first $j_0$ rows with
$y_F=x_F$, and $x-y\in S$; the rows of $A$ are independent, so the row
span is the direct sum of $S$ and the span of the first $j_0$ rows. If
$M$ is a basis of $S$ with $M[:,T]=I$ for a set $T$ of $k$ slots, then the
first $j_0$ rows of $A$ together with $M$ restrict on the columns $F\cup T$
to a block triangular matrix with nonsingular diagonal blocks
$A[[j_0],F]$ and $I$. Hence
\begin{equation}
 A[[j_0+k],F\cup T]\ \text{ is nonsingular.}
 \label{lp:frozen}
\end{equation}
The procedure $\textsc{Solve}(j_0,F,k)$ returns an ordered set $T$ of $k$
slots outside $F$ and a dyadic $k\times2N$ matrix $\widehat U$ with
entries in $e\mathbb Z$, $\widehat U[:,T]=I$ and $\widehat U[:,F]=0$, such
that $S$ has a basis $M$ with
\begin{equation}
 M[:,T]=I,\qquad\|M\|_{\max}\le2,\qquad\|\widehat U-M\|_{\max}\le100e .
 \label{lp:solve-invariant}
\end{equation}

\emph{Rows from cofactor lists.} Let $T$ be a set of $k$ slots outside $F$
for which~\eqref{lp:frozen} holds and $S$ has a basis $M$ with $M[:,T]=I$, let $v=T_a$, and request the cofactor list $(j_0+k,T')$ with
$T'=(F,T\setminus\{v\})$. The corresponding cofactor list of $A$ lies in
the row span of the first $j_0+k$ rows, vanishes on $T'$, and is nonzero
at $v$ by~\eqref{lp:frozen}. Hence $cD_z$ is a nonzero multiple of the
unique vector of $S$ that vanishes on $T\setminus\{v\}$ and equals one at
$v$, which is row $a$ of $M$. So row $a$ of $M$ is $x=(cD_z)/(cD_z)_v$.
If $\|M\|_{\max}\le2$, then $|(cD_z)_v|\ge\frac12\max_s|(cD_z)_s|$, and the
pivot-division claim yields a row $\widehat x$ with
$\|\widehat x-x\|_\infty\le46e$. It vanishes on
$F\cup T\setminus\{v\}$, where $c$ vanishes, and equals one at $v$. We call this a
\emph{refresh} of row $a$.

\emph{The case $k=1$.} Request the cofactor list $(j_0+1,F)$. As above,
$cD_z$ is a nonzero vector of the line $S$; it is nonzero because its
coefficient on row $j_0+1$ is $\pm\det A[[j_0],F]\ne0$. Let $T=(u)$ for the
maximizer $u$. By~\eqref{lp:ratio-approx}, $2^{\delta_s(z)}\le
r_s+5e\le1+7e\le2$ for all $s$, so $u$ satisfies the hypothesis of the
pivot-division claim, and $\widehat U=\widehat x$
satisfies~\eqref{lp:solve-invariant} with $M=(cD_z)/(cD_z)_u$.

\emph{The case $k\ge2$.} Put $k_1=\lfloor k/2\rfloor$ and $k_2=k-k_1$.
Compute $(T_1,\widehat U_1)=\textsc{Solve}(j_0,F,k_1)$, with basis $M_1$ of
its subspace $S_1\subseteq S$. By~\eqref{lp:frozen},
$A[[j_0+k_1],F\cup T_1]$ is nonsingular, so we may compute
$(T_2,\widehat U_2)=\textsc{Solve}(j_0+k_1,F\cup T_1,k_2)$, with basis
$M_2$. The rows of $M_2$ lie in $S$ and vanish on $T_1$. Let $U$ and
$\widehat U$ be the stacked matrices of $M_1,M_2$ and of
$\widehat U_1,\widehat U_2$, and let $T=(T_1,T_2)$. On the columns $T$
both are block upper triangular with identity diagonal blocks, so $U$ is a
basis of $S$ and $|\det\widehat U[:,T]|=1$.

Now improve the columns using $\widehat U$ only. Compute
$V=\widehat U[:,T]^{-1}\widehat U$. If some entry satisfies
$|V_{ab}|>3/2$, replace the $a$th element of $T$ by $b$ and repeat;
otherwise stop. The slot $b$ is outside $T$, where $V$ is the identity,
and outside $F$, where $\widehat U$ vanishes. By Cramer's rule an exchange
multiplies $|\det\widehat U[:,T]|$ by $|V_{ab}|>3/2$. The entries of
$\widehat U$ are less than three in absolute value, so by Hadamard's
inequality the determinant never exceeds $(3\sqrt k)^k$. Hence there are
$O(k\log(2k))$ exchanges.

At termination $\|V\|_{\max}\le3/2$. Let $T_0=(T_1,T_2)$ be the initial
column list and $J=\widehat U[:,T_0]$. Then $\widehat U[:,T]^{-1}=
V[:,T_0]J^{-1}$, and $J^{-1}$ is $J$ with its upper right block negated.
In the maximum row-sum norm this gives
$\|\widehat U[:,T]^{-1}\|_\infty\le\frac{3k}2(1+3k)\le8N^2$. Put
$\Delta=U-\widehat U$, so that $\|\Delta\|_\infty\le200Ne$ and
$\|\Delta[:,T]\|_\infty\le100Ne$. Then
$\|\widehat U[:,T]^{-1}\Delta[:,T]\|_\infty\le800N^3e\le\frac12$, so
$U[:,T]=\widehat U[:,T](I+\widehat U[:,T]^{-1}\Delta[:,T])$ is nonsingular,
and a direct computation gives
\[
 U[:,T]^{-1}U-V=\bigl(I+\widehat U[:,T]^{-1}\Delta[:,T]\bigr)^{-1}
 \widehat U[:,T]^{-1}\bigl(\Delta-\Delta[:,T]\,V\bigr).
\]
The first factor has norm at most two, and $\|V\|_\infty\le3N$, so the
right side has norm at most $2\cdot8N^2(200N+300N^2)e<\frac12$. Therefore
the basis $M:=U[:,T]^{-1}U$ of $S$, normalized on $T$, satisfies
$\|M\|_{\max}\le2$. Finally refresh every row of $\widehat U$ from a
cofactor list as described above. The refreshed matrix
satisfies~\eqref{lp:solve-invariant}, with error at most $46e$,
independently of the depth of the recursion.

\emph{Output.} Run $\textsc{Solve}(0,\emptyset,N)$, whose subspace is
$WD_z$, and output $B=\widehat U$ and $\mathcal T=T$. Then $100e\le
100(4N+4)^{-40}\le2^{-P}$. All choices depend only on the answers, so $B$
and $\mathcal T$ are the same for every compatible $z$.

\emph{Counts.} A call with parameter $k$ requests one list if $k=1$, and
otherwise $k$ lists besides those of its two subcalls. The recursion has
depth $\lceil\log_2N\rceil$, and the parameters at one depth sum to at most
$N$, so there are at most $N(1+\lceil\log_2N\rceil)$ lists, each of $2N$
minors. Each merge with parameter $k$ makes $O(1+k\log(2k))$ exchanges
and as many solves, which is $O(N\log^2(2N))$ in total. Scanning $V$
costs $O(N^2)$ per exchange, and a refresh costs $O(N\log(N+2))$
operations, so the further operations number $\softO(N^3)$.
\end{proof}

In the linear-programming model each solve costs $\softO(N^4)$ charged
operations. The matrix $X$ has entries in $e\mathbb Z$ bounded by three.
After multiplying by $2^E$ it is integral, and its characteristic
polynomial follows from the traces of its first $N$ powers by the Newton
identities, with the $j$th coefficient multiplied by $j!$ so that all data
stay integral. A matrix product of order at most $N$ costs $\softO(N^3)$
operations on sequential tapes, as in the proof of Lemma~\ref{ls:leading}.
The Cayley--Hamilton theorem then gives $\det X$ and the adjugate of $X$
with $O(N)$ further products, and one more product gives $X^{-1}Y$. All
intermediate integers have $O(N\log(N+2))$ bits. The calibration therefore
costs $\softO(N^5)$ charged operations besides its requests.

\subsection{An explicit reference bound for the original parameters}
\label{lp:reference-bound}

The polynomial in OpenAI's theorem is not a uniquely determined numerical
exponent: the cost depends on how its polynomial-time subroutines are
implemented. The following bound concerns one specified implementation,
retaining their original precision, compression extension, expert
coordinates, return constants, and lexicographic price choice. It provides
a quantitative point of comparison for Theorem~\ref{thm:lp-main}.

\begin{lemma}[A conservative original-parameter bound]
\label{lp:baseline-704}
The original-parameter algorithm of OpenAI~\cite{openai2026} has a
deterministic implementation with complete charged cost
$O((m+n+2)^{704})$ and OpenAI's exact certificate and rational-height
guarantees. The exponent $704$ is an upper bound from the accounting here;
it is neither an exponent stated by OpenAI nor a lower bound on its
possible implementations.
\end{lemma}
\begin{proof}
OpenAI use branch count $r_0=2^{19}+1$~\cite[(6.5)]{openai2026} and path
expansion $5/4$: their tree depth is the least odd $D$ with $(5/4)^D>2N$
\cite[Section~6]{openai2026}.
Define $p_0=\log r_0/\log(5/4)$. The exact integer comparison
$(2^{19}+1)^8 4^{473}<5^{473}$ proves $p_0<473/8$.
Their compression~\cite[Section~5]{openai2026} has dissociation cap $O(N^6)$
(the bound $(d+1)^6$ of their Lemma~5.1), type precision $O(N^3)$, and
logarithmic extension size fourth order in the cap and linear in the type
precision. Thus its demand radius has
$\log R=O(N^{27})$. The root repetitions multiply the recursion-tree
bound by $O(\log R)$, giving $Q=O(N^{p_0+27})$ probes per uninterrupted
run. Each original wealth update adds only a constant number of binary
places to its common denominator. The full wealth length is consequently
$B=O(Q)$.

The original experts have four tuple slots and an independently guessed
pivot demand, hence five numerical guess coordinates and
$\widetilde O(N^5)$ discrete groups. Maintain their nonempty arrangement
cells, with exact weights, counts and first moments. After $Q$ comparisons
there are $\widetilde O(N^5Q^5)$ such cells, including equality faces.
At a trial price, prepare the bounded integer comparison thresholds once
per group, integrate counts and moments over the refined cells, and then
evaluate the resulting affine expressions at that price. This separates
short integer cell arithmetic from the longer trial-price coordinates.
Exact weighted integration costs $\widetilde O(N^5Q^5B)$ per value or
subgradient call: in fixed dimension, counts and first moments over a
cell of a difference arrangement follow by eliminating one variable at
a time and summing polynomials over integer ranges. The
remaining group work is smaller because $Q\ge N$.

For the exact lexicographic choice, let $\tau$ be the common positive
wealth grid and let $M$ be the integral price-box radius. After fixing
previously selected coordinates, choose the next coordinate $y_j$ by
minimizing $\Phi(y)+\epsilon y_j$, where the positive dyadic $\epsilon$
is between $\tau/(32M)$ and $\tau/(16M)$. These bounds reserve the
primary objective gap before comparing the next coordinate. Arrangement
vertices remain half-integral after earlier coordinate pins. Their
primary objective values lie in $(\tau/2)\mathbb Z$, by the common
wealth grid. Between two vertices the perturbation changes an objective
difference by at most $2M\epsilon$, which is at most $\tau/8$ by the
choice of $\epsilon$. Thus every minimizing vertex first minimizes
$\Phi$ and then $y_j$, and every other vertex has perturbed gap at least
$\epsilon/2$. The latter bound follows either from the primary objective
gap or from a half-integer difference in $y_j$.

Compute a feasible point of perturbed gap at most
$\zeta:=\epsilon/(64M)$.
Writing the point as a convex combination of vertices of its arrangement
cell intersected with the integer box shows that nonoptimal vertices have total coefficient at most
$2\zeta/\epsilon$. Therefore its $j$th coordinate is within
$4M\zeta/\epsilon=1/16$ of the least optimal coordinate, by the box
diameter and the definition of $\zeta$.
Round to the nearest half-integer, pin that coordinate, and repeat.
The bit length of every tolerance is $O(B)$, so the ellipsoid
method~\cite{gls1981} uses $O(N^2B)$ calls in each of at
most $N$ such minimizations. The resulting $O(N^3B)$ oracle calls prove
per-proposal cost
$\widetilde O(N^8Q^5B^2)$; its polynomial matrix work is smaller.

There are at most $Q$ proposals per run, $O(N^6)$ compression restarts,
and $O(N)$ side decisions for exact recovery. The resulting market cost is
\[
 \widetilde O(N^{15}Q^6B^2)
 =\widetilde O(N^{15}Q^8)
 =\widetilde O(N^{231+8p_0}).
\]
Since $p_0<473/8$, the last exponent is strictly below $704$.

We now bound the remaining work. Write $D$ for their
dissociation cap and $\Lambda$ for its type precision plus the logarithm
of $D$. The original orders are $D=O(N^6)$ and $\Lambda=O(N^3)$. Its common-scale coefficient guards have length
$O(D^3\Lambda)$. A logarithmic sign query evaluates at most $D$ original
minors and guarded powers, so school arithmetic charges
$O(D^7\Lambda^2)$ operations. A request has at most $D$ digits, each found
by $O(D^2\Lambda)$ comparisons, and a final residual search of no greater
order. Its cost before memory access is consequently
$O(D^{10}\Lambda^3)$.
All scale, digit, and LLL arrays occupy $O(D^5\Lambda)$ bits. As a crude upper
bound on the cost of sequential access, we charge a scan of that entire
workspace for each preceding operation. This gives
$O(D^{15}\Lambda^4)=O(N^{102})$ per request.

For rebuilding, each of at most $D$ peeling stages uses a rank-$D$
integer lattice with $O(D^2\Lambda)$-bit entries. The classical LLL
bound of $O(r^4\beta)$ integer instructions on $O(r\beta)$-bit
operands~\cite[Proposition~1.26]{lll1982}, followed by school arithmetic,
gives $O(D^{12}\Lambda^3)$ bit work per stage. Multiply by $D$ stages,
at most $D$ rebuilds, and the workspace scan: the total is
$O(D^{19}\Lambda^4)=O(N^{126})$ per side decision. A label uses $O(N^2)$ minor
requests. All requests, restarts, and recovery decisions thus cost at
most $\widetilde O(N^{138+p_0})$, and all rebuilding and exact recovery
cost at most $\widetilde O(N^{127})$. These bounds multiply respectively
by the proposal count, restart cap, and recovery count already charged
above. Short label feasibility tests and original-dimensional algebra
are smaller. Every subordinate term is below the market bound.
The strict margin absorbs fixed logarithmic factors. All operations use
the same guarded original-value arithmetic, so exact certificates and
polynomial rational heights are preserved.
\end{proof}

\providecommand{\exshift}{\vartheta}
\providecommand{\desc}{\mathfrak d}
\providecommand{\Zr}{Z_R}
\providecommand{\Wrow}[1]{\mathsf W_{#1}}
\providecommand{\Srow}[1]{\mathsf S_{#1}}

\section{Signature searches and the linear-programming bound}
\label{ls:section}

This section completes the proof of Theorem~\ref{thm:lp-main}. The price
search of Sections~\ref{ex:sec}--\ref{hs:section} needs labels that are
consistent with one integer hypothesis of demand bound $R$, where
$\log R=\softO(N^4)$. Section~\ref{lp:section} explains why such labels
can be computed from short logarithmic data, but the compression used
there may have to change during the computation: a minor whose
logarithm is not close to a signed sum of the learned logarithms
enlarges the learned list (Lemma~\ref{lp:dissociation}). If such a
change restarted the price search, the
number of searches would be multiplied by $\softO(N^2)$, and exact
recovery by coordinate restriction would multiply it by another factor
$N$. We remove both factors.

First, a lexicographic skew lift of the subspace turns the recovery of
an exact witness into at most two computations of a full sign
pattern, so that the linear program needs a constant number of
\emph{signature searches} (Section~\ref{ls:sig-sub}). Second, one
signature search uses a single budget of $\softO(N^4)$ root trials
across all changes of the learned list. Trial answers are used only
through their signs, and the analysis compares the experts across a
change of scale through polytopes of demands that are consistent with
all past labels. These polytopes are defined by learned quantities
only. A transport map moves the integer centres of new priors from one
scale to the next, so that progress made before a change is lost only
up to $O(D_*)$ per stage, where $D_*=\softO(N^2)$ is the dissociation
bound of Lemma~\ref{lp:dissociation}.

We keep the notation of Section~\ref{lp:section}: slots $s=(i,\sigma)$,
the paired subspace, reciprocal scalings and the dissociation bound
$D_*=128(N+1)^2\lceil\log_2(N+2)\rceil$. Notation for experts, blocks
and histories is that of Sections~\ref{ex:sec} and~\ref{hs:section}.
All logarithms of sizes are to base two, scores and log wealth use
natural logarithms, and all statements are for $N$ larger than a fixed
constant; smaller instances are padded (Section~\ref{ls:sig-sub}).
Throughout, $\softO$ hides fixed powers of $\log(N+2)$.

\subsection{Signatures and a constant number of searches}
\label{ls:sig-sub}

For a subspace $V\subseteq\R^k$ its \emph{signature} has a plus at a
coordinate $j$ if some $v\in V$ satisfies $v\ge0$ and $v_j>0$, and a
minus otherwise. By the side decision of Section~\ref{lp:section},
exactly one of $V$ and $V^\perp$ has such a vector at $j$. A
\emph{signature search} for $V$ computes all $k$ signs. It is a
special case of the price problem: in the paired subspace
$V\times V^\perp$, a nonnegative circuit of $V$ containing $j$ is a
hypothesis on positive slots and one of $V^\perp$ is a hypothesis on
negative slots, so a price meeting all positive demands of such
circuits has the sign of the signature at every coordinate. The next
lemma shows that signatures also give exact witnesses.

Let $C\subseteq\R^{n_0}$ be given by a row basis and let $i$ be a
coordinate. For real $t>0$ put
$\mathbf g(t):=(t,t^2,\ldots,t^{n_0})^\top$ and
\[
 \mathcal D_t:=\bigl\{\bigl(x,\ w+x_i\,\mathbf g(t)-(\mathbf g(t)^\top x)\,
 \mathbf e_i\bigr):\ x\in C,\ w\in C^\perp\bigr\}\subseteq\R^{2n_0}.
\]
The map $x\mapsto x_i\mathbf g(t)-(\mathbf g(t)^\top x)\mathbf e_i$ is
given by the skew-symmetric matrix
$\mathbf g(t)\mathbf e_i^\top-\mathbf e_i\mathbf g(t)^\top$. Hence
$\mathcal D_t$ has dimension $n_0$, and $\mathcal D_t^\perp$ is
$\mathcal D_t$ with its two blocks of coordinates interchanged: for
$(x,w+Kx)$ and $(w'+Kx',x')$ with $K$ skew, the inner product is
$x^\top w'+x^\top Kx'+w^\top x'+(Kx)^\top x'$, which
vanishes since $x\perp w'$, $w\perp x'$ and
$x^\top(K+K^\top)x'=0$; the two spaces have complementary dimensions. We use the signature of $\mathcal D_t$ for
all sufficiently small $t>0$; the next subsection computes it without
choosing a numerical $t$. Put
\[
 \mathcal P:=\{x\in C:\ x_i=1,\ x\ge0\}.
\]

\begin{lemma}[Witnesses from one signature]\label{ls:skew}
If $\mathcal P$ is nonempty, there is a vertex $x^\star$ of $\mathcal P$
that is the unique minimizer of $\mathbf g(t)^\top x$ on $\mathcal P$
for all sufficiently small $t>0$. For such $t$ the signature of
$\mathcal D_t$ has a plus at coordinate $i$ of the first block if and
only if $\mathcal P\neq\emptyset$. In that case the plus signs of the
first block are exactly $\supp(x^\star)$, and the vectors of $C$ that
vanish outside $\supp(x^\star)$ form the line $\R x^\star$.
\end{lemma}

\begin{proof}
If $\mathcal P$ is nonempty, every nonempty sublevel set of the linear
cost on $\mathcal P$ is compact, since $\mathbf g(t)>0$ and
$\mathcal P$ lies in the nonnegative orthant. So the minimum is
attained on a face, and also at a vertex. The cost difference of two
distinct vertices is a nonzero polynomial in $t$ without constant
term, because the vectors differ in some coordinate. Among the
finitely many vertices one is therefore strictly cheapest for all
sufficiently small $t>0$; this is $x^\star$, and it is the unique
minimizer since a minimizing face with two vertices would contain two
minimizing vertices.

Let $\mathcal P\ne\emptyset$ and let $x$ minimize the cost. Linear
programming duality for $\min\{\mathbf g(t)^\top x: x\in C,\ x_i=1,\
x\ge0\}$ gives $\lambda=\mathbf g(t)^\top x$ and $w\in C^\perp$ with
$y:=\mathbf g(t)-\lambda\mathbf e_i+w\ge0$. Since $x_i=1$,
$(x,y)\in\mathcal D_t$, and $(x,y)\ge0$ is positive on $\supp(x)$, in
particular at $i$. Conversely, let $(x,y)\in\mathcal D_t$ be
nonnegative with $x_i>0$. Then $x/x_i\in\mathcal P$, and for every
$z\in\mathcal P$,
\[
 0\le z^\top y=z^\top w+x_i\,\mathbf g(t)^\top z-(\mathbf g(t)^\top x)z_i
 =x_i\,\mathbf g(t)^\top z-\mathbf g(t)^\top x ,
\]
because $z\in C\perp w$ and $z_i=1$. So $x/x_i$ is a minimizer and
equals $x^\star$. If $x_i=0$ and $\mathcal P\ne\emptyset$, the same
identity with $z=x^\star$ gives $\mathbf g(t)^\top x\le0$, hence $x=0$.
Thus the plus signs of the first block are those of $x^\star$ when
$\mathcal P\ne\emptyset$, and there are none at $i$ otherwise.

Finally, if $u\in C$ vanishes outside $\supp(x^\star)$ and $u_i=0$,
then $x^\star\pm\epsilon u\in\mathcal P$ for small $\epsilon>0$, and
both have cost $\mathbf g(t)^\top x^\star\pm\epsilon\,\mathbf
g(t)^\top u$. Uniqueness forces $u=0$. Hence the restriction of $C$ to
$\supp(x^\star)$ is the line spanned by $x^\star$.
\end{proof}

When $\mathcal P$ is empty, the side decision gives a nonnegative
vector of $C^\perp$ positive at $i$, and the lemma applied to
$C^\perp$ finds it. Thus at most two signature searches, followed by
one linear solve on the support, return an exact nonnegative circuit
positive at $i$, on the side where it exists. The lexicographic
perturbation of the cost is the classical device for making an
optimal vertex unique~\cite[Section~11.4]{schrijver1986}.

\paragraph{The original linear program.}
For the input $\max\{c^\top x:Ax\le b\}$, with $m$ inequalities and
$n$ variables, execute the following exact feasibility computations.
\begin{enumerate}
\item Test $Ax\le b$. Return its Farkas certificate if infeasible;
      otherwise retain a feasible point.
\item Test $Ar\le0$ and $c^\top r\ge1$. A feasible solution is an
      improving ray, which is returned with the retained feasible point.
\item Otherwise solve
\[
 Ax\le b,\quad y\ge0,\quad A^\top y=c,\quad
 b^\top y=c^\top x,\quad b-Ax+y>0.
\]
      Return the resulting strictly complementary primal--dual pair.
\end{enumerate}
Duality and strict complementarity guarantee feasibility in the last
case. Equalities are eliminated before homogenization. In any system of
$p$ weak inequalities in free variables, use the slack subspace
\[
 C=\{(\alpha b-Ax,\alpha):x\text{ free},\ \alpha\in\mathbb R\}
   \subseteq\mathbb R^{p+1}.
\]
A nonnegative witness positive at the last coordinate yields a feasible
point by division by $\alpha$. A witness in its orthogonal complement
has the form $(y,-b^\top y)$ with $A^\top y=0$, and yields
$y\ge0$, $b^\top y<0$. Its circuit support has at most
$1+\operatorname{rank}A$ inequalities, as also follows from a minimal
positive dependence in the augmented columns.

The first two slack dimensions are $m+1$ and $m+2$. After eliminating
its equalities, the third system has $2m$ weak and $m$ strict inequalities.
Homogenize with a variable $\alpha\ge1$ and replace every strict slack
by a lower bound of one. Scaling a feasible strict solution proves the
forward implication; division by $\alpha$ proves the reverse. There are
$3m+1$ weak inequalities, so the third slack dimension is $3m+2$.

Each of the three steps asks for a nonnegative circuit positive at the
last coordinate of a slack space $C$ of ambient dimension
$n_0\le3m+2$, or for the opposite alternative, and the witness
returned by Lemma~\ref{ls:skew} is such a circuit. So at most six
signature searches are needed, each for a lifted space
$\mathcal D_t\subseteq\R^N$ with
\[
 N:=2n_0\le6m+4 .
\]
This $N$ is the dimension of the price problem below, and its paired
space has $2N$ slots. Only a constant number of basis constructions
and final solves involve the original dimension $m+n+2$
(Lemma~\ref{ls:original} below). If $N$ is
below a fixed constant $N_0$ required by the estimates of this
section, append zero coordinates to $C$ until $2n_0\ge N_0$. This does
not change the nonnegative vectors of $C$, and the appended
coordinates of $C^\perp$ are free, so the witnesses at the original
coordinates are unchanged.

\begin{lemma}[Work in the original dimension]\label{ls:original}
The elimination of the equalities of the third system, the row bases of
$C$ and $C^\perp$ for the slack spaces of the three steps, and the final
solves that turn a support returned by Lemma~\ref{ls:skew} into a
nonnegative circuit and then into a Farkas certificate, a feasible point,
an improving ray or a primal--dual pair, take $O((m+n+2)^7)$ charged
operations in total. On rational input every intermediate value has
polynomial height, also in the unreduced numerator--denominator
representation.
\end{lemma}

\begin{proof}
Put $K=3(m+n+2)$. Every matrix below has at most $K$ rows and columns.
Clear the denominators of rational input by multiplying each row by the
product of the denominators of its entries; then all computations below
are ring operations on integers, so every intermediate value is an
integer polynomial of degree polynomial in $K$ in polynomially many input entries,
and its height is polynomial in either representation. We use four
primitives.
\begin{enumerate}[label=(\roman*)]
\item \emph{Determinants.} A matrix product of order at most $K$ costs
$\softO(K^3)$ operations on sequential tapes, as in the proof of
Lemma~\ref{ls:leading}. The characteristic polynomial of a matrix of order
at most $K$ follows from the traces of its first $K$ powers by the Newton
identities, with the $j$th coefficient multiplied by $j!$, which keeps all
values integral. Its constant term is the determinant, so a determinant
costs $\softO(K^4)$.
\item \emph{Independent columns.} A maximal independent set of columns of
a matrix $G$ is found greedily: a column is added when the Gram
determinant of the chosen columns together with it is nonzero. This is
at most $K$ Gram matrices and determinants, $\softO(K^5)$ in total. The
same procedure on the rows of the selected columns gives a nonsingular
square submatrix $G[I,J]$ of order $\operatorname{rank}G$.
\item \emph{Kernels.} With $G[I,J]$ as in (ii), the rows outside $I$ are
combinations of the rows in $I$. For each column $f\notin J$, the vector
$x^{(f)}$ with $x^{(f)}_f=\det G[I,J]$, with $x^{(f)}_j$ for $j\in J$ equal
to minus the determinant of $G[I,J]$ after replacing its column $j$ by
$G[I,f]$, and with zeros elsewhere, lies in $\ker G$ by Cramer's rule.
These vectors form a basis of $\ker G$. They take at most $K^2$
determinants, $\softO(K^6)$ in total.
\item \emph{Solutions.} A solution of a consistent system $Gx=h$ is
obtained in the same way from the system restricted to the rows $I$, as
an integer vector divided by $\det G[I,J]$, in $\softO(K^5)$.
\end{enumerate}
The third system is reduced by (iv) and (iii) applied to
$A^\top y=c$, $b^\top y-c^\top x=0$, which parametrizes its solutions as
a particular solution plus a combination of a kernel basis, and by one
matrix product that substitutes this parametrization into the
inequalities. For each of the three systems, now of the form $Hx\le h$
with $p$ inequalities, $C$ is the column space of
$\bigl(\begin{smallmatrix}-H&h\\0&1\end{smallmatrix}\bigr)$, so (ii) gives
a row basis of $C$ and (iii), applied to the transpose, a row basis of
$C^\perp$. Given the support $\Sigma$ of the vertex of Lemma~\ref{ls:skew},
the vectors of $C$ vanishing outside $\Sigma$ form a line, which (iii)
computes as the kernel of the transposed basis restricted to the rows
outside $\Sigma$; the case of $C^\perp$ is the same. Its generator, with
the sign that makes it nonnegative, is the circuit. For a circuit
$(\alpha h-Hx,\alpha)$ with $\alpha>0$, (iv) recovers $x$ and one division
by $\alpha$ the feasible point; a circuit of $C^\perp$ is a Farkas vector
as it stands. Undoing the parametrization costs one more product.
These are a constant number of uses of (i)--(iv), which cost
$\softO(K^6)\subseteq O((m+n+2)^7)$.
\end{proof}

\subsection{Leading data of symbolic minors}
\label{ls:minors-sub}

Take row bases $B$ of $C$ and $B'$ of $C^\perp$. Then
\[
 \begin{pmatrix} B & BK_t^\top\\ 0& B'\end{pmatrix},\qquad
 K_t:=\mathbf g(t)\mathbf e_i^\top-\mathbf e_i\mathbf g(t)^\top,
\]
is a row basis of $\mathcal D_t$, and interchanging its column blocks
gives a row basis of $\mathcal D_t^\perp$. The \emph{paired basis} is
the block-diagonal $N\times2N$ matrix $B_W(t)$ with the first basis on
the positive slots and the second on the negative slots. Every minor
of $B_W(t)$ is a polynomial in $t$. A \emph{request} asks for one
minor $M_u(t)$, indexed by its rows and columns. Its \emph{leading
data} is zero if $M_u\equiv0$, and otherwise the pair $(k_u,\zeta_u)$
with $\zeta_u\ne0$ and
\[
 M_u(t)=\zeta_u t^{k_u}(1+o(1)),\qquad
 \log_2|M_u(t)|=k_u\log_2t+\log_2|\zeta_u|+o(1)\qquad(t\downarrow0).
\]
The eventual sign of $M_u$ is the sign of $\zeta_u$. Since only
finitely many minors exist, all eventual statements hold
simultaneously for all $t$ below some positive threshold.

\begin{lemma}[Leading data]\label{ls:leading}
The leading data of a requested minor can be computed in
$\softO(N^4)$ charged sequential operations. The order satisfies
$0\le k_u\le4n_0\le2N$. The coefficient $\zeta_u$ is an integer
polynomial in the at most $N^2$ entries of $B$ and $B'$, of total
degree at most $N$ and coefficient one-norm at most $N!(2n_0+2)^N$.
On rational input all intermediate values have polynomial height.
\end{lemma}

\begin{proof}
The polynomial part of the paired basis consists of the two copies of
$BK_t^\top=(B\mathbf e_i)\mathbf g(t)^\top-(B\mathbf g(t))\mathbf
e_i^\top$, which are rank-one terms with one constant and one
polynomial factor of degree at most $n_0$. A square submatrix of size
$p\le N$ therefore has the form $A+U(t)V(t)^\top$ with $A$ constant
and $U,V$ of width $r\le4$. The determinant of
$A+\sum_{l\le4}u_lv_l^\top$ is affine in each outer product
$u_lv_l^\top$, and each outer product has polynomial entries of degree
at most $n_0$ without constant term in $t$ in its polynomial factor.
Hence $M_u$ has degree at most $4n_0$, which bounds the order.

Compute the characteristic polynomials of $A^\top A$ and $AA^\top$ by
the traces of the first $p$ powers and the Newton identities, keeping
the $j$th coefficient multiplied by $j!$ so that all data stay
integral after clearing the denominators of the basis. A matrix product
of order $N$ is computed on sequential tapes in $\softO(N^3)$
operations: for each row of the first factor, copy the row to a
separate tape and rewind it once for each column of the transposed
second factor, which is read sequentially; the tapes are simulated by
Lemma~\ref{aq:tapes}. No instruction scans the whole workspace. The
$O(N)$ products therefore take $\softO(N^4)$. Let $b$ be the multiplicity of the
root zero, which is the nullity of $A$. If $b>r$ the rank of
$A+UV^\top$ is below $p$ and $M_u\equiv0$. Otherwise write the
characteristic polynomial of $A^\top A$ as $z^bq(z)$ with $q(0)\ne0$.
By the spectral theorem $q(A^\top A)=q(0)\Pi_R$, where $\Pi_R$ is the
orthogonal projector onto $\ker A$, since $q$ vanishes at the nonzero
eigenvalues. Select greedily $b$ coordinate vectors whose images under
$\Pi_R$ are independent, testing independence by Gram determinants of
order at most four, and let $F$ be the matrix of these coordinate
vectors; choose $E$ in the same way for the left kernel. Then
$A':=A+EF^\top$ is nonsingular. Indeed, if $A'v=0$, projecting onto
$\ker A^\top$ annihilates $Av$, so $\Pi_LE\,(F^\top v)=0$ and hence
$F^\top v=0$, because the projected columns of $E$ are independent.
Then $Av=0$, so $v\in\ker A$, and $F^\top v=0$ says that $v$ is
orthogonal to the basis $\Pi_RF$ of $\ker A$; hence $v=0$.

With $\widehat U=[U,-E]$ and $\widehat V=[V,F]$ we have
$A+UV^\top=A'+\widehat U\widehat V^\top$, and the matrix determinant
identity gives
\[
 M_u(t)=\det A'\cdot\det\bigl(I+\widehat V(t)^\top
 A'^{-1}\widehat U(t)\bigr).
\]
Compute $\det A'$ and $A'^{-1}$ from the characteristic polynomial of
$A'$ by the Cayley--Hamilton theorem, again in $\softO(N^4)$. The inner
matrix has order at most eight and polynomial entries of degree
$O(N)$; it needs $O(N^2)$ scalar products of the inverse with the
columns of $\widehat U$ and $O(N)$ products of two polynomials of
degree $O(N)$ per entry, which is $O(N^3)$ in total. Its determinant is
expanded directly. A scan returns the first nonzero coefficient or
certifies $M_u\equiv0$.

For the coefficient bounds, every entry of $B_W(t)$ is a polynomial in
$t$ and the basis entries with coefficient one-norm at most $2n_0+2$
and degree one in the basis entries. Expanding a determinant of order
$p\le N$ gives at most $p!$ products of $p$ entries; the coefficient of
$t^{k_u}$ therefore has degree at most $N$ and one-norm at most
$N!(2n_0+2)^N$. Heights stay polynomial because all products have
bounded depth over common denominators, and the factorial scales and
one determinant denominator are polynomial in length.
\end{proof}

\paragraph{Dissociation.}
By Lemma~\ref{ls:leading}, every leading coefficient $\zeta_u$ is the value,
at the vector of the at most $N^2$ entries of $B$ and $B'$, of an integer
polynomial of degree at most $N\le(N+1)^4$ whose coefficient one-norm $H$
satisfies $\log_2H\le\log_2(N!(2n_0+2)^N)\le2N\log_2(N+2)\le(N+1)^6$.
Lemma~\ref{lp:dissociation}, applied with denominators $Q_u=1$, therefore
shows that every list of proxies for values $\log_2|\zeta_u|$, each within
$1/(8D_*)$ of its value, on which distinct subset sums differ by more than
two, has fewer than $D_*$ members. Only the real coefficients $\zeta_u$ are
compressed; the
orders $k_u$ are small integers.

\paragraph{Proxies.}
Let $E=40\lceil\log_2(4N+4)\rceil$ and $e=2^{-E}$ be the calibration
parameters of Section~\ref{lp:calibration}, and let $H_*$ be the least
power of two with $H_*\ge2^{10}D_*/e$; thus $\log H_*=O(\log(N+2))$.
Fix the public cutoff $T_{\rm cut}=2^{C_{\rm cut}D_*^2\lceil\log_2(2D_*)
\rceil}$ for a sufficiently large absolute constant $C_{\rm cut}$. For a
nonzero leading coefficient $\zeta_u$, its \emph{proxy} $v_u$ is
$\log_2|\zeta_u|$ itself if $|\log_2|\zeta_u||\ge T_{\rm cut}$ (a
\emph{large} proxy), and otherwise the multiple of $1/H_*$ obtained by
the fixed rule of OpenAI~\cite[Section~5]{openai2026}, which lies
within $1/H_*$ of $\log_2|\zeta_u|$. A small proxy is formed by
comparing $|\zeta_u|$ or its reciprocal with successive squares of two
up to the cutoff, extracting the integer part of the logarithm along
the same ladder in descending order, and evaluating $\log H_*+6$ terms
of the series $\ln z=\sum_{j\ge1}(1-1/z)^j/j$ on the normalized mantissa
$z\in[1,2)$, whose terms decrease geometrically since $0\le1-1/z<1/2$. This takes $\softO(\log T_{\rm cut})=\softO(D_*^2)$
operations. A \emph{sign test} decides the sign of
$c_0+\sum_jc_jv_j$ for rational coefficients with
$H_*\sum_j|c_j|+H_*|c_0|<T_{\rm cut}$. If all proxies involved are
small, it is integer arithmetic on the numerators $H_*v_j$. Otherwise
it compares $\prod_{\text{large}}|\zeta_j|^{H_*c_j}$ with
$2^{-H_*(c_0+\sum_{\text{small}}c_jv_j)}$, using powers with exponents
below $T_{\rm cut}$. Heights stay polynomial: if a large proxy occurs on rational
input, then $T_{\rm cut}$ is at most the logarithm of the height of a
leading coefficient, which is polynomial in the input length by
Lemma~\ref{ls:leading}, so every exponent and every height stays
polynomial. All linear tests below on proxies have coefficients of
$O(D_*^2\log(2D_*))$ bits, and $C_{\rm cut}$ is chosen so that they are
admissible sign tests.

\subsection{Decoding a requested logarithm}
\label{ls:decoder-sub}

A \emph{learned list} is a list $v_J=(v_1,\ldots,v_s)$ of proxies of
leading coefficients, with $s+1\le D_*$. Write $D:=D_*$ in this
subsection only. Given a further proxy $v_u$, the decoder looks for a
short integer vector $c$ with $v_u$ close to $c^\top v_J$.

\begin{lemma}[Decoder]\label{ls:decoder}
After a preparation depending only on $v_J$, a request with proxy
$v_u$ either rejects or returns $c\in\Z^s$ with
\[
 \|c\|_1\le2^{60D},\qquad|v_u-c^\top v_J|\le2^{200D^2}.
\]
It does not reject if some $c^*\in\{-1,0,1\}^s$ satisfies
$|v_u-c^{*\top}v_J|\le3$. A request costs $\softO(D^2)$ charged
operations, excluding the formation of $v_u$. The preparation consists
of $O(D)$ phases with $O(D^2)$ lattice reductions in total, each of
rank at most $D$ on integer vectors of $O(D^2)$ bits, $O(D^4)$ sign
tests, and the tables of $O(D)$ visits described in the proof.
Repeated requests with the same proxy give the same answer.
\end{lemma}

\begin{proof}
We use the LLL algorithm with parameter $3/4$~\cite{lll1982}. Its
output $b_1,\ldots,b_r$ with Gram--Schmidt vectors $b_l^*$ satisfies
$|\mu_{lk}|\le1/2$ and $\|b_{l+1}^*\|^2\ge\|b_l^*\|^2/2$, hence
$\|b_k\|^2\le2^{l-1}\|b_l^*\|^2$ for $k\le l$. Two consequences are
used repeatedly. If a lattice contains $r$ independent vectors of
length at most $A$, every $\|b_l^*\|$ is at most $2^{r/2}A$, because
some of these vectors has its last nonzero coefficient at an index
$\ge l$, and projection onto that direction proves the bound. And if
$\|b_1^*\|\ge1$, the left inverse of the basis matrix has norm at most
$2^{2r}$, by inverting the unit triangular matrix of the $\mu_{lk}$.

\emph{Phases.} Maintain an integral basis $U=(U_1,\ldots,U_r)$ of a
sublattice $L\subseteq\Z^s$ with column norms at most $2^{6D}$,
initially the identity. Put $x=\max_l|v_J^\top U_l|$, with $x=0$ if
$r=0$, determined by sign tests. If $x\le2^{100D^2}$, stop. Otherwise
start a phase: find dyadics $p_l$ within $2^{-1000D^2}$ of
$v_J^\top U_l/x$ by bisection, and let $\tilde f$ be the linear
function on $\operatorname{span}L$ with $\tilde f(U_l)=p_l$. For
$\lambda=2^j$, $j=0,1,\ldots$, reduce the graph columns
$(U_l,\lambda p_l)\in\R^{s+1}$, after clearing the common denominator.
Let $J$ be the first $j$ at which some Gram--Schmidt length exceeds
$2^{10D}$. In the reduced basis at $J$, keep the prefix through the
last Gram--Schmidt length at most $2^{4D}$ (possibly empty), and let
the horizontal parts of the kept columns be the next $U$. Let $k$ be
the number of removed columns.

We verify the claims about phases. The graph map is injective on
$\operatorname{span}L$, so a unimodular change of graph columns is a
unimodular change of the horizontal basis, and the kept columns span a
sublattice. At $j=0$ the columns have length at most $2^{6D}+2$, so no
Gram--Schmidt length exceeds $2^{7D}$ and $J\ge1$. Write
$f(\cdot)=v_J^\top(\cdot)/x$ on $\operatorname{span}L$. Since the
product of the singular values of $U$ is $\det L\ge1$ and each is at
most $2^{7D}$, the least one is at least $2^{-7D^2}$, so
$|\tilde f(u)-f(u)|\le2^{-900D^2}\|u\|$ for $u\in\operatorname{span}L$.
Some column has $|p_l|\ge1/2$, so $\|\tilde f\|\ge2^{-6D-1}$ and the
covolume of the graph lattice is
$\det L\sqrt{1+\lambda^2\|\tilde f\|^2}\ge\lambda2^{-6D-1}$. If all
Gram--Schmidt lengths were at most $2^{10D}$ the covolume would be at
most $2^{10D^2}$; hence $J\le50D^2$. At $J$ the previous reduced basis,
whose columns are shorter than $2^{11D}$, stretched by two in the last
coordinate, gives independent vectors of length at most $2^{12D}$, so
all reduced columns at every scale of the phase have norm at most
$2^{14D}$. Since Gram--Schmidt lengths decrease by at most $\sqrt2$ per
index, the last one at $J$ exceeds $2^{9D}$, so $k\ge1$ and there are at
most $D$ phases. Each kept Gram--Schmidt length is at most $2^{5D}$, so
the kept columns, and the next $U$, have norms at most $2^{6D}$.

\emph{Total scale.} Let $\Phi(U)=\det L\cdot\max\{1,\|f\|\}$, where
$\|f\|$ is the norm of $f$ on $\operatorname{span}L$, and $\Phi=1$ at
rank zero. By the singular value bound,
$1\le\Phi(U)\le2^{O(D^2)}$. At the scale $J$ the graph covolume is at
least $\det L\cdot\lambda\|\tilde f\|\ge2^{-6D-2}\lambda\Phi(U)$. It is
also the product of the covolume of the kept prefix and the removed
Gram--Schmidt lengths, each at most $2^{14D}$. The kept prefix is the
graph of $\tilde f$ over the next lattice $L'$. Its columns have last
entries at most $2^{6D}$, so $\lambda x'/x\le2^{7D}$, where $x'$ is
the next maximum; hence
$\lambda\|\tilde f|_{L'}\|\le2^{7D}\|f'\|+1$, where $f'=v_J^\top(\cdot)/x'$
on $\operatorname{span}L'$ (and $\lambda\|\tilde f|_{L'}\|\le1$ if
$x'=0$). The prefix covolume is therefore at most
$2^{7D+2}\Phi(U')$. Taking logarithms,
\[
 J\le14Dk+13D+4+\log\Phi(U')-\log\Phi(U),
\]
and summing over the at most $D$ phases gives $\sum J=O(D^2)$.

\emph{Visits and corrections.} Within a phase, visit the positive
multiples of $D$ below $J$ and then $J$; there are $O(D)$ visits in
total. At a visit with scale $\lambda=2^j$ write the reduced basis as
$[A\ S]$, where $S$ is the removed suffix if $j=J$ and is empty
otherwise, and let $A^+=(A^\top A)^{-1}A^\top$. Maintain $c_0\in\Z^s$,
initially zero. Under the promise of the lemma, with $c^*$ as there,
$v:=c^*-c_0$ lies in the current lattice; we show below that
$\|v\|\le2^{20D}$ after each visit. Choose $r\in\Z$ with
$|r-\lambda(v_u-v_J^\top c_0)/x|\le1$ and the target $t=(-c_0,r)$. Let
$G(v)=(v,\lambda\tilde f(v))$. Since $|v_u-v_J^\top c^*|\le3$,
$x>2^{100D^2}$, $\lambda\le2^{51D^2}$ and $\|v\|\le2^{32D}$ on entry
(see below), we get $|\lambda\tilde f(v)-r|\le2$ and
$\|G(v)-t\|\le\sqrt D+2$. Descending nearest-plane rounding on the last
$k$ columns only~\cite{babai1986} returns the exact suffix
coefficients $a$ of $G(v)$: once the later coefficients agree, the
error along the normalized Gram--Schmidt direction is at most
$(\sqrt D+2)2^{-4D}<1/2$. Then compute an integer vector $b$ with
\[
 \|b-A^+(re-Sa)\|_\infty\le2^{2D},
\]
where $e$ is the last unit vector, by the chunk rule below, and add the
horizontal part of $Sa+Ab$ to $c_0$. The new difference $v'$ lies in
the lattice of $A$. Since $G(v)-Sa$ lies in the span of $A$, with
$\Pi=AA^+$,
\[
 G(v')=G(v)-Sa-Ab=\Pi(G(v)-re)+A\bigl(A^+(re-Sa)-b\bigr),
\]
so $\|v'\|\le\|G(v')\|\le\|v\|+2+2^{18D}$. Over $O(D)$ visits this
keeps $\|v\|\le2^{20D}$ and the prefix coefficients $A^+G(v')$ below
$2^{24D}$. Entering the next visit of a phase stretches the last
coordinate by $2^D$, and entering a new phase expresses $v$ by its
prefix coefficients in the new $U$, with $|p_l|\le2$; in both cases
the incoming norm is at most $2^{32D}$, as used above. Consequently
$|r|$ and all $|a_l|$ are at most $2^{40D}$.

\emph{Chunk rule.} Write each of $r,a_1,\ldots,a_k$ in signed radix
$2^D$ with $42$ places. For the vectors $z\in\{e,-S_1,\ldots,-S_k\}$
and places $l\le41$ precompute $b_{zl}=\lfloor2^{Dl}A^+z\rfloor$
componentwise, and let $b$ be the sum of these vectors times the
corresponding digits. The error is at most $42(k+1)2^D\le2^{2D}$ per
entry. Only horizontal corrections are needed online, namely the
horizontal parts of $Ab_{el}$ and of $Ab_{-S_m,l}+2^{Dl}S_m$; they
have $O(D)$-bit entries.

\emph{Output and rejection.} At the end, $c:=c_0$. The last prefix
coefficients and the stopping bound give
$|v_u-v_J^\top c|\le3+\sqrt D\,2^{24D}2^{100D^2}\le2^{200D^2}$ and
$\|c\|_1\le D+\sqrt D\,2^{20D}\le2^{60D}$. The algorithm rejects if
an extracted $r$ or $a_l$ exceeds $2^{40D}$, or if a final explicit
test of the two output bounds fails. Under the promise neither
happens; without it the answer, if any, still satisfies both bounds.
All choices are deterministic.

\emph{Implementation.} If all proxies are small, keep the integer
$\Sigma=H_*(v_u-v_J^\top c_0)$ in a register. The products of $H_*v_J$
with the prepared correction vectors are precomputed, so each
correction digit updates $c_0$ by one scan of $O(D)$ entries and
$\Sigma$ by one operation, and $r$ is an $O(D)$-bit quotient of
$2^j\Sigma$ by $H_*x$, extracted in $O(D)$ operations by descending
binary multiples. A suffix step is a dot product with a prepared
Gram--Schmidt functional and one $O(D)$-bit rounding. The visit tables
are streamed in visit order. The work is
$O(D\sum(1+k)+\sum J)=O(D^2)$, including rewinding. If a large proxy
occurs, the same comparisons are made multiplicatively: maintain
$Z=2^{H_*(v_u-v_J^\top c_0)}$ and $Z^{2^j}$ as monomials in original
leading coefficients and powers of two, advance $Z^{2^j}$ by squaring
for the increments of $j$ only ($\sum J=O(D^2)$ squarings), extract
$r$ by comparing with prepared powers of $2^{H_*x}$, and multiply by
prepared powers $2^{-H_*v_J^\top w}$ and $2^{-2^jH_*v_J^\top w}$ of the
correction vectors $w$, raised to the digits, in $O(D)$ operations per
digit. All exponents are bounded by a fixed power of $T_{\rm cut}$, so
the height guard applies; the scaled monomial is never reused at
another visit. The work is again $\softO(D^2)$.

\emph{Preparation.} It consists of the phases, the bisections
($O(D)$ coordinates with $O(D^2)$ bits in each of $O(D)$ phases), the
$\sum J=O(D^2)$ reductions of graph bases with $O(D^2)$-bit entries
after clearing $2^{1000D^2}$, and, at each of the $O(D)$ visits, the
Gram--Schmidt functionals, $A^+$ and the chunk tables. These come
from $O(D^2)$ Gram cofactors of order at most $D$ with $O(D^3)$-bit
entries and $O((k+1)D)$ roundings of $O(D)$-bit quotients; for large
proxies they also include the prepared monomials, $O(D)$ per visit.
\end{proof}

\subsection{Stages and compressed logarithms}
\label{ls:stages-sub}

Fix one signature search. Its learned list starts empty. A request
for a minor computes its leading data; a zero minor is answered
exactly. For a nonzero minor it forms the proxy $v_u$ and runs the
decoder. On acceptance with vector $c_u$, it rounds the residual to
$\bar e_u\in H_*^{-1}\Z$ with $|\bar e_u-(v_u-c_u^\top v_J)|\le1/H_*$
and $|\bar e_u|\le2^{200D_*^2}+1$. On rejection it appends $v_u$ to
the learned list. The appended list is again dissociated: two distinct
subsets that differ in the new element give a difference
$v_u-c^\top v_J$ with $c\in\{-1,0,1\}^s$, which exceeds $2$ in absolute
value since the decoder would otherwise have accepted. So there are
fewer than $D_*$ rejections in a signature search. A \emph{stage} is a
maximal period with an unchanged learned list. Put
\[
 \mathfrak b:=D_*^2\lceil\log_2(2D_*)\rceil^3,\qquad
 V_*:=2^{10\mathfrak b},\qquad R:=V_*^2=2^{20\mathfrak b},
\]
so that $\log R=\softO(N^4)$. Integral affine forms
$\ell(x)=c_0+\sum_{l\le s}c_lx_l$ in the comparison box
\[
 |c_0|\le2^{300D_*^2},\qquad |c_l|\le2^{120D_*}
\]
are compared at the learned proxies and at a short replacement $\phi$.
An old form is extended by zeros when the list grows.

Table~\ref{ls:scales} collects the scales of this section. Only their
orders in $D_*$ matter for the cost; the numerical factors in the
exponents are chosen so that each scale dominates the ones it must
absorb by a wide margin, and they are not optimized.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{ll}
\toprule
scale & role\\
\midrule
$H_*\ge2^{10}D_*/e$ & common denominator of the proxies\\
$T_{\rm cut}=2^{C_{\rm cut}D_*^2\lceil\log_2(2D_*)\rceil}$ & small/large cutoff for proxies; bound in sign tests\\
$2^{6D_*}$, $2^{100D_*^2}$, $2^{-1000D_*^2}$ & basis norms, stopping value and power precision of the decoder\\
$2^{120D_*}$, $2^{300D_*^2}$ & coefficient bounds of the comparison box\\
$2^{200D_*}$, $2^{400D_*^2}$ & coefficient bounds of the enlarged box (Lemma~\ref{ls:center})\\
$\mathfrak b=D_*^2\lceil\log_2(2D_*)\rceil^3$ & bit length of the replacement $\phi$\\
$V_*=2^{10\mathfrak b}$ & middle scale of the encoded values\\
$R=V_*^2$ & demand bound of the labels\\
\bottomrule
\end{tabular}
\caption{Scales used in the signature search.}
\label{ls:scales}
\end{table}

\begin{lemma}[Compressed logarithms]\label{ls:center}
At every stage one can compute a rational vector $\phi$ with
$\|\phi\|_\infty\le2^{4\mathfrak b}$ and a common denominator of
$O(\mathfrak b)$ bits such that every form of the comparison box has
the same sign, including zero, at $v_J$ and at $\phi$. Moreover there
is $m_{\rm ineq}=\softO(D_*^4)$ such that for the vector $\phi'$ of any later
stage and every form $\ell$ of the old comparison box,
\[
 |\ell(\phi')|\le(4m_{\rm ineq}+1)\,|\ell(\phi)|.
\]
\end{lemma}

\begin{proof}
Write $D=D_*$. \emph{An auxiliary vector.} Apply
Theorem~\ref{lp:anisotropic-theorem} to $(v_J,1)$ with the bounds
$2^{200D}$ on the first $s$ coordinates and $2^{400D^2}$ on the last
(the \emph{enlarged box}). By the theorem, its oracle queries are linear
forms with integer coefficients of $O(D^2)$ bits, so they are admissible sign
tests. The product of the bounds has logarithm
$O(D^2)$, so the integral weights have $O(D^2)$ bits; the last one is
positive, and dividing by it gives a rational $v$ whose numerators and
common denominator have at most $\mathfrak b$ bits. Every form of the
enlarged box has the same sign at $v$ and at $v_J$. The rest of the
construction uses only $v$ and bounded rational data.

\emph{A short list of tests.} Write $a=(c_1,\ldots,c_s,c_0)$ for the
coefficients of $\ell=\ell_a$ and $T$ for the diagonal matrix of the
comparison-box bounds. At each scale $u=2^k$, $|k|\le3\mathfrak b$,
LLL-reduce the lattice $\{(T^{-1}a,\ell_a(v)/u):a\in\Z^{s+1}\}$ and
take the prefix through the last Gram--Schmidt length at most $2D$. By
projecting at the last nonzero coefficient, every lattice vector of
length at most $2D$ is in the integral span of the prefix, and the
prefix columns have length at most $2^{2D}$. Multiply each prefix
column $B_l$ by the power of two $m_l\ge1$ with
$1\le m_l\|B_l\|\le2^{2D+1}$ ($m_l=1$ if $\|B_l\|\ge1$), and let $a_l$
be the integral coefficient vector of $m_lB_l$. A lattice vector of
length at most $2D$ has real coefficients at most $2^{5D}$ in the
columns $m_lB_l$: in the original columns its $l$th coefficient is at
most $2D\cdot D2^D\max_{k\ge l}\|B^*_k\|^{-1}$, and
$\|B_l\|\le\sqrt D\,2^{D/2}\|B_k^*\|$ for $k\ge l$. If all
$\ell_{a_l}(v)$ vanish, impose the equalities $\ell_{a_l}(x)=0$.
Otherwise let $p=\pm\ell_{a_{l_0}}$ have the largest absolute value at
$v$, signed so that $p(v)>0$; impose $p(x)>0$ and place every ratio
$\ell_{a_l}(x)/p(x)$ between the two consecutive multiples of
$2^{-12D}$ that bracket its value at $v$, closed at a grid value. The
cleared tests lie in the enlarged box, so their signs at $v$ are their
signs at $v_J$. There are $\softO(D^3)$ tests per stage.

They force the signs of the comparison box. Let $\ell$ be in the box
with $\ell(v)\ne0$. Then $2^{-\mathfrak b}\le|\ell(v)|\le2^{3\mathfrak
b}$, so some scale has $u/2\le|\ell(v)|\le u$. The vector
$(T^{-1}a,\ell(v)/u)$ has length at most $2D$, so
$\ell=\sum_l\beta_l\ell_{a_l}$ with $|\beta_l|\le2^{5D}$, and
$p(v)\le2^{2D+1}u$. Under the tests $\ell(x)/p(x)$ differs from
$\ell(v)/p(v)$ by at most $D2^{5D}2^{-12D}$, which is less than
$|\ell(v)|/p(v)\ge2^{-2D-2}$. For $\ell(v)=0$ use $u=2^{-3\mathfrak b}$:
the prefix values satisfy $|\ell_{a_l}(v)|\le2^{-3\mathfrak b+2D+1}$,
below the reciprocal of the denominator of $v$, so they vanish, the
equalities were imposed, and $\ell$ vanishes wherever the tests hold.

\emph{The polytope.} Take the union of the test lists of all stages
so far, extended by zeros. Orient every strict test so that it is
positive at $v$, require it to be at least $2^{-4\mathfrak b}$, keep the
equalities exact, and add $|x_l|\le2^{4\mathfrak b}$. Call the
resulting polytope $K$; it has $m_{\rm ineq}=\softO(D^4)$ inequalities. The
vector $v$ satisfies all equalities and has slack at least
$2^{-\mathfrak b-1}$ in every inequality, since old tests lie in the
enlarged box and have nonzero values with denominators at most
$2^{\mathfrak b}$ at $v$. The projection of a later polytope to the
old coordinates lies in $K$, because the later one contains all these
tests. By the previous paragraph, every form of the comparison box has
constant sign, equal to its sign at $v_J$, on $K$.

\emph{A central point.} For each inequality of $K$ find a point of
$K$ whose slack in it is at least a quarter of its maximum over $K$,
and let $\phi$ be the average of these $m_{\rm ineq}$ points. For $y\in K$ each
slack at $y$ is at most four times its value at its point, hence at
most $4m_{\rm ineq}$ times its value at $\phi$. Therefore
$\phi+(\phi-y)/(4m_{\rm ineq})\in K$, and every affine form that is nonnegative
on $K$ is at most $(4m_{\rm ineq}+1)$ times its value at $\phi$ anywhere on $K$.
Applied to the signed forms of the old comparison box and to a later
$\phi'$, whose old coordinates lie in $K$, this is the distortion bound.

\emph{Finding the points.} Eliminate a maximal independent set of
equalities by incremental fraction-free row reduction and substitute.
The substitution has a common determinant denominator, and the reduced
inequalities in the free coordinates have coefficients of at most
$8\mathfrak b$ bits. The ball of radius $2^{-20\mathfrak b}$ around the
free part of $v$ lies in $K$ with all slacks at least $2^{-\mathfrak
b-2}$. For one slack $\sigma$ with maximum $M\in[2^{-\mathfrak
b-1},2^{12\mathfrak b}]$, search over integers $k\in[-4\mathfrak
b,12\mathfrak b]$ for the largest $k$ at which the test below
succeeds, by binary search. The test asks for a point with
$\sigma\ge2^k+2^{-30\mathfrak b}$ and all other slacks at least
$2^{-30\mathfrak b}$. If $2^k\le M/2$, the combinations with weight
$3/4$ on a maximizer and $1/4$ on the ball around $v$ show that the
test region contains a ball of radius $2^{-20\mathfrak b-3}$, inside a
ball of radius $2^{5\mathfrak b}$. The central-cut ellipsoid method
with rounded arithmetic~\cite{gls1981} then finds a point in
$O(D^2\mathfrak b)$ iterations; each iteration evaluates the $m_{\rm ineq}$
inequalities and updates an ellipsoid with $O(D^2)$ operations rounded
to $O(D^2\mathfrak b)$ bits. If the method finds no point within its
iteration bound, the test fails, which is correct whenever $2^k>M/2$ is
possible. Round the point to the mesh $2^{-50\mathfrak b}$ in the free
coordinates, which the extra $2^{-30\mathfrak b}$ covers, and apply the
substitution. The point of the largest successful $k$ has
$\sigma\ge2^k>M/4$. All points share one grid and one substitution, so
$\phi$ has a common denominator of $O(\mathfrak b)$ bits.
\end{proof}

\paragraph{Encoded logarithms.}
For an accepted nonzero minor $u$ keep the formal expression
\[
 \hat\ell_u(x,\tau):=c_u^\top x+\bar e_u-k_u\tau .
\]
The algorithm uses the \emph{encoded value} $\hat\ell_u(\phi,V_*)$
with the current $\phi$. The analysis uses the \emph{proof value}
$\hat\ell_u(v_J,-\log_2t)$ at one fixed small $t>0$. Since
$c_u^\top v_J+\bar e_u$ is within $1/H_*$ of $v_u$, which is within
$1/H_*$ of $\log_2|\zeta_u|$, the proof value is within $3/H_*$ of
$\log_2|M_u(t)|$ for all sufficiently small $t$. Old expressions keep
their meaning when the list grows, because their coefficients on new
proxies are zero. We fix $t$ once, after the computation, below the
thresholds of the finitely many minors, paths and cycles that occur.

\begin{lemma}[Sign rule]\label{ls:sign-rule}
Consider a sum of at most $10(N+1)^3$ expressions $\pm\hat\ell_u$ of
accepted minors and a constant in $H_*^{-1}\Z$ of absolute value at most
$(N+1)^6$. In every stage containing all its proxies, its sign at the
encoded evaluation $(\phi,V_*)$ equals its sign at the proof
evaluation $(v_J,-\log_2t)$, including zero.
\end{lemma}

\begin{proof}
Let $\kappa$ be the total coefficient of $\tau$, an integer. If
$\kappa\ne0$, then at the encoded evaluation $|\kappa V_*|\ge2^{10\mathfrak
b}$, while the remaining terms are at most
$10(N+1)^3(D_*2^{60D_*}2^{4\mathfrak b}+2^{200D_*^2}+1)+(N+1)^6<2^{5\mathfrak
b}$; at the proof evaluation the term $-\kappa\tau=\kappa\log_2t$
dominates the fixed remainder for small $t$. Both signs are that of
$-\kappa$. If $\kappa=0$, multiply by $H_*$: the result is an integral
affine form in $x$ with coefficients at most
$10(N+1)^3H_*2^{60D_*}\le2^{120D_*}$ and constant at most
$H_*(10(N+1)^3(2^{200D_*^2}+1)+(N+1)^6)\le2^{300D_*^2}$, so
Lemma~\ref{ls:center} applies.
\end{proof}

\subsection{Labels}
\label{ls:labels-sub}

The labels use the calibration of Lemma~\ref{lp:calibration-lemma} for
the paired basis $B_W(t)$ at the fixed $t$, whose row space is the paired
space $\mathcal D_t\times\mathcal D_t^\perp$, with encoded values in place
of logarithms. Every cofactor list of that calibration fixes prefix rows
and all but one column, so after discarding zero entries all its slots
have the same sign: in the block-diagonal paired basis the variable
column must complete the column count of one particular block. A request
for a cofactor list is answered as follows. Each entry is a requested
minor, whose zero pattern and sign at the fixed $t$ are given by its
leading data. For a query at a grid price $Y$ the data value of a nonzero
entry $s$ is $\rho_s:=\hat\ell_s(\phi,V_*)-Y_s$, where $Y_s=\sigma Y_i$ for
$s=(i,\sigma)$. Maximizers, clipped differences $\omega_s$ and
compatibility of a vector $z\in\R^N$ are then as in
Section~\ref{lp:calibration}, with $\ell_s$ the true $\log_2$-magnitude of
the minor of entry $s$ at the fixed $t$.

\begin{lemma}[Calibration for every compatible scaling]
\label{ls:calibration}
For each query the calibration computes a dyadic $N\times2N$ matrix
$B$ with an ordered set $\mathcal T$ of $N$ columns on which it is the
identity, using $O(N^2\log(N+2))$ minor requests, $\softO(N)$ pivot
solves of order at most $N$, and $\softO(N^3)$ further operations. For
every $z$ compatible with the requested lists there is a row basis $M$
of the reciprocally scaled paired space $(\mathcal D_t\times\mathcal
D_t^\perp)D_z$ with
\[
 M[:,\mathcal T]=I,\qquad\|M\|_{\max}\le2,\qquad
 \|B-M\|_{\max}\le2^{-P},
\]
where $P=2\lceil\log_2N\rceil+10$ as in Section~\ref{lp:calibration}.
\end{lemma}

\begin{proof}
The answers described above are answers to requests in the sense of
Section~\ref{lp:calibration} for the matrix $B_W(t)$, because the zero
patterns and signs of the minors at the fixed $t$ are those of their
leading data. Lemma~\ref{lp:calibration-lemma} applies.
\end{proof}

The ratio estimates of the calibration are evaluated on clipped
differences rounded to $O(\log(N+2))$ fractional bits; each costs
$\softO(1)$ after the floor of $\omega_s/e$ is extracted from the encoded
values by Lemma~\ref{hs:arith}(a); their common denominator has
$O(\mathfrak b)$ bits.

\paragraph{Label tests.}
Let $\varepsilon_0=1/(1024N)$ and $\delta_{\rm lab}=1/(16384N)$. With
the matrix $B$ of Lemma~\ref{ls:calibration}, let $W_B$ be its row
space and $\Pi_B=B^\top(BB^\top)^{-1}B$ the orthogonal projector onto
$W_B$. For each coordinate $i$ consider the system
\[
 z\in W_B,\qquad -1\le z_{\mathcal T}\le1,\qquad
 -\varepsilon_0\le z_s\le2\ \text{ for all slots }s,\qquad
 z_{(i,+)}\ge1/4 .
\]
Start at $z=0$. While some inequality $\mathbf a^\top z\le\beta$ of
the system is violated, with $\mathbf a$ a signed unit vector, replace
$z$ by $z-\delta_{\rm lab}\Pi_B\mathbf a$; stop after
$2+\lceil8N/\delta_{\rm lab}^2\rceil$ tests. The label of coordinate
$i$ is $+1$ if a feasible point is found and $-1$ on timeout. A slot
$s$ of a nonnegative circuit is \emph{visible} under a scaling $D_z$ if
the scaled circuit has magnitude at $s$ at least one third of its
largest magnitude.

\begin{lemma}[Labels]\label{ls:labels}
Let $z$ be compatible with the requested lists of a query. Then the
label at every coordinate $i$ such that $(i,\sigma)$ is a visible slot
of a nonnegative circuit, under $D_z$, equals $\sigma$. A label vector
costs $\softO(N^6)$ charged operations, including all minor requests,
also when the query is interrupted by a rejection.
\end{lemma}

\begin{proof}
Let $M$ be as in Lemma~\ref{ls:calibration}. For $\xi\in[-1,1]^N$ the
vectors $\xi B$ and $\xi M$ differ by at most
$\delta_0:=N2^{-P}\le\varepsilon_0$ in every entry. Suppose
$(i,+)$ is a visible slot of a nonnegative circuit, normalize the
scaled circuit vector to maximum one, and write it as $\xi M$ with
$\xi=$ its restriction to $\mathcal T$, so $\|\xi\|_\infty\le1$. Then
$z^*:=\frac9{10}\xi B$ satisfies every inequality of the system with
slack at least $\varepsilon_0/10>\delta_{\rm lab}$: its entries are
at least $-\frac9{10}\varepsilon_0$, at most $\frac9{10}(1+\varepsilon_0)$,
it equals $\frac9{10}\xi$ on $\mathcal T$, and its entry at $(i,+)$ is
at least $\frac3{10}-\varepsilon_0$. For an iterate $z\in W_B$
violating $\mathbf a^\top z\le\beta$ we have
$(\Pi_B\mathbf a)^\top(z-z^*)=\mathbf a^\top(z-z^*)>\delta_{\rm lab}$
and $\|\Pi_B\mathbf a\|\le1$, so the squared distance to $z^*$ falls by
at least $\delta_{\rm lab}^2$. It starts at $\|z^*\|^2\le8N$, so a
feasible point is found before the timeout, and the label is $+1$.

Suppose instead that $(i,-)$ is a visible slot of a nonnegative
circuit, and let $z^-=\frac9{10}\xi'B$ be the corresponding point,
with entry at $(i,-)$ at least $\frac3{10}-\varepsilon_0$ and all
entries at least $-\varepsilon_0$. If the test at $i$ found a feasible
$z$, the midpoint $m=(z+z^-)/2$ would be $\xi''B$ with
$\|\xi''\|_\infty\le1$, entries in $[-\varepsilon_0,2]$, and both
$m_{(i,+)}$ and $m_{(i,-)}$ at least $1/10$. Every vector $y$ of the
scaled paired space satisfies $\sum_ky_{(k,+)}y_{(k,-)}=0$, since the
scaling is reciprocal and the two factors are orthogonal. For
$y=\xi''M$ each product changes by at most $5\delta_0$, so
$|\sum_km_{(k,+)}m_{(k,-)}|\le5N\delta_0\le5/1024$. But the pair at
$i$ contributes at least $1/100$ and every other pair at least
$-2\varepsilon_0$, so the sum is at least $1/100-1/512>5/1024$. Hence
the test times out and the label is $-1$.

\emph{Cost.} A query makes $O(N^2\log(N+2))$ requests. Each costs
$\softO(N^4)$ for the leading data (Lemma~\ref{ls:leading}),
$\softO(D_*^2)$ for the proxy, the decoder and the residual, and $O(D_*)$
for the encoded value. The $\softO(N)$ pivot solves cost $\softO(N^4)$
each by characteristic polynomials and the Cayley--Hamilton theorem,
on matrices with $O(\log N)$-bit dyadic entries. The projector costs
$\softO(N^4)$ in the same way. In a label test, finding a violated
inequality scans $z$, and an update reads one column of $\Pi_B$,
which costs $O(N^2)$ by a scan; with $O(N^3)$ tests per coordinate and
$N$ coordinates this is $O(N^6)$. The iterates have one common
denominator, the determinant of $BB^\top$ times that of
$\delta_{\rm lab}$, so heights stay polynomial. A rejected request
stops the query, whose cost so far is within the same bound.
\end{proof}

\subsection{Demand polytopes and the transport of comparisons}
\label{ls:polytopes-sub}

The algorithm never needs a hypothesis. The analysis needs, for every
stage, demands that make all labels of that stage consistent, and a
way to compare experts across stages. Fix a coordinate and a
nonnegative circuit support $S$ containing it on its true side; for
sufficiently small $t$ the nonnegative circuit supports of the paired
space are fixed, since ranks of column sets and the relative signs of
a minimal vector are given by eventual signs of minors. All slots of
$S$ have one sign $\sigma$, because a circuit of $\mathcal
D_t\times\mathcal D_t^\perp$ has minimal support and so lies in one
factor. Let $g_i$ be the $\log_2$-magnitude of the circuit at the slot
of $S$ at coordinate $i$, at the fixed $t$.

The system of the compatibility conditions, with the encoded values
$\hat\ell_s(\phi,V_*)$ and unknown $z$, consists of difference
constraints in $z$ whose constants are differences of two encoded
values plus multiples of $e$ of absolute value at most $E+1$: we write
it as the system \emph{(C)} of a query, with $\omega_s$ replaced by the
bracket endpoints $e\lfloor\omega_s/e\rfloor$ and $e\lceil\omega_s/e\rceil$,
or by $-E$ below the cutoff. At the encoded evaluation $z=Y$ is
feasible. A system of difference constraints is feasible exactly when
every simple cycle of its constraint graph has nonnegative length:
otherwise shortest distances from a new source joined to every vertex
by zero edges are a solution. A simple cycle has at most $N$ edges, so
its length is a sum of at most $2N$ expressions plus a constant of at
most $N(E+1)$. By Lemma~\ref{ls:sign-rule}, (C) is also feasible at the
proof evaluation, and every solution $z$ there is compatible: the proof
values are within $3/H_*\le e/2$ of the true logarithms.

\begin{lemma}[Witnesses for wrong labels]\label{ls:witness}
If the label of a query of a completed trial is wrong at a slot $i$ of
$S$, there are $j\in S$ and an expression $\Pi_{ij}(x,\tau)$, a signed
sum of at most $2N$ expressions $\hat\ell_u$ of that query's lists and a
multiple of $e$ of absolute value at most $N(E+1)$, such that
\[
 \Pi_{ij}(v_J,-\log_2t)>g_i-g_j+\tfrac32,\qquad
 \Pi_{ij}(\phi,V_*)\le Y_{(i,\sigma)}-Y_{(j,\sigma)},
\]
with the $\phi$ of the query's stage.
\end{lemma}

\begin{proof}
In the variables $y_k=\sigma z_k$ the system (C) is still a system of
difference constraints. If some solution $z$ at the proof evaluation
satisfied $y_i-y_j\le g_i-g_j+3/2$ for all $j\in S$, the scaled
magnitude at $i$ would be at least $2^{-3/2}>1/3$ times every other,
so $i$ would be visible and, by Lemma~\ref{ls:labels}, correctly
labeled. Hence (C) together with these constraints is infeasible at
the proof evaluation, and its constraint graph has a negative simple
cycle. The added constraints are all edges into the vertex $i$, so the
cycle uses exactly one of them, say from $j$, and a path of (C) from
$i$ to $j$; (C) alone has no negative cycle. The path certifies
$y_i-y_j\ge\Pi_{ij}$ for every solution of (C), where $\Pi_{ij}$ is
minus its length, and negativity of the cycle is the first
inequality. At the encoded evaluation $z=Y$ solves (C), which is the
second inequality.
\end{proof}

In stage $j$ of the search let $\mathcal Q_j$ be the set of
$a\in\R^S$ with
\[
 1\le a_i\le R,\qquad a_i-a_l\le\Pi_{il}(\phi_j,V_*)-\tfrac54
 \tag{Q}
\]
for every witness of Lemma~\ref{ls:witness} from every completed trial
of stages $1,\ldots,j$, each evaluated at the current $\phi_j$. The
polytopes are used only in the analysis.

\begin{lemma}[Demand polytopes]\label{ls:polytope}
Each $\mathcal Q_j$ is nonempty. For every $a\in\mathcal Q_j$ the
floors $A_i=\lfloor a_i\rfloor$ are integer demands in $[1,R]$ for
which every label of every query in the completed trials of stage $j$
is consistent. For $p(a)=a_i$ or $p(a)=a_i-a_l$, the endpoints of
$p(\mathcal Q_j)$ have the form
\[
 \Xi_{\phi_j}(\mathbf m):=mR+kV_*+\ell(\phi_j)/H_*,\qquad
 |m|\le2,\ |k|\le(N+1)^5,\ |c_0|\le2^{220D_*^2},\ |c_l|\le2^{80D_*},
\]
where $\mathbf m=(m,k,c_0,c_1,\ldots,c_s)$ is integral and $\ell$ has
coefficients $c_0,c_l$. Each endpoint is given by a path of
constraints (Q), and the same path evaluated at a later $\phi_{j'}$
bounds $p(\mathcal Q_{j'})$ on the same side.
\end{lemma}

\begin{proof}
At the proof evaluation the true magnitudes satisfy
$g_i-g_l<\Pi_{il}-3/2$, so every simple cycle of the constraints (Q)
without the box has positive length there, by at least a quarter per
edge. Such a cycle is a sum of at most $2N^2$ expressions and a
constant of at most $N^2(E+1)+2N$, so by Lemma~\ref{ls:sign-rule} it
is positive at the encoded evaluation. Shortest distances from a
source therefore solve (Q) without the box; each edge has absolute
value at most $\operatorname{poly}(N)V_*$, so the solution has range
below $R-1$ and can be translated into the box.

For $a\in\mathcal Q_j$ and a query of a completed trial of stage $j$
whose label is wrong at $i\in S$, the witness gives
$A_i-A_l<a_i-a_l+1\le\Pi_{il}(\phi_j,V_*)-\frac14<Y_{(i,\sigma)}-Y_{(l,\sigma)}$,
so $i$ does not maximize $A-Y$ on $S$. Hence every maximizer is
correctly labeled, which is consistency.

For the endpoints, adjoin a vertex for zero with the box edges. The
maximum of $p$ is the length of a shortest simple path between the two
vertices of $p$, and the minimum is minus the length of one in the
opposite direction. A simple path has at most $N+1$ edges, uses at
most one box edge into and one out of the zero vertex, and each other
edge is $\Pi-\frac54$ with at most $2N$ expressions, orders at most
$2N$, decoder coefficients at most $2^{60D_*}$ and residuals at most
$2^{200D_*^2}+1$. Clearing $H_*$ gives the stated bounds. Since later
polytopes keep all earlier witnesses, re-evaluated, the same path still
bounds the later image.
\end{proof}

At a change from stage $j$ to stage $j+1$ let $T_*$ be the diagonal
matrix of the bounds on $\mathbf m$ in Lemma~\ref{ls:polytope}, and
$\Xi_{\phi_{j+1}}$ the evaluation with zero coefficients on the newly
learned proxy. Write $\Zr=[-4R,4R]\cap\Z$.

\begin{lemma}[Moving an integer comparison]\label{ls:map}
There is a map $\Psi_j:\Zr\to\Zr$, computed from $\phi_j$, $\phi_{j+1}$
and the public bounds only, such that for every support $S$, every
projection $p$ as above, all floors $A,A'$ of points of
$\mathcal Q_j,\mathcal Q_{j+1}$ and every $u\in\Zr$,
\[
 1+|p(A')-\Psi_j(u)|\le2^{O(D_*)}\bigl(1+|p(A)-u|+\operatorname{width}
 p(\mathcal Q_j)\bigr).
\]
\end{lemma}

\begin{proof}
First, for integral $\mathbf m$ with $\|T_*^{-1}\mathbf
m\|_\infty\le2^{6D_*}$,
\[
 |\Xi_{\phi_{j+1}}(\mathbf m)|\le(4m_{\rm ineq}+1)\,|\Xi_{\phi_j}(\mathbf m)|.
\]
If $m=k=0$ this is Lemma~\ref{ls:center}, since $H_*\Xi$ is then a form
of the comparison box. Otherwise the highest nonzero term among $mR$
and $kV_*$ exceeds four times the sum of the lower terms at both
evaluations, because $R=V_*^2$ and $|\ell(\phi)|/H_*\le2^{5\mathfrak b}$.

For each power of two $r\le8R$ prepare an LLL basis of the lattice
$\{(T_*^{-1}\mathbf m,\Xi_{\phi_j}(\mathbf m)/r)\}$, of rank at most
$D_*+2$. On input $u$ run nearest-plane rounding for the target
$(0,u/r)$ and accept the first scale at which the returned point is
within $2^{4D_*}$ of the target; call its coefficient vector
$\widehat{\mathbf m}$. Nearest-plane rounding is within a factor
$2^{2D_*}$ of a closest point at this rank: at the last index where it
differs from a closest point, the closest point has error at least half
the Gram--Schmidt length there, and each earlier rounding error is at
most half its own length, at most $2^{(l'-l)/2}$ times the former. The
last scale succeeds by comparison with zero. For the vector $\mathbf m$
of an old endpoint, any scale $r\ge\max(1,|\Xi_{\phi_j}(\mathbf m)-u|)$
succeeds by comparison with $\mathbf m$, whose point is within
$\sqrt{D_*+4}$ of the target. Hence $\|T_*^{-1}\widehat{\mathbf
m}\|_\infty\le2^{4D_*}$ and
$|\Xi_{\phi_j}(\widehat{\mathbf m})-u|\le2^{4D_*+1}(1+|\Xi_{\phi_j}(\mathbf m)-u|)$.
Let $\Psi_j(u)$ be the nearest integer to
$\Xi_{\phi_{j+1}}(\widehat{\mathbf m})$, clipped to $\Zr$.

Let $\mathbf m_\pm$ be the endpoint vectors of $p(\mathcal Q_j)$. Both
endpoints are within $1+|p(A)-u|+\operatorname{width}p(\mathcal Q_j)$
of $u$, since flooring moves $p$ by less than one. Applying the
distortion bound to $\widehat{\mathbf m}-\mathbf m_\pm$ shows that
$\Xi_{\phi_{j+1}}(\mathbf m_\pm)$ are within
$2^{O(D_*)}(1+|p(A)-u|+\operatorname{width}p(\mathcal Q_j))$ of
$\Xi_{\phi_{j+1}}(\widehat{\mathbf m})$. By Lemma~\ref{ls:polytope}
the new image $p(\mathcal Q_{j+1})$ lies between them, and $p(A')$ is
within one of it. Rounding adds $1/2$, and clipping only moves toward
$[-R,R]\ni p(A')$.
\end{proof}

\subsection{Trials, priors and the signature}
\label{ls:trials-sub}

\paragraph{The search.}
A \emph{trial} is one execution of the price recursion from its root,
with the schedule of Table~\ref{ls:runs} in
Section~\ref{ls:cost-sub}. Its label queries are answered as in
Section~\ref{ls:labels-sub} with the $\phi$ of the current stage. A
rejected request interrupts the current trial. The interrupted trial
is discarded: every weight, record and batch is restored to its state
at the end of the last completed trial (or at the entry of the stage
if there was none), and the next trial starts in the new stage. A
signature search runs until $T$ trials have been completed, where $T$
is the least odd integer at least
$C_T(N^4+\mathfrak b+D_*^2)\lceil\log_2(2N)\rceil^2$ for a sufficiently
large constant $C_T$. Let $x^{(1)},\ldots,x^{(T)}$ be the answers of
the completed trials. The signature has a plus at coordinate $i$ if
the median of the $x^{(\cdot)}_i$ is positive, and a minus otherwise.
There are at most $T+D_*=\softO(N^4)$ trials, including interrupted
ones.

\paragraph{Classes retained at the root.}
Classes that are not retained at the root (Lemma~\ref{hs:retention})
restart within every trial, and nothing changes for them. For a class
retained at the root, the initial weights of each stage are priors
around integer \emph{centres}. For every direction of the class (an
axis of a descriptor together with its slots and pivot data, as in
Section~\ref{hs:section}) keep a finite set $\mathcal Z\subseteq\Zr$,
shared by all descriptors using the direction and fixed within a stage,
initially $\{-4R,4R\}$. For $y\in\Zr$ put
\[
 r_{\mathcal Z}(y):=1+\min_{u\in\mathcal Z}|y-u|,\qquad
 \pi_{\mathcal Z}(y):=\frac{2^{-\lfloor\log_2r_{\mathcal Z}(y)\rfloor}}
 {\sum_{y'\in\Zr}2^{-\lfloor\log_2r_{\mathcal Z}(y')\rfloor}} .
\]
At most $2\cdot2^\kappa$ points have a given nearest centre and
$2^\kappa\le r_{\mathcal Z}<2^{\kappa+1}$, so
\begin{equation}\label{ls:prior-bounds}
 \frac1{2|\mathcal Z|(1+\lfloor\log_2(8R+1)\rfloor)\,r_{\mathcal Z}(y)}
 \le\pi_{\mathcal Z}(y)\le\min\Bigl\{\frac2{r_{\mathcal Z}(y)},\frac12\Bigr\}.
\end{equation}
At the entry of a stage every expert of the class starts at the product
of the priors of its axes. The prior is determined by the cuts at the
midpoints between consecutive centres and at the dyadic distances in
its definition, $O(|\mathcal Z|\log(2R))$ cuts per direction; they form
the static cut family of Definition~\ref{ex:actual} for the stage, a
separate batch that is never widened. Within a stage the class runs
exactly as in Sections~\ref{ex:blocks-sub} and~\ref{hs:retention-sec},
with the binary trial merges of Lemma~\ref{hs:retention} confined to
the stage. At a change of stage let $\mathcal K^{\rm ret}$ be the set of
cuts, in the direction, of the completed records of the class after
the last widening of the stage, recorded as the integer to the left of
each cut, including those of a last incomplete trial group. The next
centres are
\[
 \mathcal Z':=\{-4R,4R\}\cup\Psi_j(\mathcal Z\cup\mathcal K^{\rm ret}),
\]
and no other part of the history of the stage is kept. The return
factor of the stage, that is, the product of all factors, exits and
discounts applied to an expert during the stage, is determined by
$\mathcal K^{\rm ret}$ without the static cuts, since the static cuts
change only the pricing and every recorded factor is a function of
record cuts (Lemma~\ref{ex:keys}).

\paragraph{Blocks across rejections.}
Rejections and rollbacks never restart a class inside a block, and they
keep the records of every class in execution order. Blocks of type (I)
of Definition~\ref{ex:blocks} are calls inside one trial. A rollback
removes the interrupted trial completely, so every block of type (I)
either belongs to a completed trial and was run to its exit, or is
removed with all its records. For a class whose blocks are groups of
trials (type (II)), a rejection ends the current group at its last
completed trial: the group discount of Lemma~\ref{ex:restart} is
applied there, which is allowed because the discount does not depend on
the realized length of the group, and the following stage starts with
the new priors, which is a start of the class in the sense of
Definition~\ref{ex:actual}. The static family changes only at such a
start. The records that survive a rollback are those of the completed
trials, in their original order, and trial merges never combine trials
of different stages. Consequently, Lemma~\ref{ex:restart} applies to
every block of every stage, and Lemma~\ref{ex:restart}(d) bounds the
actual weights of a root-retained class within a stage by its total at
the stage entry, which is at most the number of its descriptors.

\paragraph{The reference.}
The analysis integrates log returns of true experts against the root
reference of Theorem~\ref{pr:schedule}. The demands used by the
analysis change from stage to stage, so the integrals of different
stages are comparable only if the reference itself does not depend on
the demands. The next lemma proves this.

\begin{lemma}[A root reference independent of the demands]
\label{ls:reference}
Fix a support $S$ of one sign. There are coefficients
$\mu_S(\desc)\ge0$ on the descriptors of the classes active at the root,
of total mass at most $U_*$, determined by $S$ and the schedule alone,
with the following property. For every integer demand vector $a\in[1,R]^S$ and
every completed trial whose labels are consistent with the hypothesis
$(S,a)$, let $\nu^a$ be the measure that puts mass $\mu_S(\desc)$ on the
true expert $(\desc,z^a(\desc))$ of Definition~\ref{ex:true}. Then the
integral against $\nu^a$ of the logarithm of the root return of the trial
is at least $c_*$ if the trial's output fails $(S,a)$, and at least
$-a_*$ always, where $U_*$ and $c_*>a_*>0$ are the constants of
Theorem~\ref{pr:schedule}. The bounds include the blocks, widenings and
cutoffs inside the trial.
\end{lemma}

\begin{proof}
Theorem~\ref{pr:schedule}(a), applied to the hypothesis $(S,a)$, gives
a reference $\nu_{\rm root}$ on true experts with the two score bounds,
provided every call has deficit at most $\upsilon_0$ on its nominal
reference. This holds for our choices: the block length is taken as in
Corollary~\ref{pr:trials} with $\upsilon_0/2$ in place of $\upsilon_0$,
which bounds the deficit of the block discounts, and $\delta_{\rm ret}$ is
so small that the omissions and widenings of Lemma~\ref{hs:retention}(a),(b)
cost at most $\upsilon_0/2$ per call, by the remark after that lemma. What we must check is that the coefficients of
$\nu_{\rm root}$ on descriptors are the same for all demand vectors
$a$ with support $S$, so that only the true expert read at each
descriptor depends on $a$.

The reference of the root is the nominal reference of
Lemma~\ref{pr:concat}, built upward from the last run. At a call it is
determined by the proof state of the call, the incoming slot law, the
threshold and the pivot data. It is the sum of the local term (at the root, and at the lower run
entries whose references are transported, the local mass $M_0$ times the
product law of the incoming slot law, with all marks zero for a signed
row, weighted as in Definition~\ref{sg:reference}), the deep terms at every offset (row
constants times product laws of the incoming law, with a factor for
pivots born at later depths), and the transported reserves of the
boundary frames (the constant $\theta$ times lower nominal references,
multiplied by the factors of Lemma~\ref{pr:transport} and maximized over
state sequences), all capped atomwise by the public caps of
Lemma~\ref{pr:concat}(b). Each of these ingredients is a row constant,
a boundary constant, a cap or a product law of the incoming slot law.
The executed measures of the analysis do depend on the demands, through
the order of the slots by surplus, the transferred ranks, the child
states and the pivots. They enter only the induction inside a call,
where they are dominated by the nominal components for every choice of
the ranks, and the domination losses are charged to the floors and the
deficit.

At the root the proof state is zero, there is no threshold and no
pivot, and the incoming slot law is the uniform law on $S$. So the
nominal root reference, as a function of descriptors, is determined by
$S$ and the schedule; this is the last sentence of the proof of
Theorem~\ref{pr:schedule}(a). Define $\mu_S$ by these coefficients. The
algorithm does not depend on $a$, and the analysis of a completed trial
is made after the fact for whichever consistent hypothesis $(S,a)$ is
given, so the two bounds hold with the same $\mu_S$ for every such $a$.
A class active at the root but not retained there returns the factor
one at the root (Lemma~\ref{hs:retention}), so it contributes zero, and
its omission loss is part of the deficit. We finally set $\mu_S$ to zero on
the descriptors of such classes. This changes neither bound, since their
root log returns vanish, and $\mu_S$ is still determined by $S$ and the
schedule, since retention depends only on public data.
\end{proof}

\begin{lemma}[Score of one stage]\label{ls:stage}
Fix a stage $j$ with $n_j$ completed trials, a support $S$ and an integer demand
vector $a\in[1,R]^S$ consistent with all labels of the completed trials
of the stage, and let $f_j$ be the number of these trials that fail for
$(S,a)$. For a descriptor $\desc$ in the support of $\mu_S$ let
$W^{\rm in}_j(\desc)$ and $W^{\rm out}_j(\desc)$ be the weights of its
true expert at the entry of the stage and after its last completed
trial, including the closing discount. Then
\[
 \int\log\frac{W^{\rm out}_j}{W^{\rm in}_j}\,d\mu_S
 \ge f_jc_*-(n_j-f_j)a_*-\delta_{\rm st}n_j
 -O\bigl((1+\mathcal D)(1+n_j/L_{\rm b})\log\Gamma\bigr),
\]
where $\delta_{\rm st}=O(\delta_{\rm ret})$ can be made smaller than
$(c_*-a_*)/4$, $\mathcal D$ is the depth of the
recursion and $\Gamma$ the block mass bound.
\end{lemma}

\begin{proof}
The weight after the stage is the initial weight times the trial
returns, the widenings at the trial merges and the discounts of the
trial groups. Lemma~\ref{ls:reference} bounds the integrated logarithm
of each trial return. By Lemma~\ref{hs:retention}(b) the merges, which
are confined to the stage, lower the integrated logarithm by at most
$\delta_{\rm ret}n_j/(1+\mathcal D)$ per class. By
Lemma~\ref{ex:restart}(b) each trial group costs at most
$U_*\log\Gamma$ per class, and a class has at most
$1+n_j/L_{\rm b}$ groups in the stage, including the group closed at
the rejection. There are at most $1+\mathcal D$ classes. The
consistency hypothesis is the one needed by Lemma~\ref{ls:reference}
for every completed trial of the stage, and $\Gamma$ is polynomial
because the static batch has polynomially many cuts (see below).
\end{proof}

\begin{lemma}[Carrying progress to the next stage]\label{ls:carry}
Fix a support $S$. One can choose integer demands $a^{(j)}$, the floors
of points of $\mathcal Q_j$, such that for every descriptor $\desc$ in
the support of $\mu_S$, the true experts for $a^{(j)}$ and $a^{(j+1)}$
satisfy
\[
 \log W^{\rm in}_{j+1}(\desc)\ge\log W^{\rm out}_j(\desc)-O(D_*).
\]
\end{lemma}

\begin{proof}
\emph{Anti-concentration.} Each axis of a descriptor in the support of
$\mu_S$ carries, on its true expert, a value $p(a)$ with $p(a)=a_s$ or
$p(a)=a_s-a_{s'}$ for slots $s,s'$ of $S$. Let $\Delta_p$ be the width
of $p(\mathcal Q_j)$ and $h$ the affine dimension of $\mathcal Q_j$. If
$\Delta_p>0$, the push-forward of the uniform measure on $\mathcal
Q_j$ under $p$ has density at most $h/\Delta_p$: the section of
largest area and the two extreme points of $p$ span two cones in
$\mathcal Q_j$ with disjoint interiors whose volumes add to that area
times $\Delta_p/h$. Let $M$ be the number of pairs $(p,u)$ with
$\Delta_p>0$ and $u\in\mathcal Z\cup\mathcal K^{\rm ret}$ in the
direction of $p$; it is polynomial. The set of points with
$|p(x)-u|<\Delta_p/(4hM)$ for some pair has probability at most
$1/2$. Take $a^{(j)}$ to be the floor of a point outside it. Then
\begin{equation}\label{ls:avoid}
 \Delta_p\le N^{O(1)}\bigl(1+|p(a^{(j)})-u|\bigr)
\end{equation}
for all these pairs. By Lemma~\ref{ls:polytope}, $a^{(j)}$ is
consistent with the completed trials of stage $j$.

\emph{Comparison.} Fix an axis and write $y=p(a^{(j)})$,
$y'=p(a^{(j+1)})$. The cuts $\mathcal K^{\rm ret}$ alone partition
$\Zr$ into gaps; let $g$ be the size of the gap containing $y$ and
$s=\min\{g,r_{\mathcal Z}(y)\}$. Some $u\in\mathcal Z\cup\mathcal
K^{\rm ret}$ has $1+|y-u|\le s$: a nearest centre, or the cut at the
end of the gap. By Lemma~\ref{ls:map} and~\eqref{ls:avoid},
\[
 r_{\mathcal Z'}(y')\le1+|y'-\Psi_j(u)|\le2^{O(D_*)}(1+|y-u|+\Delta_p)
 \le2^{O(D_*)}s,
\]
so $\pi_{\mathcal Z'}(y')\ge2^{-O(D_*)}/s$ by~\eqref{ls:prior-bounds},
the polynomial factors being absorbed. On the other hand the gap
contains $s$ consecutive integers including $y$ on which
$r_{\mathcal Z}\le2r_{\mathcal Z}(y)$, so $\pi_{\mathcal Z}\ge\pi_{\mathcal
Z}(y)/4$ there. Take the product $F$ of these sets over the axes of
$\desc$, with sizes $s_l$. The return factor of the stage is constant on
$F$, so the experts $(\desc,z)$ with $z\in F$ have total exit weight at
least $W^{\rm out}_j(\desc)\prod_l(s_l/4)$, and this is at most the
total weight of the class, which is polynomial. The new prior gives
$W^{\rm in}_{j+1}(\desc)\ge\prod_l2^{-O(D_*)}/s_l$. Since a descriptor
has a constant number of axes, the claim follows. The product $F$ may
contain experts that are not true for any hypothesis; this is
harmless, because the guesses are independent.
\end{proof}

\begin{theorem}[Signature search]\label{ls:signature}
The search returns the signature of $\mathcal D_t$ for all sufficiently
small $t>0$.
\end{theorem}

\begin{proof}
Fix a coordinate and a nonnegative circuit support $S$ on its true side
containing it, and let $J\le D_*$ be the number of stages, including
those without completed trials, for which Lemma~\ref{ls:stage} holds with
$n_j=f_j=0$. Choose $a^{(j)}$ by Lemma~\ref{ls:carry}. Every
demand of $a^{(j)}$ is at least one. If the sign at the coordinate is
plus, an answer whose coordinate is not positive fails for
$(S,a^{(j)})$; if it is minus, an answer whose coordinate is positive
fails, since the slot is negative. If the output sign were wrong, at
least $(T+1)/2$ completed trials would fail, so $\sum_jf_j\ge T/2$.

Integrate against $\mu_S$, which is the same in all stages by
Lemma~\ref{ls:reference}. Lemma~\ref{ls:stage} and $\sum_jn_j=T$ give
\[
 \sum_j\int\log\frac{W^{\rm out}_j}{W^{\rm in}_j}\,d\mu_S
 \ge T\Bigl(\frac{c_*-a_*}2-\delta_{\rm st}\Bigr)
 -O\bigl((1+\mathcal D)(J+T/L_{\rm b})\log\Gamma\bigr).
\]
On the other hand, by Lemma~\ref{ls:carry} the left side is at most
\[
 \int\Bigl(\log W^{\rm out}_J-\log W^{\rm in}_1\Bigr)d\mu_S+O(JD_*)
 =O\bigl(\log(2R)+\log(2N)+D_*^2\bigr),
\]
because exit weights are polynomial by Lemma~\ref{ex:restart}(d) and
initial weights are at least $(2R\log_2(16R))^{-O(1)}$
by~\eqref{ls:prior-bounds}, a descriptor having a bounded number of
axes. Choose the constant $C_{\rm b}$ in the block length of
Section~\ref{pr:root} so large that the constant in the term with
$T/L_{\rm b}$ satisfies $O((1+\mathcal D)\log\Gamma)/L_{\rm b}\le
(c_*-a_*)/8$; this is possible since $L_{\rm b}\ge C_{\rm b}(1+\mathcal D)\log\Gamma$
by Corollary~\ref{pr:trials}. Choose
$\delta_{\rm ret}$ so that $\delta_{\rm st}\le(c_*-a_*)/8$. The lower
bound is then at least $T(c_*-a_*)/4-O((1+\mathcal D)J\log\Gamma)$,
where $(1+\mathcal D)J\log\Gamma=\softO(N^2)$, while the upper bound is
$\softO(N^4)$ because $\log R=20\mathfrak b$ and $D_*^2=\softO(N^4)$.
For $C_T$ large the lower bound exceeds the upper bound, a
contradiction. Every completed trial's labels are consistent with
$(S,a^{(j)})$ by Lemma~\ref{ls:polytope}, as Lemmas~\ref{ls:reference}
and~\ref{ls:stage} require.
\end{proof}

\subsection{The schedule and the proof of Theorem~\ref{thm:lp-main}}
\label{ls:cost-sub}

\paragraph{Runs.}
The price recursion of a trial uses four runs, in this order from the
root, joined by the frames of Section~\ref{pr:join}: the signed
six-slot row $\Srow6$ of Lemma~\ref{sg:row-lp}, the ordered row
$\Wrow6^{\rm ord}$ and the median rows $\Wrow5$ and $\Wrow4$ of
Table~\ref{pr:table}. A run of branching $r$ and \emph{width} $w$ has
depth equal to the least $k$ with $r^k\ge(4N)^w$. The widths, the rates
$\varpi$ and the slopes $\hat\varpi$ are listed in
Table~\ref{ls:runs}, together with the cumulative width $X$ (the sum of
the widths of the run and of all runs above it) and a per-probe cost
exponent $C$ justified below.

\begin{table}[htbp]
\centering
\begin{tabular}{lrrrrrr}
\toprule
run & $q$ & $r$ & width $w$ & $X$ & rate $\varpi$ & $C$\\
\midrule
$\Srow6$ & 6 & 155001 & 19.146 & 19.146 & .04407 & 10\\
$\Wrow6^{\rm ord}$ & 6 & 10093 & 2.918 & 22.064 & .0411746 & 7.082\\
$\Wrow5$ & 5 & 7227 & .577 & 22.641 & .036957 & 6.505\\
$\Wrow4$ & 4 & 6519 & .504 & 23.145 & .029353 & 6.001\\
\bottomrule
\end{tabular}
\caption{The linear-programming schedule. In every row $4+X+C=33.146$.
The slopes are $\hat\varpi>.836$ for $\Srow6$ (Lemma~\ref{sg:row-lp}),
$.8377$ for $\Wrow6^{\rm ord}$ and $.785$ for $\Wrow5$ and $\Wrow4$.}
\label{ls:runs}
\end{table}

\begin{lemma}[Validity of the schedule]\label{ls:valid}
The product of the per-level expansions over the ordinary levels of
every root-to-leaf path exceeds $2N$, so Lemma~\ref{pr:leaf} and
Theorem~\ref{pr:schedule} apply. The recursion has depth
$\mathcal D=O(\log(N+2))$, and a trial makes $O(N^{X})$ probes in the
run with cumulative width $X$.
\end{lemma}

\begin{proof}
A run of depth $k$ expands by $A_*^k>r^{k\varpi}\ge(4N)^{w\varpi}$, by
the rate condition of Definition~\ref{pr:row}. The products of
Table~\ref{ls:runs} give $\sum w\varpi=1.0000298\ldots>1$, so the total
expansion exceeds $4N$. The depth of a run is at most
$1+w\log(4N)/\log r$. Since $r^{k}\le r(4N)^w$ and the frames multiply
the number of calls below them by constants, the number of calls of a
run, and of their probes, is $O(N^X)$ per trial.
\end{proof}

\paragraph{Mass caps and retention exponents.}
For a class activated in a run of arity $q$, Lemma~\ref{pr:concat}(b)
bounds its mass at a call $u$ above its activation by
$C_0(1+\mathcal D)^{a_{\rm c}}(2N)^{q+1}\prod_e\rho_e\beta_e^{-v_e-1}$, where
$C_0$ and $a_{\rm c}$ are the constants $C_0,a$ of that lemma. By the slope
condition, an edge in a run of slope $\hat\varpi$ contributes at most
$r^{-\hat\varpi}$ times a bounded state ratio, and the number $l_u$ of
probes of the class below $u$ grows by the factor $r$ per edge. Put
$h_0=.836$, the slope bound of $\Srow6$ (Lemma~\ref{sg:row-lp}), which is
the least slope among the first two runs. The runs of slope below $h_0$ are $\Wrow5$ and $\Wrow4$,
where the slope deficit is $.836-.785=.051$, and they span at most
$N^{w}$ probes each, up to constants. Hence
\[
 U_u\le N^{\,q+1+e_q}\,l_u^{-h_0}\log^{c}(N+2),\qquad
 e_6=0,\quad e_5=.051\cdot.577,\quad e_4=.051\cdot(.577+.504),
\]
for a constant $c$. Lemma~\ref{hs:live-bound} gives
$V_0=\softO(N^4)$: the initial weights below satisfy
$\log(1/w)=O(\log R)=\softO(N^4)$, and $T=\softO(N^4)$, so the term
$T\log(N+2)$ is $\softO(N^4)$ as well. By
Lemma~\ref{hs:retention}(d) with $a=q+1+e_q$, $b=4$ and $h=h_0$, every
retained call with a scheduled widening has $l_uU_u=\softO(N^{\mu_q})$
with
\[
 \mu_q:=\frac{q+5+e_q}{h_0}-4,\qquad \mu_6<9.158,\quad
 \mu_5<7.997,\quad \mu_4<6.832 .
\]
The same proof shows that a class retained at the root has
$l_{\rm root}\le\softO(N^{\mu_q+4})$ probes per trial. Since
$\mu_q+4<13.16<19.146$, a class activated below the signed run is never
retained at the root.

\paragraph{Per-probe costs.}
We use the following costs per probe, amortized, in charged
operations; $\gamma=\xi_{\rm t}=.0004$ absorb logarithmic factors and
the thinning of Theorem~\ref{hs:lp-cost}.
\begin{itemize}
\item A winner probe of arity $q$: pricing $\softO(N^{5+\max(1,q-4)})$
by Lemma~\ref{pc:lp-winner}; posting $\softO(N^6)$ by
Lemma~\ref{ex:posting}; the label query of its call $\softO(N^6)$ by
Lemma~\ref{ls:labels} (a call makes $O(1)$ label queries and has $r$
probes); and the history $\softO(N^{q+1}+N^6+N^{5/2}\sqrt{\mathcal
M N^{\xi_{\rm t}}})$ with $\mathcal M=N^{\mu_q}$ by
Theorem~\ref{hs:lp-cost}(a). The exponent is at most
$\max\{6,q+1,5+\max(1,q-4),\frac52+\frac{\mu_q+\xi_{\rm t}}2\}+\gamma$,
which is $7.0796$, $6.4991$ and $6.0004$ for $\Wrow6^{\rm ord}$,
$\Wrow5$ and $\Wrow4$, below the values of $C$ in Table~\ref{ls:runs}.
\item A signed probe: $\softO(N^{10})$ for pricing by
Lemma~\ref{pc:lp-signed}, and $\softO(N^7+N^3\sqrt{N^{\mu_6}})=
\softO(N^{7.579})$ for the history by Theorem~\ref{hs:lp-cost}(b).
\end{itemize}
In every row of Table~\ref{ls:runs}, $4+X+C=33.146$.

\paragraph{Static batches, centres and maps.}
Only classes activated in the signed run can be retained at the root,
and only they carry centres. After the last widening of a stage, such
a class has $\softO(N^{\mu_6})$ distinct cut values per direction, by
Lemma~\ref{hs:retention}(c) and the bound on $l_uU_u$ at the root
merges. Over at most $D_*=\softO(N^2)$ stages,
$|\mathcal Z|\le2+\softO(N^{2+\mu_6})$ per direction, and the static
batch has $\mathcal M_{\rm s}=O(|\mathcal Z|\log R)=\softO(N^{6+\mu_6})$
cut positions per direction. By the last part of
Theorem~\ref{hs:lp-cost}, building the static batches costs
$\softO(N^6\mathcal M_{\rm s})$ per class and stage, in total
$\softO(N^{2+6+6+\mu_6})=\softO(N^{23.16})$, and reading them costs
$\softO(N^6+N^3\sqrt{\mathcal M_{\rm s}})=\softO(N^{10.58})$ per probe of
a root-retained class. There are $\softO(N^{4+\mu_6+4})$ such probes over
all trials, so the reads cost $\softO(N^{27.74})$. One evaluation of a
map $\Psi_j$ makes nearest-plane roundings at $O(\log R)=\softO(D_*^2)$
scales, each with $O(D_*)$ roundings of $O(\mathfrak b)$-bit quotients
and $O(D_*^2)$ further operations, hence $\softO(D_*^5)$ operations. A
change of stage evaluates it on $\softO(N^{2+\mu_6})$ points in each of
$\softO(N^2)$ directions, so all maps cost
$\softO(N^{2+2+2+\mu_6+10})=\softO(N^{25.16})$.

\paragraph{Setup.}
We count the work of a stage that does not depend on the queries,
using two facts about the model. An integer floor of a rational of
absolute value below $2^L$ costs $O(L)$ operations, by comparison with
successive powers of two. The LLL algorithm on $r$ vectors in
$\Z^m$, $r\le m$, with squared norms at most $B$ performs $O(r^2\log
B)$ exchange steps~\cite[Proposition~1.26]{lll1982}; each step makes
$O(rm)$ arithmetic operations, which also pay for one sequential pass
over the basis and the Gram--Schmidt data, and $O(r)$ floors of
$O(r\log B)$-bit quotients. So one reduction costs
$O(r^3m\log B+r^4\log^2B)$. Write $D=D_*$ and recall
$\mathfrak b=\softO(D^2)$; all lattices below have $r,m\le D+3$ and
$\log B=\softO(D^2)$ after clearing denominators.
\begin{itemize}
\item Theorem~\ref{lp:anisotropic-theorem} for $(v_J,1)$: at most $D+1$
rank drops, each with $O(D^2)$ scales of one reduction, and $O(D^3)$
sign tests on proxies of $\softO(D^2)$ each: $\softO(D^{11})$.
\item Tests of Lemma~\ref{ls:center}: $\softO(D^2)$ scales of one
reduction, and $\softO(D^3)$ brackets: $\softO(D^{10})$.
\item Central point: $m_{\rm ineq}=\softO(D^4)$ slacks, $O(\log\mathfrak b)$
tests each, $O(D^2\mathfrak b)=\softO(D^4)$ ellipsoid iterations per
test; an iteration evaluates the $m_{\rm ineq}$ inequalities with $D$
coefficients each, $\softO(D^5)$ operations, and rounds $O(D^2)$ entries
to $O(D^2\mathfrak b)$ bits, $\softO(D^6)$ operations: $\softO(D^{14})$.
\item Decoder preparation (Lemma~\ref{ls:decoder}): $O(D^2)$ reductions,
$O(D^4)$ sign tests, and visit tables with $O(D)$ inversions of order
$D$ by characteristic polynomials and $O(D^2)$ floors of $O(D)$ bits
per visit: $\softO(D^{10})$.
\item Map preparation (Lemma~\ref{ls:map}): $\softO(D^2)$ scales of one
reduction: $\softO(D^{10})$.
\end{itemize}
A stage therefore costs $\softO(D^{14})$, and the at most $D$ stages of
one search cost $\softO(D^{15})=\softO(N^{30})$.

\begin{proof}[Proof of Theorem~\ref{thm:lp-main}]
Run the algorithm of Section~\ref{ls:sig-sub}. It makes at most six
signature searches, each in dimension $N\le6m+4$, padded to at least
the constant $N_0$, and a constant number of exact solves in the
original dimension. By Theorem~\ref{ls:signature} each search returns
the signature of its lifted space for all sufficiently small $t>0$, and
by Lemma~\ref{ls:skew} and the paragraph after it, a final solve on the
support returns an exact nonnegative witness on the correct side. The
three steps then return a Farkas certificate supported on at most
$1+\rank A$ inequalities, a feasible point with an improving ray, or a
strictly complementary optimal pair, as in Section~\ref{ls:sig-sub}.

A search runs at most $T+D_*=\softO(N^4)$ trials, completed or
interrupted. By Lemma~\ref{ls:valid} and the per-probe costs, the probes
of the run with cumulative width $X$ and cost exponent $C$ cost
$\softO(N^{4+X+C})=\softO(N^{33.146})$ over all trials, for each of the
four runs. The label queries are included in the probe costs, and each
interrupted trial costs at most a completed one, its last query
included (Lemma~\ref{ls:labels}). Rollbacks restore stored states and
cost at most the work that produced them. The remaining terms are the
setup $\softO(N^{30})$, the maps $\softO(N^{25.16})$, the static batches
$\softO(N^{23.16})$ and $\softO(N^{27.74})$, and the requests that
learn new proxies, fewer than $D_*$ at $\softO(N^4)$ each. All are below
$N^{33.146}$. The fixed logarithmic factors are absorbed by the margin
to $33.15$, and $N=O(m+1)$, so the search costs $O((m+1)^{33.15})$.
The constant number of basis constructions and final solves in the
original dimension cost $O((m+n+2)^7)\subseteq O((m+n+2)^9)$ by
Lemma~\ref{ls:original}.

\emph{Heights.} Leading coefficients have polynomial height by
Lemma~\ref{ls:leading}. Small proxies, encoded values and the vector
$\phi$ have $\softO(N^4)$ bits, and large proxies are used only through
powers with exponents bounded by a power of $T_{\rm cut}$, which is
polynomial in the input length whenever a large proxy occurs. The
calibrated matrices are dyadic with $O(\log N)$ fractional bits, and the
label tests keep one polynomial denominator. Priors are rationals whose
numerators and denominators have $O(\log R)$ bits, the map values lie
in $\Zr$, and the histories have polynomial heights by
Section~\ref{hs:lp}. The final solves are exact linear algebra on the
input with polynomial heights (Lemma~\ref{ls:original}), in the unreduced integer-pair
representation as well.
\end{proof}

\paragraph{Certificate.}
The script \path{certificates/schedule/lp_exponent.py} recomputes, in
exact rational arithmetic, the identity $4+X+C=33.146$ for every run of
Table~\ref{ls:runs}, the sum $\sum w\varpi>1$, the retention exponents
$\mu_q$, the lower bounds on $C$ from the per-probe costs above, the
exclusion $\mu_q+4<19.146$, and the exponents of the setup, map and
static terms. It runs with \texttt{python3 -I
certificates/schedule/lp\_exponent.py} from the repository root.

\section*{Disclosure of AI assistance}

ChatGPT (OpenAI), including GPT-6.2 Astra and GPT-6.3 Astra, and Claude (Anthropic) assisted with organizing and editing the supplied research
notes, checking source attributions, reconstructing proof arguments, and
implementing and reviewing the rational arithmetic checks reported here.
These checks are not formal proof verification. The authors are responsible
for the mathematical claims and the final manuscript.

\bibliographystyle{plain}
\bibliography{explicit_lp_fixedpoints}

\appendix
\section{Charge bounds from the orderings in a call}\label{app:envelopes}
The median rows used by both schedules have the same boost and cutoff rules as in Section~\ref{pr:analysis}. To bound the cost of an ordinary call we use the envelope over its $r$ executed probes. The nominal reserve still controls the history cutoff and supplies a common measure across trials. We give the construction and then verify that it respects the boundary rule.

A probe posts its market price
$y$, receives a child price $x$, and rewards a slot $e$ (in this appendix $s$ denotes an exit fraction, so slots are written $e$) by the sign of
$x_e-y_e$ in the orientation of $e$, using the sign label at $x$ on equality. At the true relative guesses the winning options maximize
$d_e(y)-t$ on the tuple together with an outside option of utility and
payoff zero. The nonnegative threshold $t$ is initially zero. Local
gain $g$ is the minimum winning payoff (by Lemma~\ref{ex:true-gain}(c) the winner gain of a true expert is at least this). The local update multiplies by
$(1+\eta g)/(1+10^{-12}\eta)$. An ordinary call returns the
coordinatewise median of its odd $r$ child prices. The expert class at
offset $\ell$ (activation $\ell$ levels below this call) returns
$1-s_\ell+s_\ell P$ for the product $P$ of its factors. Here $s_0=s$,
$s_1,s_2,s_3$ are specified individually, and $s_\ell=S$ for $\ell\ge4$.
A nonretained class returns one. All fractions are public constants
attached to a type and offset. The algorithm uses the same entry,
product and affine exit operations as in Section~\ref{sec:common}. The classwise
wealth induction applies since the return is a convex mixture
with cash with a common coefficient throughout each class.

The file \path{certificates/transport/envelopes/rows} lists the parameters in order of increasing arity. Each row has fields
\[
 (q,K,r,m,B,\kappa,\rho,\eta,o,G,F,T,s,S,s_1,s_2,s_3,c_0,\ldots,c_K).
\]
Here $m$ is the number of analysis cells and $\kappa$ is the initial rank cutoff of Section~\ref{pr:analysis}. Set
\[
 Z=1+(B-1)\kappa,\quad \beta=B/Z,\quad x_0=\rho/\beta,\quad
 A=\sqrt B/Z.
\]
In state $i$ put
\[
 h_i=(ZG^i-1)/(B-1),\quad M_i=T^i,\quad
 U_G=\max_i G^i/h_i .
\]
A phase starts in state zero. At a probe order the unit slot mass $\mu$
by decreasing surplus at $y$, using a fixed tie order. Split $[0,h_i]$
into $m$ equal cells. For each state $i=0,\ldots,K$ the line of
\texttt{policies} gives a child state $j$ for each successive cell
$(u,W]$. Write $b'=\beta G^{j-i}$. The checker verifies
$b'>1$ and $b'(1+(B-1)W)\le B$. At rank $w$ in this cell, the top
$w$ receives multiplier $b'$ and the rest $(1-b'w)/(1-w)$,
in $[b'/B,1]$. Aggregate split slots to obtain child law $\mu'$.
Pass the maximum of $t$ and the surplus at $w$. A strict increase
assigns the pivot to the slot at $w$, with its level and historical price.
These ranks, measures and transitions occur only in the analysis.

For $X\sim\mathrm{Bin}(q,W)$ put
\[
 C=\max_{0\le z<q}\frac{qb'W-z}{\mathbb E(X-z)_+}.
\]
Use either independent boosted slots with density cap $D'=(b')^q$,
or the upper-count construction of Lemma~\ref{pr:tuple} with cap $D'=C$ when $C<(b')^q$.
The checker uses the latter when its intervals strictly separate the
two numbers in that order. Put
$\lambda=\min(x_0/(b')^q, ox_0/(M_jD'))$.
Here density is with respect to the preboost product.
Both laws hit any set of child mass $z$ with probability at least
$H(z)=1-(1-z)^q$ by the tuple lemma (Lemma~\ref{pr:tuple}). At
$W$ the second construction fills the upper counts of $X$ in descending
order under density cap $C$ until total mass one. Its mean is $qb'W$
and its count is below the boosted binomial in convex order. Thin to
$w$ with probability $w/W$ and sample uniformly in each stratum in
the old mass. Binomial thinning preserves convex order, giving
the hit guarantee, including split slots. At phase entry
the local law is the product. In any state its reference mass is $M_i$.

\subsection{Universal and execution-dependent measures}\label{app:env-measures}
Use the nominal reserve in the accounting of Lemma~\ref{pr:accounting}.
At offset $\ell\ge1$ reserve $I_\ell=ox_0^\ell$ times
$\mu^{\otimes q}$ for an inherited pivot. For a pivot born $k$ edges
ahead, $0\le k<\ell$, use that product times $\mu_e$ for its identity
and coefficient
\[
 P^i_{\ell,0}=I_\ell F/h_i,\qquad
 P^i_{\ell,k}=I_\ell F\beta^k U_G/G^i\quad(k\ge1).
\]
Birth at $k=0$ occurs on the current probe. The nominal deep total is
$R_i^*=ox_0(1+F/h_i+FU_G G^{-i}\rho/(1-\rho))/(1-x_0)$.
For each probe choose a subprobability $\pi$ on the ranks in $[0,h_i]$
of density at most $F/h_i$. Transfer a child's reference with
multiplier $\lambda\,d\pi$. On inherited tuples the boost costs at
most $(b')^q$. A future pivot costs at most one extra $b'$. On current
birth the rank interval has $\pi$-mass at most $F\mu_e/h_i$.
The nominal reserve covers the transfer, since
$\lambda(b')^q\le x_0$, $\lambda M_jD'\le ox_0$ and
$x_0 b' P^j_{\ell-1,k}\le P^i_{\ell,k+1}$. These comparisons hold
on the true descriptors, separately for each birth level.

Fix the incoming state, threshold, law and the execution of one call.
For each nominal component take the pointwise maximum of the densities
needed on its at most $r$ probes, and use that envelope as the parent
reference component. Use transfers of the full nominal child components
with its actual local law, even if the child proved a charge with a
smaller reference. Use the chosen $\pi$ on each failing probe and zero
on others. Separate current birth from inheritance as in the nominal
formula. The local reference at the parent stays as specified at entry.
The deep envelope lies under the nominal reserve and dominates on each
probe the transfer of the child's smaller reference, by induction.
The bounds below are uniform in the incoming analytical choice and the
$\pi$'s. In particular one may construct this reference after seeing
the probe outcomes.

Take densities on independent uniform within-slot positions as well as
slot identities, and project the resulting measure to descriptors. Use
a fixed copy of the unit interval with its slot partition throughout
the $r$ orderings, translating each slot interval into its ordered
position on each probe. A tuple uses independent copies even when
identities coincide. For an unborn pivot add another independent copy.
On actual birth the pivot position in the ordering is the integration
variable $w$, whose density is bounded by $F/h_i$. Pushing these lifted
transfers to identities gives the required finite measures, since
integrating a multiplier over a split slot gives its new mass. Within a
component the true expert attached to the slots and pivot descriptor
is the same account across probes, evaluated with the historical prices
of that probe, as in Definition~\ref{ex:true} and the remark after it. Taking a maximum before projecting
still dominates every projected transfer. This argument needs no
independence between orderings on different probes.

\subsection{Six bounds on the envelope mass}\label{app:env-mass}
Normalize each component by its nominal coefficient. At offsets
$\ell\ge2$ the cases are inherited tuple ($0$), current birth ($1$),
future birth at $k=1$ ($2$), and future birth at $k\ge2$ ($3$). Cases
$4,5$ are the inherited and current-birth local transfers at offset one.
Let $a=q+1$ for cases $2,3$ and $a=q$ otherwise. For a fixed rank $w$,
$z$ counts the $a$ independent positions in the top $w$. In cases $1,5$
an additional independent pivot position supplies $w$ itself.

For a cell $(u,W]$, define upper bounds $d_z$ on the normalized
integrand. In cases $0$ through $3$ use
\[
 d_z=\frac{\lambda(b')^q}{x_0}
 \left(\frac{1/b'-u}{1-u}\right)^{a-z}
 \begin{cases}G^j/(h_j U_G)&\text{case }2,\\1&\text{otherwise.}\end{cases}
\]
The non-top multiplier divided by $b'$ decreases with $w$. In
the two future cases the extra top multiplier on the pivot cancels
against $\beta G^{j-i}$ in the coefficient ratio. The first future
edge from an immediate-birth coefficient leaves the factor
$G^j/(h_jU_G)$. For cases $4,5$ use $d_z=\lambda M_j d'_z/(ox_0)$,
where $d'_z=(b')^z((1-b'u)/(1-u))^{q-z}$ for independent slots.
For the upper-count law let $v_t$ denote its density at count $t$
at the right endpoint $W$. Use
\[
 d'_z=\mathbb E\,v_{z+Y},\qquad
 Y\sim\mathrm{Bin}(q-z,(W-u)/(1-u)).
\]
In the thinning experiment, conditional on $z$ retained top positions,
each other position originally belonged to the top $W$ with
probability $(W-w)/(1-w)$. The density relative to the thinned old
count is the conditional expectation of $v$ at this augmented count.
The $v_t$ are nondecreasing, so substituting $u$ gives an upper bound.
Conditional position sampling transfers the count density to tuples.

For $0\le z\le a$ let
\[
 T_z(W)=\Pr(\mathrm{Bin}(a,W)\ge z),\qquad
 J_z(W)=\int_0^W T_z(w)\,dw
       =\frac{\mathbb E(\mathrm{Bin}(a+1,W)-z)_+}{a+1}.
\]
The identity follows by differentiating the binomial polynomial and
using its value at zero. On each probe, except on current birth,
the density is an integral against $\pi$ of mass at most one. For
current birth it is bounded at the pivot rank, with the rank density
bound $F/h_i$ already in the nominal coefficient.

Use levels $l/32$ for $0\le l<32$. For each level a cell and count
are eligible when the upper bound $d_z$ reaches the level (including
an interval-arithmetic tie). Every exact integrand is at most one by
nominal domination. It is bounded by $1/32$ times the number of levels
eligible at its rank and count. Integrate this staircase against $\pi$
in the integral cases. For the maximum across probes use subadditivity
of the maximum over this sum. The contribution of each level before
the factor $1/32$ is at most one. Two further bounds apply.
\begin{enumerate}
\item For each $z$ take the greatest eligible cell endpoint $W_z$,
skipping empty sets of cells. Existence at a probe implies at least
$z$ positions in the top $W_z$ for some $z$. In a current-birth case
the pivot rank $w\le W_z$ must have $z$ positions before it. Union over
counts and probes gives $r\sum_z T_z(W_z)$, respectively
$r\sum_z J_z(W_z)$. This bounds the integral of a level indicator
since $\pi$ has mass at most one.
\item In a cell let $z$ be the smallest eligible count and skip cells
without one. Under the product reference the probability at each $w$ is
at most $T_z(w)$. The expected level integral per probe is bounded by
the sum of $J_z(W)-J_z(u)$, with factor $F/h_i$ in the integral cases
by the density bound on $\pi$. In the current-birth cases the pivot
rank is uniform under the nominal product, giving the same sum without
that factor. Sum over the $r$ probes to bound their maximum.
\end{enumerate}
Take the least of one and these two bounds and average over the levels.
Write $E_0,\ldots,E_5$ for the resulting upper bounds in this state.
Each bound applies to all components of its kind. The integral is
against the product for the fixed call, and pays for the envelope used
across all its probes.

Use upper coefficients $a_\ell$ for the resulting masses at each offset:
\[
\begin{split}
a_1&=ox_0(E_4+FE_5/h_i),\\
a_\ell&=ox_0^\ell\left(E_0+FE_1/h_i+
 FU_G G^{-i}\big(\beta E_2+\textstyle\sum_{k=2}^{\ell-1}\beta^k E_3\big)\right)
 \quad(\ell\ge2).
\end{split}
\]
Their sum is
\[
 R=a_1+\frac{ox_0^2}{1-x_0}(E_0+FE_1/h_i)
 +\frac{ox_0FU_G G^{-i}\rho}{1-x_0}
       \left(E_2+\frac{\rho E_3}{1-\rho}\right).
\]
These coefficients also cover a finite or truncated run.

\subsection{Induction on failing calls}
The score of a call is the integral of its log returns on its reference.
Put $\upsilon_{\rm m}=10^{-3}$, $\nu=\log(1+10^{-12}\eta)$ and
$J_\ell=-\log s_\ell$. A local return has log at least $-L_0$,
$L_0=-\log(1-s)$. For $1\le\ell\le5$ use
\[
 L_\ell=-\log(1-s_\ell+s_\ell\exp(-rL_{\ell-1})).
\]
This follows by multiplying $r$ child returns with the stated floor.
At all $\ell\ge6$ use $L_\ell=-\log(1-S)$; an omitted return is one.
Let $\bar{\mathcal L}=\max_{\ell\ge0}[-\log(1-s_\ell)]$ be the largest single-exit floor, as in Section~\ref{pr:analysis}. Set
\[
 K_i=rM_i\nu+M_iJ_0+
          \sum_{\ell\ge1}a_\ell(rL_{\ell-1}+J_\ell).
\]
The sum from $\ell=7$ onward uses the residual mass
$R-\sum_{\ell=1}^6 a_\ell$. On $(z,h_i]$ let $V_i(z)$ be the maximum
integral of $\lambda(c_j-\upsilon_{\rm m})$ over the allowed $\pi$.
Writing $a=\log(1+\eta)$ and $u_0=-\log(1-\eta)$, the certificate gives
\begin{align}
 c_i+K_i &<\frac r2\{ M_i[aH(z)-u_0(1-H(z))]+V_i(z)\}
                       &&(0\le z\le h_i),\label{eq:envelope-charge}\\
 c_i &>2(M_i+R_i^*)\bar{\mathcal L}+\upsilon_{\rm m} .\label{eq:envelope-floor}
\end{align}

A call fails when its returned price has maximum surplus above $t$.
We show its score then exceeds $c_i$. On a probe with child maximum
$d^*>t$ let $z=\mu\{e:d_e(y)\ge d^*\}$. A hit on this set makes all
winning options strictly better than the outside option, and each has
$x_e\ge y_e$. Equality implies a maximizing slot at $x$, with positive
feedback by the label contract. The local score before normalization
therefore gives the local term in \eqref{eq:envelope-charge}. When $z<h_i$,
every rank in $(z,h_i]$ passes a threshold strictly below $d^*$.
Choose the maximizing subprobability in the definition of $V_i(z)$.
By induction each corresponding child supplies a failing charge.
Shift the log at each offset by its floor loss to make it nonnegative.
Domination by the parent reference then gives at least the integrated
child credit, even if a smaller child reference was used. At an omitted
offset the possible missing positive score costs at most $\upsilon_{\rm m}$ per
child as justified below. Undoing the shifts costs at most
$\sum a_\ell L_{\ell-1}$ per probe. For $z\ge h_i$ the endpoint local
bound suffices. At a probe with $d^*\le t$ a winning slot has
$d_e(y)\ge t$ and nonnegative feedback, including at a tie with the
outside option; only shifts and normalization are charged.

A violating signed coordinate of a median violates on at least half
the probes. The bracketed credit is positive by \eqref{eq:envelope-charge}.
Normalization and shifting on all $r$ probes and the exit inequality
$\log(1-s_\ell+s_\ell P)\ge\log P-J_\ell$ cost at most $K_i$.
This proves the desired charge. At the leaf take the coordinatewise
median of the ancestral ordinary proposals with weights $\log B$.
If a signed slot violates the terminal threshold it was strictly above
the outgoing threshold on proposals of at least half the total weight:
on that much weight its signed posted price is at most the signed
median, and thresholds only increase. It therefore receives $b'$ there
and at least $b'/B$ elsewhere. In each phase the $G^{j-i}$ telescope
from state zero to a nonnegative final state. Initial uniform mass
$1/(2N)$ would grow by at least the product of the $A$'s, chosen
$\ge4N$. This contradicts unit total mass. In particular a failing probe
with $z<h_i$ cannot invoke a failing terminal leaf.

\paragraph{Finite verification.} The checker \path{certificates/transport/envelopes/check.py} tests boost admissibility by exact fractions
and evaluates the analytic quantities by closed decimal intervals.
The interval primitives widen each rounded endpoint by one ulp,
including the correctly rounded decimal logarithm and exponential.
Powers are integer products. Mass sums for the six probabilities round
up on a $10^{-26}$ grid. The program scans counts in increasing order
to integrate the smallest eligible count on each cell for each level.
For the charge test it rounds credit and rank capacity down and fills
the highest-credit cells in each suffix under total mass one. This
gives a feasible lower bound at each endpoint. At an interior point the
capacity of the partially available cell is affine; interpolation of
two endpoint allocations is feasible, realized by uniform density on
the available portions. Since $H$ is concave, the endpoint tests prove
\eqref{eq:envelope-charge} throughout. The checker also verifies \eqref{eq:envelope-floor}.

\paragraph{A common reference at a boundary.}
For the absolute cap we work on the finite set of descriptor atoms. At each deep offset first project the lifted envelope to these atoms. For each probe this projection dominates the projected transfer of the capped child, since projection preserves measure inequalities. Independently, the atomwise cap of Section~\ref{pr:join} dominates that same transfer: on a specified atom the child cap is multiplied by at most $x_0/(b')^q$ and integrated against rank mass at most one. Use the smaller of the projected envelope and the parent cap on each atom. It still dominates every required transfer, and its offset mass satisfies all the envelope estimates above. This induction leaves the local and first-offset charges unchanged. The shifted returns integrated in the charge proof are nonnegative, and the floor and exit expenses only decrease with the mass bounds.

At a lower entry use its capped nominal reference, including its incoming local law, on every repetition. Its mass is at most the quantity $U_{\rm low}$ of Lemma~\ref{pr:concat}(c): $M_0+R_0^*$ plus, if another run follows, the transported reserves of the boundary below. Replacing the envelope on a failing trial by this reference costs at most $U_{\rm low}\bar{\mathcal L}$ by the exit floors; on any trial the nominal score is at least $-U_{\rm low}\bar{\mathcal L}$. Inequality~\eqref{eq:envelope-floor}, strengthened by the choice of $\theta$ at the boundary below, leaves a positive gap. The boundary argument of Lemma~\ref{pr:concat} now applies with the least floor among the finitely many return fractions. Transporting the extra lower reference across upper levels uses the nominal reserve, so its mass and both cutoff estimates in that section are unchanged as upper bounds. At the first level the same gap applies across root trials.

\providecommand{\Bin}{\operatorname{Bin}}

\section{Envelopes and dual tests of the arity-six winner rows}\label{al:sec}

This appendix gives the executed references, the expenses and the finite tests of the two arity-six winner rows of Lemmas~\ref{pr:list-row} and~\ref{pr:ordered-row}. Both rows follow the construction of Appendix~\ref{app:envelopes} for the median rows. We describe what changes and how the checkers evaluate each quantity. The notation is that of Section~\ref{pr:analysis}: in state $i$ the row has scale $G^i$, top rank $h_i=(ZG^i-1)/(B-1)$, and $m_c$ cells $(u,W]$ of equal length $h_i/m_c$, each with a child state $j$, boost $b'=\beta G^{j-i}$ and multiplier~\eqref{pr:lambda}.

\subsection{Executed masses}\label{al:masses}

The executed reference of a call must dominate, on each of its $r$ probes, the transfer of the child's nominal reference by $\lambda\,d\pi$, and it must be dominated by the call's own nominal reference~\eqref{pr:nominal}. Each nominal component is a product of independent draws, so we normalize it by its coefficient and bound the density of the required transfer with respect to the product law. As in Appendix~\ref{app:envelopes}, there are six kinds of components. Kinds $0$ to $3$ live at offsets $\ell\ge2$: inherited tuples, tuples whose pivot is born at the present edge, and tuples whose pivot is born one, respectively at least two, edges ahead. Kinds $4$ and $5$ are the child-local tuples at offset one, without and with a present birth. Kinds $2$ and $3$ have $a=q+1$ draws, the others $a=q$.

For a cell $(u,W]$, a transferred rank $w$ in it and a number $z$ of draws among the top $w$ of the parent law, the normalized density of a transferred component is at most
\[
 d_z=\frac{\lambda(b')^q}{x_0}\Bigl(\frac{1/b'-u}{1-u}\Bigr)^{a-z}\times
 \begin{cases}G^j/(h_jU_G)&\text{kind }2,\\ 1&\text{kinds }0,1,3,\end{cases}
 \qquad
 d_z=\frac{\lambda M_j\,d'_z}{o\,x_0}\quad\text{(kinds 4, 5)},
\]
where $d'_z$ is the density of the child's tuple law (Lemma~\ref{pr:tuple}) on tuples with $z$ draws in the top $W$, computed from the count densities of the second law of Lemma~\ref{pr:tuple} by the thinning formula $d'_z=\EE v_{z+Y}$ with $Y\sim\Bin(q-z,(W-u)/(1-u))$, or $d'_z=(b')^z((1-b'u)/(1-u))^{q-z}$ for the product law. Appendix~\ref{app:envelopes} proves these bounds; they use only~\eqref{pr:admissible} and the fact that the non-top multiplier divided by $b'$ decreases in $w$. Every normalized density is at most one by Lemma~\ref{pr:reserve}.

The executed reference is the pointwise maximum over probes of the required densities. Its normalized mass is bounded level by level. For a level $v\in(0,1)$ call a pair (cell, count $z$) \emph{eligible} if $d_z\ge v$. The integrand exceeds $v$ only on tuples for which some eligible pair is realized, and the measure of this event, maximized over probes, is at most the least of three numbers: one; $r\sum_z T_z(W_z)$, or $r\sum_zJ_z(W_z)$ for kinds with present birth, where $W_z$ is the largest right endpoint of an eligible cell with count $z$; and $r$ times the sum over cells of $J_z(W)-J_z(u)$ for the least eligible count $z$ of the cell, multiplied by the density cap for kinds without present birth; for these kinds the last bound controls the expected integral of the eligibility indicator against $\pi$, which is what the mass bound uses (Appendix~\ref{app:env-mass}). Here
\[
 T_z(W)=\Pr(\Bin(a,W)\ge z),\qquad J_z(W)=\int_0^WT_z(w)\,dw=\frac{\EE(\Bin(a+1,W)-z)_+}{a+1}.
\]
Integrating over $v$ gives an upper bound $E_k$ on the normalized executed mass of kind $k$, valid for every component of that kind. The executed deep mass at offset $\ell$ is then bounded by
\[
 a_1=o\,x_0\,(E_4+f_iE_5),\qquad a_\ell=o\,x_0^\ell\Bigl(E_0+f_iE_1+\frac{FU_G}{G^i}\Bigl(\beta E_2+\sum_{k=2}^{\ell-1}\beta^kE_3\Bigr)\Bigr)\ (\ell\ge2)
\]
for the list row, with density cap $f_i=F/h_i$, and the sum of all offsets by the corresponding geometric series. For the ordered row the pivot coefficients are uniform in $k$ (Section~\ref{pr:rows}), there are five kinds (kinds $2$ and $3$ merge), and
\[
 a_1=o\,x_0\,(E_3+C_iE_4),\qquad a_\ell=o\,x_0^\ell\Bigl(E_0+C_iE_1+C_iE_2\sum_{k=1}^{\ell-1}\beta^k\Bigr)\ (\ell\ge2),\qquad C_i=\frac F{\kappa G^i}.
\]

\paragraph{Expenses.} The expense of Lemma~\ref{pr:accounting} is computed from these masses with the floors $\mathcal L_\ell$ of Section~\ref{pr:analysis}: the offsets $1$ to $6$ individually, with exit fractions $s_1,s_2,s_3$ and then $s_\infty$, and the remaining mass at the rate $-r\log(1-s_\infty)-\log s_\infty$.

\subsection{The list row}\label{al:list}

The data of the list row are $q=6$, $K=24$, $r=9943$, $m_c=192$, the rationals $B,\kappa,\rho,\eta,o,G,F,\alpha$ and $s_0,s_\infty,s_1,s_2,s_3$, and for each state the local mass $M_i$, the scale $\gamma_i$ of the target~\eqref{pr:target} and the allowance $P_i$. The checker evaluates the masses of Section~\ref{al:masses} with $512$ equally spaced levels, each level rounded so as to enlarge the bound. It verifies the expense bound $K_i+10^{-3}<P_i$ and the entry inequality $\gamma_i/2-P_i>2(M_i+R_i^*)\bar{\mathcal L}+10^{-3}$, with $R_i^*$ from~\eqref{pr:nominal}.

For the dual test the profile is $l(z)=\log(1+\eta)-(\log(1+\eta)-\log(1-\eta))(1-z)^6$, so $d'_C=M_i(\log(1+\eta)-\log(1-\eta))((1-u)^6-(1-W)^6)$ and $L_i^*=M_il(h_i)$. The checker rounds $d'_C$ up and $c'_C$ and $\min(m_C,d'_C/b'_C)$ down to rationals with denominator $10^{26}$. Rounding in these directions can only lower the left side of~\eqref{pr:dual}. Each summand $-[d'_C-\mu_C(c'_C-v)_+]_+$, with $\mu_C=\min(m_C,d'_C/b'_C)$, is a piecewise linear function of $v$ with breakpoints $c'_C-d'_C/\mu_C$ and $c'_C$. The checker sweeps all breakpoints in increasing order with exact rational slopes and records the least value of the left side of~\eqref{pr:dual} over $v\ge0$. This minimum, plus $L_i^*$ in interval arithmetic, times $r$, exceeds $\gamma_i$; the printed charge slack is the excess. Since every $c'_C$ is positive for these data, the minimum over all breakpoints bounds the minimum over the test points of (H3).

For (H4) the checker computes the largest shortfall $\Xi=\max_C\lambda_C(P_j-\alpha\gamma_j)$, which is nonpositive for all states, so (H4) is vacuous. The checker nevertheless finds the least grid point $a_0$ with $M_iS(a_0)\ge\max(\Xi,0)$ and verifies that the cells above $a_0$ without shortfall and with credit at least that of every cell with shortfall have total capacity above one.

\subsection{The ordered row}\label{al:ordered}

The data of the ordered row are $q=6$, $K=24$, $r=10093$, $m_c=168$, $n_{\rm ord}=11$, the rationals $B,\kappa,\rho,\eta,o,G,F$ and $s_0,s_\infty,s_1,s_2,s_3$, then for each state the local mass $M_i$, the per-probe credit $b_i$ and the allowance $K_i$, and finally $W_1,\ldots,W_5$ and $\tau_1,\ldots,\tau_5$; the checker sets $W_6=1-W_5,\ldots,W_{11}=1$ and $\tau_6=\frac12$, $\tau_{12-l}=1-\tau_l$, and verifies that both sequences increase strictly. The density cap is $C_i=F/(\kappa G^i)$. The masses of Section~\ref{al:masses} are integrated exactly over density levels: the checker sorts the pairs (cell, count) by decreasing $d_z$ and adds the contribution of each interval between consecutive values, so no level grid is needed. It verifies that the expense is below $K_i$, that $c_{i,1}=r\tau_1b_i-K_i>10^{-3}$, and, for state zero, that $c_{0,6}>2(M_0+R_0^*)\bar{\mathcal L}+10^{-3}$ with $R_0^*$ from~\eqref{pr:nominal}.

\paragraph{The graded dual.} Write $\mathsf Q_{C,k}=\lambda_C(c_{j,k}-10^{-3})_+$ for $1\le k\le11$ and $\mathsf Q_{C,0}=0$. The checker rounds these credits and the local terms $M_i[H_6(W)-H_6(u)]G_k$ down to integers in units of $10^{-40}$, with $G_k=\log(1+\eta(1-2W_k))$, and verifies that $G_k$ decreases and $\mathsf Q_{C,k}$ increases in $k$. For each cell the term
\[
 \phi_C(y)=\min_{0\le k\le11}\Bigl\{M_i[H_6(W)-H_6(u)]G_k+C_i(W-u)(\mathsf Q_{C,k}-y)_+\Bigr\}
\]
of~\eqref{pr:piece} is the lower envelope of twelve functions, each constant beyond its credit. The checker computes this envelope from the largest grade downwards. On $[\mathsf Q_{C,k},\mathsf Q_{C,k+1}]$ the minimum is the least of the constant $M_i[H_6(W)-H_6(u)]G_k$ and the affine function inherited from the higher grades, so the envelope has at most one breakpoint in each such interval. The checker records the breakpoints as events and sweeps $y$ upwards in exact integer arithmetic, maintaining the slope of $y+M_i(1-h_i)^6G_{11}+\sum_C\phi_C(y)$. Its least value exceeds $b_i$ by the printed margin. The final slope is one, which confirms that the function increases beyond the last event.

The function \texttt{ledger} of each checker also verifies the rate and slope inequalities $\varpi<\log A_*/\log r$ and $\hat\varpi<\log(\beta^{q+1}/\rho)/\log r$ of Table~\ref{pr:table}.

\providecommand{\Bin}{\operatorname{Bin}}

\section{Envelopes and certificates for the signed rows}\label{as:section}

This appendix proves Lemmas~\ref{sg:nominal} and~\ref{sg:envelope} and
describes the three exact certificates for the signed rows. Notation is that
of Section~\ref{sg:sec-rows}. The construction follows
Appendix~\ref{app:envelopes}; the differences are the rates, which enter the
coefficients of the local transfers, and the strict boosts of rule (B).

\subsection{Nominal references and executed envelopes}\label{as:envelopes}

\paragraph{Lifted positions.}
Within one call in state $i$ we represent slot draws by points of $(0,1]$. Fix
a copy of $(0,1]$ in which slot $s$ owns an interval of length $\mu_s$. On each
probe the layout by decreasing $d_s(Y)$ translates every slot interval to its
position in that probe's order, so a point has a rank position on every probe
and the uniform law is preserved. A tuple is a vector of $q$ independent
uniform points, and a pivot not yet born is one further independent point. A
measure on these points with density $\Psi$ projects to a measure on slot
tuples, with density the conditional expectation of $\Psi$ given the slots.
Since a conditional expectation of a maximum is at least the maximum of the
conditional expectations, the projection of a pointwise maximum of lifted
densities dominates each projected density. The mass is unchanged by
projection.

At a rank $w$ in band $j$ of a probe, the child law $\mu'$ has lifted density
$b=b_{ij}$ on the boosted points and $(1-ba_0)/(1-a_0)$ elsewhere. Divided by $b$,
the factor of a point is $1$ on the boosted part and
$T'=(1/b-a_0)/(1-a_0)$ elsewhere. With full boosts $a_0=w$, the boosted part is
$(0,w]$ in the probe's order, and $T'\le T_{ij}$ because $(1/b-w)/(1-w)$
decreases in $w$ and $w\ge u_{ij}$. With strict boosts $a_0\le w$.

\paragraph{Nominal coefficients.}
The nominal deep reference of a call in state $i$ consists of the following
components, each a product of independent draws from $\mu$ times a constant.
At offset $\ell\ge1$ there is an inherited component on $q$ draws, and for each
$0\le k<\ell$ a component with one additional draw for a pivot born $k$ edges
ahead. The coefficients are, for rule (L), with one component per rate,
\[
 o_\theta x_0^\ell\quad\text{(inherited)},\qquad
 o_\theta x_0^\ell\,\frac{\bar f}{g_i}\cdot\begin{cases}F^*_i,&k=0,\\ \beta^k,&k\ge1,\end{cases}
 \qquad (o_1\text{ for rate }1,\ o_\chi\text{ for rate }\chi),
\]
and for rule (B)
\[
 x_0^\ell\cdot\begin{cases}O_i,&\ell=1,\\ o,&\ell\ge2\end{cases}
 \quad\text{(inherited)},\qquad
 x_0^\ell\beta^k\frac{\bar f}{g_i}\cdot
 \begin{cases}D_i^*,&k=0,\ \ell=1,\\ o',&k\ge1,\ \ell=k+1,\\ o,&\ell\ge k+2.\end{cases}
\]

\begin{proof}[Proof of Lemma~\ref{sg:nominal}]
\emph{Mass.} For rule (L) the masses sum, using $F^*_i\le1$ and
$\sum_{\ell>k}x_0^\ell\beta^k=x_0\rho^k/(1-x_0)$, to at most
$o\frac{x_0}{1-x_0}\big(1+\frac{\bar f}{g_i}(1+\frac\rho{1-\rho})\big)=R_i^*$. For rule
(B), $D_i^*\le O_i\le o$ and $o'\le o$ since $F_{ij}\le1$, and the same sums
give $R_i^*$. At a fixed offset $\ell$ every coefficient is at most $o\rho^\ell$
for the inherited component and at most $o\rho^\ell\bar f/g_i\le o\bar f\rho^\ell$
for each of the $\ell$ birth components, since $x_0^\ell\beta^k=\rho^\ell\beta^{k-\ell}
\le\rho^\ell$ for $k<\ell$ and $g_i\ge1$. Hence the mass at offset $\ell$ is at
most $o(1+\ell\bar f)\rho^\ell\le o(1+\bar f)(1+\ell)\rho^\ell$. Each component
is by construction a constant times a product of $q$ or $q+1$ independent draws.

\emph{Local transfers.} Consider the child's local reference $\sigma_j$ after a
transfer at rank $w$. Relative to the parent's product, the child tuple law has
lifted density $b^{\#\text{boosted}}\prod_{\text{unboosted}}(1-ba_0)/(1-a_0)$, and
$\sigma_j$ has the additional density $M_j/\theta_e$. Multiplying by
$\lambda_{ij}=x_0/b^q$ gives $x_0(M_j/\theta_e)\prod_{\text{unboosted}}T'$. Under
rule (L) the rate is $\chi$ exactly when all $q$ points are boosted, and then
the density is $x_0M_j/\chi\le x_0o_\chi$; otherwise at least one point is
unboosted and the density is at most $x_0M_jT_{ij}\le x_0o_1$. Under rule (B)
the marks are the boosted points by Lemma~\ref{sg:bands}; with $k$ marks the
density is at most $x_0M_jb^{k-q}/\theta_k=x_0m_{ijk}\le x_0O_i$, since unboosted
factors are at most one before division by $b$. Integration against $\pi$,
which has mass at most one, preserves these bounds for inherited thresholds.
If the transfer creates a pivot, the child experts carry the slot at rank $w$
as pivot. Lift this slot to an independent point whose rank position is $w$.
The density of $\pi$ is at most $f_{ij}=F_{ij}\bar f/g_i$, which gives the factor
$F_i^*\bar f/g_i$ under rule (L) and the coefficient $D_i^*\bar f/g_i$ under rule (B).

\emph{Deep transfers.} A child nominal component at offset $\ell-1$ has a
constant density with respect to the child's product law. Each of its points
costs at most $b$ relative to the parent's product, since the unboosted
multiplier is at most one. For $q$ points this cancels against $\lambda_{ij}$ and
leaves the factor $x_0$. A component with an unborn pivot has $q+1$ points and
leaves $x_0b$, and $b\bar f/g_j=\beta \bar f/g_i$. Thus the child's coefficient
$o_\theta x_0^{\ell-1}(\bar f/g_j)\cdot(F^*_j$ or $\beta^{k-1})$ becomes at most
$o_\theta x_0^\ell(\bar f/g_i)\beta^k$ with $F^*_j\le1$, and the child's inherited
coefficient becomes $o_\theta x_0^\ell$. A pivot born at this probe for a deep
component adds the rank density $f_{ij}\le F^*_i\bar f/g_i$. For rule (B) the same
computation maps the child's coefficients $O_j\le o$, $D^*_j\le o'$ and $o$ to
the listed parent coefficients. All bounds hold uniformly in $j$ and $w$,
which proves domination for every allowed $\pi$, also when $\pi$ depends on the
probe outcome.
\end{proof}

\paragraph{Eight lists.}
For a state $i$ and each band $j$ write $u=u_{ij}$, $\bar w=\bar w_{ij}$, $f=f_{ij}$,
$T=T_{ij}$, and for $a\in\{q,q+1\}$ and $0\le k\le a$
\[
 \tau=T^{a-k},\qquad m=\int_u^{\bar w}\Pr\big(\Bin(a,w)=k\big)\,dw .
\]
For rule (B) put also $H^*_k=\max_{0\le l\le k}m_{ijl}$. Each list collects one
(height, mass) pair for every band and every count. The heights are bounds on
normalized lifted densities, and $k$ counts points below the rank.

Each list bounds the executed mass of one kind of deep component, listed in
the last column of the table below. A component carried from a child is a
lifted density on $q$ points, or on $q+1$ points if a pivot is not yet born,
and on a given probe its height depends only on the band of the transferred
rank and on how many of the points lie below that rank, that is, are boosted
under full boosts. Under strict boosts this description holds after the
refinement in the proof of Lemma~\ref{sg:envelope}, which replaces the boosted
set by the initial interval $(0,w]$ without decreasing the bound.
The mass of the band and the binomial law of this count give the mass $m$
attached to each height; a present birth places the pivot at the transferred
rank, so its rank density $f$ enters the height instead of the mass. The two
rate rules need different lists because the rate divides the local density in
different ways: under rule (L) only the all-boosted event is divided by $\chi$,
which separates lists 6 and 7 from lists 4 and 5, while under rule (B) the
local density depends on the number of marks through $m_{ijk}$, and the offsets
$\ell=1,2$ carry the separate coefficients $O_i$, $D^*_i$ and $o'$ of the
nominal reference.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\small
\begin{tabular}{cclll}
\toprule
list&$a$&rule (L)&rule (B)&component\\
\midrule
0&$q$&$(\tau,mf)$&$(\tau O_j,mf)$&inherited, offset $\ge2$ (L) or $=2$ (B)\\
1&$q$&$(\tau f,m)$&$(\tau fO_j,m)$&present birth, same offsets\\
2&$q{+}1$&$(\tau F_j^*,mf)$&$(\tau D_j^*,mf)$&birth one edge ahead ((B): offset $2$ only)\\
3&$q{+}1$&$(\tau,mf)$&$(\tau,mf)$&all other future births\\
4&$q$&$(M_j\tau,mf)$, $k<q$&$(H^*_k,mf)$&local child, inherited\\
5&$q$&$(M_j\tau f,m)$, $k<q$&$(fH^*_k,m)$&local child, present birth\\
6&$q$&$(M_j/\chi,mf)$, $k=q$&$(\tau,mf)$&(L) local, all boosted; (B) inherited, offset $\ge3$\\
7&$q$&$(M_jf/\chi,m)$, $k=q$&$(\tau f,m)$&(L) local, all boosted; (B) present birth, offset $\ge3$\\
\bottomrule
\end{tabular}
\end{center}

For each list put
\[
 E_l=\min_{v\ge0}\Big(v+r\sum_{(\text{height},\,m')\in\text{list }l}m'(\text{height}-v)_+\Big).
\]
With $t_0=ox_0/(1-x_0)$ define
\begin{align*}
 R_i&=x_0\sum_{l=4}^7E_l+t_0x_0(E_0+E_1)
     +\frac{ox_0\bar f\rho}{g_i(1-x_0)}\Big(E_2+\frac\rho{1-\rho}E_3\Big)
     &&\text{(rule (L))},\\
 R_i&=x_0(E_4+E_5)+x_0^2\big(E_0+E_1+t_0(E_6+E_7)\big)
     &&\text{(rule (B))},\\
 &\quad+\frac{x_0\bar f\rho}{g_i}\Big(E_2+E_3\Big[t_0+\frac\rho{1-\rho}(o'+t_0)\Big]\Big).
\end{align*}

\begin{proof}[Proof of Lemma~\ref{sg:envelope}]
For each nominal deep component, take on the lifted space the pointwise maximum
over the $r$ probes of the lifted densities of the transferred child nominal
components, using on each probe the subprobability $\pi$ actually used there
(zero on probes without transfer), and project. By the remarks on lifted
positions this dominates each probe's transfer, hence also the transfers of
the smaller executed child references. By Lemma~\ref{sg:nominal} it lies below
the nominal component. It remains to bound its mass.

Divide each component by a divisor that leaves in the heights the coefficient
factors of the child. Under rule (L) divide by $x_0$ at offset one, by
$o_\theta x_0^\ell$ for inherited and present-birth components, and additionally
by $\beta^k\bar f/g_i$ for a pivot born $k\ge1$ edges ahead. Under rule (B) divide
by $x_0$ for lists 4 and 5, by $x_0^2$ for lists 0 and 1 (the factor $O_j$ is in
the heights), by $ox_0^\ell$ for lists 6 and 7 at offset $\ell\ge3$, by
$x_0^2\beta\bar f/g_i$ for list 2 (the factor $D^*_j$ is in the heights), and for
list 3 by $x_0^\ell\beta^k\bar f/g_i$ times the coefficient $o'$ or $o$ of the table.
Summing the divisors over the offsets and birth levels gives the coefficients of
the $E_l$ in $R_i$. Fix a component and a level $v\ge0$. For probe $p$ let
$\Psi_p$ be its normalized lifted density. The maximum of $r$ numbers is at most
$v$ plus the sum of their excesses over $v$, so the mass is at most
$v+\sum_p\EE(\Psi_p-v)_+$. For components without present birth,
$\Psi_p=\int\phi_w\,d\pi_p(w)$, where $\phi_w$ is the normalized density at rank
$w$. Since $\pi_p$ has mass at most one, $(\int\phi_w\,d\pi_p-v)_+\le
\int(\phi_w-v)_+\,d\pi_p$, and $d\pi_p\le f\,dw$ on each band; dropping the
restriction to ranks above $z$ only increases the bound. For components with
present birth the rank is the position of the pivot point, so $\Psi_p$ is at
most $f\phi_w$ evaluated there, and the expectation over the pivot point is an
integral $dw$ over the bands. Under the uniform law the number of points below
rank $w$ is $\Bin(a,w)$. Each probe contributes the same form of bound, which
gives the factor $r$.

It remains to bound $\phi_w$ by the heights. Under full boosts each unboosted
point contributes a factor at most $T$, which gives $\tau=T^{a-k}$ times the
coefficient ratio. That ratio is $1$ in lists 0, 1, 3, it is $F^*_j\le1$ for the
child's present-birth coefficient in list 2, and in the local lists it is
$M_j$, divided by $\chi$ exactly when all $q$ points are boosted. Under strict
boosts consider first lists 0, 1, 2, 3, 6, 7. Each point has normalized factor
$X=1$ with probability $a_0$ and $X=T'$ otherwise, with mean $1/b$. Refine $X$
by splitting the value $T'$ between $1$ and $(1/b-w)/(1-w)$ while preserving the
conditional mean; this is possible since $(1/b-w)/(1-w)\le T'\le1$. The refined
factor $X'$ equals one with probability $w$ and $(1/b-w)/(1-w)\le T$ otherwise.
Doing this independently for the points, the product of the $X'$ has
conditional mean the product of the $X$. Conditional Jensen for the convex
function $x\mapsto(cx-v)_+$, $c\ge0$, shows that replacing $X$ by $X'$ does not
decrease $\EE(\phi_w-v)_+$, and the refined law is the binomial one used in
the lists. In the local lists 4 and 5 the density with $k$ marks is at most
$m_{ijk}\le H^*_k$. The number of marks is $\Bin(q,a_0)$, which is
stochastically below $\Bin(q,w)$, and $H^*$ is nondecreasing in $k$.

Taking the least $v$ gives $E_l$ for each component. Summing over offsets and
rates with $\beta x_0=\rho$ gives $R_i$. For rule (L) the inherited and
present-birth components at offsets $\ell\ge2$ contribute
$\sum_{\ell\ge2}ox_0^\ell=t_0x_0$ times $E_0+E_1$; births one edge ahead
contribute $\sum_{\ell\ge2}ox_0^\ell\beta \bar f/g_i$ times $E_2$, and later births
$\sum_{k\ge2}\sum_{\ell>k}ox_0^\ell\beta^k\bar f/g_i$ times $E_3$. For rule (B) offset
two contributes $x_0^2(E_0+E_1)$ with $O_j$ in the heights, offsets $\ell\ge3$
contribute $\sum_{\ell\ge3}ox_0^\ell=x_0^2t_0$ times $E_6+E_7$, the birth with
$k=1,\ell=2$ contributes $x_0^2\beta \bar f/g_i=x_0\bar f\rho/g_i$ times $E_2$ with $D^*_j$
in the height, and the remaining births contribute $x_0\bar f\rho/g_i$ times
$t_0+\frac\rho{1-\rho}(o'+t_0)$ times $E_3$.
\end{proof}

\paragraph{The dual test for list rows.}
For a list row in state $i$, with the profiles of Section~\ref{sg:sec-rows},
the cells of Lemma~\ref{pr:charge-test} are the bands $j$, with
\[
 m_j=f_{ij}(\bar w_{ij}-u_{ij}),\quad d'_j=M_i\big(l_i(\bar w_{ij})-l_i(u_{ij})\big),\quad
 c'_j=\lambda_{ij}\big((1-\alpha)\gamma_j-P_j\big),\quad
 b'_j=\lambda_{ij}(1-2\alpha)\gamma_j ,
\]
and $L_i^*=M_il_i(h_i)$. The dual tests are
\begin{equation}\label{as:dual}
 L_i^*+v-\sum_j\Big[d'_j-\min\big(m_j,d'_j/b'_j\big)\,(c'_j-v)_+\Big]_+>\frac{\gamma_i}r
 \qquad(v=0\ \text{and}\ v=c'_j\ \text{for every}\ j),
\end{equation}
and the cutoff test requires, when $D_0=\max_j(b'_j-c'_j)_+>0$, that the cells
with $c'_j$ larger than every $c'$ of a cell with $b'>c'$, and with
$M_iS(u_{ij})\ge D_0$, have total capacity $\sum m_j>1$. The smallest $u_{ij}$
among those cells is then a valid cutoff.

\subsection{The three certificates}\label{as:certificates}

The certificates are in \path{certificates/signed_fp}, \path{certificates/signed_fp4}
and \path{certificates/signed_lp}. Each consists of a checker \texttt{check.py}
and a data file, uses only the Python standard library, and runs with
assertions enabled, from the repository root, as
\texttt{python3 -I certificates/<dir>/check.py}. All arithmetic is exact in
rational numbers, with the decimals of the data read literally. Logarithms of
$y\ge1$ are bounded by reducing to $[1,2]$ by powers of two and summing
$2t^j/j$ over odd $j\le39$, $t=(y-1)/(y+1)$; the tail is between $0$ and
$2t^{41}/(1-t^2)$, and $\log2$ is bounded the same way. The integral of
$\Pr(\Bin(a,w)=k)$ from $0$ to $z$ is $\Pr(\Bin(a+1,z)>k)/(a+1)$. Each $E_l$ is
computed at the height where $r$ times the cumulative mass in decreasing order
of height reaches one, or at $v=0$ if it never does; this minimizes the
piecewise linear objective, and any $v$ gives an upper bound. Polynomial sign
conditions are checked in the Bernstein basis: nonnegative coefficients prove
nonnegativity, and the coefficients on subintervals are obtained by repeated
adjacent averaging (de Casteljau subdivision).

\paragraph{The list rows $\mathsf S_6$, $\mathsf S_5$
(\texttt{certificates/signed\_fp}).}
The file \path{data} contains, for each arity, the parameters
$q,K+1,r,B,\omega,\rho,\eta,\bar f,\alpha,\theta_{q-2},\theta_{q-1},\theta_q$, the roots,
then $g_i$, $M_i$, $\gamma_i$ and the matrix $F_{ij}$. The checker
\begin{itemize}[leftmargin=*]
\item builds $w^\circ$ from the roots by Lemma~\ref{sg:shape}(b), checks positive
normalization, $w^\circ_q=0$ and nonnegative prefix sums, that the ratios
$\tau_j$ are nonincreasing and that $w^\circ_j=0$ implies $w^\circ_{j+1}=0$;
\item checks $\eta\chi S_*<1$, the positivity condition
$\eta\chi S_w^+<1$ for the perturbed weights,
$\eta\zeta(S_*+1)/(1-\eta\chi S_*)<10^{-9}$, computes upper estimates $C_k$ and
checks that they are nondecreasing, and computes the lower estimate $A_+$;
\item checks that $B_0$ is nondecreasing and concave on $[0,h_K]$, $h_K<1$, that
the polynomial \eqref{sg:tangent-pol} is nonnegative on $[0,1]$, and that each
$\Lambda_k$ is nondecreasing on $[0,p_i]$;
\item checks the band conditions of Section~\ref{sg:sec-rows}, computes the eight
lists for rule (B), $R_i$, $R_i^*$ and the expense bound
$P_i\ge M_i(\log r+r\eta\cdot10^{-12})+R_i(\log r+r\bar L_{\rm sg})+.002$ rounded up on
the grid $10^{-19}$, and checks $\gamma_i/2-P_i>2(M_i+R_i^*)\bar L_{\rm sg}+.002$ and
$\gamma_i/(2\cdot10^9)<.0005$;
\item checks the cutoff test and \eqref{as:dual} at all seven test values in
each state, and checks that $\log A_*/\log r$ exceeds the row rate given in
Table~\ref{sg:tab-rows}.
\end{itemize}
It also checks the rates of the winner rows and the exponent lines of the
fixed-point schedule. Output:
\begin{verbatim}
arity 6 tests 42 minimum slack times 10^6 >= 4939
arity 5 tests 42 minimum slack times 10^6 >= 4978
verified upper line 26.159 2.935
verified upper line 26.264 2.301
verified upper line 26.322 2.014
verified upper line 24.731 3.605
verified upper line 27.168 3.001
\end{verbatim}
The slack is $r$ times the margin in \eqref{as:dual}, minimized over test
values and states.

\paragraph{The median row $\mathsf S_4$ (\texttt{certificates/signed\_fp4}).}
The file \path{bands} contains three blocks, for arities $6,5,4$, each with
$q,K+1,r,B,\omega,\rho,\eta,\bar f,\chi$, the roots, then $g_i$, $M_i$, $c_i$ and
$F_{ij}$. The fixed-point schedule uses only the block of arity four; the other
two blocks and the final lines of output concern an alternative schedule and
are not used. For each block the checker builds $w^\circ$ from the roots and
the perturbed weights $w$ with $\zeta=10^{-10}$, computes $V_{w^\circ}$ by
Lemma~\ref{sg:moment}(b) and $V'=(1-\zeta)V_{w^\circ}+\zeta$, checks
$0<\eta\chi S_w\le\eta\chi S_w^+<1$, the band conditions and $0<p_i<1$, computes
the eight lists for rule (L), $R_i$ and $R_i^*$, checks \eqref{sg:floor}, and
checks \eqref{sg:credit} at $z=0$ and $z=\bar w_{ij}$ with the greedy allocation,
with $K_i$ computed from the upper bound on $\log r$ and
$\varepsilon_{\rm sg}=10^{-12}$. It checks the row rate. Output:
\begin{verbatim}
arity 6 tests 42 minimum slack times 10^6 >= 4888
arity 5 tests 42 minimum slack times 10^6 >= 4975
arity 4 tests 30 minimum slack times 10^6 >= 4977
Power bound 27.421 2.516 verified
Power bound 27.489 2.112 verified
Power bound 27.550 1.806 verified
Power bound 25.907 3.449 verified
Power bound 27.770 3.001 verified
\end{verbatim}

\paragraph{The linear-programming row (\texttt{certificates/signed\_lp}).}
The file \path{bands} contains $q,K+1,r,B,\omega,\rho,\eta,\bar f,\chi$, the weights
$w$, then $g_i$, $M_i$, $c_i$ and $F_{ij}$. The checker verifies
\eqref{sg:lp-prefix}; the Bernstein coefficients of $P_w$ on $[0,1/4]$ are
positive and nonincreasing, which proves \eqref{sg:lp-shape} there. On $2048$
equal pieces of $[0,1]$ it bounds the negative part of $P_w$ by that of its least
coefficient, giving $\int|P_w|=1+2\int(P_w)_-\le1.001754$. It raises $P_w$ to
degree eight, subtracts $9c_9(1-z)^8$, bounds the absolute value on each piece
by the largest absolute coefficient, and checks that the cumulative sum stays
below $\varphi(1-(1-a)^6)$ at every subdivision point $a$; between points the
cumulative bound is linear and the right side is concave, which proves
\eqref{sg:lp-approx}. It then checks $\bar w_{ij}\le1/4$ and the other band
conditions, computes $V'=(s+\varphi)^2$ from Lemma~\ref{sg:moment}(b), checks
$0<\eta\chi S<1$ with $S=S_w+\varphi$, the eight lists for rule (L),
\eqref{sg:floor} and \eqref{sg:credit} with $\varepsilon_{\rm sg}=10^{-8}$, the
bounds $\log A_*/\log r>.04407$ and $\log(\beta^7/\rho)/\log r>.836$ that give the
row rate $\varpi=.04407$ and a slope $\hat\varpi>.836$. It also checks the
parameter inequalities used by Lemma~\ref{pc:lp-signed} and the ledger of the
linear-programming schedule. Output:
\begin{verbatim}
Upper bounds in millionths, integrated difference and negative excess 48125 1754
arity 6 tests 42 minimum slack times 10^6 >= 4948
Lower expansion sum 5000149019/5000000000
Total exponent before logs at most 33.146
\end{verbatim}

\section{A fixed number of sequential tapes}\label{aq:section}

The linear-programming implementation keeps, at each of the
$O(\log(N+2))$ activation depths, a constant number of logical
sequential tapes, together with shared work tapes and temporary lists.
This appendix gives the uniform simulation used to interleave them on a
constant number of physical tapes, and records the cost of sorting.

\begin{lemma}[Tape simulation and sorting]\label{aq:tapes}
\begin{enumerate}[label=(\alph*)]
\item A computation that performs $T'$ operations on $k$ logical
sequential tapes, each holding records of a bounded number of scalars
and short fields and each of length polynomial in $N$, can be simulated
on a constant number of physical tapes in $\softO(kT')$ operations,
where $\softO$ hides powers of $\log(T'+N+2)$.
\item A list of $n$ such records stored on a tape can be sorted by a key
computed from each record in $O(1)$ operations, in $O(n\log(n+2))$
operations on three tapes.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), represent each logical tape head by a current record and two
stacks for the two sides, supplying blanks when a side is empty. A move
of the head is a pop from one stack and a push onto the other. For $k$
stacks arrange storage on one physical tape in bands of levels
$i=0,1,\ldots$, with room in band $i$ for each stack for a constant
number of consecutive runs of $2^i$ records. Within a stack, small
levels hold the records nearest its top. Keep one to three runs per
level below the last occupied level, and at most three at the last. A
push or a pop changes the number of runs at level zero by one. When a
level reaches four runs, join its bottom two runs and push that run to
the next level, leaving two. When a level becomes empty while higher
levels are occupied, pop one run from the next level and split it into
two runs, in order. Empty top levels need no repair. These steps only
move and copy records. A carry or refill between levels $i$ and $i+1$
costs $O(k2^{i+1})$ sequential steps apart from short control: scan from
the origin through these bands, using a work tape for the copies, and
return. Newly used bands are initialized within the same budget. A short
table records the last occupied level of each stack.

Between two transfers from level $i$ that request a change at level
$i+1$, there have been at least two unit changes at level $i$, since a
transfer leaves two runs there. The first transfer also needs at least
two changes, starting from empty stacks: an overflow needs four runs, and
a refill requires that a higher level was supplied earlier. By
induction over the levels, $T'$ elementary stack changes produce at most
$T'/2^{i+1}$ transfer requests at level $i$, summed over all stacks. Each
costs $O(k2^{i+1})$, and there are $O(\log(T'+2))$ levels, so the total is
$O(kT'\log(T'+2))$. Initial writes count as pushes. Scans of the short
table and the assembly of a record field by field cost polylogarithmic
work per step. Contents discarded at the end of an epoch are cleared by
popping, which is charged to their insertion.

For (b), use merge sort with runs of doubling length, distributing runs
alternately to two tapes and merging them back. Each of the
$\lceil\log_2(n+1)\rceil$ passes reads and writes every record once and
computes $O(1)$ keys per comparison.
\end{proof}


\section{On the model of computation for linear programming}\label{app:model}

Our linear-programming bound, like the strongly polynomial algorithm of
OpenAI~\cite{openai2026} on which it builds, counts operations in the
\emph{arithmetic model} of Section~\ref{hs:models}. Scalars are
manipulated by exact addition, subtraction, multiplication, division by
a nonzero scalar, comparison and copying, each at unit cost; the only
constants are those built from $0$ and $1$; discrete control is charged
at bit cost; and large collections are accessed sequentially. For
rational input the intermediate numbers have binary length polynomial
in the input length. This is the standard setting for strongly
polynomial algorithms~\cite{Tardos1986,Megiddo1983,GLS1988}: the number
of elementary arithmetic operations must be bounded by a polynomial in
the dimension, and on rational input the numbers that occur must have
size polynomial in the input size~\cite{GLS1988}.

The arithmetic model charges unit cost also for operations on long
numbers that an algorithm builds itself. In particular it permits
\emph{integer packing}: many short records can be stored in one scalar,
appending a bit by doubling and adding, and read back by comparisons
with powers of two, without any floor operation, so that one unit-cost
operation acts on many records at once. Lemma~\ref{hs:packed} uses this.
Unit-cost arithmetic on long integers is known to be
powerful~\cite{HartmanisSimon1974,Schonhage1979,BertoniMauriSabadini1985}.
When the goal is an explicit exponent, it is natural to ask whether the
exponent should instead be measured in a model that charges such work
by its bit length, so that the degree is an exponent of the running
time.

This appendix explains why we nevertheless state the linear-programming
result in the arithmetic model. Every alternative we know of fails at
least one of three requirements stated below, and the obstruction comes
from the algorithm of~\cite{openai2026} itself. The fixed-point result
is unaffected: Theorem~\ref{thm:fp-main} is stated in a finite-word
model that charges every number by its length.

\subsection{Requirements}

In this appendix $\gamma$ denotes a candidate exponent and $k$ a
constant, and
\[
  F_{\gamma,k}(m,n)=(m+1)^\gamma\log^k(m+2)+(m+n+2)^9 .
\]
An instance is \emph{$X$-bit rational} if every entry is $p/p'$ with
$p,p'\in\Z$, $p'\ge1$ and $|p|,p'\le 2^X$. A model for explicit exponents
should satisfy the following.
\begin{enumerate}[label=(R\arabic*)]
\item\label{app:R1} \textbf{The algorithm of~\cite{openai2026} has a
  finite exponent.} It is the basis of this line of work, including
  ours; a model in which it is not strongly polynomial of any degree
  cannot be the model in which improvements to it are measured.
\item\label{app:R2} \textbf{Packing is not free.} Work on long
  constructed numbers must be charged so that it shows in the
  exponent. In particular an arithmetic-model exponent must not
  transfer to the model automatically.
\item\label{app:R3} \textbf{Naturalness.} A reader should be able to
  accept the model without an ad hoc constant, a restriction to a
  regime of inputs, or a special-purpose type system; ideally it is a
  standard model.
\end{enumerate}

\subsection{Two facts}

The analysis of every candidate model rests on two facts. The first
concerns the large-proxy branch of the signature search: its numbers are
short relative to the precision, but it cannot be run in a word RAM at a
cost polynomial in the dimension. The second is a transfer principle for
models that allow polynomial dependence on the input precision.

\paragraph{The large-proxy branch.}
The signature search compares logarithms of leading coefficients
$\zeta_u$ of minors using short data (Section~\ref{ls:minors-sub}). Our
proxies and sign tests follow~\cite[Section~5.5]{openai2026}, which has
the same two branches: rounded logarithms below a cutoff, and exact
comparisons of products of powers of minors and of two above it. The
following discussion therefore applies to the preprint's algorithm as
well. The proxy of $\zeta_u$ is a short multiple of $1/H_*$ found by a squaring
ladder $2,2^2,2^4,\ldots$ that stops once it passes $|\zeta_u|$ or
$|\zeta_u|^{-1}$, unless $|\log_2|\zeta_u||\ge T_{\rm cut}$; then the
proxy is \emph{large}, and the sign tests compare monomials
\[
  2^{c_0}\prod_u |\zeta_u|^{e_u}
\]
whose integer exponents are bounded by a fixed power of $T_{\rm cut}$
(Section~\ref{ls:decoder-sub}). Here $N=O(m+1)$ is the slack dimension
of Section~\ref{ls:section}, $D_*=\softO(N^2)$, and
$\log T_{\rm cut}=\softO(D_*^2)=\softO(N^4)$ by Table~\ref{ls:scales},
so $T_{\rm cut}$ is exponential in the dimension.

\begin{lemma}\label{app:large-branch}
There is a fixed polynomial $p$ such that, on $X$-bit rational input,
every leading coefficient satisfies
$|\log_2|\zeta_u||\le p(m+n+2)(X+1)$. Consequently the large-proxy
branch is entered only if $X+1\ge T_{\rm cut}/p(m+n+2)$. Every number it
forms then has length polynomial in $m+n$ and $X$, and if $n\le m+1$
this length is at most $(X+1)^{O(1)}$.
\end{lemma}

\begin{proof}
By the proof of Lemma~\ref{ls:original}, after clearing denominators
the entries of the row bases $B,B'$ are ratios of integers of length at most $p_0(m+n+2)(X+1)$ for
a fixed polynomial $p_0$. By Lemma~\ref{ls:leading}, $\zeta_u$ is an
integer polynomial of degree at most $N$ in these entries, with
coefficients of polynomial length; hence $\zeta_u$ is a ratio of two
integers of length at most $p(m+n+2)(X+1)$. As $\zeta_u\ne0$, both
$|\zeta_u|$ and $|\zeta_u|^{-1}$ are below $2^{p(m+n+2)(X+1)}$, which
gives the first bound. If a large proxy occurs, then
$T_{\rm cut}\le p(m+n+2)(X+1)$. The numbers of the branch have length
at most a fixed power of $T_{\rm cut}$ times $p(m+n+2)(X+1)$, which is
polynomial in $m+n$ and $X$. If $n\le m+1$, then
$\log T_{\rm cut}$ grows faster than $\log p(m+n+2)$, so
$T_{\rm cut}\ge p(m+n+2)^2$ for large $m$. Then $p(m+n+2)\le X+1$
and $T_{\rm cut}\le(X+1)^2$, so every fixed power of $T_{\rm cut}$ and
of $m+n+2$ is at most a fixed power of $X+1$.
\end{proof}

Thus the cost of the branch is polynomial in the precision $X$. It is
not polynomial in the dimension alone, as the next lemma and its
corollary show. The models below differ in which of these two measures
they charge.

\paragraph{A lower bound in the word RAM.}
The decoder of Lemma~\ref{ls:decoder} starts each phase by computing
dyadic numbers within $2^{-1000D_*^2}$ of the coordinates of the learned
vector of logarithms divided by its largest entry. The rounding step
of~\cite[Section~5]{openai2026} likewise computes, by binary search, a
rational vector within a precision fixed by the dimensions of a
normalized vector of logarithms. Such a computation must form long
numbers.

\begin{lemma}\label{app:resolution}
Fix the dimensions and all input entries except two positive entries
$x,y$, the fixed entries being rational. Let $0<\eta<1/32$, and let a
computation whose number of operations is bounded by a function of the
dimensions output a dyadic number within $\eta$ of $\log x/\log y$
whenever $x=y^r$ with $1/2<r<1$ and $y$ is large enough, except for
finitely many slopes $r$. Then for every large $X$ it forms, on some
$X$-bit rational input, a number of $\Omega(X/\eta)$ bits in lowest
terms. In particular it costs $\Omega(1/\eta)$ word operations
in the word RAM of (M2) below.
\end{lemma}

\begin{proof}[Proof sketch]
Unroll the computation into a tree; on each path every scalar is a
rational function of $x$ and $y$, and every test is the sign of a
polynomial. Let $H=\lfloor1/(8\eta)\rfloor$. If some scalar has
degree at least $H$ in $x$ on a path followed on an open set, fix $y$
to a suitable rational and take $x=a/2^l$ with $a$ odd: the reduced
numerator or denominator then has at least $lH-O(1)$ bits, because
two coprime binary forms take values whose greatest common divisor
divides a fixed integer. Otherwise every test polynomial has degree
less than $2H$ in $x$. On the ray $x=y^r$ its monomials become powers
$y^{ir+j}$ with $|i|<2H$, and two such exponents coincide only at
rationals $r$ with denominator less than $2H$, none of which lies in
$(1-1/(2H),1)$. Hence every test, and every divisor, which is not
identically zero, has the same eventual sign for all $r$ in this
interval. The computation follows one path there and outputs one
dyadic number, which cannot be within $\eta$ of $r$ on an interval of
length $1/(2H)\ge4\eta$.
\end{proof}

\begin{corollary}\label{app:word-lower}
Run the algorithm of Theorem~\ref{thm:lp-main} on $n=1$, $b=c=0$,
$A=(1,x_1,\ldots,x_{m-1})^\top$ with $x_1=y$, $x_2=x=y^r$ and the
other entries zero. For every large $X$ it makes
$2^{\Omega(D_*^2)}=2^{\Omega(m^4\log^2(m+2))}$ word operations on
some $X$-bit rational input, and so does any implementation of the
first phase of its decoder. Its degree in (M2) is not finite.
\end{corollary}

\begin{proof}[Proof sketch]
By the column scan of Lemma~\ref{ls:original}, the first row of the
slack basis is
\[
 (-1,-x_1,\ldots,-x_{m-1},0),
\]
and the descent of the
signature search requests the cofactor list of this single row first
in every query. Once $\log y>2^{200D_*^2}$, the decoder rejects
$\log x_1$ against the empty list and $\log x_2$ against
$(\log x_1)$, since $r$ is not an integer; both are appended. The next
query prepares the decoder for the list $(\log y,\log x)$, whose first
phase outputs a dyadic within $2^{-1000D_*^2}$ of $r$.
Lemma~\ref{app:resolution} with $\eta=2^{-1000D_*^2}$ gives the bound,
whatever the order of the list entries.
\end{proof}

A repair cannot simply make this phase coarser. The phase must find a
proper subspace of $\R^s$, for a list of length $s$, that contains
every ternary vector $a\in\{-1,0,1\}^s$ which the approximation $p$
of the normalized vector $u$ cannot distinguish from a relation, that
is, every $a$ with $|a^\top p|\le\|a\|_1\eta$ when
$\|p-u\|_\infty\le\eta$. Lemma~\ref{ls:decoder} meets this
requirement. Suppose any procedure meets it with a precision $\eta$
fixed by the dimensions. Build from Sylvester--Hadamard blocks a
$k\times k$ ternary matrix $H$ with $H^\top H$ diagonal, let $S$ be
the shift matrix, and put
$M=\left(\begin{smallmatrix}I&H\\ SH^\top&I\end{smallmatrix}\right)$
with $k=\lfloor(s-4)/2\rfloor$. Then $\det M=1$, but $Mz$ is a unit vector for an
integer vector $z$ with $\|z\|_\infty\ge P=2^{(s/2)\log s-O(s)}$,
so all rows of $M$ nearly vanish at $z/\|z\|_\infty$. Taking $u$
close to this direction, with four spare coordinates whose signed pairs
absorb the error of $p$, every row of $M$ lies in the required
subspace unless $\eta\le2/P$. Hence $1/\eta\ge2^{(s/2)\log s-O(s)}$,
and Lemma~\ref{app:resolution} again gives exponential word cost. This
holds even if the repaired algorithm makes different decisions and
decides no sign exactly. It does not exclude a decoder whose precision
depends on the input, or a different algorithm.

One might hope to compare the logarithms
$\Lambda=c_0+\sum_u e_u\log_2|\zeta_u|$ approximately instead of the
monomials. Deciding exact signs from approximations moves the
difficulty into the precision. Lower bounds for nonzero linear forms
in logarithms~\cite{BakerWustholz1993,Matveev2000} have the form
$|\Lambda|\ge\exp(-C(r)\log E\prod_u h(\zeta_u))$ for $r$ terms,
exponents bounded by $E$ and heights $h(\zeta_u)$, where $C(r)$ grows
exponentially in $r$ in Matveev's form~\cite{Matveev2000}. The required
precision is therefore exponential in the number of terms, and
polynomial in $X$ with degree $r$. Approximate
comparisons would be cheap, but they change what the algorithm decides,
and its correctness proof would have to be redone.

\paragraph{The precision split.}
The second fact shows that any allowance polynomial in $X$ makes the
arithmetic exponent transferable.

\begin{proposition}[Transfer]\label{app:transfer}
Let $\gamma>9$. Suppose an algorithm solves linear programs in the
sense of Theorem~\ref{thm:lp-main} with $O(F_{\gamma,k})$
arithmetic-model operations and, on $X$-bit rational input, forms only
numbers of binary length polynomial in $m$, $n$ and $X$. Then there is
an algorithm with $O(F_{\gamma,k'})$ arithmetic-model operations, for a
constant $k'$, such that on $X$-bit rational input the same execution,
charged by the bit lengths of its operands, costs
$O(F_{\gamma,k'}(X+1)^{k'})$ bit operations.
\end{proposition}

\begin{proof}[Proof sketch]
\emph{Reduction.} Select a basis of original columns of the matrix with
rows $A$ and $c^\top$, by elimination with Schur complements, and drop
the other columns. This preserves every attainable pair
$(Ax,c^\top x)$, so certificates extend by zeros, and leaves a core of
$O((m+1)^2)$ input entries with at most $m+1$ columns. After clearing
denominators row by row, fraction-free elimination makes
$O((m+n+2)^3)$ operations on minors of order at most $m+2$, of
$O((m+n+2)^2(X+1))$ bits. This is $\softO((m+n+2)^5(X+1))$ bit
operations, within the $(m+n+2)^9$ term.

\emph{Recognition.} Fix an integer $\ell\ge1$ with $9+2/\ell<\gamma$
and put $\lambda=\lceil(m+2)^{1/\ell}\rceil$. For each core entry run a
continued-fraction expansion that accepts only a representation $p/p'$
with $|p|,p'\le2^\lambda$. Each partial quotient is compared first with
$2^\lambda+1$, built by doubling, and the entry is rejected if it is
larger; otherwise the quotient is found by binary search among powers
of two. The remainder is inverted and the expansion repeated; since
continuants grow at least like Fibonacci numbers, $O(\lambda)$ steps
suffice for an accepted fraction, and the entry is rejected after that
many. An accepted fraction is checked by an exact equality. No floor
operation is used. This costs $\mathrm{poly}(\lambda)$ operations per
entry, on numbers of $O(X+\lambda)$ bits when the input is $X$-bit
rational. On a real entry that is not such a fraction the test
rejects, so a real input reaches the next step only if it is exactly a
$\lambda$-bit rational instance.

\emph{The short case.} If every core entry is accepted, solve the core
exactly with explicit bit strings. After clearing denominators each of
the three certificate systems is $Gu=g$, $u\ge0$ with $\nu=O(m+1)$ rows
and columns and integer entries of $P=O(\nu\lambda)$ bits. If it is
feasible, it has a solution of $Q=O(\nu^2\lambda)$ bits (Cramer's rule
on a basic solution); otherwise a Farkas vector of $Q$ bits exists. Hence the
system is feasible if and only if a box-bounded relaxation with
tolerance $2^{-O(Q)}$ is nonempty, and in the feasible case the
relaxation contains a ball of some radius $\varrho=2^{-O(Q)}$. A
central-cut ellipsoid method decides this in $O(\nu^2Q)$ iterations.
The usual analysis needs precision proportional to the number of
iterations, which would cost extra powers of $\nu$. To keep every
number at $O(Q)$ bits, round the center and shape to a grid of mesh
$\delta=2^{-O(Q)}$ after each step, add $2\nu\delta$ times the identity
to the rounded shape and inflate it by a factor $1+O(1/\nu^2)$; the
added multiple of the identity exceeds the rounding error in operator
norm, so the shape stays positive definite even when the set is empty.
Whenever the largest diagonal entry of the shape exceeds a fixed
multiple of the squared box radius, cut along that coordinate instead
of a violated constraint. These slab cuts keep the trace, and hence all
entries, at $2^{O(Q)}$, and still shrink the volume by
$e^{-\Omega(1/\nu)}$. While the ellipsoid contains the ball of radius
$\varrho$, its shape is at least $\varrho^2$ times the identity, so
rounding never loses a feasible point; guards on the trace and the
center, and the iteration bound, reject the empty case. With
quasi-linear integer multiplication~\cite{harvey2021} on the tapes, one
iteration costs $\softO(\nu^2Q)$ bit operations, so one feasibility test
costs $\softO(\nu^4Q^2)$. Testing the three systems, and then deleting
columns one at a time while feasibility persists to reach a basic
solution, takes $O(\nu)$ tests, for a total of
$\softO(\nu^5Q^2)=\softO((m+1)^{9}\lambda^2)=\softO((m+2)^{9+2/\ell})$,
which is $O(F_{\gamma,k})$. The final exact solve on the remaining independent
columns has the same cost.

\emph{The long case.} If some entry is rejected, run the given
algorithm on the core; its operation count is unchanged. On $X$-bit
rational input rejection gives $X>\lambda\ge(m+2)^{1/\ell}$, so
$m+2\le(X+1)^\ell$. The core has $O((m+1)^2)$ entries, so every number
the algorithm forms has length polynomial in $m$ and $X$, hence at most
$(X+1)^{O(\ell)}$, and every operation, copy and tape step costs
$(X+1)^{O(\ell)}$ bit operations. The arithmetic count and the bit count
refer to one execution: recognition reads only scalars, never their
encodings, so the branch taken is determined by the scalar operations.
\end{proof}

The exact solver runs only on inputs that recognition has verified to
be $\lambda$-bit rational, where it is exact and polynomial in the
dimension. Every other real input takes the strongly polynomial
branch.

\subsection{Candidate models}

\paragraph{(M0) The arithmetic model.}
This is the model of~\cite{openai2026} and of
Theorem~\ref{thm:lp-main}; together with the polynomial-size condition
it is the standard definition of a strongly polynomial algorithm. It
satisfies \ref{app:R1} and \ref{app:R3} and fails \ref{app:R2}.

\paragraph{(M1) Bit cost with a polynomial precision allowance.}
In addition to (M0), require that the same algorithm on $X$-bit
rational input runs in $O(F_{\gamma,k}(X+1)^k)$ bit or logarithmic-word
operations. After the column reduction in the proof of
Proposition~\ref{app:transfer}, which gives $n\le m+1$,
Lemma~\ref{app:large-branch} shows that the large-proxy branch costs a
polynomial in $X$, so \ref{app:R1} holds, and the model is
natural. But by Proposition~\ref{app:transfer} every arithmetic
exponent above $9$ with polynomial heights transfers to it, packed
exponents included, so \ref{app:R2} fails. Above the threshold $9$,
(M1) gives the same exponents as (M0) with the polynomial-size
condition.

\paragraph{(M2) Word RAM with input-sized words.}
Let words have at least $X+\lceil\log_2(mn+2)\rceil$ bits, so that every
input number fits in one word, charge every word operation one unit,
charge an operation on a scalar of $B$ bits by the word operations of a
multi-word implementation, and require $O(F_{\gamma,k})$ word operations
with no factor depending on $X$. This is a standard model. Long
constructed numbers are charged by their length in words, and
Proposition~\ref{app:transfer} no longer applies: its long case costs a
factor $(X+1)^{O(\ell)}$, which (M2) does not allow. So \ref{app:R2} and
\ref{app:R3} hold. By Corollary~\ref{app:word-lower}, however, our
algorithm has no finite degree in this model, and by
Lemma~\ref{app:resolution} the same holds for every implementation of
a decoder that approximates normalized logarithms to a precision fixed
by the dimensions, as the rounding step of~\cite{openai2026} does;
\ref{app:R1} fails. A factor
$\log^k(X+2)$, which is harmless for \ref{app:R2}, does not change
this.

\paragraph{(M3) (M2) with an additive allowance $k(X+1)^c$ for a fixed $c$.}
For a large enough fixed $c$ the large-proxy branch fits by
Lemma~\ref{app:large-branch}, and because $c$ is fixed the precision
split of Proposition~\ref{app:transfer} gains much less. But the choice
of $c$ has no justification other than the size of one branch of one
algorithm; a different algorithm, or a different cutoff, would call for
a different $c$. \ref{app:R3} fails.

\paragraph{(M4) Bit cost only at polynomial precision.}
Require the bound of (M2) only on instances with $X\le(m+2)^a$, for
every constant $a$, with constants depending on $a$. For $X$ polynomial
in $m$ the large-proxy branch does not occur once $m$ is large, so
\ref{app:R1} is plausible, and the precision split no longer transfers
exponents. But
there is no reason to care about bit cost only for inputs of polynomial
precision, and packing guarded by a test $|x|\ge2^{2^{m}}$, which a
stopped squaring ladder implements, escapes the requirement altogether.
\ref{app:R3} fails, and \ref{app:R2} holds only partly.

\paragraph{(M5) Input-derived numbers free, constructed numbers charged.}
One could charge unit cost for numbers derived from the input and bit
length for numbers the algorithm constructs. Making this precise is the
difficulty. If derivation is tracked through data only, a constructed
packed integer becomes input-derived by adding $x-x$ for an input entry
$x$; if it is tracked through control as well, a single comparison with
the input taints the whole computation. If instead one bounds the
height of every intermediate value in terms of the heights of the
inputs, the squaring ladder already violates any bound that does not
depend on the input magnitudes, and the algorithm is not strongly
polynomial in such a model. Either \ref{app:R2} or \ref{app:R1} fails,
and the formalization is not natural.

\paragraph{(M6) Formal-size accounting.}
One can charge every scalar by the size of its formal description: the
size of the arithmetic circuit producing it from the input, the
coefficient norm and the degree of the rational function it computes,
together with a separate register type for positive products
$\prod_i a_i^{e_i}$ that may only be multiplied, divided, copied and
compared, charged by the bit lengths of their exponents. A packed
integer then pays its length, so \ref{app:R2} holds, and the
large-proxy monomials are products with polynomially long exponents, so
\ref{app:R1} holds. But the model is long to state, the product type
exists only to accommodate comparisons of the kind used
in~\cite{openai2026}, every claim would need formal-size bounds for
every scalar, and the resulting exponent is no longer the exponent of
any running time. \ref{app:R3} fails.

\subsection{Summary and choice of model}

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lccc@{}}
\toprule
Model & \ref{app:R1} & \ref{app:R2} & \ref{app:R3}\\
\midrule
(M0) arithmetic model & yes & no & yes\\
(M1) bit cost, factor $(X+1)^k$ & yes & no (Prop.~\ref{app:transfer}) & yes\\
(M2) word RAM, input-sized words & no (Cor.~\ref{app:word-lower}) & yes & yes\\
(M3) (M2) $+\,k(X+1)^c$, fixed $c$ & yes, for large $c$ & largely & no\\
(M4) (M2) at polynomial precision only & plausibly & partly & no\\
(M5) input-derived vs.\ constructed & no, or \ref{app:R2} fails & -- & no\\
(M6) formal-size accounting & yes & yes & no\\
\bottomrule
\end{tabular}
\caption{Candidate models for explicit linear-programming exponents
against requirements \ref{app:R1}--\ref{app:R3}.}
\label{app:model-table}
\end{table}

Table~\ref{app:model-table} summarizes the comparison. The difficulty
comes from the algorithm of~\cite{openai2026}: its decoder needs the
direction of a vector of logarithms to a precision exponentially small
in the dimension, and on short inputs with long logarithms this forces
numbers whose length is not bounded by a polynomial in the dimension
(Corollary~\ref{app:word-lower}). A model that charges bit length
uniformly in the input precision does not accommodate it; a model that
accepts it by allowing polynomial dependence on the precision admits
the precision split of Proposition~\ref{app:transfer}, under which
packing is free again; and the intermediate models we found are
tailored to the size of this one branch. We do not claim that no
natural model meets all three requirements, only that none of those we
know does, and that the obstruction is the large-proxy branch rather
than a feature of our own algorithm; the remark after
Corollary~\ref{app:word-lower} shows that coarsening that branch does
not help.

We therefore state Theorem~\ref{thm:lp-main} in the arithmetic model
(M0), the standard model for strongly polynomial algorithms and the
model of~\cite{openai2026}. Its exponent bounds arithmetic operations,
with intermediate numbers of polynomial binary length; it is not an
exponent of bit running time, and packing is permitted, as it is in the
standard definition.

\end{document}